\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Uniqueness of Transition Paths in the Aiyagari Model: Productivity Shocks and Capital Income Tax Reforms in a Heterogeneous-Agent Economy with Incomplete Markets},pdfauthor={Tohid Atashbar}]{hyperref}
\allowdisplaybreaks[1]
\makeatletter\g@addto@macro\UrlBreaks{\do\_\do\-}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}

\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}
\newcommand{\E}{\mathbb E}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\title{\vspace{-3em}{\normalsize Uniqueness and Dynamics in the Aiyagari Model --- Research Series, Paper 4\thanks{This paper is Paper~4 of the research series \emph{Uniqueness and Dynamics in the Aiyagari Model}. All four papers of the series are work in progress; for the most recent version of each, readers should check its GitHub repository: Paper~1, \emph{A Unique Steady State Does Not Guarantee Convergence in the Aiyagari Model}, \url{https://github.com/tatashbar/aiyagari-unique-steady-state-no-convergence}; Paper~2, \emph{A Unique Steady State Does Not Determine the Future in the Aiyagari Model}, \url{https://github.com/tatashbar/aiyagari-unique-steady-state-dynamic-multiplicity}; Paper~3, \emph{Stationary Uniqueness, Dynamic Determinacy, and Global Convergence in the Aiyagari Model}, \url{https://github.com/tatashbar/aiyagari-uniqueness-determinacy-convergence}; Paper~4, \emph{Uniqueness of Transition Paths in the Aiyagari Model}, \url{https://github.com/tatashbar/aiyagari-unique-transition-paths}.}}\\[1.2ex] Uniqueness of Transition Paths in the Aiyagari Model\\[.6ex] {\large Productivity Shocks and Capital Income Tax Reforms\\ in a Heterogeneous-Agent Economy with Incomplete Markets}}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.2, 28 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check \url{https://github.com/tatashbar/aiyagari-unique-transition-paths}.}}
\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\maketitle

\begin{abstract}
\noindent Does a policy reform lead to exactly one transition path? We study perfect-foresight transitions after a permanent and unanticipated change in the Aiyagari model, with heterogeneous agents, incomplete markets and capital. In a two-state annual economy with log utility, exactly one equilibrium path starts from the old stationary distribution after a productivity change between $-15.3\%$ and $+11.9\%$, after the repeal of a capital income tax of $10$ or $20$ percent, and after the introduction of a tax of exactly $10$ percent. We impose no terminal condition. For productivity changes between $-1.8\%$ and $+2.1\%$ we prove convergence to the new steady state; for larger changes at log utility and for these tax reforms it is open. In the same economy exactly one path follows a productivity change of up to $10$ percent in either direction at risk aversion exactly two, and of up to one percent at risk aversion exactly three. It converges to the new steady state, and we prove no rate. At risk aversion one, two and three, sufficiently small changes of productivity, or of a tax near zero, give exactly one path, which converges geometrically. In a five-state economy with extreme parameters, not a calibration, at least two paths follow a productivity increase, and an increase of $0.1$ percent raises ex ante welfare on one and lowers it on the other, against the old stationary allocation. These proofs are computer-assisted. This is Paper~4 of the series ``Uniqueness and Dynamics in the Aiyagari Model'', which has four papers; the footnote on page~1 lists them with their repositories. The paper has not yet been peer reviewed.
\end{abstract}


\section{Introduction and main results}\label{sec:intro}
A researcher studies a permanent change of productivity, or the repeal of a tax on capital income whose proceeds are rebated equally to households. The economy starts from the stationary distribution of wealth and earnings under the old regime. The researcher computes a path for capital, wages and interest rates that ends at the new steady state. If the new steady state is unique, it tells the researcher where a convergent path must end. It does not say whether another path starts from the same distribution. The question of this paper is when there is no other path.

We answer it for the two-state annual benchmark of Paper~2 of this series and for changes that are permanent and unanticipated. The literature calls such a change an ``MIT shock''. There is no aggregate risk, and households have perfect foresight after the change. The discount factor is $.96$, output is $K^{.36}$, depreciation is $.08$, earnings are $.8$ and $1.2$ and stay the same with probability $.9$, and households cannot borrow.

\begin{theorem}[Exactly one transition path at log utility; computer-assisted]\label{thm:main}
Take the annual benchmark with log utility. Start from the stationary joint distribution of assets and earnings before the change. In each of the following cases exactly one perfect-foresight equilibrium path exists.
\begin{enumerate}
\item At zero tax, productivity is multiplied permanently by a factor $A$ with
\[
 .8467\le A\le1.1197 .
\]
The exact range is $1.297^{-16/25}\le A\le.838^{-16/25}$. If in addition $.9817\le A\le1.0218$ (exactly, $1.02929^{-16/25}\le A\le.96679^{-16/25}$), capital and prices converge geometrically to their values in the new stationary equilibrium, and the joint distribution converges to its stationary distribution.
\item A tax on net capital income of $10$ percent, or of $20$ percent, with equal rebates, is repealed.
\item A tax on net capital income of exactly $10$ percent, with equal rebates, is introduced.
\end{enumerate}
No terminal condition is imposed: the statement excludes every other path, whether or not it converges.
\end{theorem}

\noindent At log utility convergence is open for productivity changes outside the smaller range and for all three tax reforms. For the introduction of a tax, the rate is $10$ percent and no other. The proofs do not cover rates between zero and $10$ percent, except for rates that are sufficiently small in the sense of the next theorem.

\begin{theorem}[Small changes; computer-assisted]\label{thm:small}
Take the annual benchmark with relative risk aversion $\gamma\in\{1,2,3\}$. There is a number $\epsilon>0$ with the following property. Start at the old stationary distribution and either change the tax between any two rates in $[0,\epsilon)$, or multiply productivity at zero tax by any number in $(1-\epsilon,1+\epsilon)$. Then both economies have a unique stationary equilibrium, and there is exactly one perfect-foresight equilibrium path. Capital, prices and the joint distribution converge geometrically to the new steady state. For the distribution, distance is the mean absolute difference in wealth under a coupling with common labor states.
\end{theorem}

\noindent The theorem gives no value of $\epsilon$. At risk aversion two and three, Section~\ref{g2:sec} gives an explicit range of productivity changes for which exactly one path exists. It is minute: the changes are a few parts in a billion. The next two results, proved by a different argument, cover productivity changes of ordinary size at these two values.

\paragraph{Productivity changes of ordinary size at risk aversion two and three.} Theorem~\ref{ra2:thm} in Section~\ref{ra2:sec} treats relative risk aversion exactly two. In the annual benchmark at zero tax, start from the stationary joint distribution before the change and multiply productivity permanently and without warning by any factor $A\in[.90,1.10]$. Then exactly one perfect-foresight equilibrium path exists, and capital and the joint distribution converge to the new steady state. Theorem~\ref{ra3:thm} in Section~\ref{ra3:sec} gives the same conclusion at relative risk aversion exactly three for $A\in[1.016^{-16/25},.984^{-16/25}]$, which contains $[.989893,1.010376]$ and so a change of one percent in either direction. Both theorems are computer-assisted, impose no terminal condition and give no rate of convergence. They hold for this calibration and for these two values of risk aversion. Values between one and two, between two and three and above three are not covered, larger changes at risk aversion three are not decided, and no tax change of ordinary size is covered at risk aversion two or three.

\begin{theorem}[Existence and bounds for specified changes]\label{thm:specified}
Take any of the seventeen earnings processes of Section~\ref{app:grid} with $(\beta,\alpha,\delta)=(.96,.36,.08)$, relative risk aversion $1\le\gamma\le5$, and any of the following permanent and unanticipated changes: the tax on net capital income moves from zero to $10$, $20$ or $36$ percent, or from any of these rates to zero; or productivity at zero tax is multiplied by $1\pm.01$, $1\pm.05$ or $1\pm.10$. A stationary equilibrium exists before and after the change, and from every stationary distribution of the old economy there is at least one perfect-foresight equilibrium. Let $K_R$ be the stock at which the discounted after-tax return of the new economy equals one, and $M$ the largest stock that the new technology can maintain. Every such path satisfies
\[
 1-.3(.99)^t\le\frac{K_t}{K_R}\le\frac{\max\{K_0,M\}}{K_R}.
\]
For each fixed initial distribution and change there are $\eta>0$ and a finite $N$ such that $K_t\ge(1+\eta)K_R$ on every path at every $t\ge N$. If capital converges, prices and the joint distribution converge to a stationary equilibrium, with convergence of mean wealth.
\end{theorem}

\noindent This theorem is proved without a computer. It gives no value of $N$ or $\eta$, and it does not say how many paths there are.

\paragraph{What is decided and what is not.} Table~\ref{tab:cases} counts the changes of Theorem~\ref{thm:specified} at the five integer values of risk aversion. Of $1{,}020$ cases, exactly one path is proved in $17$, all of them in the two-state benchmark: nine at log utility, six at risk aversion two and two at risk aversion three. In ten of the $17$ convergence is proved as well: productivity changes of $+1\%$ and $-1\%$ at all three values, and of $\pm5\%$ and $\pm10\%$ at risk aversion two. In the other $1{,}003$ cases we know that a path exists and where it can go. We do not know whether it is the only one or whether it converges, and we give no second path for any of them.

\begin{table}[ht]
\centering
\caption{Annual experiments at risk aversion $1,\ldots,5$. Existence and the bounds of Theorem~\ref{thm:specified} hold in every row.}\label{tab:cases}
\small
\begin{tabular}{@{}llllr@{}}
\toprule
Earnings states and change & $\gamma$ & Number of paths & Convergence & Cases\\
\midrule
Two, productivity $\pm1\%$ & $1$, $2$, $3$ & One & Proved & 6\\
Two, productivity $\pm5\%$, $\pm10\%$ & $2$ & One & Proved & 4\\
Two, productivity $\pm5\%$, $\pm10\%$ & $1$ & One & Open & 4\\
Two, repeal of a tax of $10\%$ or $20\%$ & $1$ & One & Open & 2\\
Two, introduction of a tax of $10\%$ & $1$ & One & Open & 1\\
\midrule
Two, other tax changes & $1$--$5$ & Not decided & Open & 27\\
Two, productivity $\pm5\%$, $\pm10\%$ & $3$ & Not decided & Open & 4\\
Two, productivity changes & $4$, $5$ & Not decided & Open & 12\\
Three or five, tax changes & $1$--$5$ & Not decided & Open & 480\\
Three or five, productivity changes & $1$--$5$ & Not decided & Open & 480\\
\midrule
Total & & & & 1,020\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{An economy with more than one path.} A unique steady state before and after the change is not enough for a unique path. Section~\ref{sec:five} gives an economy with five earnings states in which the stationary equilibrium is unique at every level of productivity and at least two paths follow a permanent productivity increase of $.1$, $1$, $5$ or $10$ percent from the same initial distribution. Households start with the same assets, earnings and current prices on both paths, and they expect different future prices. Both expectations come true, and neither path settles down. After an increase of $.1$ percent, ex ante welfare rises by about $.298$ percent of consumption on one path and falls by about $.149$ percent on the other, against the old stationary allocation. The opposite signs come from leaving the stationary path and not from the reform (Section~\ref{sec:welfare}). The example has a discount factor of $.42$, a capital share of about $.1$ percent and depreciation of $97$ percent. It is not a calibration, and it lies more than ten interval widths away from the annual parameter ranges in the measure of Section~\ref{app:distance}. It shows what a unique steady state alone does not exclude.

\paragraph{How the proofs work.} The proofs at log utility have two parts. The first bounds capital on every possible path. Suppose that capital were too high at some date. The Euler inequalities then bound consumption from below, so households cannot have saved much, and capital must already have been high the period before. Repeating the argument contradicts either a bound already established or the initial distribution. A separate argument keeps capital from falling too far. The second part compares two paths that stay within these bounds. We give both paths the same initial households and the same later earnings, multiply the difference of the Euler inequalities by the difference in saving, and average. The terms that measure the redistribution of wealth between households absorb only a part of the positive term in the squared difference of the two capital stocks. Summing over all dates gives a positively weighted sum of squares that is at most zero, so the two paths have the same capital at every date.

Existence follows from a fixed-point argument on sequences of capital stocks, which also requires no terminal condition. For convergence, and for small changes, we use the same comparison with weights that do not fall over time. For small changes it bounds the distance between two trial paths by the distance between their market-clearing errors. For the convergence part of Theorem~\ref{thm:main} it compares a trial path with the stationary path. In both cases it allows us to construct an equilibrium path that approaches the new steady state geometrically. The exclusion of all other paths, proved separately, identifies this path with the only equilibrium.

The proofs for productivity changes of ordinary size at risk aversion two and three do not use one fixed band of prices around the steady state. They bound the prices of the constructed path separately at each date before $96$ and at all dates from $96$ on together. Near one of finitely many computed trial paths, $1{,}985$ at risk aversion two and $257$ at risk aversion three, they construct a path that clears markets at every date and converges. A separate comparison of this path with an arbitrary other one excludes every other path.

\paragraph{Two proofs for productivity changes.} Two separately obtained proofs cover productivity changes at log utility. The first, in Section~\ref{sc:sec}, turns the change of productivity into a change of the scale of initial assets and uses weights that are affine in wealth. It gives the range of Theorem~\ref{thm:main}. The second, in Section~\ref{sec:dated}, uses bounds on capital that tighten over time. It gives the smaller range $[.90,1.10]$ for $A$, and it also covers the repeal of a tax, for which it is needed.

\paragraph{What the proofs take from the other papers of the series.} We refer to the other three texts as Papers~1, 2 and~3 (Atashbar, 2026a, 2026b and~2026c). The proofs take the results on the stationary equilibria of the benchmark, and several finite tests, from Paper~2. In particular we use its Sections~11.2, 14 and~20 and its Theorems~3, 4, 7, 17, 18, 19, 21 and~24. Section~\ref{ra2:sec} uses the bounds of its Section~20.1 and a comparison of saving at two returns from the proof, not the statement, of its Theorem~17 (Section~19.1). Section~\ref{ra3:sec} uses its Sections~20.1, 20.2, 20.4 and~20.7, among them a comparison of saving from the proof, not the statement, of its Theorem~19. Paper~2 shows that the stationary path is the only path from the stationary distribution when nothing changes, at risk aversion one, two and three. After a reform the initial distribution is not the stationary distribution of the new economy, and that argument does not apply. The present paper compares two paths that both move.

\paragraph{Plan.} Section~\ref{sec:model} sets out the model and the experiments. Section~\ref{sec:scale} shows that a productivity change is a change of the scale of initial assets. Section~\ref{sec:exist} proves Theorem~\ref{thm:specified}, and Section~\ref{sec:prices} gives cases with one stationary equilibrium in the presence of a tax. Sections~\ref{sc:sec} to~\ref{tx:sec} prove Theorem~\ref{thm:main}. Section~\ref{sec:small} proves Theorem~\ref{thm:small}, and Section~\ref{g2:sec} gives the explicit range at risk aversion two and three. Sections~\ref{ra2:sec} and~\ref{ra3:sec} prove the theorems on productivity changes of up to ten percent at risk aversion two and of one percent at risk aversion three. Section~\ref{sec:memory} relates convergence to the changes in capital from one date to the next. Section~\ref{sec:five} gives the five-state example and Section~\ref{sec:welfare} its welfare comparisons. Section~\ref{sec:literature} discusses related work. Section~\ref{sec:how} states how the work was carried out, the status of each result, what remains open and the limits.

\section{The model and the experiments}\label{sec:model}
A unit mass of households takes prices as given and supplies labor inelastically. Competitive firms rent capital and labor and produce $AK^\alpha$ from capital $K$ and the mean labor input of one. Capital depreciates at rate $\delta$. We take $A>0$, $\alpha,\beta,\delta\in(0,1)$, relative risk aversion $\gamma>0$ and a tax rate $\tau\in[0,1)$. The labor productivity $\ell_i>0$ of a household follows a finite Markov matrix $P$ with invariant distribution $\pi$ and mean one. A household maximizes $\E\sum_{t\ge0}\beta^tu(c_t)$ with $u'(c)=c^{-\gamma}$, which is log utility at $\gamma=1$. The only asset is capital. Consumption is positive, and saving $a_{t+1}$ is nonnegative and chosen before the earnings of the next date are known. Write
\[
 F(K)=(1-\delta)K+AK^\alpha,\qquad
 w(K)=(1-\alpha)AK^\alpha,\qquad
 r(K)=1+(1-\tau)(F'(K)-1).
\]
Here $w$ is the marginal product of labor, $F'(K)-1=\alpha AK^{\alpha-1}-\delta$ is the marginal product of capital net of depreciation, and $r$ is the gross return after the tax. At aggregate capital $K_t$ the budget of a household is
\[
 c_t+a_{t+1}=r(K_t)a_t+w(K_t)\ell_{i_t}+\tau(F'(K_t)-1)K_t .
\]
The last term is the rebate, equal for all households. It balances the tax on net capital income, which allows for depreciation. Households take prices and the rebate as given. Summing budgets gives $C_t+K_{t+1}=F(K_t)$, where $C_t$ is mean consumption.

A \emph{perfect-foresight equilibrium} consists of a deterministic sequence of positive capital stocks and optimal plans of all households, such that mean incoming wealth equals capital at every date. The joint distribution of wealth and earnings evolves by applying the saving rule and then $P$. Labor starts at $\pi$. Plans are distinguished only up to histories of probability zero. A \emph{stationary equilibrium} has constant prices and a joint distribution that is invariant under the optimal rule. ``Path'' without further qualification means a perfect-foresight equilibrium path; a \emph{trial path} is a sequence of capital stocks that need not clear markets.

\paragraph{The experiments.} At date zero households learn the new policy or the new productivity before they consume. The change is permanent, and nobody expected it. Incoming assets and labor states have the stationary joint distribution of the old economy. Only one input changes at a time: productivity is fixed when the tax changes, and the tax is zero when productivity changes. We do not require that a path converges, and we impose no condition at infinity beyond the optimality of the household plans.

\paragraph{The annual benchmark.} Throughout, $(\beta,\alpha,\delta)=(.96,.36,.08)$ in the annual experiments. The two-state benchmark has earnings $(.8,1.2)$ and probability $.9$ of staying in either state. The discount factor, capital share and depreciation rate are those of Aiyagari (1994, p.~675); the two-state earnings process is ours, and it is that of Paper~2. We normalize the original productivity to one. At log utility its stationary gross return lies in $(1.04044,1.04049)$ (Paper~2, Section~11.2). Section~\ref{app:grid} describes the processes with three and five states.

\paragraph{Notation.} The stock $K_R$ solves $\beta r(K_R)=1$, and $M$ is the positive solution of $F(M)=M$. Each section with proofs states its own units and letters, since the finite tests use different normalizations. ``Computer-assisted'' means that finitely many inequalities in the proof are checked by programs in exact rational or outward-rounded arithmetic, or in floating-point arithmetic with proved error allowances. The tables of pointwise inequalities on which the uniqueness proofs rest are checked by two separately written programs, and Section~\ref{sec:how} lists which program checks which inequality.

\section{A productivity change is a change of the scale of initial assets}\label{sec:scale}
At zero tax, a permanent change of productivity can be moved into the initial distribution by a change of units.

\begin{proposition}[Change of units]\label{prop:scale}
Let the tax be zero, and let productivity change from one to $A>0$. Put $s=A^{-1/(1-\alpha)}$. Multiplying all goods, assets and capital stocks by $s$ gives a one-to-one map between the paths of the economy with productivity $A$ that start from a distribution of $(a,i)$ and the paths of the economy with productivity one that start from the distribution of $(sa,i)$. Stationary equilibria correspond to each other in the same way. At $\alpha=.36$ we have $s=A^{-25/16}$ and $A=s^{-16/25}$.
\end{proposition}
\begin{proof}
Put $\widetilde K=sK$. Since $s^{\alpha-1}=A$, we have $\alpha\widetilde K^{\alpha-1}=\alpha AK^{\alpha-1}$, so the gross return is the same, and $(1-\alpha)\widetilde K^\alpha=s\,s^{\alpha-1}(1-\alpha)K^\alpha=s\,(1-\alpha)AK^\alpha$, so wages are multiplied by $s$. A plan is feasible in one economy if and only if the plan multiplied by $s$ is feasible in the other. The change multiplies $c^{1-\gamma}/(1-\gamma)$ by a positive constant when $\gamma\ne1$ and adds a constant to $\log c$, so the ranking of plans does not change. Mean assets equal capital in one economy if and only if they do in the other.
\end{proof}

\noindent Start from the stationary distribution at productivity one. After the change of units, the economy after the change has the old technology, and its initial assets are the stationary assets multiplied by $s$. A productivity gain makes $s$ smaller than one: households are poor relative to the new steady state. A cut makes $s$ larger than one. Table~\ref{tab:scale} gives the ranges used below at log utility; Sections~\ref{ra2:sec} and~\ref{ra3:sec} use the same change of units. A tax reform cannot be rewritten in this way, because the tax changes the shape of the distribution as well as its scale.

\begin{table}[ht]
\centering
\caption{Scale of initial assets and productivity at log utility. The values of $A$ are rounded inward.}\label{tab:scale}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Scale $s$ & Productivity factor $A=s^{-16/25}$\\
\midrule
Exactly one path (Theorem~\ref{sc:thm}) & $[.838,1.297]$ & $[.8467,1.1197]$\\
The path converges (Theorem~\ref{cv:thm}) & $[.96679,1.02929]$ & $[.9817,1.0218]$\\
\bottomrule
\end{tabular}
\end{table}

\section{Existence and bounds for every path}\label{sec:exist}
This section proves Theorem~\ref{thm:specified}. No program is needed. Section~\ref{app:exist} gives existence and a first lower bound, Section~\ref{app:grid} the earnings processes and the lower bound that rises over time, and Section~\ref{app:limit} the statements on late dates. The arguments adapt those of Paper~3, Theorems~1 to~3 and~6, to a tax with a rebate.

\subsection{Existence and a first lower bound}\label{app:exist}
Let $A>0$, $0<\alpha,\delta,\beta<1$, $1\le\gamma<\infty$,
$0\le\tau<1$. Take a strictly positive finite transition matrix
with nonconstant earnings $\ell_i$ of invariant mean one. Write
\[
 F(K)=(1-\delta)K+AK^\alpha,\quad
 r(K)\!=1+(1-\tau)(F'(K)-1),\quad
 y_i(K)=(1-\alpha)AK^\alpha\ell_i+\tau(F'(K)-1)K.
\]
These are resources, the after-tax gross return and income inclusive
of the equal rebate. Let $F(M)=M$ and $\beta r(K_R)=1$ at positive
stocks. Then $K_R<M$, since $F'(M)<F(M)/M=1$ gives $\beta r(M)<1$. Assume $\min_i\ell_i>\tau$. This suffices
for $y_i(K)>0$ on $(0,M]$, since
$y_i(K)/[(1-\alpha)AK^\alpha]\ge \ell_i-\tau$.

\paragraph{Stationarity.}
There is at least one stationary equilibrium. Every stationary
equilibrium with finite mean wealth has stock in $(K_R,M)$
and bounded wealth support. To see this, use the household budget
$c+s=ra+y_i$, $s\ge0$, taking prices as given. At each constant
$K\in(0,M]$ let $g=(\beta r)^{1/\gamma}$. The saving rule
is nondecreasing and $\min(r,g)$-Lipschitz in wealth.
For continuation consumption rules $C_j(s)$, the
threshold is
\[
 D_i(s)=\left(\sum_jP_{ij}C_j(s)^{-\gamma}\right)^{-1/\gamma}/g.
\]
At positive saving, $s+D_i(s)=ra+y_i$ and otherwise
$ra+y_i\le D_i(0)$. These relations follow from the one-sided
Euler conditions, starting at a terminal date with consumption
of cash. If the next consumption slopes in wealth are at least
$p=(r-g)^+$, then thresholds have slopes at least $p/g$.
The negative power mean increases at least one for one under
a positive common shift, by Jensen's inequality applied to its
directional derivative. Inversion gives the stated bound on
saving and restores the lower consumption slope.

The passage to infinite planning also applies to varying prices
on a compact stock interval with positive incomes. Normalize
utility to zero at one. Its positive part is bounded by
$\log^+ c$, cash grows at most geometrically from bounded wealth,
and consuming all subsequent cash gives a uniform lower bound on
per-period continuation utility. Truncated values therefore converge
locally uniformly in initial wealth and uniformly over price paths,
with error $O((n+1)\beta^n)$ at horizon $n$. Finite values and
initial decisions are continuous by backward maximization on compact
saving intervals, since zero consumption has utility $-\infty$.
Values are concave in initial wealth by mixing feasible plans.
Uniform convergence and strict concavity of the current objective
give convergence of initial decisions, including along any
sequence of coordinatewise convergent price paths and convergent
initial wealth. The Bellman rule attains the infinite optimum since
the discounted remaining value tends to zero by the same bounds.
Thus all slope and threshold comparisons pass to the limit.

For $K>K_R$ up to $M$, common earnings histories give a contraction
in wealth. Starting at zero arbitrarily far in the past yields a
unique invariant law, since $s_i(a)\le ga+\max_i y_i$ and iteration
bounds invariant support by $\max_i y_i/(1-g)$. Its mean is continuous
in $K$ by locally uniform contraction. At $M$, this mean is below
$M$ since $r(M)<1$, $r(M)M+\sum_i\pi_i y_i(M)=M$ for invariant
weights $\pi_i$, and consumption is positive. No stationary stock
can reach or exceed $M$, by aggregate feasibility.

At $K\le K_R$, $g\le\beta r<r$. Consumption is at least the
fraction $1-g/r$ of cash by the threshold slope argument. Thus
marginal utility is bounded. Its stationary Euler inequality rules
out $\beta r>1$ by integration. At equality it is a stationary
martingale, hence constant along each history by equality of
successive second moments. Summing discounted budgets then fixes
the entire present value of income at date zero, since
$r^{-n}a_n$ tends to zero in mean. This contradicts the positive
probability of arbitrarily long runs of the highest and lowest
earnings starting tomorrow, whose present-value ranges are disjoint
for long enough runs. Consequently the invariant mean diverges as
$K\downarrow K_R$. Otherwise, a subsequence with bounded means would
have a weak limit with finite mean. Local uniform convergence
of policies and tightness pass invariance to this limit by
testing against bounded continuous functions. This would supply the
excluded law. Continuity now gives a clearing stock. This reasoning
extends the stationary argument of Paper~2 (proof of its Theorem~3)
to the rebate.

\paragraph{An infinite transition.}
Start with bounded wealth, invariant labor marginal and mean
$K_0>0$. Set $U=\max(M,K_0)$ and suppose incomes remain strictly
positive through $U$, automatic for a productivity change at zero
tax and for tax changes from a stationary law at fixed productivity.
Choose $0<\epsilon<\min(K_R,K_0)$. For horizon $n$ and prices
at stocks $(K_0,K_1,\ldots,K_n)$, optimize with consumption of all
cash at $n$. Push the initial law through these choices. Map
$(K_1,\ldots,K_n)\in[\epsilon,U]^n$ into this box by projecting
mean incoming wealth at dates $1,\ldots,n$ onto $[\epsilon,U]$.
The map is continuous by the preceding argument and bounded wealth
at each fixed date. Brouwer's theorem gives a fixed point.
Take a coordinatewise convergent diagonal subsequence as $n\to\infty$.
Convergence of decisions and bounded convergence at each finite
date give infinite optimal plans and
$K_t=\min(U,\max(\epsilon,A_t))$, with $A_t$ mean incoming wealth.

Write $C_t$ for aggregate consumption. The budget is
$C_t+A_{t+1}=F(K_t)+r(K_t)(A_t-K_t)$. Induction from $A_0=K_0$
gives $A_{t+1}<U$, since $F(U)\le U$. If the earliest lower hit occurs
at $t$, then $C_{t-1}\ge F(\epsilon)-\epsilon>0$.
The household Euler inequalities and Jensen give
$C_t\ge(\beta r(\epsilon))^{1/\gamma} C_{t-1}>C_{t-1}$.
It follows that $A_{t+1}<\epsilon$. Repetition forces geometric
growth of consumption despite bounded resources. Thus both markets
clear at every date. Conversely the same descent argument for any
actual equilibrium shows $K_t\ge\min(K_0,K_R)$ throughout. At the
initial violation, use the violated stock in place of $\epsilon$ and
repeat at successively lower stocks. Returns only rise, while
$F(K)-K$ is increasing below $K_R$. The upper bound also holds for
every actual equilibrium: consumption is positive, so $K_t\le U$
implies $K_{t+1}=F(K_t)-C_t<F(U)\le U$. Euler variations are legitimate
even before proving the floor. Indeed, consumption of positive
initial cash less a sufficiently small fixed saving $h>0$, followed
by perpetual holdings $h$, gives a finite lower bound on utility.
Income plus $(r-1)h$ is uniformly positive as $r$ diverges near
zero and income has a positive floor away from zero. The discounted
positive part is finite almost surely by bounded aggregate resources.
This proves existence and a floor, without any assertion about
selection or convergence. The argument for the floor is close to that of Huggett (1997, Theorem~2),
who has bounded utility and no tax. His Theorem~1 gives the corresponding
lower bound for stationary capital.

\subsection{Seventeen earnings processes and a rising lower bound}\label{app:grid}
The two-state benchmark is one of the processes. The other sixteen are built as follows. For $n+1$ states take the count $j$ of positive signs in $n$
independent symmetric two-state chains, each retaining its sign with
probability $(1+\rho)/2$. Set $b=\sigma/\sqrt n$ and
$\ell_j=\exp((2j-n)b)/(\cosh b)^n$. The stationary binomial law gives
mean productivity one and unconditional log standard deviation $\sigma$.
Centered log earnings have conditional mean $\rho$ times their current
value and conditional variance $(1-\rho^2)\sigma^2$.
We use $n=2,4$, and we take $\rho\in\{0,.3,.6,.9\}$ and $\sigma\in\{.2,.4\}$ from Aiyagari (1994, equation~(10)). His chains have seven states and are built differently. Our chains are discrete approximations, and other processes with the same moments may behave differently. The extreme levels are $(1\pm\tanh b)^n$.
Even at $\sigma=.4$ the minimum exceeds $.36$ since $\tanh b<b$
and $b<.283$ for $n=2$, $b=.2$ for $n=4$. Thus the existence
proof covers these grids.

\paragraph{How many states?}
The same existence, floor and conditional limit arguments work for
every finite $n$ with $(1-\tanh b)^n>\max(\tau_{\rm old},\tau_{\rm new})$.
There is no size ceiling for the productivity experiment.
For the full tax and dispersion range this sufficient condition
reaches six states. Indeed the inverse minimum is
$\exp(\sigma\sqrt n)\cosh(b)^n$.
For $n\le5$ it is at most $\exp(.4\sqrt5+.08)<e<25/9$,
using $\log\cosh b\le b^2/2$ by integration.
At $\sigma=.4$, $n\ge6$, the inverse minimum exceeds
$1.08\sum_{k=0}^4 .97^k/k!>25/9$ by
$\cosh b\ge 1+b^2/2$ and $.4\sqrt6>.97$.
This identifies where the income test stops covering the $.36$ tax.
It does not establish any failure of existence or classify additional
paths. The enumerated grids keep the middle state at centered log earnings zero.

Set $d=1-\delta$, $m=\delta+(1/\beta-1)/(1-\tau)$,
$K_R=(\alpha A/m)^{1/(1-\alpha)}$ at the new policy and
$x=K/K_R$. In these units resources are $f(x)=dx+(m/\alpha)x^\alpha$.
Let $R(x)=1+(1-\tau)(m x^{\alpha-1}-\delta)$ and $g(x)=(\beta R(x))^{1/\gamma}$.
For all the specified changes, including productivity cuts, and all
$1\le\gamma\le5$, every equilibrium satisfies
\[
 x_t\ge 1-.3(.99)^t,\qquad
 x_{t+1}\ge T(x_t)=1+.99(\min\{1,x_t\}-1).
\]
Indeed the old stationary capital exceeds the old critical stock.
The ratio of old to new critical stocks exceeds $.7$ since
$.121<m<.146$ and $(.121/.146)^{5/3}>.7$
for tax changes, while $1/1.1^2>.7$ for productivity changes.
Thus $x_t\ge.7$ by Section~\ref{app:exist}.

Define $D=f-T$. For $.7\le x\le1$, $D>.19$ since
$x^{.36}\ge\sqrt{.7}>.83$, and $.05<D' <.14$ below one
since $1.041<f'(x)\le .92+.146/.7$. Also
$g(T)-1\ge .0088(1-T)$ by differentiation. Indeed $\beta R$ is
between one and $1+.96(.146)(1/.7-1)<1.07$ on this interval,
and $.96(.64)^2(.121)/(5\cdot1.07)>.0088$.
Thus $D(T)-D(x)\le .0014(1-x)\le (g(T)-1)D(x)$.
For $x\ge1$ the final comparison follows by monotonicity of $D$.
Suppose now $E=C_t-D(x_t)>0$ with aggregate consumption
measured in units of $K_R$. Then $x_{t+1}=T(x_t)-E<1$.
Euler aggregation gives $C_{t+1}\ge g(x_{t+1})C_t\ge g(T(x_t)) C_t$.
Since $D(T(x_t))\le g(T(x_t))D(x_t)$, and since $D'>.05$ between
$x_{t+1}\ge.7$ and $T(x_t)$, the next excess
$C_{t+1}-D(x_{t+1})$ is at least $1.05 E$. By repetition the
excess grows without bound.
This contradicts $E\le T\le1$. Iterating the resulting lower bound
proves the claim. It does not imply convergence.
\subsection{A strict lower bound at late dates, and where a convergent path ends}\label{app:limit}
Fix a reform and calibration covered by
Sections~\ref{app:exist} and~\ref{app:grid}, and fix the initial
stationary law. There are $\eta>0$ and a finite date $N$, both
unspecified, such that every equilibrium satisfies $K_t/K_R\ge
1+\eta$ at all $t\ge N$. Also, if capital converges, the joint
law converges to a stationary equilibrium, including convergence
of its mean. These conclusions leave open persistent oscillations.

Suppose a sequence of equilibria and dates tending to infinity
has $x_t=K_t/K_R$ tending to one. Shift dates to put each such
visit at zero. By the capital bounds and tightness from bounded
mean wealth, a diagonal subsequence has limiting prices and weak
limits of the joint laws at all integer offsets. Every limiting stock
is at least one in these units by Section~\ref{app:grid}. The
household law evolves according to optimal policies at the limiting
price path by the continuity argument in Section~\ref{app:exist}.
This statement uses bounded continuous test functions and does
not require convergence of mean wealth. The aggregate scalar
inequalities pass separately to the limit by continuity.
With $x_0=1$ in the limit,
\[
 f(1)-x_1\ge g(1)(f(x_{-1})-1)\ge f(1)-1.
\]
Here notation is as in Section~\ref{app:grid}. Since $x_1\ge1$,
both inequalities are equalities and $x_1=1$. Repetition gives
constant future prices at $K_R$. The time averages of the limiting
laws are tight with bounded means. Any weak subsequential limit
is invariant by telescoping against bounded continuous functions,
since the constant-price household transition preserves continuity
of such functions. This contradicts the critical-price exclusion.
The uniform strict asymptotic floor follows by contradiction.

Now let capital converge to $K_\infty$. Its limiting return $r_*$
is strictly subcritical. If $r_*<1$, saving is eventually uniformly
contractive in wealth by monotonicity of consumption and the
budget. Otherwise take a small closed interval of returns about
$r_*$ on which $p_0=\min_r\{1-(\beta r)^{1/\gamma}/r\}>0$
and $(1-p_0)\max r<1$. Such an interval exists since
$(\beta r_*)^{1/\gamma}<1$. Once prices stay in this interval,
the cash consumption slope is at least $p_0$. Indeed the threshold
slope is at least $p_0 r'/(\beta r')^{1/\gamma}\ge p_0/(1-p_0)$
by backward induction using tomorrow's return $r'$.
Thus the saving maps again have a uniform wealth contraction
factor $q<1$. Wealth then has bounded support by the budget and
bounded initial support. Couple a stationary household at the
limiting prices with an actual one on the same labor history.
By uniform policy convergence on bounded sets their mean absolute
wealth difference satisfies $d_{t+1}\le qd_t+o(1)$, so tends
to zero. The limiting invariant law therefore clears at
$K_\infty$, as claimed.

\paragraph{What follows for vanishing reforms.}
Fix the initial untaxed stationary law. Suppose that the stationary
path is the only perfect-foresight equilibrium from this law at
unchanged primitives, as in the annual two-state results of
Paper~2 at $\gamma=1,2,3$. For every fixed finite horizon,
all transition capital paths approach the stationary path uniformly
on that horizon as the tax or productivity change tends to zero.
Indeed, a sequence violating this assertion has a coordinatewise
convergent subsequence by the common floor and resource ceiling.
Incomes stay uniformly positive there for sufficiently small
reforms. The household continuity proof in Section~\ref{app:exist}
works also for varying primitives here, with uniform utility
tail bounds. At each fixed date wealth is uniformly bounded by
the iterated cash bound. Passing to the limit in clearing and
choices gives an equilibrium at unchanged primitives from the
same initial law, contradicting the assumed uniqueness. This
deduction inherits the computer assistance of the underlying
benchmark result. It supplies neither a numerical neighborhood
nor a bound on departures at unbounded dates.

The associated consumption equivalents converge uniformly over equilibrium selections. Indeed the date-by-date convergence just shown along any sequence implies uniform convergence of household values on the bounded initial support by the finite horizon and uniform tail bounds in Section~\ref{app:exist}. Integrating over the fixed law preserves convergence. The inverse of period utility is continuous at the normalized stationary welfare and has a positive value there. Hence the ratio of the consumption equivalents of any two selections tends to one. A sequence violating uniformity would contradict the same argument.

\paragraph{Proof of Theorem~\ref{thm:specified}.} The minimum productivity of the seventeen processes exceeds $.36$, so Section~\ref{app:exist} applies to every listed tax rate and gives the stationary equilibria, the path and the upper bound. Section~\ref{app:grid} gives the lower bound $1-.3(.99)^t$, and Section~\ref{app:limit} gives the last two statements.\qed

\section{Stationary equilibria with a tax}\label{sec:prices}
A convergent path ends at a stationary equilibrium of the new economy. The following cases have only one. The comparison of saving rules in Section~\ref{app:tax} is also used in the proof for the repeal of a tax.

\begin{proposition}[One stationary equilibrium]\label{prices}
The stationary equilibrium is unique in the following cases of the annual parameters.
\begin{enumerate}
\item The two-state benchmark at $\gamma=1$ and $\gamma=2$, at every tax rate on net capital income from zero to $.36$.
\item Log utility at zero tax, for each of the seventeen earnings processes; and log utility at $\tau=.1$ and $\tau=.2$, for the three-state processes with $\sigma=.2$ at every listed persistence.
\item The three-state process with $\rho=0$ and $\sigma=.2$, at $\gamma=2$ and zero tax.
\end{enumerate}
\end{proposition}
\noindent The proof needs no program. In wage units the rebate varies with the return. The proof bounds this variation together with the effect of the return on the consumption that supports a given level of saving. In suitable units desired stationary assets then rise weakly with the return, while the demand for capital falls strictly. For the untaxed two-state benchmark, Paper~2, Theorems~17 and~19, has uniqueness of the stationary equilibrium at every risk aversion from one to five.

\subsection{Log utility, and one three-state case beyond it}\label{app:prices}
\paragraph{A test with taxes at log utility.}
Write $Q=\alpha/(1-\alpha)$, $d_\tau=1-(1-\tau)\delta$,
$L=\min\ell$, $H=\max\ell$. In stationary wage units capital demand
and the common transfer are
\[
 B(R)=\frac{(1-\tau)Q}{R-d_\tau},\qquad
 q(R)=\frac{\tau Q(R-1)}{R-d_\tau}.
\]
For log utility all stationary prices satisfy
$(1-\beta R)B(R)\le\beta(1-L)$.
Indeed at subcritical prices with positive incomes consumption at
asset $a$ is at least
$(1-\beta)Ra+L+q+(1-\beta)(\ell_i-L)$.
Finite horizon induction starts at consume-all. At positive
saving $s$, the Euler threshold is at least
$((1-\beta)Rs+L+q)/(\beta R)$ by the induction hypothesis,
which gives the claim by substitution, using $\beta R\le1$.
Taking means proves the price bound.

For the two-state benchmark and the three-state grid with
$\sigma=.2$ use $L>.737$, $H<1.304$ since $b<.1415$.
At $\tau=.1,.2$ we have $R>1.002$ since
$(1-\beta\cdot1.002)B(1.002)>.259>.96(.263)$.
Divide wage units by $H+q$. The new earnings
$e_i=(\ell_i+q)/(H+q)$ rise weakly in $R$, with
\[
 Re_i'/e_i\le
 \frac{1.002\tau Q(1-d_\tau)}{(1.002-d_\tau)^2}
 (1/.737-1/1.304)<.98
\]
since $Rq'(R)$ decreases and $q\ge0$.
Thus when $R$ rises by a factor $u>1$ every new income
lies between its old value and $u$ times that value.
By the finite horizon log induction of Paper~2 (proof of its
Theorem~3) at fixed cash,
consumption falls weakly. Indeed each successor cash at a fixed
saving increases by at most the factor $u$, and concavity with
zero consumption at zero cash bounds the rise in successor consumption
by the same factor, canceled by the new return in the Euler threshold.
At fixed incoming wealth saving thus rises weakly, including at corners.
The ordering passes to infinite horizons and invariant means by common
labor histories. Demand $B/(H+q)$ falls strictly. Hence the stationary
price is unique. At zero tax the original log comparison works
directly for every grid without a price floor of one, as in
Paper~2, Theorem~3.

\paragraph{A three-state result beyond log utility.}
For $n=2$, $\rho=0$, $\sigma=.2$, $\tau=0$, $\gamma=2$,
the stationary equilibrium is unique at every productivity.
The consumption floor $L$ (by induction using the Euler threshold)
and aggregation give $R\ge (Q+.263d)/(Q+.263)>.974$ and $R<1/\beta$.
Put $g=\sqrt{\beta R}$, $p=R-g>0$. Finite horizon consumption
as a function of cash is common across labels by independence,
increasing and concave, with slopes at least $p/R$.
These are the power mean induction properties of Paper 2.
At wealth $s$ successor consumption $C_j(s)$ therefore exceeds
or equals $ps+L$, and successor saving is at most $gs+\ell_j-L$.

Multiply wage units by the gross return. At each reference price
use a common constant divisor equal to this reference return,
so units there are ordinary wage units. We show by induction that
saving at fixed scaled wealth rises weakly with the price. At a positive
current saving $s$ let $y=N(C(s))=gc$, where $c$ is consumption,
$N(z)=(\mathbb E z^{-2})^{-1/2}$ and $N_j$ its partial derivatives at $C(s)$.
Holding scaled $s$ fixed and raising the price from $R$ to $R+u$
raises successor cash by $u(s+\ell_j/R)$.
By induction the consumption increase is no larger.
Concavity of $N$ bounds the upper right derivative of the Euler
threshold $N/g$ by
$\sum_j N_j(s+\ell_j/R)/g-c/(2R)$.
This is less than the current cash derivative $a+\ell_i/R=(s+c)/R$
provided
\[
 \sum_j N_j(Rs+\ell_j-C_j(s))<gs+y/2.
\]
This suffices by the saving threshold equation, with zero saving
automatic. Terminal saving is zero. Continuity extends each local
right comparison to the entire interval by the closed-set argument
of Paper 2, Theorem 17.

To check the inequality let $\xi=\sum_j N_j$ and
$f=\max C_j(s)/\min C_j(s)$. Concavity in cash and the floor give
\[
 f-1\le\min\{.77,(.583/s)(1-.737/y)\},
\]
using $(H-L)/R<.583$ and comparing the low consumption at cash
$Rs+L$ to that at $L$. Put $U=(y/C_j(s))^2$ with probabilities
given by the earnings law. Then $\mathbb E U=1$ and
$\xi=\mathbb E U^{3/2}\le\sqrt{\mathbb E U^2}$.
If $U\in[v,vf^2]$, then
$\mathbb E U^2\le v(1+f^2)-v^2f^2\le(1+f^2)^2/(4f^2)$.
Thus $\xi-1\le(f-1)^2/2$. The gradients $N_j$ divided by
probabilities are decreasing in $\ell_j$, so the left side of
the required inequality less $gs$ is at most
\[
 gs(\xi-1)+(1-L)\xi
 \le .225(1-.737/y)+.263(1+.77^2/2)<y/2 .
\]
The last comparison holds at $.737$ and the right side increases
faster thereafter. Infinite horizon limits preserve the order.
The saving contraction at every subcritical price gives ordered
invariant means in scaled units, whereas $RQ/(R-d)$ decreases
strictly. This proves the claim, with existence as above.
\subsection{The two-state benchmark with the rebate}\label{app:tax}
Take the two-state annual benchmark, $0\le\tau\le.36$
and $\gamma\in\{1,2\}$. The stationary equilibrium is unique.
We extend the fixed-wealth comparison of Paper~2, Theorem~17,
to a price-dependent common component of income. In wage units
write $R$ for the after-tax gross return, $u=1-\tau$, $Q=.5625$ and
\[
 B=\frac{uQ}{.08u+R-1},\qquad
 L=.8+\frac{\tau Q(R-1)}{.08u+R-1},\qquad
 L'=\frac{.08u\tau Q}{(.08u+R-1)^2}.
\]
Capital demand is $B$, and income in state $i$ equals $L+d_i$,
with $(d_L,d_H)=(0,.4)$. By Section~\ref{app:exist}, at a clearing
price $R<25/24$. Put $g=(.96R)^{1/\gamma}$ and $p=R-g$.
Consumption is at least $L$ by threshold induction since $g\le1$.
Thus $(1-R)B\le .2$, or $R\ge1-.016u/(uQ+.2)>.979$.
Also $L\ge.8-.2\tau/u\ge.6875$, and $p>0$.

At every finite planning horizon and in the limit, consumption
$c_i(a)$ at wealth $a$ satisfies
\[
 c_i(a)\ge pa+L+h_i,\qquad (h_L,h_H)=(0,.1).
\]
At positive saving $s$ this follows from the slope induction
and the negative power mean $N_i$ in Section~\ref{app:exist},
provided $N_i(L,L+.1)\ge g(L+d_i)-R(d_i-h_i)$.
For the low state this is immediate. For the high state the right
side increases in $R$ holding $L$ fixed, ending at $L+.0875$.
The left side exceeds this by the common shift inequality and
$(.1/.68^2+.9/.78^2)^{-1/2}>.7675$.
The terminal and zero-saving cases follow from cash.
Hence $(1-g)B\le.15$ at clearing. For $R\le1$ demand $B$ is
minimized over $u$ at $1$. For $\gamma=1$ we therefore have
$R>1$, and for $\gamma=2$ we have $R>.9985$ since
$(1-\sqrt{.96\cdot.9985})(.5625/.0785)>.15$.
Throughout these respective price ranges, up to $25/24$, we have
\[
 \begin{array}{c|ccc}
 \gamma& L\text{ at least}&L'\text{ at most}&g\text{ at least}\\ \hline
 1&.8&4&.96\\
 2&.793&4.2&.979
 \end{array}
\]
These bounds follow by setting $u=.64$ at the lower endpoint
for $L'$ and the lower income bound.

We prove by induction on the finite horizon that saving at fixed
wealth is nondecreasing in $R$. Let $C_j(s)$ denote next consumption
at saving $s$, $s>0$ an interior choice at present, $y=gc_i(a)=N_i(C(s))$,
$f=C_H(s)/C_L(s)$, $b=f-1$ and $h=c_i(a)-pa-L$.
The spread argument of Paper~2, Theorem~17, gives
\[
 0\le b\le .4/L,\qquad sb\le\frac{.4}{R-.9}(1-L/y).
\]
For completeness, ordered transition rows give ordered consumption
by threshold induction. Constant incomes $L$ and $L+.4$ bracket
the rules, so homogeneity and monotonicity give the ratio bound.
For $D=.4/(R-.9)$, induction gives $C_H(s)\le C_L(s+D)$.
Indeed the current low state with $D$ more wealth has $.9D$
more cash. At $.9D$ more saving, convexity of $C_L^{-\gamma}$
(consumption is concave by concavity of the power mean and
threshold inversion) bounds the low successor inverse power
by $.1 C_L(s)^{-\gamma}+.9 C_H(s)^{-\gamma}$. The high
successor inverse power is at most $C_H(s)^{-\gamma}$.
The resulting low row puts weight $.09$ on the larger term
versus $.1$ in the high row. Hence consumption covers that
of the high household even at zero original saving, starting
the induction with terminal cash. Concavity of $C_L$ now yields
$sb\le D(1-L/C_L(s))\le D(1-L/y)$.

With $q=P_{iL}$ let $\xi$ be the sum of partial derivatives of
$N_i$ at $C(s)$. We have $\xi(1)=1$ and
\[
 \xi'(f)=\frac{(\gamma+1)q(1-q) f^{\gamma-1}(f-1)}
 {(1-q+q f^\gamma)^{2+1/\gamma}}
 \le .324(f-1).
\]
For curvature two, maximize $.27f/(.9+.1f^2)^{5/2}$ at $1.5$.
Thus $\xi-1\le.162 b^2$ and $s(\xi-1)\le.66 b(1-L/y)$.

For a positive return increment, the induction hypothesis implies
that next consumption at fixed saving increases by at most the
increment in next cash. The upper right derivative of the threshold
at fixed $s$ is consequently at most
$\xi(s+L')/g-c_i(a)/(\gamma R)$. This is strictly below
$a+L'$ if
\[
 h-d_i+\frac{y}{\gamma R}-.66 b(1-L/y)
      -L'(1-g+.162b^2)>0.\tag{T}
\]
Here $ga-s=h-d_i$ by the budget. At curvature one use
$b\le.5$ and minimize $.96y-.33(1-.8/y)$ over $y\ge.8$ at
$.8$. This gives $-.4+.768-4(.04+.162\cdot.25)>0$.
At curvature two in the low state, $h\ge0$, $b\le.505$,
and $.48y-.66(.505)(1-.793/y)$ increases for $y\ge.793$.
The resulting lower bound is $.48(.793)-4.2(.021+.162(.505)^2)>0$.

In the high state at curvature two, $h\ge.1$ and
\[
 N_H(1,1+b)=y/C_L(s)
 \le (ps+R(L+h)-p(L+.4))/(ps+L).
\]
If $h\le.32$, the last expression is at most $1+h/L$ since
$R(L+h)-p(L+.4)=g(L+h)+p(h-.4)\le L+h$.
Concavity and evaluation at $b=.505$ give
$N_H(1,1+b)\ge1+.8b$. Hence, with $z=\min(h,.32)$,
$b\le1.577 z$ (also when $h>.32$ by $.4/.793<1.577(.32)$).
Now $y\ge.979(.793+z)$. After replacing $L$ by $.793$ the
$y$-dependent lower bound increases in $y$.
At this lower endpoint, $1-.793/y\le z/.893$.
The left side of (T) is thus at least
\[
 z-.4+.48(.979)(.793+z)
 -(.66\cdot1.577/.893+4.2\cdot.162\cdot1.577^2)z^2
 -4.2\cdot.021.
\]
This concave quadratic exceeds $.002$ at both endpoints $.1,.32$.

Threshold inversion proves the right-sided saving comparison,
trivial at zero saving. Continuity extends it to all larger returns
in the interval, since the closed set where saving exceeds or equals
its starting level cannot have a maximum below the right endpoint.
Terminal saving is zero, completing the induction. Passing to the
limit and driving the saving rules from zero on common labor
histories gives nondecreasing invariant mean supply. Demand $B$
strictly decreases, which proves uniqueness.

\section{Uniqueness from scaled stationary assets}\label{sc:sec}
Here we multiply all stationary assets by one common factor and show that exactly one path starts from the scaled
distribution. By a change of units this is the same as a permanent productivity change that nobody expected.

\begin{theorem}[Exactly one path from scaled stationary assets; computer-assisted]\label{sc:thm}
Take log utility, $\beta=.96$, no borrowing, labor states $.8,1.2$ with persistence $.9$ in each state, production
$K^{.36}$ and depreciation $.08$. Let $S$ denote stationary capital and let $(b_*,i)$ have the stationary joint law of
incoming assets and labor. For every
\[
 .838\le s\le1.297
\]
there is exactly one deterministic perfect-foresight equilibrium from $(s b_*,i)$. Equivalently, from the unscaled law
this holds for a permanent surprise productivity multiplier $s^{-.64}$.
\end{theorem}

\noindent The equivalence is a change of units. Dividing the quantities of the scaled economy by $s$ gives the
technology with multiplier $s^{-.64}$ and changes log utility by an additive constant.

\paragraph{Notation in this section.}
Write $d=.92$, $\alpha=.36$, and, in goods, $R(K)=d+\alpha K^{\alpha-1}$ and $w(K)=(1-\alpha)K^\alpha$. The stock $K_R$
is defined by $R(K_R)=1/\beta$. A prime denotes the next date. Section~\ref{sc:corridor} measures capital by $z=K/K_R$
and household variables in units of the wage at $K_R$. From Section~\ref{sc:energy} on, the unit is the stationary wage,
$S$ is stationary capital in that unit, and the letters $x,p$ denote capital divided by $S$ on the two paths that are
compared. There $(b,c)$ are incoming assets and consumption on the reference path and $(a,u)$ those on the rival path.
Coordinates of the finite test in Section~\ref{sc:pointwise} are again called $q,z$; they are introduced there.

\paragraph{Inputs and programs.}
We use the stationary theorem of Paper~2 (Section~11.2, Theorem~4 and its proof), in particular the bracket
$1.04044<R_*<1.04049$ for the stationary gross return and the stationary asset support in $[0,140]$ in stationary wage
units. We adapt the corridor of Paper~2, Section~14, and replace its stationary energy estimate. All new numerical
inequalities are checked in exact rational or outward-rounded integer arithmetic by the programs in \prog{code/scaled/}.
The command is \texttt{python3 -B} \prog{code/scaled/run.py}. The proof of Theorem~\ref{sc:thm} takes the rest of this section.

\subsection{Bounds for every equilibrium}\label{sc:corridor}
Use the units of Paper~2, Section~14.1. Let $m=1/\beta-d$, $B=.5625/m$, $z=K/K_R$ and $\sigma=S/K_R\in(1.015,1.016)$.
Aggregate resources in $K_R$ units are $F(z)=dz+(m/\alpha)z^\alpha$. The gross return and the wage relative to the wage at
$K_R$ are $r(z)=F'(z)$ and $w(z)=z^\alpha$. Mean assets in these wage units equal $Bz$.

Define
\[
 T(z)=1+h(\min(z,1.42)-1),\qquad
 h=\begin{cases}.90&z<1,\\ .87&z\ge1,\end{cases}
\]
\[
 G_j(z)=1+j+.92(z-1),\quad
 U(z)=\min(1.32,G_{j(z)}(z)),\qquad
 j(z)=\begin{cases}.018&z<1,\\ .019&z\ge1.\end{cases}
\]
We prove $T(z)\le z'\le U(z)$. Thus at every date the explicit bounds are
\begin{equation}\label{sc:eq:corridor}
 \frac{T^t(s\sigma)}{\sigma}\le\frac{K_t}{S}\le
 \frac{U^t(s\sigma)}{\sigma},
\end{equation}
where powers of maps denote iteration. The checks are in \prog{code/scaled/corridor.py}.

\paragraph{Lower bound and first ceiling.}
The optimality, feasibility and Euler--Jensen arguments that open Section~14 of Paper~2 apply for any of these starts. A
fall below both the previous stock and one forces the impossible descending sequence of Section~14.1 there. Thus
$z\ge\min(1,z_0)\ge.85$. With $D=F-T$, the derivative of $\beta r(T)D-D(T)$ is
\[
 -.64\beta m h T^{-1.64}D+\beta r(T)(r(z)-h)-h r(T)+h^2.
\]
On cells of length $.001$ the program bounds this above by zero below one, and below by $.001$ above one through $1.42$,
using monotonicity of each factor. The difference is zero at one and increases beyond the cap. The excess-consumption
argument of Paper~2, Section~14.1, now works across the kink as well, with growth factor at least
$(1+\beta)r(T(1.42))-.90>1$. This proves the lower bound. Above one all subsequent stocks stay above one, so the 90-step
floor induction and the ceiling test of Paper~2, Section~14.1, apply unchanged. From below one use $F(1)<1.42$. Initially
$z_0<1.318$.

Throughout, consumption as a function of cash is increasing and concave with slopes in $[.04,1]$. At fixed cash it
increases weakly with future wages and decreases weakly with future returns, by the log threshold comparison of Paper~2,
Section~14.2. The proof works for independent changes of the two prices. In particular, raising the next return by a
factor $\kappa>1$ raises successor cash by at most that factor, so by concavity the Euler threshold after division by the
return cannot increase. Backward induction and uniform discounted utility tails give the infinite-horizon assertions.
Consumption at incoming wealth $b$ is at least $.5+.04r(z)b$. The floor induction in Paper~2, Section~14.1, works since
earnings exceed $.75$, returns are below $1.056$ and $.04(.75)+.5/1.056>.5$.

\paragraph{Predecessor tests.}
If tomorrow's stock is at least $y$, take a lower forecast beginning with $y$ followed by 100 iterates of $T$ rounded
down. For any coupled $0\le q\le b$ with $q\le3.1$, the saving slope bound gives
\begin{equation}\label{sc:eq:pred}
 z'\le P(z)=F(z)-\E c_i(r(z)q+w(z)\ell_i)/B
             -.04r(z)(z-\E q/B),
\end{equation}
where $c_i$ can be any lower consumption bound under this forecast. Use the lower chords of Paper~2, Section~14.2, on the
saving grid $0,.02,\ldots,4$, starting at the last forecast date with $.5+.04b$. Specifically, a saving knot $a$ and
successor lower values $V_j(a)$ give a point $(a+D_i,D_i)$ with
$D_i=\mathcal H_i(V_j(a))/(\beta r_{\mathrm{next}})$, where $\mathcal H_i$ is the conditional harmonic mean. Round $D_i$
down, include the origin and extend at slope $.04$. These are lower bounds by the Euler threshold, concavity and the slope
bound.

With $q=0$ and $y=1.32$, nine successive tests as in Paper~2, Section~14.2, force a predecessor above $1.42$. At each step
the program verifies $P(v)<y$, prepends $v$ to the forecast and tests again. Each $v\ge1.318$ excludes date zero. For this
implication use inequality (P) of Paper~2, Section~14.2, or note that the saving upper bound increases in the current stock
when expressed using the true lower-forecast rule. Bisection only selects test points.

On each cell $[l,l+\Delta]$, take $y=G_j(l)$. Cash at $q$ increases since $q<Bz\ell_i$, and the derivative of
$r(z)(z-\E q/B)$ exceeds $d$. Consequently
\[
 P(l)-y+\Delta[r(l)-.04d-.92]<0
\]
excludes $z'\ge G_j(z)$ throughout the cell. This holds first for $j=.023$, $\Delta=.004$, $q=0$, replacing $r(l)-.04d$ by
$1.02$. It then holds for $j=j(l)$, $\Delta=.002$, with the following lower wealth law. Cells where the cap suffices may be
skipped.

\paragraph{Lower wealth law.}
Divide $[.85,1.32]$ into cells of length $.01$. Use cash at the left endpoint and the upper forecast that starts from the
right endpoint and follows $\min(1.32,G_{.023})$ for 60 dates, then $1.32$ forever. On a $.0025$ grid through 6, start with
the consume-all upper bound and work back through 170 constant dates including that first bound, then the listed forecast.
Use the same harmonic thresholds, now rounded up with running maxima. At upper cash $M$, an upper threshold $D_k$ for
saving $a_k$ guarantees saving at least $a_k-.96(D_k-M)^+$. Use zero and the adjacent grid thresholds, rounding the saving
bound down. Subtract from $M$ for upper consumption. At lower current cash take the largest passed grid saving or zero,
capped at $3.1$. Take the pointwise minimum over cells. A stock that has reached one never falls below one again, by the
lower bound. So when testing $z<1$ only preceding stocks below one are possible, and only those cells are used.

Also minimize against a stationary prehistory with assets scaled by $.838$. At $q$ use unscaled incoming $q/.838$, lower
stock $1.015$ for cash and constant $1.016$ for the upper forecast with the same 170 passes. Cash increases since
$3.1/.838<1.015 B\ell_L$. Multiply lower saving by $.838$ and round down. This comparison ends below actual date-zero
assets. Start the lower process at zero 100 dates before the tested date with invariant labor masses, using such a
prehistory when necessary. The common minimum rule and shared labor draws preserve $q\le b$. Propagate masses exactly with
denominator $2\cdot10^{100}$. This proves the claimed corridor. Monetary rounding here uses a $10^{-10}$ lattice or exact
fractions. Powers use integer comparisons of $w^{25}$ and $z^9$.

\subsection{Comparing two moving equilibria}\label{sc:energy}
Change to stationary wage units, so $S=.5625/(R_*-d)<4.68$. Write $x,p$ for reference and rival capital divided by $S$,
$v=p-x$,
\[
 R=d+(R_*-d)x^{-.64},\quad r=d+(R_*-d)p^{-.64},
 \quad e=(R-r)/v,\quad f=(p^{.36}-x^{.36})/v,
\]
using continuous extensions. Both ratios lie in $[.838,1.301]$. Couple the same initial draw and all labor histories. For
incoming assets and consumption $(b,c),(a,u)$ put
\[
 X=a-b,\quad Z=X',\quad y=u-c=rX-Z+Mv,\quad
 M=f\ell_i-eb,\qquad \E X=Sv.
\]
In particular $X_0=v_0=0$. The initial support is bounded by $140s$. Later wealth need not have stationary support. By the
lower corridor, the shortfall of $K_t/K_R$ below one is at most $.15(.90)^t$. Thus $(\beta r_t-1)^+$ and its reference
analogue are summable by the bounded price derivative. All subproducts of discounted returns are bounded above. Saving is
at most $.96$ times cash, so both wealths grow at most linearly. Consumption is bounded below by $.5$ by the floor argument
in these units too. All discounted sums and shifts below are absolutely convergent.

Let $\lambda=1/c$, $\mu=1/u$, $W=\lambda\mu$, $D=\lambda-\beta R'\E_t\lambda'$ and $D_u=\mu-\beta r'\E_t\mu'$.
Complementarity gives $\mathcal L=(D-D_u)Z\ge0$. Tomorrow's two marginal utilities have the same ordering over labor
states, at their respective predetermined wealths. In finite planning the high state assigns more probability to the high
successor, which raises Euler-implied consumption at a fixed saving by induction. It also raises current cash at fixed
wealth. The order passes to infinite planning. Hence $\E_t W'\ge\E_t\lambda'\,\E_t\mu'$. For $Z>0$, $D_u=0$ and
$Z\mu\le24$ by the saving bound. For $Z<0$, $D=0$ and $-Z\lambda\le24$. Consequently
\begin{equation}\label{sc:eq:square}
 WZ^2\le\beta^2 R'r'\,\E_t W'\, Z^2+24\mathcal L.
\end{equation}

Use the following two weights, evaluated at reference wealth. A prime means evaluation at $b'$.
\[
 H=.9+.0463b,\qquad L=.015+.00021b,\qquad 24L\le H.
\]
Write brackets for expectations summed with weights $\beta^t$. Multiply the Euler-slack identity by $H'$ and shift. Since
$H',Z$ are known before the next labor draw, $\lambda-\mu=Wy$ and $R\lambda-r\mu=rWy+ev\lambda$, we obtain
\[
 -\langle H'\mathcal L\rangle=
 \langle W[H'y^2-H'Mvy+(H-H')rXy]+evH\lambda X\rangle .
\]
Multiplying \eqref{sc:eq:square} by $L'$ and shifting gives
$\langle W(L'Z^2-\beta RrLX^2)\rangle\le\langle H'\mathcal L\rangle$. Both shifts use $X_0=0$. Adding gives
$\langle I\rangle\le0$ with
\begin{equation}\label{sc:eq:I}
 I=W[H'y^2-H'Mvy+(H-H')rXy+L'Z^2-\beta RrLX^2]+evH\lambda X .
\end{equation}

\subsection{Consumption and wealth at every date}\label{sc:consumption}
We enclose consumption conditional on \emph{every} $b\ge0$. This avoids propagating a stationary tail estimate through
moving prices. An affine cost in $b$ will use the exact mean $Sx$.

For either capital ratio define the lower and upper maps
\[
 T_0(x)=.984+\min\{.90(x-.984),.87(x-.984)\},\qquad
 U_0(x)=\min\{1.301,.92x+.986(.08+j)\},
\]
where $j=.018$ for $x<.984$ and $.019$ otherwise. These follow from Section~\ref{sc:corridor} since
$.984<1/\sigma<.986$. For $t\ge1$ both ratios therefore lie in
\begin{equation}\label{sc:eq:range}
 [\min(.984,.9s+.0984),\ \max(1.221,.92s+.097614)] .
\end{equation}
In fact their upper bound is $U_0(1.297)<1.293$ by monotonicity and iteration. To bound $p$ given $x\le X_h$, at age $n$
the common start is at most $u_n=\min(1.301,T_0^{-n}(X_h))$ with the cap applied at each step. Take the largest
$U_0^n(u_n)$ for possible ages. Stop when $u_n<.838$ or when it hits the cap, since the upper iterates from the cap
decrease. At 80 steps the upper iterate from the cap bounds all older ages. The program rounds inverse and upper steps up.
This uses the unrounded lower map for inversion.

Let $D_c=c-.04Rb$. The slope bound makes $D_c$ nondecreasing in $b$. On the actual and synthetic price paths used below,
\[
                      .5\le D_c\le3.
\]
The lower induction uses earnings at least $.75$ and returns below $1.056$. For the upper bound, expected consumption $j$
dates ahead is at least $c\beta^j$ times the intervening gross-return product by Euler--Jensen. Sum finite discounted
budgets at market prices, drop nonnegative terminal assets and let the horizon grow. Returns exceed $1.02$ and earnings are
bounded by $1.32$, so $D_c\le .04(1.32)\sum_{j\ge0}1.02^{-j}<3$.

For each reference stock cell, iterate $T_0$ from its left endpoint, rounded down, and $U_0$ from its right endpoint,
rounded up, for 180 dates. Use low wages and high returns for the lower continuation, high wages and low returns for the
upper. These synthetic prices can be continued within the stated price bounds. At the current date use lower cash for the
lower residual and upper cash for the upper residual. This is valid since $c(M)-.04M$ is nondecreasing in cash $M$, and
$D_c=c(M)-.04M+.04w\ell_i$. Comparisons at fixed cash use the price order in Section~\ref{sc:corridor}.

The details of \prog{code/scaled/domain.py} and \prog{code/scaled/residual.cpp} are as follows. Start at the last date with
the two universal residual bounds. At each backward step convert successor bounds into lower or upper cash thresholds
$M_j=a_j+d_j$ by the same harmonic formula as in Section~\ref{sc:corridor}. For a lower threshold, consumption there is at
least $d_j$, so for cash $M\ge M_j$ use $d_j+.04(M-M_j)$ from the preceding knot. Below the first threshold consume all.
For an upper threshold use $d_j-.04(M_j-M)$ at $M\le M_j$ from the next knot. Always cap upper consumption by cash. A
global upper residual vector $A$ also propagates as
\[
 A_i^{\mathrm{now}}=.04w\ell_i+\E_i A_j^{\mathrm{next}}/R'.
\]
Indeed at positive saving use the Euler equality and harmonic mean at most arithmetic, then substitute the budget. At zero
saving the Euler inequality gives the same upper bound. This vector covers the entire upper tail. The grid ends at 60 with
steps $.0025,.01,.05$ separated at 4 and 15. Its endpoint residual bounds enclose each intervening bin by monotonicity. At
$b\ge60$ use the lower endpoint and the global upper vector. The lattice is $10^{-8}$. These iterations improve valid
infinite-horizon bounds. They impose no terminal behavior.

\subsection{The pointwise bound along moving paths}\label{sc:pointwise}
At each date $t\ge1$ select a closed price rectangle containing $(x,p)$ from \prog{code/scaled/budget.txt}. Use the same
row for every household. Its entries are the four endpoints and $\tau$ in thousandths, then $m_b,h_L,h_H$ in millionths.
Define $B_i(b)=h_i+m_b b$. The certified pointwise bound is
\begin{equation}\label{sc:eq:G}
 I-e\tau v X\ \ge\ -e\tau S v^2 B_i(b).
\end{equation}
The clearing term has expectation $e\tau S v^2$. The entire redistribution cost in these units, including all wealth above
60, is at most
\begin{equation}\label{sc:eq:eta}
 \E B_i(b)=(h_L+h_H)/2+m_b Sx
 \le (h_L+h_H)/2+4.68m_b X_h=:1-\eta .
\end{equation}
Only the labor marginal and mean wealth enter. No independence of wealth and labor is assumed.

\paragraph{Finite verification.}
For $v\ne0$ write $q=X/v$, $z=y/v$, $V=H-\tau c$. Multiply \eqref{sc:eq:G} through by $cu/v^2$. Substituting
$Z/v=rq+M-z$ reduces the claim to nonnegativity of
\begin{equation}\label{sc:eq:poly}
 Az^2+Bqz+Cq^2+Dz+Eq+F_1+e\tau S B_i(b)c(c+vz),
\end{equation}
where
\[
\begin{aligned}
 A&=H'+L', & B&=-r(H'-H+2L')+evV,\\
 C&=r(rL'-\beta RL), & D&=-(H'+2L')M,\\
 E&=2rL'M+ecV, & F_1&=L'M^2.
\end{aligned}
\]
Here $B$ and $D$ denote coefficients of the polynomial, and $b'-b=(\beta R-1)b+x^{.36}\ell_i-D_c$. Both programs verify
$A>0$ and $4AC>B^2$. Thus at $v=0$ the original homogeneous form in $(y,X)$ is nonnegative too. At date zero $X=v=0$, so
$I=W(H'y^2+L'Z^2)\ge0$ without any grid test.

Let $D_*,F_*$ absorb the linear and constant parts of the added charge. After eliminating $z$ and multiplying by $4A$, the
test is
\[
 gq^2+2jq+k\ge0,\qquad
 g=4AC-B^2,\quad j=2AE-BD_*,\quad k=4AF_*-D_*^2 .
\]
One can lower the charge coefficient before this test since $u=c+vz>0$. Either $gk>j^2$, or on $vq\ge-b$ the minimum can be
checked at the finite endpoint if the vertex is outside. The constraint follows from $a\ge0$.

Two separately written programs check the same proposed bounds, and each computes the margins.
\begin{itemize}
\item \prog{code/scaled/verify.cpp} uses the variables $q/(ec),z/(ec)$ and divides by $H(ec)^2$. It bounds $B_i/H$ by its
endpoint minimum. For a remaining quadratic $GQ^2+JQ+F$ it uses a positive discriminant margin or, with $v_*=ev$, checks
$Jv_*>2Gb/c$ and $G(b/c)^2-Jv_*b/c+Fv_*^2>0$.
\item \prog{code/scaled/verify_b.cpp} sets $t=(1+.04b)^{-1}$ and scales the entire polynomial by $t^3$, with variables
$tq,tz$. It tests the displayed minors directly, bounding their coefficients on the two halves of the permitted interval if
necessary. For negative $v$ it reflects $q$.
\end{itemize}
Both represent infinite wealth by including $t=0$ in the normalized bounds. The secants $e,f$ decrease in both arguments by
convexity of returns and concavity of wages. The programs enclose $x^{9/25}$ by bisection with integer power comparisons,
and bisect closed boxes adaptively on dyadic lattices $2^{-44}$ and $2^{-43}$ respectively. The certificate covers 1,641
stock rectangles and 403,686 cells of labor state and wealth. The two energy checks use common proposed consumption bounds
and candidate coefficients. A separate program, \prog{code/scaled/check_claims.cpp}, rechecks all consumption bounds via
saving cones from adjacent thresholds, using a $10^{-10}$ lattice and 200 dates. Its upper residual starts at $2.7$, valid
since $.04(1.32)\sum_{j\ge0}1.02^{-j}=2.6928$. Each verifies every cell, including the shared endpoints. The candidates
were chosen numerically. Only the integer inequalities certify them.

\paragraph{Margin and uniqueness.}
For $s\in[l,h]$, retain rectangles meeting the bounds \eqref{sc:eq:range} with $l$ used below and $h$ above, for both
stocks. A lower margin is the minimum over retained rows of $.225\tau\eta$, since
\[
 eS\ge .5625\cdot .64(1.301)^{-1.64}>.225 .
\]
The ten rows after the row \emph{overall} in \prog{outputs/scaled/margins.csv} give a piecewise constant lower bound as a
function of $s$ (Table~\ref{sc:tab}). At a shared endpoint either bound applies. Even including unused rows,
$\eta\ge.00221708$, the relative cost is at most $.99778292$ and the additional tail charge is zero. Including the
observation at date zero, we have
\[
 0\ge\langle I\rangle\ge .00042701\sum_{t\ge0}\beta^t v_t^2 .
\]
All stocks coincide. Strict concavity and common prices then give identical choices and laws.

\begin{table}[ht]
\centering
\caption{Certified margins by starting scale. The second column bounds the redistribution cost relative to market
clearing from above. The third bounds the coefficient of $v_t^2$ in the comparison from below. The row ``all rows'' also
includes rectangles that no start uses.}\label{sc:tab}

\smallskip\small
\begin{tabular}{lcc}
\toprule
Starting scale $s$ & Relative cost, at most & Coefficient of $v_t^2$, at least\\
\midrule
$.838$ to $.86$ & $.99690711$ & $.00072095$\\
$.86$ to $.90$ & $.98837264$ & $.00268940$\\
$.90$ to $.95$ & $.97627485$ & $.00540221$\\
$.95$ to $1.18$ & $.97107761$ & $.00583075$\\
$1.18$ to $1.23$ & $.97365364$ & $.00528771$\\
$1.23$ to $1.25$ & $.97795211$ & $.00438532$\\
$1.25$ to $1.27$ & $.98469146$ & $.00300353$\\
$1.27$ to $1.28$ & $.98866608$ & $.00220331$\\
$1.28$ to $1.29$ & $.99304957$ & $.00134490$\\
$1.29$ to $1.297$ & $.99709421$ & $.00055965$\\
\midrule
all rows & $.99778292$ & $.00042701$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Comparison with stationary wealth.}
The proof does not use this paragraph. For an explicit comparison with stationarity, continue the unscaled stationary draw on
the same labor history. Let $b^*_t$ be that wealth, $\Delta_t=b_t-b^*_t$ and $s_{t,i}(b)$ the moving saving rule at
incoming wealth $b$. Write $d_t=s_{t,i}(b^*_t)-b^*_{t+1}$. Then $\Delta_0=(s-1)b^*_0$ and
\[
 d_t+\beta R\min(0,\Delta_t)\le\Delta_{t+1}
 \le d_t+\beta R\max(0,\Delta_t).
\]
These bounds follow by the saving slope. The enclosures of Section~\ref{sc:consumption} at $b^*_t$ bound $d_t$ by
subtracting consumption from cash and then subtracting $b^*_{t+1}$. Thus they give pathwise bounds at every date, even when
$\beta R>1$. For averaging \eqref{sc:eq:G} the signed difference has known mean $S(x-1)$, which gives the exact mean used
above without accumulating errors from the two bounds.

\subsection{Existence}\label{sc:existence}
In goods let $F_0(K)=dK+K^{.36}$. Choose $0<\epsilon<\min(K_0,K_R)$ and $M>K_0$ with $F_0(M)<M$. Choose $\epsilon$ small
enough that $\beta R(\epsilon)\ge2$ and $F_0(\epsilon)>2\epsilon$, possible since $\alpha<1$. Fix $K_0=sS$. Map a forecast
in $[\epsilon,M]^{\{1,2,\ldots\}}$ to the actual mean assets $A_t$ chosen under its prices, clipped coordinatewise to this
interval.

This map is product-continuous. On bounded initial asset sets, bounded prices give a uniform exponential upper bound on
feasible cash, hence a summable discounted upper bound on log utility. Consuming all cash at a truncation and all
subsequent earnings gives a uniform lower tail bound. Finite-horizon values therefore converge uniformly on these sets.
They are continuous by backward induction, since the log penalty excludes zero consumption locally. Strict concavity gives a
unique continuous saving choice by compact maximization. Bellman choices attain the value by the same discounted tail
bounds. For each fixed date iterate along finite histories and integrate using bounded initial support and the cash bound.

Schauder--Tychonoff gives a fixed point. At the first mismatch $t\ge1$, previous clearing implies
$A_t\le F_0(K_{t-1})<M$, so $K_t=\epsilon>A_t$. Then
\[
 C_{t-1}=F_0(K_{t-1})-A_t\ge F_0(\epsilon)-A_t,
\]
and Euler--Jensen gives
\[
 C_t\ge \beta R(\epsilon)C_{t-1}\ge 2(F_0(\epsilon)-A_t)
 >2(F_0(\epsilon)-\epsilon)>F_0(\epsilon).
\]
Yet aggregate cash at date $t$ is $F_0(\epsilon)-R(\epsilon)(\epsilon-A_t)<F_0(\epsilon)$. This contradiction proves
clearing. The fixed point thus lies in the corridor \eqref{sc:eq:corridor}, which completes the proof of
Theorem~\ref{sc:thm}.\qed

\section{Geometric convergence from scaled stationary assets}\label{cv:sec}
Section~\ref{sc:sec} shows that one path starts from the scaled distribution. It does not say where that path goes. Here
we show, for a smaller range of scales, that capital returns to its stationary level and give a bound on the distance at
every date.

\begin{theorem}[Convergence from scaled stationary assets; computer-assisted]\label{cv:thm}
In the economy of Theorem~\ref{sc:thm} (log utility, $\beta=.96$, no borrowing, labor $.8,1.2$ with persistence $.9$,
production $K^{.36}$ and depreciation $.08$), start from the joint law of $(s b_*,i)$ with $(b_*,i)$ stationary. For every
\[
 .96679\le s\le1.02929
\]
the unique perfect-foresight equilibrium satisfies
\[
 \left|K_t/S-1\right|\le .1\left(\sqrt{95999/96000}\right)^t,\qquad t\ge0.
\]
The joint law converges to the stationary law in Wasserstein distance of order one.
\end{theorem}

\noindent The factor $\sqrt{95999/96000}$ comes from the estimates of the proof. It is a bound set by the
method and not an estimate of the speed at which this economy moves.

\paragraph{Notation in this section.}
The unit is the stationary wage throughout. The stationary gross return is $R\in[1.04044,1.04049]$, and
$S=.5625/(R-.92)$ is stationary capital. Here $(b,c)$ are incoming wealth and consumption of the \emph{stationary}
household and $(a,u)$ those of the household on a trial path, with the same labor history. Capital on the trial path is
$S(1+v_t)$. The initial displacement is $\delta=s-1$. Primes denote the next date. The letter $d$ is a decay factor from
Section~\ref{cv:energy} on, and $d_t=(-v_t)^+$ in Section~\ref{cv:household}. The letters $L$, $f_1$, $A$, $B$ and $D$ are
defined where they are used, and their meaning is local to the paragraph or table concerned.

\paragraph{Method and programs.}
We use Theorem~\ref{sc:thm}, including its existence part. We construct a clearing path in a weighted ball. This lets us
test only trials in the ball, even if the corridor for arbitrary equilibria is wider. The comparison adapts the signed
energy argument of Paper~2, Section~14, and the weighted comparison and finite-dimensional construction that serve for
small changes in Section~\ref{sec:small}. The estimates below use finite differences throughout. The command
\texttt{python3 -B} \prog{code/scaled/run.py} runs all checks. It needs Python 3.10 or later and a 64-bit GCC toolchain supporting
C++20, static linking and 128-bit integers. The proof of Theorem~\ref{cv:thm} takes the rest of this section.

\subsection{Trial problem and prices}\label{cv:trial}
Write $\rho_* =96000/95999$. For $1\le\rho\le\rho_*$ and horizon $n$ take
\begin{equation}\label{cv:eq:ball}
 v_0=\delta,\qquad \sum_{t=1}^n\rho^t v_t^2\le .01,\qquad v_t=0\quad(t>n).
\end{equation}
Set $x=1+v$, $r=.92+(R-.92)x^{-.64}$, $w=x^{.36}$, $e=(R-r)/v$, $f=(w-1)/v$ with continuous extensions. Both secants
decrease. All trials have $.9\le x\le1.1$.

Couple stationary and trial households on the same draw and labor history. Denote their incoming wealth and consumption by
$(b,c),(a,u)$, with $a_0=s b_0$. The trial uses optimal infinite-horizon policies. The expected excess of proposed over
chosen assets is $F_t=Sv_t-\E(a_t-b_t)$. We will exclude $F_t=-\xi v_t$ for all $1\le t\le n$ on the boundary, for every
$\xi\ge0$.

Use the policy properties in Sections~\ref{sc:corridor} to~\ref{sc:consumption}. At fixed cash consumption is concave with
slopes in $[.04,1]$, and saving is convex with slopes in $[0,.96]$. At saving $z$ the Euler consumption threshold is
$\mathcal H_i(c'_j(z))/(\beta r')$, with $\mathcal H_i$ the conditional harmonic mean. The threshold equals consumption at
positive saving and bounds it above at zero.

\subsection{Household estimates}\label{cv:household}
Throughout, $1.033<r<1.0495$, $.768\le .8w$, $w<1.04$. For either policy the residual consumption after subtracting $.04$
times gross asset income lies between $(.72,.77)_i$ and $1.36$. For the lower induction, with $l=(.72,.77)$, use
\[
 .04w\ell_i+\mathcal H_i(l)/r'\ge l_i .
\]
Indeed the harmonic mean increases by at least a common increment to its arguments. Substitute the budget at positive
saving and use cash at zero. The consume-all terminal rule starts the induction. Euler--Jensen and the present-value budget
as in Section~\ref{sc:consumption} bound the residual above by
$.04(1.04)\sum_{j\ge0}(1+.2\cdot .8^j)/1.033^j$. On trials with $x\le1$ throughout, replace $1.04,1.033$ in this expression
by $1,1.04044$ to get $1.064$.

At common wealth the high-to-low consumption ratio lies in $[1,1.5]$. Ordering follows from Section~\ref{sc:energy}. For
the upper endpoint, bracket both policies by those with deterministic all-low and all-high incomes at the same prices. This
follows by induction on Euler thresholds. The upper deterministic consumption at wealth $a$ equals $1.5$ times the lower at
$a/1.5$ by log homogeneity.

The high-minus-low difference is at least $.056$. Let $D_*$ be its infimum over dates and common wealth. For a difference
$z<.384$, high saves at least $.384-z$ more, hence has Euler equality. For successor ratio $l_*$ the two conditional
harmonic means at common saving differ by $.8$ times the successor spread divided by $1+.09(l_*-1)^2/l_*\le1.016$.
Comparing thresholds and using the $.04$ slope gives $\beta z\ge .8D_* /(1.016\cdot1.0495)+.04(.384-z)$. Taking the infimum
gives the assertion. Thus the trial ratio is at least $1.016$ for wealth at most 50 and at least $1.006$ through 180, by
the upper residual bound.

\paragraph{Saving at unchanged cash.}
Write $d_t=(-v_t)^+$ and define $E_t$ backwards from zero continuation by
\begin{equation}\label{cv:eq:E}
33E_t^2=32E_{t+1}^2+3.1^2 d_{t+1}^2.
\end{equation}
The trial increase in saving at any fixed cash is at most $E_t$. In particular $\sum E_t^2\le3.1^2\sum_{t\ge1}v_t^2$.

The proof is as follows. Price order reduces the upper comparison to $x_t=1-\lambda d_t$, $0\le\lambda\le1$. In this
paragraph write $c$ for consumption along this interpolation. Put $H_c=\mathcal H_i(c'_j)$, $A_j=p_j(H_c/c'_j)^2$ for its
partials with conditional probabilities $p_j$, and $V(z)=.09[z/(1+.1z)]^2$. For successor ratio at most $1+z$,
$1\le\sum A_j\le1+V(z)$. To see this, let $l=c'_H/c'_L\ge1$ be the successor ratio and $p=p_L\in\{.1,.9\}$. Then
$H_c/c'_L=l/(pl+1-p)$ and $H_c/c'_H=1/(pl+1-p)$, so
\[
 \sum_jA_j=\frac{pl^2+1-p}{(pl+1-p)^2}
 =1+\frac{p(1-p)(l-1)^2}{(pl+1-p)^2}\le1+.09\left[\frac{l-1}{1+.1(l-1)}\right]^2=1+V(l-1),
\]
since $p(1-p)=.09$ and $pl+1-p\ge1+.1(l-1)$, and $V$ increases. We call this the variance formula.
Take $z=.344/.72$ by the residual bounds. At positive saving
the cash slope is at most $(1+V(z))/(\beta+1+V(z))<.52$ by the threshold slope.

The supremum $D$ of the spread on this interpolation is at most $.32$. High always saves by $1.064<1.5(.768)$. At spread
$m>.32$, low saves too, since otherwise $m\le1.064-.768$. The high conditional harmonic mean has saving slope at most
$r'[.52(1+V(z))+.48(.1)(1+z)^2]<.65r'$, using the high successor's positive saving. Consequently
$\beta m\le .8D/1.04044+.65(.4-m)^+$. Taking suprema proves the bound.

Put $L=1.08$, $W_c(y)=\min(1,y/L)$. By backward induction the upper right rate of decrease of consumption with $\lambda$ at
fixed cash is bounded by $W_c(c)E_t$. It vanishes on the stationary continuation. At the next date write
$r=r(x_{t+1})$, $e_1=-r_x$, $f_1=w_x$. For a parameter increment $h>0$ consider positive decreases $m$ of current
consumption, so saving increases from $z$ to $z+m$. Both Euler equations bind in the limit by continuity, including a
possible base kink. Change successor policy first at old cash, then change cash by
$r_{\mathrm{new}}m+(e_1z-f_1\ell_j)d_{t+1}h+o(h)$. Take new-policy cash secants $\phi_j\in[.04,1]$. The exact harmonic
difference coefficients $p_j(H_c/c'_j)(H_{\mathrm{new}}/c'_{j,\mathrm{new}})$ tend to $A_j$. Collect the terms in $m$ before
dividing by $h$ and take a limsup along convergent secants. With
$\eta=\sum A_j\phi_j/(\beta+\sum A_j\phi_j)\in[.04,.52]$, the upper rate is at most
\[
 \frac{1-\eta}{\beta r}\sum_j A_j\left[W_c(c'_j)E_{t+1}
 +\left(\phi_j f_1\ell_j+\frac{e_1}{r}(c'_j-\phi_jrz)\right)d_{t+1}\right].
\]
This uses $\sum A_j c'_j=H_c=\beta r c$. Nonpositive decreases already satisfy the bound.

Divide by $W_c(c)$ to obtain an upper bound $A E_{t+1}+B d_{t+1}$. For $c<L$, use $c>.71$ at equality and take
\[A=1-\eta,\qquad B=L(Ae_1/r+1.2\eta f_1/(.71r)).\]
Otherwise take
\[A=\frac{(1-\eta)(1+V(.32/L))}{\beta r},\qquad
 B=\frac{1.2\eta f_1}{r}+\frac{1.064(1-\eta)(1+V(.32/.72))e_1}{\beta r^2}.\]
For the first case, $W_c(c)=c/L$ and $W_c(y)\le y/L$ give
\[
 \sum_jA_jW_c(c'_j)\le\frac1L\sum_jA_jc'_j=\frac{\beta rc}{L}=\beta r\,W_c(c),
\]
which yields $A$. The first term of $B$ uses $\sum A_jc'_j=\beta rc$ again. The second uses
$(1-\eta)\sum A_j\phi_j=\beta\eta$, $\ell_j\le1.2$ and $L/c<L/.71$. In the other case $W_c(c)=1$. There
$c'_j-\phi_jrz\le1.064$ by the residual bound and $\phi_j\ge.04$, and $\sum A_j\le1+V(.32/.72)$ by the spread bound and
$c'_L\ge.72$. This gives $B$. For $A$ we need $\sum A_j W_c(c'_j)\le1+V(.32/L)$. For ratio $l\le B_0=1+.32/L$ use the
variance formula and $W_c\le1$. Otherwise $(l-1)c'_L\le.32$ gives $c'_L<L$ and
$lW_c(c'_L)=lc'_L/L\le(c'_L+.32)/L\le B_0$. With $p=p_L$ the sum is then at most $(plB_0+1-p)/(pl+1-p)^2$,
decreasing for $l\ge B_0$.

The program \prog{code/scaled/gain.py} checks $33(A^2/32+B^2/3.1^2)<.997749716$ by convexity in $\eta$ and rational bounds
on cells of length $.001$ in $[.9,1]$. Cauchy--Schwarz proves the induction. Continuity and the upper right Dini derivative
inequality on $[0,1]$ prove the saving claim.

\paragraph{Wealth along the coupling.}
Let $\mathcal E_0=.16\delta^2$ and $\mathcal E'=\mathcal E+.71v^2+.29 E_t^2/3.1^2$. Thus
$\mathcal E\le .87(.034)^2+.01<.105^2$. On bins of stationary wealth of length $.01$ (left closed, the last includes 140)
let $L_b$ be the entry of \prog{code/scaled/prop.txt} divided by $10^4$. We claim
\begin{equation}\label{cv:eq:wealth}
 (a-b)^+\le L_b\sqrt{\mathcal E}\le40,\qquad a\le28\ \text{when } b=0.
\end{equation}
Initially $L_b\ge2.5 b$. For a bin with right endpoint $x_0$ put $W=.105L_b$. For state $i$ let $D$ bound the secant slope
of stationary saving in wealth on $[x_0,x_0+W]$. By convexity it bounds the change from $b$ over any positive increment at
most $W$. Replace negative $a-b$ by zero by monotonicity. At the resulting wealth, the cash change due to prices contributes
at most $q|v|$ to saving, where $q=.96\max(.45,.085(x_0+W)-.27)$ by $.27\le f\ell_i\le .45$, $0<e<.085$. Add $E_t$ for
future prices. Now \prog{code/scaled/carry.py} checks
\[L_{b'}^2\ge (D L_b)^2+q^2/.71+3.1^2/.29.\]
Cauchy--Schwarz proves the induction. The program uses the smallest possible successor bin and the smaller of $.998871$ and
an upper saving secant. This proves the two caps and justifies the ratio bounds of this section at successor wealth, with
the stronger one whenever $b'\le10$.

\paragraph{Table verification.}
We use the stationary household bounds of Paper~2 at returns $1.04044,1.04049$. The programs
\prog{code/scaled/household.py} and \prog{code/scaled/stationary.py} separately check the two piecewise affine consumption
enclosures on $[0,400]$. On every linear piece, split again at successor knots, the Euler threshold test after clearing
denominators is quadratic. The first program uses endpoint and mixed coefficients, the second endpoints and interior
vertices. Upper consumption allows zero saving without an Euler equality. Both saving maps remain in the domain. The tests
bound the true policy by threshold monotonicity and backward iteration (one may use terminal concave utility with
derivative reciprocal to the proposed consumption in incoming resources, bounded on this domain, or extend it beyond the
last knot with constant derivative). To spell out the iteration, the terminal marginal value in wealth is return divided by
proposed consumption. One optimizing step gives the stated one-sided consumption comparison, so its marginal value is
ordered the same way as the terminal marginal value. Iterate the globally defined terminal utility, comparing on the domain
only at the proposed successors. The terminal term vanishes uniformly on bounded initial sets since $\beta R<1$ and the
extension grows at most linearly. Thus first choices converge by strict concavity and the utility tail bounds of
Section~\ref{sc:existence}. Saving increases with the stationary return at fixed wealth by price order and higher cash.
Subtracting the two saving bounds from cash encloses consumption, equivalently allowing $\pm .00005 b$ on the opposite
return's consumption. All wealth evaluations above lie inside the checked range.

\subsection{Energy with the initial displacement}\label{cv:energy}
Choose $d=.81$ for $\delta<0$, $.75$ otherwise. Put
\begin{gather*}
 \theta_t=d^t\delta,\qquad Y=a-(1+\theta)b,\qquad Z=Y',\\
 y=u-c=rY-Z+Mv+A\theta,\qquad M=f\ell_i-eb,\qquad A=rb-db'.
\end{gather*}
Thus $Y_0=0$ and $\E Y=S(v-\theta)-F_t$. Write $\lambda=1/c,\ \mu=1/u,\ W=\lambda\mu$, $D=\lambda-\beta R\,\E_t\lambda'$,
$D_u=\mu-\beta r'\E_t\mu'$. Let $H=1+.042b$, $U=H'/H$. Use $k$ from \prog{code/scaled/k.txt}, and $G$ from
\prog{code/scaled/G81.txt} for $\delta<0$ and from \prog{code/scaled/G.txt} otherwise. Entries are divided by $10^{12}$,
with two state columns on the same bins as above and a final row overriding the first bin at zero. Define
\[
 J=H(R\lambda-r\mu)Y,\qquad
 B=H(RrW kY^2+G r\mu\theta Y).
\]
At dates $t\ge1$ use $h=h_t$ from Section~\ref{cv:boundary} below, and set
\begin{equation}\label{cv:eq:Q}
 Q_t=h(J-B/\beta)-H'W y Z+H'(D-D_u)Z+\E_t B'.
\end{equation}
Since $H',Z$ are predetermined and $\lambda-\mu=Wy$, the last three terms equal $-\beta\,\E_t(J'-B'/\beta)$. Use these
three terms alone as $Q_0$. With $p_0=1,\ p_t h_t=\beta p_{t-1}$ we have
\begin{equation}\label{cv:eq:shift}
 \sum_{t\ge1} p_t\,\E Q_t
 =\beta\,\E J_1-\E B_1=-\E Q_0 .
\end{equation}
Both shifted boundary terms are retained. Beyond $n$ the trial uses stationary policies, so $|a-b|$ decays at least
geometrically with factor $\beta R<.998871$. The sums converge since $p_t\le\rho_*^t$ and $\rho_*(.998871)^2<1$.

\paragraph{Successor bound.}
Put $g=\E_t(G'\mu')/\E_t\mu'$. We bound
\[
 H'(D-D_u)Z+\E_t B'
 \ \ge\ H'W[P Z^2+T v Z+ c d g\theta Z/\beta].
\]
Here $T=-.014$ in the low state on $0\le b<.01$ and zero elsewhere. With low successor probability $p$ and ratios
$l=c'_H/c'_L,\ j=u'_H/u'_L$, first take a lower bound $P_0$ for
\[
 \frac{plj k'_L+(1-p)k'_H}{\beta^2(1-p+pl)(1-p+pj)} .
\]
This is separately fractional linear. Use endpoint ratios and minima over possible successor bins. Enclose
$g=(pj G'_L+(1-p)G'_H)/(1-p+pj)$ the same way. For the quadratic term the displayed ratio multiplies
$H'(\lambda-D)(\mu-D_u)Z^2$. The linear term is $H'g(\mu-D_u)d\theta Z/\beta$.

When $Z<0$, $D=0$ and $-Z\le(1+\theta')b'$. Reduce $P_0$ if necessary to ensure
$P_0(1+|\theta'|)b'\le c(1-|g\theta'|/\beta)$. Then the $D_u$ terms suffice. When $Z>0$, $D_u=0$. If $b'>0$ take $P=P_0$. At
$b'=0$ write $\phi=1-cD=\beta R c\,\E_t\lambda'$. The available terms after removing the linear potential are
$\phi P_0 Z^2+(1-\phi)uZ$ in units $H'W$. Here $Z=a'\le28$ and Euler equality gives $u\ge .72/(\beta r')+Z/24\ge .7+Z/24$.
Hence we can use
\[
 P=\phi P_0+(1-\phi)/24+[.7(1-\phi)-Tv]/28
\]
when the bracket is nonnegative. In the special low bin both programs verify strict zero saving by the Euler threshold at
zero and check this bracket. Elsewhere one can also use just $\phi P_0$ when zero saving is possible. If a bin permits both
cases take a common lower bound, using $\phi=1$ in the interior. The case $Z=0$ is automatic.

\subsection{Exact local charges}\label{cv:charges}
Set $\tau=.984$. The programs certify, with coefficients that depend on state and bin,
\begin{equation}\label{cv:eq:charges}
 Q_t\ge h e\tau vY-f_0 v^2-f_1v\theta-f_2\theta^2,\qquad
 Q_0\ge -f_{\mathrm{in}}\delta^2 .
\end{equation}
For reproducibility here is the full polynomial test. Normalize $m=M/c,\ a_1=A/c,\ t_1=T/c,\ q=Y/c,\ z=Z/c$, and put
$b_1=a_1-dg/\beta$, $V=1+P$, $\sigma=h e(1-\tau c/H)$, $N=hr+\sigma v$. For an added charge $H\Psi$ multiply the claimed
difference by $u/(Hc)$. A lower bound is
\[
\begin{aligned}
 &(Nq-Uz)(rq-z+mv+a_1\theta)+(\sigma v-hrG\theta/\beta)q
 -hRrkq^2/\beta\\
 &\qquad+UPz^2+U(t_1v+dg\theta/\beta)z
 +\Psi(1+rq-z+mv+a_1\theta).
\end{aligned}
\]
Eliminate $z$ then $q$ by completing squares. Write
\[
\begin{aligned}
 C&=Nr-hRrk/\beta-(N+Ur)^2/(4UV),&
 J_0&=N-(N+Ur)/(2V),\\
 J_z&=r-(N+Ur)/(2UV),& F&=U/(4V),\\
 D_v&=\sigma+J_0m+(N+Ur)t_1/(2V),&
 D_\theta&=J_0a_1+[(N+Ur)dg/(2V)-hrG]/\beta .
\end{aligned}
\]
Both pivots $UV,C$ are checked positive. The remaining minimum is
\[
 \Psi(1+mv+a_1\theta)
 -F[(m-t_1)v+b_1\theta+\Psi/U]^2
 -(D_v v+D_\theta\theta+J_z\Psi)^2/(4C).
\]
At date zero $q=0,\ v=\theta=\delta$. Drop the last square and set $\Psi=x_{\mathrm{in}}\delta^2$. Cancel $\delta^2$ and take
the smaller root. This uses the complete initial budget.

For later dates use $\Psi=xv^2+y_1v\theta+z_2\theta^2$. For $x$ take the smaller root of
\[
 x(1+mv)-F(m-t_1+xv/U)^2-(D_v+J_z xv)^2/(4C)=0 .
\]
Put $m_1=m-t_1+xv/U$, $D_1=D_v+J_z xv$,
\[
 L=xv a_1-2Fm_1b_1-D_1D_\theta/(2C),\qquad
 Q=m-2Fm_1/U-D_1J_z/(2C).
\]
Make the mixed coefficient zero by $y_1=-(L+Q\theta z_2)/(1+vQ)$. With $\zeta=(-Lv+\theta z_2)/(1+vQ)$ take the smaller
root in $z_2$ of
\[
 z_2+a_1\zeta-F(b_1+\zeta/U)^2-(D_\theta+J_z\zeta)^2/(4C)=0 .
\]
The zero quadratic-coefficient case uses the linear root. These formulas apply even at $v=0$ or $\theta=0$. Multiplying the
coefficients by $H$ gives the asserted charges. Use upper endpoints, except for the mixed charge when $v\theta<0$, since the
original multiplier $u/c$ is positive.

The program \prog{code/scaled/energy.cpp} uses an equivalent unnormalized form on a $2^{-47}$ lattice and encloses the
smaller roots by the rationalized formula with integer square roots. For $b\ge28$ it uses the two squares at $\Psi=0$
multiplied by $Hc/.7$ as a sufficient charge, bounding the mixed term in absolute value. The program
\prog{code/scaled/compare.cpp} works in normalized variables on a $10^{-14}$ lattice. It uses a sufficient root rounded up on
the increasing branch of each concave polynomial. If the second test is inconclusive, after adding $Hxv^2$ the remaining
deficit is at most $-Lv\theta+(F b_1^2+D_\theta^2/(4C))\theta^2$ in normalized units. Multiply by $Hc/u$ with
$0<c/u\le c/.7$. Both programs enclose price powers by integer comparisons and use outward rounding. They were written
separately.

\paragraph{Averages.}
The stationary marginal of labor is uniform. For each state enclose the conditional distribution function of wealth by
propagating two chains on $[0,140]$ in steps of $.0005$. Start the lower wealth chain at zero and the upper at 140. Round
lower saving down and upper saving up. Monotonicity and stationary invariance preserve the brackets at every finite
iteration. For each wealth cutoff and preceding state, use the distribution function at the last node that maps below or at
the cutoff. Mix the two results using the reversed labor probabilities, equal here to the forward probabilities. Round the
distribution function of the lower wealth chain up and that of the upper chain down. On each common quantile interval take
the worst coefficient among bins between its two wealth endpoints. This allows nonmonotone charges and atoms. The program
\prog{code/scaled/integrate.cpp} uses 8,000 steps with probability unit $10^{-18}$ and \prog{code/scaled/mean.cpp} uses 3,500
with unit $10^{-17}$. No mixing-rate estimate enters. The files \prog{outputs/scaled/charges_A.csv} and
\prog{outputs/scaled/charges_B.csv} give the resulting bounds by sign and price group.

\subsection{Boundary estimate}\label{cv:boundary}
Each price file of \prog{code/scaled/} whose name starts with \texttt{e} or \texttt{l}, followed by a number, groups adjacent
cells for dates 1--14 or dates 15 onward, respectively. Use any containing row, with the same row for all households. Fields
are endpoints for $v,h,\tau$ (the last two pairs are singletons). Use early groups for the initial charge. For $d=.81,.75$
respectively the tests cover $|\delta|\le .034,.032$ and later $|\theta_t|\le d$ times the corresponding cap, reduced after
date 14 to $d$ times $.0018,.0006$ since $d^{14}|\delta|$ is then small enough.

Suppose $F_t=-\xi v_t$ on the finite coordinates. Then $v\,\E Y\ge S(v^2-v\theta)$, also beyond $n$. Write $[l_-,l_+]$ for a
group's bounds on $h e\tau S$ and use bars for its average charge bounds. Reserve $\gamma=.152$ early and $.169$ late. With
$A_0=l_--\bar f_0-\gamma>0$, set
\[
 j=\begin{cases}l_++\bar f_{1,\max}&v\theta\ge0,\\
 -l_--\bar f_{1,\min}&v\theta<0.\end{cases}
\]
At a zero endpoint use the sign of the group. For the theorem's respective side radius $\Delta=.03321$ or $.02929$, maximize
$\bar f_2+jz-A_0 z^2$ over $z\ge\min_{\mathrm{group}}|v|/(\Delta d^t)$ by clipping the vertex from below. The maximum over
groups and zero is $B_t$. This gives $\E Q_t\ge\gamma v_t^2-B_t\theta_t^2$ by taking $z=|v/\theta|$, with the case $\delta=0$
immediate. Use $B_{15}$ throughout the tail since the domain shrinks.

Put $h_0=.95999$ as a constant for comparison. The grid verifies $h\ge h_0$ and
\[
\begin{aligned}
 .96219\le h&\le h_0(1.0023)(1+1.82v^2)&&\text{early},\\
 h/h_0&\le 1+26.05v^2&&\text{late}.
\end{aligned}
\]
Late, either $h/h_0\le1.003$ or $h/h_0\le1+13.025v^2$. Thus with $m=\beta d^2/.96219$ the total cost coefficient is at most
\begin{equation}\label{cv:eq:cost}
 \bar f_{\mathrm{in}}+\sum_{t=1}^{14}m^t B_t+
 m^{14}\frac{\rho_*d^2}{1-\rho_*d^2}B_{15}.
\end{equation}

For the positive term put $z_t=\rho^t v_t^2$, and let $E,L$ be its early and late sums, $E+L=.01$ on the boundary. We have
$p_t/\rho^t\ge\prod_{j=1}^t h_0/h_j$. Early, telescope using $\sum z_t/\prod_{j\le t}(1+1.82z_j)\ge E/(1+1.82E)$. The
accumulated early factor carried into later dates is at least $(1.0023)^{-14}\exp(-1.82 E)$. For late dates put $D=26.05$.
Each preceding late step costs a factor at worst $\exp(-Dz_j)$, and the current one satisfies
\[
 z_t h_0/h_t\ge .997(1-\exp(-Dz_t))/D .
\]
This follows from the late alternative and $(1-e^{-x})/x\le1/(1+x/2)$ for $x\ge0$, by differentiation. Summing telescopes.
Hence the reserved sum is at least
\[
 (1.0023)^{-14}\left[
 .152 E/(1+1.82E)+.169(.997)e^{-1.82 E}(1-e^{-DL})/D\right].
\]
Use $e^{-1.82E}\ge 1-1.82E$. The bracket as a function of $E$ is concave with this replacement. For the second term, writing
$a=1.82$, the second derivative before its positive coefficient is $e^{-DL}(2a-D(1-aE))<0$. Its minimum is at an endpoint.
Using the fourth-degree Taylor lower bound for $1-e^{-DL}$ at $L=.01$ gives, with $x=.2605$,
\begin{equation}\label{cv:eq:credit}
\begin{aligned}
 \sum_{t\ge1}p_t\gamma_t v_t^2
 &\ge \frac{.01}{1.0023^{14}}
 \min\left\{\frac{.152}{1.0182},\ .169(.997)(1-x/2+x^2/6-x^3/24)\right\}\\
 &>.001436335587 .
\end{aligned}
\end{equation}

The final tests use exact fractions in \prog{code/scaled/margin.py} and \prog{code/scaled/boundary.py}.
Table~\ref{cv:tab} gives the result. Check A uses the charges of \prog{energy.cpp} averaged by \prog{integrate.cpp}; check B
uses those of \prog{compare.cpp} averaged by \prog{mean.cpp}. The upper bounds in the table include date zero. The gaps are
lower bounds at the respective endpoints, calculated before display rounding.

\begin{table}[ht]
\centering
\caption{The boundary estimate at the two ends of the range of $s$. The gap is the lower bound \eqref{cv:eq:credit} on the
positive term minus the total cost at that end.}\label{cv:tab}

\smallskip\small
\begin{tabular}{ccccc}
\toprule
Check & Side & Initial coefficient & Total coefficient & Boundary gap\\
\midrule
A & $s<1$ & $.293569445$ & $1.302166240$ & $.000000171103$\\
B & $s<1$ & $.289660255$ & $1.283120112$ & $.000021177155$\\
A & $s>1$ & $.465767752$ & $1.673270912$ & $.000000829612$\\
B & $s>1$ & $.461364617$ & $1.629996283$ & $.000037955094$\\
\bottomrule
\end{tabular}
\end{table}

Thus $\sum_{t\ge0} p_t\,\E Q_t>0$ on the proposed boundary with $F=-\xi v$, contradicting the exact shift identity
\eqref{cv:eq:shift}. At $s=1$ the cost vanishes.

\subsection{Clearing and the law}\label{cv:clearing}
Take $\rho=\rho_*$. On the finite ellipsoid apply Brouwer to the projection of $v-F$ onto it in the norm with squared weights
$\rho^t$ on coordinates $1,\ldots,n$. Household demand is continuous by Section~\ref{sc:existence}. The auxiliary multipliers
are absent from this map. A boundary fixed point would have $F=-\xi v$ by radial projection in this norm. Hence there is an
interior fixed point, giving clearing through $n$.

Pass along a coordinatewise convergent subsequence as $n\to\infty$. By the same continuity every fixed date clears. Every
finite partial sum of $\rho_*^tv_t^2$ is bounded by $.01$. Each term is then at most $.01$, so
$|v_t|\le.1\rho_*^{-t/2}$, which is the asserted rate for $t\ge1$. The initial bound holds directly, since $|\delta|<.1$.
Theorem~\ref{sc:thm} identifies this path with the equilibrium in the statement.

The shifted price forecasts converge coordinatewise to stationary prices. Product continuity and compactness imply that the
trial and stationary savings at the same incoming wealth in $[0,140]$ differ by at most $\epsilon_t\to0$, uniformly in both
labor states. In the common-history coupling,
\[
 |a'-b'|\le\beta r_t |a-b|+\epsilon_t .
\]
Here $\beta r_t\to\beta R<1$ and the initial support is bounded. Iteration gives uniform convergence of the wealth difference
to zero. Labor agrees exactly. This proves the assertion on the joint law and completes the proof of
Theorem~\ref{cv:thm}.\qed

\section{Bounds that tighten over time, and the repeal of a tax}\label{sec:dated}
This section proves the second part of Theorem~\ref{thm:main}, on the repeal of a tax. The same argument gives a second proof for productivity changes in the smaller range $[.90,1.10]$, obtained separately from that of Section~\ref{sc:sec}, together with explicit bounds on the path at every date.

\begin{theorem}[One path and its bounds; computer-assisted]\label{thm:dated}
Take the annual benchmark at log utility. Either repeal a tax of $10$ or $20$ percent on net capital income, or multiply productivity at zero tax by a factor $A\in[.90,1.10]$. Write $J$ for the event that a tax is repealed or $A>1.01$. From the old stationary distribution there is exactly one perfect-foresight equilibrium path. Let $S$ be stationary capital after the change. At every date $t\ge1$ capital satisfies $L_t\le K_t/S\le U_t$, where
\[
 L_t=\begin{cases}
 .86 & J,\quad 1\le t\le7,\\
 .927 & J,\quad 8\le t\le16,\\
 .962 & J,\quad 17\le t\le54,\\
 .983 & \text{otherwise},
 \end{cases}
 \quad
 U_t=\begin{cases}
 1.202 & A<.95,\quad 1\le t\le19,\\
 1.153 & A<.95,\quad 20\le t\le75,\\
 1.133 & \text{otherwise}.
 \end{cases}
\]
\end{theorem}
\noindent After the repeal of a tax, households face the prices of the untaxed economy from date zero on. The former tax matters only through the initial distribution. This is why the bounds and the comparison for productivity changes also serve for the repeal, once the old distribution is bounded from below. The introduction of a tax changes the return and the rebate along the whole path and needs the separate argument of Section~\ref{tx:sec}.

\paragraph{A bound for a computed path.} The comparison also gives an error bound. Let $K$ be the equilibrium capital path of Theorem~\ref{thm:dated}. Take a trial path $\widehat K$ with the same initial stock and distribution, solve the problems of the households exactly at its prices, and let $F^a_t$ be proposed capital less mean incoming wealth. If $L_t\le\widehat K_t/S\le U_t$ for every $t\ge1$, then
\[
 \|\widehat K-K\|_\pi\le D_A\|F^a\|_\pi,\qquad
 \|y\|_\pi^2=\sum_{t\ge0}(.96/.99)^t y_t^2 ,
\]
with $D_A=64$ after a repeal or a productivity change with $A\ge.95$, and $D_A=256$ for $A<.95$. The bound is computer-assisted. It needs control of the errors over the whole infinite path, and errors in the solution of the household problems would need bounds of their own. It is proved at the end of Section~\ref{app:dates}.

\paragraph{Order of the proof.} Section~\ref{app:qcap} bounds capital, Section~\ref{app:qlog} compares two moving paths for $A\in[.95,1.01]$, and Section~\ref{app:dates} extends the comparison to $A\in[.90,1.10]$. Existence is in Section~\ref{app:exist}. Section~\ref{app:qoldtax} treats the repeal.

\subsection{Capital bounds after a change of productivity}\label{app:qcap}
Use the two-state log benchmark with
zero tax. Write $A$ for new productivity divided by old productivity
and $x_t=K_t/K_R$ with $K_R$ evaluated after the change.
For every transition from the original stationary law,
\[
\begin{array}{ll}
 .90\le A\le1.10:&1-.13(.90)^t\le x_t<1.22,\\
 .95\le A\le1.10:&x_t<1.15,\\
 .95\le A\le1.01:&1-.0004(.90)^t\le x_t<1.15.
\end{array}
\]
The ceiling $1.15$ also holds from date $76$ on throughout
$[.90,1.10]$. If $S$ denotes the new stationary capital, then
$.983<K_t/S<1.133$ for every date for $A\in[.95,1.01]$,
from date $55$ for $A\in(1.01,1.10]$, and from date $76$
for $A\in[.90,.95)$. These bounds do not select a path.

\paragraph{Initial position and lower bound.}
Use $d=.92$, $m=1/\beta-d$, $B=.5625/m$,
$f(x)=dx+(m/.36)x^{.36}$, $r=f'$ and $w=x^{.36}$.
The unit of household goods is the new wage at $K_R$, so mean
assets are $Bx$. If $R$ is the old stationary return,
\[
 X=\frac{S}{K_R}=\left(\frac{m}{R-d}\right)^{25/16},
 \qquad h=A^{-25/16},\qquad x_0=hX.
\]
Indeed TFP rescales stationary stocks and wages by $A^{25/16}$.
For $1.04044<R<1.04049$ from Paper~2 we have
$1.0153<X<1.016$. The full reform range gives
$.87<x_0<1.20$ and $h>.86$, while $A\ge.95$ implies
$x_0<1.101$ and $A\le1.01$ implies $x_0>.9996$.
The stated bounds on $K_t/S=x_t/X$ follow from these inequalities,
$.13(.90)^{55}<.0004$, $.9996/1.016>.983$ and
$1.15/1.0153<1.133$. All power comparisons use integer
powers after clearing denominators.

By the descent argument in Section~\ref{app:exist}, whenever $x$
reaches one or higher it stays at or above one. For the improving
lower bound replace $.99$ by $.90$ in the function $T$ of
Section~\ref{app:grid}. On $[.87,1]$ we have $x^{.36}>.95$ and
$x^{-.64}<1.1$ so $D=f-T>.238$, $.14<D'<.154$ below one,
and $\beta r(T)-1\ge .96(.64)m(.90)(1-x)>.067(1-x)$
for $x<1$. Consequently
$D(T)-D(x)\le .0154(1-x)\le(\beta r(T)-1)D(x)$.
The same excess-consumption proof applies.

\paragraph{Transferring the upper test.}
We use the inequalities of Paper~2, Sections~14.1--14.2, with a
different starting law. On the part of the path at or above one,
all future prices obey the same restrictions as in that proof.
Thus $x'\ge T_+(x)=1+.87(\min(x,1.42)-1)$ when $x\ge1$.
Specifically the derivative of
$\beta r(T_+)(f-T_+)-(f-T_+)\circ T_+$
exceeds $.001$ on the $.001$ mesh of $[1,1.42]$ by interval bounds,
and $(1+\beta)r(T_+(1.42))-.87>1$.
For $1\le x\le1.42$ the one-step upper test uses
$L_i^0=.8$ and
\[
 L_i^{j+1}(x)=\min\left\{w(x)\ell_i,
 .04w(x)\ell_i+\frac{H_i(L^j(T_+(x)))}{r(T_+(x))}\right\},
\]
where $H_i$ is the conditional harmonic mean.
Threshold induction gives consumption at least $.04r(x)a+L_i^j(x)$
at incoming wealth $a$. On each interval $[u,v]$ of length $.002$,
verify $f(v)-.04r(v)v-(L_L^{90}(u)+L_H^{90}(u))/(2B)<1.42$.
For $x<1$, feasibility gives $x'\le f(1)<1.42$ directly.

To exclude a candidate $x_t\ge U$, the following inequality forces
its predecessor above $v$ whenever the current lower target is $u$:
\[
 f(v)-B^{-1}\E\underline c_i(r(v)q+w(v)\ell_i)
       -.04r(v)(v-\E q/B)<u.\tag{P$'$}
\]
Here $q$ is coupled lower wealth, and $\underline c_i$ bounds
consumption below given the forced lower future stocks.
This is Paper~2's test (P). Higher future stocks weakly increase log
consumption at fixed cash. Saving at any fixed continuation is nondecreasing and
$\beta$-Lipschitz in cash. Its value at actual cash is
bounded by saving at $r(x)q+w(x)\ell_i$ plus
$\beta r(x)(a-q)$ for $q\le a$. For $v\ge x$, replacing
$x$ by $v$ in the saving rule at $q$ changes its value by at
least $\beta(r(v)-r(x))q$ since wages rise. Adding the
change in $\beta r(x)(Bx-\mathbb E q)$ to the expected
saving change leaves a lower bound $\beta B(vr(v)-xr(x))\ge0$.
Using the consumption lower bound at $v$ gives (P$'$).
This argument also works below one.

Start the future lower path at $U$, iterate $T_+$ for 140 steps,
and use terminal lower consumption $.8+.04a$ at assets
$a=j/2500$, $0\le j\le9000$, since $r(1.42)>1$.
The backward step at next stock $z$ and lower consumptions $V$
uses $d_j\le H_i(V(a_j))/(\beta r(z))$ as a lower consumption
at cash $a_j+d_j$. Verify strictly increasing cash points, join
by chords from the origin and continue with slope $.04$,
valid by concavity and the cash slope bound. Each successful
test adds its predecessor to the forecast. For $U=1.22$ the
33 tests with $q=0$ all force $v>1.20$, ending at $v=1.42$.
Reaching date zero earlier also contradicts $x_0<1.20$.

\paragraph{Lower bounds on household wealth.}
For $(Z,U)=(1.22,1.17),(1.17,1.15)$ take $Z$ as the established
ceiling. For every grid point at perpetual $Z$ the upper consumption
table $V_i(a_j)$ is cash rounded up less $a_k$, where $k$ is the
listed saving index. Verify positivity and, whenever $k>0$,
\[
 a_k+H_i(V(a_k))/(\beta r(Z))\le r(Z)a_j+w(Z)\ell_i .
\]
The maximum-ratio proof of Paper~2, Section~14.2, gives an upper
bound at all grid points. Thus the left side also bounds from
above the cash threshold for saving $a_k$ along any continuation
under the ceiling. Also verify this table at $Z=1.016$ for the unchanged
stationary economy.

At a date with a previously forced lower stock $z\ge1$ use the
cash lower bound $r(z)q+w(z)\ell_i$. Indeed cash at fixed
$q\le 3.6$ increases for stocks above one since
$B\ell_i>3.6$. Propagate the largest grid saving whose
running maximum of upper thresholds fits this cash,
allowing zero always, and split the masses according to the
labor row. Unforced dates contribute zero outgoing lower wealth.

\paragraph{The initial distribution.}
In units of the old wage at its critical stock, the stationary
capital ratio equals $X$. Propagate zero incoming wealth for
60 steps with the lower stock $1.015$, the ceiling $1.016$ and
the invariant labor marginal. Call the resulting lower law $L$.
The true initial wealth in new units equals $h$ times the old
one, so the law of $.86$ times the wealth in $L$ remains a
lower bound conditional on each labor state.

For each candidate date $t$ and each row of tests, form synthetic
lower laws $W_i$ at lags $i=60,59,\ldots,1$ before the candidate.
Start at zero, propagating with the bounds established by earlier rows,
using zero outgoing lower wealth on every unforced date.
For each $i$ and each labor state verify
\[
 \Pr_{W_i}(q<a\mid\ell)\ \ge\
 \Pr_L(.86q<a\mid\ell)
\]
at each grid atom $a$ of the synthetic law. The probabilities refer
to lower wealth with the indicated law. These checks imply the same
inequality for every real $a$ by moving up to the next synthetic atom.
Thus a conditional quantile coupling places $W_i$ below the actual
initial law. In particular, if $1\le t<60$ one can start with $W_t$
at the reform, without assuming any of the earlier synthetic prices
occurred.

\begin{lemma}[Truncating the predecessor tests]\label{lem:trunc}
Take the known ceiling $Z$ at all dates and suppose $x_t\ge U>Z_0$,
where $Z_0=1.101$ bounds $x_0$. For a row of trial predecessors
$v_1,\ldots,v_n$, with $n\le60$, verify (P$'$) using $W_i$ at lag
$i$ and $v_i>1.033$. Use the larger of earlier and new bounds for
all later steps in that row. Stop the mathematical induction in each
row at $\min(n,t)$. The numerical check may continue beyond this cutoff.
If the last row has $\min_i v_i>Z_0$ and $v_n=Z$, the candidate is
impossible.
\end{lemma}
\begin{proof}
Induct on rows. If $t\ge60$, incoming wealth dominates
zero at lag 60. Otherwise start at lag $t$ by the preceding coupling.
Moving forward along actual dates gives the required lower laws because
each previously forced price bound at an actual date holds by induction.
Now (P$'$) forces the predecessor bounds in order, back to the cutoff.
No bound at a negative calendar date enters this inference. If the last
row reaches lag $t$, then $x_0>v_t>Z_0$, a contradiction. If it ends
before lag $t$, the stock at lag $n$ exceeds $Z$.
\end{proof}

Both rounds pass. For $A<.95$ do not impose $x_0<1.101$.
In the round from $1.22$ to $1.17$ the coupling and the truncated
induction still work for every $t\ge20$. The last row has length
20, so it forces $x_{t-20}>1.22$, impossible. For the reduction
from $1.17$ to $1.15$ the longest row has length 56 and no row
has a forced date at lag 57. Thus all the lower laws at lag 56
are zero in wealth. For $t\ge76$ start with zero there. The entire
argument uses dates from 20 on, when the ceiling is already $1.17$.
Again the last row contradicts the ceiling. This proves the sharper
dates used below. The bound from date 120 in the output of
\prog{code/dated_stages/capital_bounds/run.py} also follows by simply allowing 60 dates per round.

\paragraph{Arithmetic.}
The program \prog{code/dated_stages/capital_bounds/run.py} adapts programs of
Paper~2 (its folder \prog{code/corridor/}). The three \texttt{forced} files supply
candidate predecessors and the three \texttt{cap} files supply
saving indices. It uses rational arithmetic, enclosing $w$ by
integer comparison of $w^{25}$ and $x^9$ on a $10^{-12}$
lattice. Forecasts and intercepts round down on that lattice.
Grid consumption bounds and cash thresholds round outward on
a $10^{-10}$ lattice. Propagated masses round down to
multiples of $10^{-22}$ with omitted mass assigned to zero
in the same earnings state. The direction of each bound makes
the upper test harder to pass.

A separately written program, \prog{code/dated_stages/capital_bounds_check.py}, uses a lattice of
spacing $1/(2500\cdot 2^{40})$ with directed integer rounding and
retains exact probability numerators at every date. It evaluates
(P$'$) by adding upper bounds for saving at the lower wealth atoms
to $\beta r(v)(Bv-\E q)$ and comparing directly to $Bu$.
All 33, 100 and 184 predecessor comparisons pass, respectively,
as do the 720 paired comparisons of the conditional distributions.
\subsection{A comparison of two moving paths}\label{app:qlog}
In the two-state annual log benchmark
without taxes use the post-reform stationary wage as unit, and let
$R_*$ and $S=.5625/(R_*-.92)$ denote the post-reform stationary
return and stock. Productivity cancels in these units.
Paper~2, Section~11, gives $1.04044<R_*<1.04049$.
For productivity ratios in $[.95,1.01]$ the preceding bounds
imply $.983\le K_t/S\le1.133$: multiply the bounds
$.9996,1.15$ by $[(R_*-.92)600/73]^{25/16}$ using the corresponding
return endpoints. In fact the comparison below requires only that
both paths start from the same bounded initial law with stationary
labor marginal and stay within these bounds.

At a given date denote the two stocks divided by $S$ by $x,z$.
Write $w=x^{.36}$, $R=.92+(R_*-.92)x^{-.64}$, and $r$ for the
return at $z$. Put $v=z-x$, $e=(R-r)/v$, $f=(z^{.36}-w)/v$,
using the continuous extensions. Couple initial assets identically
and all subsequent labor draws in common. Denote incoming assets
and consumption by $(b,c),(a,u)$, with $X=a-b$, $Z=X'$,
$y=u-c$. Then $y=rX-Z+(f\ell_i-eb)v$ and $\E X=Sv$.

\paragraph{Consumption bounds.}
At fixed cash, higher future wages or lower future returns raise
log consumption by the threshold induction of Paper~2, Sections~11
and~14. Thus use constant future pairs $(R_-,w_-)=(1.04182,.99384)$
for a lower bound and $(R_+,w_+)=(1.031,1.046)$ for an upper
bound. The entire range satisfies $R_+\le R\le R_-$ and
$w_-\le w\le w_+$ by raising to integer powers. Cash consumption
is increasing, concave and has slopes between $.04$ and one.

The file \prog{code/dated_stages/moving_paths/box.txt} gives increasing
asset knots on $[0,120]$ and two positive, nondecreasing
consumption columns for each bound, all divided by $10^{10}$.
For the lower pair let $C$ denote the chord interpolants continued
with slope $.04 R_-$ beyond 120. At every knot $b$ require
\[
 s=R_-b+w_-\ell_i-C_i(b)\ge0,\qquad
 \beta R_- C_i(b)\sum_j P_{ij}/C_j(s)\le1.
\]
By finite planning induction, true consumption at the proposed
saving is bounded below by the successor entries. Thus the Euler
threshold at $s$ is at least $C_i(b)$ and the claim follows at
the knots. Concavity and the slope bound extend it to all assets
at every induction step and in the limit.
For the upper pair use chord interpolation and require on the
entire interval
\[
 s=R_+b+w_+\ell_i-C_i(b)\le120,\qquad
 \beta R_+ C_i(b)\sum_j P_{ij}/C_j(s)\ge1\quad(s>0).
\]
If the maximum of true to proposed consumption exceeded one,
true saving at a maximizer would be strictly less than $s$.
Strictly increasing successor consumption and the Euler inequality
would bound current consumption strictly below this ratio times
$C_i(b)$, a contradiction.

At actual cash $M=Rb+w\ell_i$, evaluate the lower table
at $(M-w_-\ell_i)/R_-$ and the upper at
$\max(0,(M-w_+\ell_i)/R_+)$ when at most 120.
An alternative upper bound, valid everywhere, is
\[
 .04\left[M+w_+\left(\frac1{R_+-1}
              +\frac{.8(\ell_i-1)}{R_+-.8}\right)\right].
\]
Indeed under the upper pair future expected consumption after
$j$ steps is at least $(\beta R_+)^j c$ by Euler and Jensen.
Sum expected discounted budgets at return $R_+$ and use conditional
mean labor $1+.8^j(\ell_i-1)$. Always impose $c\le M$.

\paragraph{A dated comparison.}
Take $H=1+.049b$, $U=H'/H$, $W=1/(cu)$, $h=.99$,
$k=.014$ and $\pi=\beta/h$. Let $D$ be the Euler slack of
the household consuming $c$ minus that consuming $u$, multiplied
by $Z$. Complementarity gives $D\ge0$. As in Section~\ref{app:oneg},
ordering across labor states and the saving slope give
$WZ^2\le\beta^2R'r'\E_t(W')Z^2+24D$.
Multiplying by $kH'$, using $24k<1$, and shifting this inequality
and the Euler slack products under weights $\pi^t$ gives
\[
 \sum_{t\ge0}\pi^t\E I_t\le0,\qquad
 I=HW\{(hrX-UZ)y+heu vX+k(UZ^2-h\beta Rr X^2)\}.
\]
Here $R/c-r/u=rWy+ev/c$ and $X_0=0$. All shifts are absolutely
summable since both asset paths are bounded by a constant times
$(\beta R_-)^t$ by the saving slope, $\pi(\beta R_-)^3<1$
and consumption has a positive floor.

\paragraph{Condition on the preceding labor draw.}
Use \prog{code/dated_stages/moving_paths/fee.txt}, dividing integers by $10^6$.
The six leading columns give lower and upper $x$, lower and upper
$z$, $\tau$ and slope $s_0$ on 27 closed price rectangles covering
the square. Resolve price ties in common. The remaining triples
$(\mu,a_L,a_H)$ are indexed by the conditional low probability
$q=.9,.1$ in that order, then by the wealth band $j$ between
successive entries of $(0,.06,.3,1,2,4,7,\infty)$. For a given
history resolve wealth ties before drawing current labor.
Both $b$ and $X$ are fixed before that draw. Hence
\[
 \tau_i=\tau+\mu(\mathbf1_{\{i=L\}}-q)
 \quad\text{satisfies}\quad \E(\tau_i X)=\tau Sv.
\]
This adjustment allows the comparison to place different weights
on the two labor outcomes while preserving the aggregate term.
At date zero the differences $X,v$ both vanish, so this adjustment
is unnecessary there.

\paragraph{Finite inequalities and implication.}
Set $p=1/H$, $d=b/H=(1-p)/.049$, $C_0=c/H$,
$N=f\ell_i p-ed$, $T=he\tau S(a_i p+s_0d)$,
$V=1-\tau_i C_0$. Use
$U=1+.049[(R-1)d+w\ell_i p-C_0]$.
The target is $I-he\tau_i vX+he\tau S(a_i+s_0 b)v^2\ge0$.
For $v\ne0$ divide by $HW(Hv)^2$, substitute
$Z/(Hv)=rQ+N-Y$ with $Q=X/(Hv)$, $Y=y/(Hv)$.
This yields $AY^2+BQY+CQ^2+DY+EQ+F$ with
\[
\begin{aligned}
 A&=U(1+k),& B&=r[h-U(1+2k)]+hevV,\\
 C&=kr(Ur-h\beta R),& D&=-U(1+2k)N+TC_0v,\\
 E&=2UkrN+he C_0 V,& F&=UkN^2+TC_0^2.
\end{aligned}
\]
Here $D$ now denotes a polynomial coefficient. Minimize over $Y$,
leaving $JQ^2+GQ+L$, where $J=C-B^2/(4A)$,
$G=E-BD/(2A)$, $L=F-D^2/(4A)$. Verify $A,J,L>0$ and
either $4JL>G^2$ or
\[
 v>0,\quad G>0,\quad Gv\ge2Jd,\quad
 Jd^2-Gdv+Lv^2>0 .
\]
In the latter case $Q\ge-d/v$ by nonnegative assets and the
vertex is at or below this lower endpoint. At $v=0$ positive
$A,J$ suffice by homogeneity. Thus the target holds pointwise.

For each price rectangle with upper endpoint $x^+$ check
$s_0,\tau>0$ and
\[
 4.671x^+s_0+\tfrac12\sum_{q\in\{.9,.1\}}
        \max_j\{q a_L(q,j)+(1-q)a_H(q,j)\}\le\kappa,
 \qquad \kappa=.98060995891.
\]
This bounds the expected charge since $\E b=Sx$,
$S<4.671$, and the preceding states have equal masses.
Consequently $\E I\ge he\tau S(1-\kappa)v^2$ at every date.
Summation implies $v=0$ everywhere. Strict concavity at common
prices determines the plans. Together with existence this proves
uniqueness without an assumption on either path's convergence.

\paragraph{Verification.}
The calculations in \prog{code/dated_stages/moving_paths/envelope.py} use
exact rationals. For the upper test split at knots, zero saving
and preimages of knots. After clearing denominators verify the
quadratic on each rescaled interval as
$A(1-t)^2+B t(1-t)+C t^2\ge0$ by checking $A,C\ge0$ and
$B\ge0$ or $B^2\le4AC$. Verify price coverage by testing the
grid of all rectangle edges, and the average inequality directly.

The program \prog{code/dated_stages/moving_paths/energy.cpp} covers each rectangle, band and
pair of labels by adaptive closed splits in $x,z,p,C_0$. The
present-value bound gives $C_0<2$. To tighten each box, the
consumption intercept $c-.04Rb$ increases weakly with $b$.
Evaluate its lower and upper bounds at the corresponding wealth
endpoints, using the present-value intercept also at infinity.
If $I_0$ bounds this intercept, use
$C_0=.04R/.049+p(I_0-.04R/.049)$, with $I_0$ taken as an
interval, and intersect with normalized cash. Both secant slopes
decrease in each stock, so evaluate at the two ordered corners.
For stocks less than $10^{-5}$ apart enclose the derivatives on
their hull. Bracket each wage guess with radius $10^{-11}$ and
verify by the powers 25 and 9. Binary64 operations use
round-to-nearest without contraction and outward endpoint padding
$10^{-14}(1+|x|)$ for result $x$, covering the rounding errors
including padding. Splits share their rounded boundary. A failed
enclosure must subdivide successfully or reject.

Separately, \prog{code/dated_stages/household_check.py} checks the household
quadratics by endpoints and interior vertices with exact rational
arithmetic while a second C++ program, \prog{code/dated_stages/energy_check.cpp}, checks price coverage and the aggregate bound.
The C++ program uses directed integer bounds on
the $10^{-12}$ lattice. It encloses wages by the degree-20
binomial series, with remainder below $10^{-12}$ since
$|x-1|<.14$ and the absolute coefficients are at most one.
It tests expanded determinants after clearing $4A$ in the
quadratic comparison. Neither proof requires accuracy guarantees
for the construction of the two input tables.
\subsection{Larger changes, with bounds that tighten over time}\label{app:dates}
Here $A$ is the productivity ratio
and the stocks $x,z$ are relative to the new stationary stock.
The preceding comparison already covers $A\in[.95,1.01]$.
For the other changes we let the weight on the squared saving
difference rise over a finite number of dates. Every date after
the last row of the applicable schedule uses the comparison of
Section~\ref{app:qlog} unchanged.

\begin{center}\small
\begin{tabular}{@{}llrlllr@{}}
\toprule
$A$ & Dates & File & Range for $x,z$ & Range for $k_t$ & $g_t$ & Boxes\\
\midrule
$(1.01,1.10]$ & 1--7 & 1 & $[.86,1.133]$ & $[.007835,.010715]$ & .00048 & 24\\
 & 8--16 & 8 & $[.927,1.133]$ & $[.01089,.01229]$ & .000175 & 9\\
 & 17--54 & 17 & $[.962,1.133]$ & $[.012335,.014]$ & .000045 & 27\\
\midrule
$[.90,.95)$ & 1--19 & 61 & $[.983,1.202]$ & $[.00888,.01176]$ & .00016 & 96\\
 & 20--75 & 62 & $[.983,1.153]$ & $[.0118,.014]$ & .00004 & 60\\
\bottomrule
\end{tabular}
\end{center}
The first schedule follows by dividing $1-.13(.90)^t$ by
$1.016$ and $1.15$ by $1.0153$. For the second use the floor
of one in critical units, and divide $1.22,1.17$ by $1.0153$
in order. All subsequent dates satisfy the original bounds
by Section~\ref{app:qcap}.

\begin{lemma}[Dated squares]\label{lem:dated}
Set $k_t=.014$ after the schedule and at the end of its last
row. Work back using $k_{t-1}=k_t-g_t$. In $I$ replace
$k(UZ^2-h\beta RrX^2)$ by $k_t UZ^2-k_{t-1}h\beta RrX^2$.
The sum of the modified $I$ is still nonpositive.
\end{lemma}
\begin{proof}
The
outgoing bound on $WZ^2$ uses $k_tH'$ with $24k_t<1$, so
shifting its continuation term brings in $k_{t-1}$.
At date zero $X=v=0$ and $y=-Z$, hence
$I=H'W(1+k_0)Z^2\ge0$. No date-zero price box is needed.
Only finitely many terms differ from the previous summation rule.
\end{proof}

In the polynomial of Section~\ref{app:qlog}, use $k=k_t$
and add $g_t h\beta Rr$ to $C$. For each row use the slope,
conditional adjustments and costs in the file
\texttt{fee}$n$\texttt{.txt} of \prog{code/dated_stages/moving_paths/}, with $n$ the number in the column ``File''.
The same pointwise tests hold at both endpoints for $k_t$.
At any feasible fixed $Q,Y$ the unminimized polynomial is
affine in $k_t$ at fixed $g_t$, so it is nonnegative throughout
the row. The same argument applies at $v=0$ before division.
The aggregate test has $\kappa<.981$ for the first schedule and
$\kappa<.996$ for the second, including the common tail.
This proves that at most one equilibrium exists for every $A\in[.90,1.10]$.

\paragraph{Household tests by date.}
For the first schedule the lower pairs $(R_-,w_-)$ in row order
are $(1.053,.947)$, $(1.0465,.973)$ and $(1.04352,.98615)$.
Keep the original upper pair. Read the lower knots for date
$t$ from \texttt{low}$t$\texttt{.txt} through date 54, then
from the original table. Write $C_{t,i}$ for their chords
extended with slope $.04 R_{-,t}$. At every knot $b$ require
\[
 s=R_{-,t} b+w_{-,t}\ell_i-C_{t,i}(b)\ge0,\qquad
 \beta R_{-,t+1} C_{t,i}(b)
       \sum_j P_{ij}/C_{t+1,j}(s)\le1 .
\]
Induction back from date 55 works as in Section~\ref{app:qlog}.
At fixed current cash the threshold uses future consumption
divided by the future return. For fixed saving $s$,
$c(Rs+y)/R$ decreases with $R$ by concavity of cash consumption
and $y>0$. Thus comparison to future price bounds also holds
for dated pairs. Within each row the lower columns are
nondecreasing in $t$, so the first table in the row suffices
for the polynomial tests at all dates in that row.

For the second schedule keep the original lower comparison.
The upper pairs in order are $(1.0269,1.069)$ and $(1.0299,1.053)$.
Each bounds prices for the entire future from that row.
Apply the original upper test with the corresponding
file \texttt{high61.txt} or \texttt{high62.txt}. In every row
check the price endpoints by integer powers. Use the applicable
upper pair also in the present-value bound. The finite checks
add \prog{code/dated_stages/moving_paths/stages.py} and separately \prog{code/dated_stages/stages_check.py}
to the preceding programs, with the same arithmetic conventions.
For the wider price intervals the absolute remainder bound in
the series calculation of the second program is $.202^{21}/.798<10^{-12}$.

\paragraph{Discounted errors.}
The same inequality bounds the error of a computed path. Keep the equilibrium as reference. Take a trial with identical
starting law and stock, exact household choices, and capital
within the applicable bands at every positive date, including
the tail. Define $d_t=Sv_t$ and $F_t$ as the difference between
trial and equilibrium capital and the difference between trial
capital and trial mean incoming assets, respectively.
Now $\E X=d_t-F_t$ while the cost test still uses $\E b=Sx$.
With $a_t=e_t\tau_t$ and inner product weighted by
$\pi^t=(.96/.99)^t$, the very same inequality gives
\[
 (1-\kappa)\langle ad,d\rangle
 \le \langle ad,F\rangle\le\|ad\|\,\|F\|.
\]
All shifts remain summable by the common tail bound on wealth.
For $m_0\le a_t\le M_0$, integrate
$(a_t-m_0)(M_0-a_t)d_t^2\ge0$ and apply the arithmetic-geometric
mean inequality to get
\[
 \|d\|\le\frac{M_0+m_0}{2\sqrt{M_0m_0}(1-\kappa)}\|F\|.
\]
The tables have $1\le\tau_t\le1.048$ and
$e_t=.64(R_*-.92)\xi^{-1.64}$ for an intermediate stock ratio
$\xi$. For $A\ge.95$ take $(m_0,M_0)=(.062,.104)$, and
otherwise $(.056,.084)$, by raising positive quantities to
power 25. Date zero contributes nothing. The resulting factors
are below 64 and 256 respectively. These inequalities control
discounted errors. They do not force capital to have a limit.
\subsection{The stationary law before repeal of the tax}\label{app:qoldtax}
At log utility, for each tax $\tau=.10,.20,.36$ the
stationary after-tax gross return exceeds $R_0=1.039$. In the
economy's own wage units the stationary saving rule at the clearing
return therefore dominates the rule at $R_0$ by
Section~\ref{app:tax}. This permits a lower bound on initial wealth
by simulating any finite stationary labor past from zero assets at
$R_0$ with a lower saving rule.

Use the income $L+d_i$ and demand $B$ of Section~\ref{app:tax},
both evaluated at $R_0$. Each of the files \texttt{t10.txt}, \texttt{t20.txt} and
\texttt{t36.txt} in \prog{code/dated_stages/old_tax/} contains 7,801 increasing knots on $[0,120]$,
two lower consumption columns, two upper consumption columns and
two potential columns $V_i$, with low state before high throughout.
Divide integers by $10^{10}$ and join neighboring values by chords.
At every knot require positive consumption entries. With $C_i$
denoting the lower table put $s_i(b)=R_0 b+L+d_i-C_i(b)$ and check
\[
 0\le s_i(b)\le120,\qquad
 \beta R_0 C_i(b)\sum_j P_{ij}/C_j(s_i(b))\le1.
\]
Run the same calculation with the upper table $U$, requiring
$s_i^U\le120$ and the reverse Euler inequality whenever $s_i^U>0$
on every real segment. Split at zero saving and at preimages of
all knots and check the resulting quadratic after clearing
denominators, as in Section~\ref{app:qlog}. The same threshold
induction and maximum-ratio proof give consumption bounds,
hence $\max(0,s_i^U)$ is a lower bound on saving.
At this price the true saving maps preserve $[0,120]$ because
they are bounded above by $s_i$. The invariant law is supported
there by contraction from zero.

\paragraph{From finite inequalities to an upper bound on supply.}
Require each potential $V_i$ to be nondecreasing and check
\[
 b+\sum_j P_{ij} V_j(s_i(b))-V_i(b)<M_\tau<B(R_0),
 \qquad (M_{.10},M_{.20},M_{.36})=(2.243,2.197,2.111).
\]
Monotonicity permits replacing $s_i$ by true saving. Integration
against the true invariant law cancels the two potential terms.
Supply is therefore below demand. The monotonicity and uniqueness
result of Section~\ref{app:tax} locates the clearing return
strictly above $R_0$.

The integer program \prog{code/dated_stages/old_tax/verify_tax.py} checks the potential
inequality at knots with $.0001$ to spare, rounding the expected
potential up. It checks that on later segments each slope of
$V_i$ falls at most $.001$ below any earlier slope. Thus on any
subinterval the potential exceeds the chord between its endpoints
by at most $.001$ times its length. Indeed the mean slope to the
left of an interior point is at most $.001$ above the mean to
its right. Each segment maps under affine $s_i$ to an interval
of length at most $.1$, also checked. Composing with $s_i$ thus
costs at most the reserved $.0001$ in the chord comparison.
The upper consumption check uses the two endpoint coefficients
and the mixed coefficient of the quadratic in the Bernstein basis.
A separately written rational check, \prog{code/dated_stages/old_tax_check.py}, instead tests the
upper polynomial at both endpoints and any interior minimum. It
checks the displayed bounds on supply, splitting the potential
inequality at every preimage of every successor knot. On each
resulting segment both sides are affine.

\begin{lemma}[Removal of a ten or twenty percent tax]\label{lem:repeal}
For log utility and $\tau\in\{.10,.20\}$, the initial law after
repeal satisfies all the hypotheses used for the first schedule
in Section~\ref{app:dates}. Consequently there is exactly one
path. The discounted error bound holds with factor 64.
\end{lemma}
\begin{proof}
Put $u=1-\tau$. Let $R$ now denote the old stationary
after-tax return. Keeping productivity fixed, old capital in units of
the new critical stock is
\[
 x_0=\left(\frac{1/\beta-.92}{.08+(R-1)/u}\right)^{25/16}.
\]
The price bounds $1.039<R<1/\beta$ give $.87<x_0<1.101$.
The old wage relative to the new wage at critical capital is
$x_0^{.36}>.94$. Check the endpoints by raising the positive
inequalities to integer powers. This suffices for the lower floor
and the $1.22$ ceiling of Section~\ref{app:qcap}. The only part
of that argument still to verify is domination of the synthetic
wealth laws used for the two tighter ceilings.

Start 60 dates before the announcement with zero wealth and
equal labor masses. At each step with incoming wealth $b$ in
old wage units and label $i$, form the grid index
\[
 j=\max(0,\min(9000,\lfloor2500(R_0 b+L+d_i-U_i(b))\rfloor)).
\]
Pass $j/2500$ to both successors with their correct conditional
probabilities. This lower process is dominated along common histories
by true old wealth. Indeed true saving is nondecreasing in incoming
wealth and in the stationary return in these units. The upper table
bounds consumption at the lower return on the whole grid.
At the announcement multiply the resulting wealth by $.94$ to
obtain a lower law $L_\tau$ in the comparison units.

For each labor state and each lag of each row in the two reductions,
check $\Pr_{W_i}(q<a\mid\ell)\ge\Pr_{L_\tau}(q<a\mid\ell)$
at every synthetic atom $a$. This is the same strict-CDF comparison
as before, now with a different right side. All $1{,}440$ conditional
comparisons per tax pass. The program \prog{code/dated_stages/old_law.py} uses exact
rational interpolation, integer masses for the taxed prehistory
and the outward lower synthetic laws from
\prog{code/dated_stages/capital_bounds/}.
The second program uses integer mass numerators
on both sides and rounds scaled initial assets down to the preceding
grid point for the strict comparisons. The truncation lemma gives
$x_t<1.15$ in critical units throughout. At all positive dates
the first schedule therefore applies. Both paths face untaxed
prices starting at date zero, so no other coefficient changes.
Existence was established in Section~\ref{app:exist}.
\end{proof}

For $\tau=.36$ the lower endpoint obtained by substituting
$1/\beta$ in this expression for $x_0$ is below $.76$. Even
substitution of the lower return $1.039$ gives less than $.87$.
The initial-stock test used here therefore fails. The stationary
price calculation alone makes no claim about a path.

\section{Introducing a ten percent tax on net capital income}\label{tx:sec}
The economy starts from its untaxed stationary distribution. A tax of ten percent on net capital income is then
introduced without warning and stays forever, and its receipts are returned to all households in equal amounts. We show
that one path follows.

\begin{theorem}[Introducing a ten percent tax; computer-assisted]\label{tx:thm}
Let households maximize expected discounted log consumption with $\beta=.96$, no borrowing, labor $\ell_L=.8$, $\ell_H=1.2$
and transition probabilities $P_{ii}=.9$, $P_{ij}=.1$ for $j\ne i$. Output is $K^{.36}$ and depreciation is $.08$. Start with
the stationary joint distribution of assets and labor under zero tax. From date zero onward impose an unanticipated
permanent tax of $.10$ on net capital income, rebating receipts equally each date. There is exactly one deterministic
perfect-foresight competitive equilibrium from this law.
\end{theorem}

\noindent No terminal condition is imposed. The theorem concerns the rate of exactly ten percent; no other rate is
treated here. Convergence is left open.

\paragraph{Notation in this section.}
Here $K_R$ is the stock at which the \emph{after-tax} gross return equals $1/\beta$, and $z=K/K_R$. The after-tax gross
return is $r(z)$ and the pretax gross return is $o(z)$. Consumption, cash and individual assets are in units of the wage at
$K_R$, in which mean assets are $Bz$. From Section~\ref{tx:consumption} on we write $S=B$; this is a unit conversion and
not the stationary stock. When two paths are compared (Sections~\ref{tx:energy} and~\ref{tx:finite}), $x$ and $z$ are the
two normalized stocks, $R,r$ their after-tax returns, $b,a$ incoming assets and $c,u$ consumption. The symbol $Z$ is a known
ceiling in Section~\ref{tx:corridor} and a difference of savings in Section~\ref{tx:energy}. The letter $h$ is a slope in
Section~\ref{tx:corridor} and a weight from Section~\ref{tx:energy} on.

\paragraph{Inputs and programs.}
The input is Paper~2 (Section~11.2, Theorem~4 and its proof). The untaxed stationary law is unique, its gross return lies
in $(1.04044,1.04049)$ and incoming assets lie in $[0,140]$ in the old wage unit. We adapt the comparisons of Paper~2,
Section~14. The command \texttt{python3 -B} \prog{code/tax_and_curvature/run.py} replays the inequalities and the separate checks of
price coverage. The proof of Theorem~\ref{tx:thm} takes the rest of this section.

\subsection{Prices, existence and household choices}\label{tx:model}
In goods let $F_0(K)=.92K+K^{.36}$, $w(K)=.64K^{.36}$ and $R_0(K)=.1+.9F_0'(K)$. Income apart from assets is
$w(K)\ell_i+.1K(F_0'(K)-1)$. The household takes both prices and the transfer as given. Market clearing requires mean
incoming assets equal to $K$ at each date. Each labor state always has mass one half.

Let $\beta R_0(K_R)=1$, $z=K/K_R$, $m=.36 K_R^{-.64}=341/2700$ and $B=K_R/w(K_R)=6075/1364$. In units of $K_R$ resources are
$F(z)=.92z+(341/972)z^{.36}$ and the pretax gross return is $o(z)=F'(z)$. In units of $w(K_R)$ mean assets are $Bz$, and
individual consumption plus end-of-date saving equals cash
\begin{equation}\label{tx:eq:cash}
\begin{gathered}
 M_i(a,z)=r(z)a+I_i(z),\qquad r(z)=.928+(341/3000)z^{-.64},\\
 I_i(z)=(\ell_i+.05625)z^{.36}-.008Bz .
\end{gathered}
\end{equation}
The old gross return equals $o(z_0)$, giving $1.075<z_0<1.079$. Also $F(11)<11$, so feasibility implies $z<11$. Both incomes
are positive throughout $(0,11]$, since $.36(.85625)11^{-.64}>.008B$.

\paragraph{Existence.}
Fix $0<\epsilon<1$ and the initial law. Given a forecast $(z_t)_{t\ge1}$ in the product of copies of $[\epsilon,11]$, compute
mean incoming assets $A_t$ in $K_R$ units under the forecast prices, then project each $A_t$ onto that interval. This defines
a continuous map in the product topology. Indeed, prices are bounded and incomes uniformly positive. For bounded initial
wealth, attainable cash is bounded above by a constant times an exponential in time. The positive log tail thus has a
summable discounted majorant. Extending any finite optimum after consuming all terminal cash by consuming subsequent incomes
gives a uniform discounted lower tail bound tending to zero. Finite-horizon values therefore converge uniformly on bounded
wealth sets. They are continuous by backward induction, since zero consumption has value minus infinity. Compact maximization
and strict concavity yield continuous, unique saving choices. Iterating the Bellman equation attains the value by the same
tail estimates. For any fixed date integrate over the finite labor histories and bounded initial support.

Schauder--Tychonoff gives a fixed point. Write $C_t$ for aggregate consumption in stock units. The household Euler
inequalities and conditional Jensen imply $C_{t+1}\ge\beta r(z_{t+1})C_t$, even before clearing. At a first mismatch $t$,
previous clearing gives $A_t\le F(z_{t-1})<11$, so $A_t<z_t=\epsilon$. Then
\[
 C_t\ge\beta r(\epsilon)C_{t-1}> C_{t-1}\ge F(\epsilon)-A_t,
 \qquad C_t+A_{t+1}=F(\epsilon)-r(\epsilon)(\epsilon-A_t).
\]
Thus $A_{t+1}<A_t<\epsilon$. Consequently $z_{t+1}=\epsilon$ and $C_{t+1}>C_t$. Subtracting consecutive budgets at that same
clipped stock gives $A_{t+2}-A_{t+1}=r(\epsilon)(A_{t+1}-A_t)-(C_{t+1}-C_t)<0$. Induction keeps all later stocks at
$\epsilon$. Geometric growth contradicts bounded resources. This proves clearing.

\paragraph{All equilibria.}
Even before proving a positive capital floor, bounded aggregate resources imply summable discounted positive log parts for
almost every initial household. Saving half of cash guarantees a geometric consumption floor since $r\ge.928$ and incomes are
positive. Thus two-date variations are legitimate. If $z'<\min(z,1)$, then $C'>C=F(z)-z'>F(z')-z'$ and $z''<z'$. Repetition
forces consumption to grow by at least $\beta r(z')>1$ each date, impossible. Hence $z\ge1$ throughout.

At fixed cash, higher future incomes and lower future returns weakly raise current log consumption. To see this, use finite
planning with terminal consumption equal to cash. For saving $s\ge0$ the consumption threshold is
\[
 D_i(s)=\left[\beta r'\sum_j P_{ij}/C'_j(r's+I'_j)\right]^{-1}
\]
where $C'_j$ is next period's cash consumption. At cash $M$ save zero if $M\le D_i(0)$, otherwise solve $s+D_i(s)=M$. The
harmonic mean is increasing, concave and homogeneous of degree one. Thus the recursion preserves increasing concave cash
consumption, ordered by labor since incomes and transition rows are ordered. If all successor slopes are at least $.04$, the
threshold rises by at least $.04/\beta$ per unit of saving, by superadditivity of the harmonic mean. Therefore current
consumption has slopes in $[.04,1]$ and saving slopes in $[0,\beta]$. Concavity and positivity imply that
$C'_j(r's+I'_j)/r'$ is decreasing in $r'$. This proves the fixed-cash order by induction and in the infinite-horizon limit.
The conditional harmonic mean at positive inputs $v_j$ is the minimum of $\sum_jP_{ij} v_j t_j^2$ subject to
$\sum_jP_{ij} t_j=1$, proving its concavity. Inversion of the increasing concave map $s\mapsto s+D_i(s)$ gives convex saving
above the zero-saving region. The preceding tail argument applies throughout the bounded price intervals used below.

\subsection{Capital bounds for every path}\label{tx:corridor}
Put $g=\beta r$. Cash $M_i(a,z)$ increases throughout $[1,11]$ for $0\le a\le3.68$. After multiplication by $z^{.64}$ its
derivative is at least
\[
 .30825-.64(341/3000)3.68/z-(243/6820)z^{.64},
\]
concave in $\log z$ and positive at both endpoints (use $11^{.64}<5$). Hence $I_i\ge.8$. Household consumption is at least
$.8$ by finite-horizon backward induction and passage to the limit, since $g\le1$.

Put $h=.87$, $T=1+h(\min(z,1.42)-1)$, $D=F-T$, $Q=g(T)D-D(T)$. On each cell of length $.001$ from one to $1.42$ the program
requires $Q(l)\ge0$ and $Q(l)+.001\inf Q'>0$, taking $Q(1)=0$, using the left endpoint $l$ and bounding
\[
 Q'=g(T)(o-h)-h(o(T)-h)-.0698368hT^{-1.64}D
\]
factor by factor. Here $D$ increases. Beyond the cap $Q$ increases too. If $e=T(z)-z'>0$, then $C=D(z)+e$ and the next excess
is at least $[g(T(1.42))+o(T(1.42))-h]e$ by Euler--Jensen and $Q\ge0$. The bracket exceeds one, a contradiction on iteration.
This proves $z'\ge T(z)$.

\paragraph{Upper bound.}
Consumption is increasing and concave in cash with slope at least $.04$, as in Paper~2, Section~14. If $0\le q\le\min(b,3.68)$
is a coupled lower asset and $c_i$ a lower bound on the current consumption rule under a lower forecast starting tomorrow at
$y$, test
\begin{equation}\label{tx:eq:pred}
 BF(v)-\E c_i(M_i(q,v))-.04 r(v)(Bv-\E q)<By.
\end{equation}
This excludes $z'\ge y$ when $z\le v$. Indeed, raise current incomes to $I_i(v)$ and bound the increase in saving from $r(v)q$
to $r(z)b$ at true assets $b$ by $.96$ times their nonnegative difference. Then use $r(z)z\le r(v)v$ and aggregate.

Append 175 iterates of $T$ to $y$. Start from terminal consumption $.8$. At grid savings $a=0,.02,\ldots,3.68$ form a lower
threshold $d$ from the conditional harmonic mean of successor consumption bounds at $a$, divided by $g$ at the successor lower
stock. The Euler rule gives a lower consumption point $(a+d,d)$ in cash. Join by chords including the origin and extend at
slope $.04$. Evaluate at lower cash and iterate backwards. The test at $y=v=1.42$ with $q=0$ proves the ceiling $1.42$ by
induction from $z_0$.

\paragraph{Lower wealth law.}
For each known ceiling $Z$ take upper cash $M_i(a,Z)$ on a $.002$ grid through $3.68$. Iterate 300 dates from consume-all upper
consumption. Form upper thresholds plus grid savings $D_j$ with running maxima. At upper cash $M$ take the largest passed
saving or zero, maximized also with $a_j-.96(D_j-M)$ for the first unpassed point if any. Subtract this saving lower bound from
$M$ for upper consumption, valid at actual cash by monotonicity. At a forced lower stock and lower grid asset use the largest
passed grid saving at lower cash, or zero.

For prehistory repeat with $[1.075,1.079]$, return $o$ and income $\ell_i z^{.36}$, without scaling. Cash increases on this
interval since $3.68<.8B(1.075)$. Minimize the two lower saving maps so either applies regardless of the calendar date. Start at
zero with invariant labor probabilities. Shared labor draws and monotone saving keep lower assets below actual wealth, including
across date zero by stationarity of the old joint law and the surprise timing. Propagate by the Markov matrix, rounding
positive-asset masses down and assigning remainders to zero within state.

\paragraph{Certificate.}
Each block in \prog{code/tax_and_curvature/tax_corridor.witness} records curvature, ceiling, target, tangent slope and row count.
Each row records length and bounds $v_1,\ldots,v_n$ on successively earlier stocks conditional on reaching the target. Each bound
applies if its date is nonnegative. Set $v_0=y$. At index $i$ retain an earlier bound or check the strict test with target
$v_{i-1}$ and current cap $v_i$, prepending each forced price to the lower forecast. Form the lower wealth law from the preceding
row's earliest bound through index $i+1$, or use zero assets for an empty history. Nonnegative dates satisfy those earlier bounds
and negative dates use the stationary prehistory. Each final row has all entries above $1.079$ and ends with $Z$. Thus either the
initial stock would exceed $1.079$ or some stock would exceed $Z$. Successive blocks give the claimed ceiling. Stock entries use
units $10^{-9}$, slopes $10^{-3}$. The primary program \prog{code/tax_and_curvature/tax_corridor.cpp} rounds outward on a
$10^{-9}$ lattice with mass quantum $10^{-15}$, verifying root proposals by directed integer power bounds. Secants only select
test points.

The successive ceilings are $1.42,1.30,1.24,1.22,1.21,1.20,1.19,1.18,1.17,1.16,1.15$. Thus
\begin{equation}\label{tx:eq:corridor}
  1\le z_t<1.15,\qquad z_{t+1}\ge1+.87(z_t-1).
\end{equation}
The separately written program \prog{code/tax_and_curvature/taxcorr_b.py} checks the rows with exact probabilities, all unpassed
thresholds and directed bounds at denominator $2500\cdot2^{40}$. For $1<z\le1.42$ it divides $Q\ge0$ by $z-1$ and checks
\[
 (1-h)(\bar o-h)\ge\beta(.9)m h\,D(z)(1-T^{-.64})/(T-1),
\]
where $\bar o$ is the average of $o$ between $T$ and $z$. Convexity bounds this average below by $o$ at the midpoint. The power
secant decreases from $.64$.

\subsection{Consumption bounds at arbitrary wealth}\label{tx:consumption}
For the rest of the proof write $S=B$, $R(x)=r(x)$ and $Y_i(x)=I_i(x)$, with $x$ a normalized stock. The two constant price paths
below give lower and upper bounds on consumption at fixed cash, respectively.
\[
 (R_-,Y_-)=(1.041667,(.820619,1.220619)),\qquad
 (R_+,Y_+)=(1.029147,(.871580,1.298715)).
\]
The inequalities $R_+\le R\le R_-$ and $Y_{-,i}\le Y_i\le Y_{+,i}$ hold on the required $[1,1.15]$ by monotonicity and raising
endpoints to integer powers.

The file \prog{code/tax_and_curvature/tax/box.txt} gives 3,651 increasing asset knots from zero to 120, then two consumption
columns per pair in low, high order. Divide all entries by $10^{10}$. For each pair let $B_i$ be the chord interpolants, verified
positive and nondecreasing. For the lower pair extend the chords past 120 with slope $.04R_-$. At every knot $b$ require
\[
 s=R_- b+Y_{-,i}-B_i(b)\ge0,\qquad
 \beta R_- B_i(b)\sum_j P_{ij}/B_j(s)\le1 .
\]
These inequalities make the entries lower bounds by induction. The terminal plan dominates them and, if successor consumption
does, its threshold at $s$ is at least $B_i(b)$. Thus the current optimum saves at most $s$. Concavity and the minimum slope extend
the claim between knots and beyond the last.

For the upper pair on the entire interval require
\[
 s=R_+ b+Y_{+,i}-B_i(b)\le120,\qquad
 \beta R_+ B_i(b)\sum_j P_{ij}/B_j(s)\ge1\quad(s>0).
\]
If the maximum ratio of true consumption to the proposed bound exceeded one, true saving at a maximizer would be strictly below
$s$. Strictly increasing successor consumption and Euler would then put current consumption strictly below this ratio times
$B_i(b)$, a contradiction. The exact verifier splits at $s=0$ and all successor knots, clears denominators and checks each
quadratic. In the Bernstein form $A(1-t)^2+Bt(1-t)+Ct^2$ on $0\le t\le1$, require $A,C\ge0$ and either $B\ge0$ or $B^2\le4AC$.

At actual cash $M=Rb+Y_i(x)$ evaluate the lower table at $(M-Y_{-,i})/R_-$ and the upper table at $\max(0,(M-Y_{+,i})/R_+)$ when at
most 120. Always use consumption $\le M$. A second upper bound valid everywhere is
\[
 .04\left[M+\frac{\bar Y_+}{R_+-1}
       +\frac{.8(Y_{+,i}-\bar Y_+)}{R_+-.8}\right],\qquad \bar Y_+=1.0851475.
\]
Indeed under the upper pair expected consumption after $j$ steps is at least $(\beta R_+)^j$ times current consumption by Euler and
Jensen. Sum expected discounted budgets at return $R_+$, using conditional income $\bar Y_++ .8^j(Y_{+,i}-\bar Y_+)$.

\subsection{A discounted inequality for two moving paths}\label{tx:energy}
Couple initial assets and all subsequent labor draws identically. At one date denote normalized stocks by $x,z$, returns by $R,r$,
incoming assets by $b,a$, consumption by $c,u$. Write primes for the next date. Put
\[
 v=z-x,\quad e=(R-r)/v,\quad f=(z^{.36}-x^{.36})/v,\quad
 X=a-b,\quad Z=X',\quad y=u-c.
\]
Use continuous secants at equality. Then $\E X=Sv$ and
\[
 y=rX-Z+\{f(\ell_i+.05625)-.008S-eb\}v .
\]
Define $W=1/(cu)$ and
\[
 D=Z\left[(1/c-\beta R'\E_t(1/c'))-
                   (1/u-\beta r'\E_t(1/u'))\right].
\]
Complementarity implies $D\ge0$. The two successor marginal utilities are ordered in the same direction across labor draws, giving
nonnegative conditional covariance. When $Z>0$, the second Euler slack is zero and $Z/u\le24$ by the saving slope and $u\ge.04$
times cash. When $Z<0$ use $-Z/c\le24$ and the first slack vanishes. Multiplying the Euler relations therefore gives
\[
 WZ^2\le\beta^2 R'r'\,\E_t(W')\,Z^2+24D .
\]
From here on let $h=.994$, $\pi=\beta/h$, $H=1+.0444b$ and $P=.0192(1+.0115b)$. Since $24P'\le H'$, subtract $H'D$ from the
difference of the two sides of the squared saving comparison after multiplying its first two terms by $P'$. In other words,
\[
 P'WZ^2-P'\beta^2R'r'\,\E_t(W')\,Z^2-H'D\le0 .
\]
Sum expectations with weights $\pi^t$. Use $X_0=0$, $R/c-r/u=rWy+ev/c$ and the fact that $H',P',Z$ are determined before the next
labor draw. Shifting yields
\begin{equation}\label{tx:eq:I}
 \sum_{t\ge0}\pi^t\,\E I_t\le0,\qquad
 I=HW\big[(hrX-UZ)y+heu vX+P_1 Z^2-h\beta RrP_0 X^2\big],
\end{equation}
where $U=H'/H$, $P_1=P'/H$, $P_0=P/H$. All shifts are absolutely summable since the saving slope bounds both asset paths by a
constant times $(\beta R_-)^t$, consumption has a positive floor and $\beta(\beta R_-)^3<h$.

\subsection{Finite energy tests and implication}\label{tx:finite}
For each rectangle in \prog{code/tax_and_curvature/tax/fee.txt} read $x^-,x^+,z^-,z^+,\tau,s_0,a_L,a_H$ in millionths. Check that
the 19 closed rectangles cover $[1,1.15]^2$, that $\tau,s_0>0$ and that
\begin{equation}\label{tx:eq:mean}
 Sx^+s_0+(a_L+a_H)/2<.992 .
\end{equation}
Choose a common rectangle at ties. The maximum left side is $5406898129/5456000000$.

Set $p=1/H$, $d=b/H=(1-p)/.0444$, $C_0=c/H$, $V=1-\tau C_0$, $T=he\tau S(a_i p+s_0d)$ and
$N=[f(\ell_i+.05625)-.008S]p-ed$. Then
\[
\begin{gathered}
 U=1+.0444[(R-1)d+Y_i(x)p-C_0],\\
 P_0=.0192(p+.0115d),\qquad P_1=P_0+\frac{.0192\cdot.0115}{.0444}(U-1).
\end{gathered}
\]
The desired pointwise inequality is
\begin{equation}\label{tx:eq:point}
 I-he\tau vX+he\tau S(a_i+s_0 b)v^2\ge0 .
\end{equation}
For $v\ne0$ divide the left side by $HW(Hv)^2$. Write $Q=X/(Hv)$, $Y=y/(Hv)$ and substitute $Z/(Hv)=rQ+N-Y$. This gives
$AY^2+BQY+CQ^2+DY+EQ+F$ with
\[
\begin{aligned}
 A&=U+P_1,& B&=r(h-U-2P_1)+hevV,\\
 C&=r(rP_1-h\beta RP_0),&D&=-(U+2P_1)N+TC_0v,\\
 E&=2P_1rN+heC_0V,& F&=P_1N^2+TC_0^2 .
\end{aligned}
\]
Here $D$ denotes the polynomial coefficient. Minimize over $Y$, leaving $JQ^2+GQ+L$ with $J=C-B^2/(4A)$, $G=E-BD/(2A)$ and
$L=F-D^2/(4A)$. For both labor labels, $0\le p\le1$ and $C_0$ within the household bounds check $A,J,L>0$ and either $4JL>G^2$ or
\[
 v>0,\qquad G>0,\qquad Gv\ge2Jd,\qquad Jd^2-Gdv+Lv^2>0.
\]
In the latter case $Q\ge-d/v$ by nonnegative assets and the vertex lies at or below this lower endpoint. At $v=0$, $A,J>0$ suffice
for the homogeneous quadratic in $y,X$.

Since $\E b=Sx$, $\E X=Sv$ and each labor mass is one half, the tests give $\E I\ge .008 he\tau Sv^2$. Here
$eS\ge.64(.50625)1.15^{-1.64}>.257$ and all rows have $\tau>.95$, so the coefficient on $v^2$ exceeds $.00194$. The discounted sum
forces $v=0$ at every date. Strict concavity implies the same household choices. This is an at-most-one result on the corridor
\eqref{tx:eq:corridor}. Existence and inclusion of all paths in the corridor give uniqueness for the reform.

\paragraph{Verification.}
All programs named in this paragraph are in \prog{code/tax_and_curvature/tax/}. The program \prog{envelope.py} uses rational
arithmetic for the household comparisons, price bounds, rectangle coverage and average charge. The program \prog{energy.cpp} uses
adaptive bisection in $(x,z,p,C_0)$ starting with $C_0\in[0,2]$, which follows from the present-value bound and $.04R_-/.0444<2$. On
each $p$ interval use the household lower bound at the smallest wealth and the upper bound at the largest finite wealth, extending
both by the minimum cash slope $.04$ in the relevant direction. The present-value upper bound suffices at large wealth. This bounds
the actual consumption intercept $c-.04Rb$ throughout the interval. For price secants, monotonicity in both arguments bounds them
by values at opposite corners. Near equal stocks use derivative ranges. Every power proposal for $x^{.36}$ is enclosed by checking
the 25th powers against $x^9$. With IEEE binary64 round to nearest and fused operations disabled, the code widens each arithmetic
endpoint $t$ by $10^{-14}(1+|t|)$ and the rectangle boundaries by $10^{-13}$. The 19 rectangles require 187,782 box visits.

The program \prog{independent.py} verifies the consumption tables with exact fractions, splitting the upper test into 14,254 pieces
and checking each quadratic at its endpoints and any interior minimum. The program \prog{independent.cpp} uses directed integer
intervals on the $10^{-12}$ lattice. It computes $x^{.36}$ by the binomial expansion through degree 20, with absolute tail at most
$.202^{21}/.798<10^{-12}$. It forms consumption bounds directly in normalized variables $(p,d)$, including the limit $p=0$, and
checks the minors $4AC-B^2$, $4AF-D^2$ and the cross coefficient $4AE-2BD$ before the same vertex restriction. It verifies disjoint
interiors and total area of the rectangles and covers both labor states in 117,395 terminal boxes. The methods share proposed tables
and coefficients. Neither relies on a simulated path or a terminal steady state. This completes the proof of
Theorem~\ref{tx:thm}.\qed

\section{Small changes at risk aversion one, two and three}\label{sec:small}
This section proves Theorem~\ref{thm:small}. A change that is small in the sense of the theorem leaves both economies close to the benchmark. The proof has three steps. First, two paths that stay close to the old steady state must coincide (Section~\ref{app:local}). Second, a comparison with weights that grow slowly over time gives an equilibrium that stays close and converges geometrically (Sections~\ref{app:lift} to~\ref{app:highlift}). Third, no equilibrium can go far away (Sections~\ref{app:oneg} and~\ref{app:highglobal}).

\subsection{Two paths that stay close to the steady state}\label{app:local}
\begin{proposition}[At most one path near the steady state; computer-assisted]\label{prop:local}
Fix the annual two-state benchmark at an integer $\gamma\in\{1,\ldots,5\}$. There are $\epsilon,\eta>0$ such that if the old and the new productivity differ from one by less than $\eta$ and both tax rates belong to $[0,\eta)$, at most one equilibrium from a given old stationary distribution satisfies $|K_t/S-1|\le\epsilon$ at all dates. Here $S$ is stationary capital at productivity one and tax zero.
\end{proposition}
\noindent The proposition follows from strict estimates in Paper~2. It gives neither a value for the two radii nor existence of a path that stays this close. Each of the two paths may be nonstationary.

\begin{proof}
\emph{A common reference.} Use units of the baseline stationary wage. Write $R,b,c$ for the
baseline gross return, incoming assets and consumption. Consider a
sequence of counterexamples with both radii tending to zero. Old
stationary prices must tend to the baseline prices. Indeed their
stocks lie between the critical and resource bounds. Any subsequential
limit of the laws is invariant at the limiting prices by policy
continuity and tightness as in Section~\ref{app:exist}. Its finite
mean rules out a critical return there. Thus along the subsequence the
stationary saving maps eventually have a common contraction factor
strictly below one, giving bounded supports and passage of mean
clearing to the limit. Baseline stationary uniqueness (Paper~2,
Theorems 7 and 19) identifies the limit.

Couple old and baseline households using the same stationary labor
past. Iteration from zero gives a uniform asset difference tending to
zero, by convergence of policies on bounded sets and contraction.
Give the two reform paths exactly the same old household and couple
their future shocks to those of this baseline household. Uniformly
over dates and histories, both reform plans approach $(b,c)$. Indeed
$1<R<1/\beta$ and the common cash slope argument of
Section~\ref{app:limit} gives uniform contraction in assets near $R$.
Policies on bounded sets approach those at $R$ uniformly over dates
by finite planning. Iteration gives the assertion and Euler slacks
also approach their baseline values.

\emph{Comparison.} Write $X,Z=X',y,v$ for path two less path one in incoming assets,
outgoing assets, consumption and capital divided by $S$ (only the
capital difference is divided by $S$). Then $X_0=0$, $\E X=Sv$,
and with $e=.64(R-.92)$, $M=.36\ell_i-eb$, $\lambda=c^{-\gamma}$,
$W=\gamma c^{-\gamma-1}$, $G=(\beta R)^{1/\gamma}$,
\[
 y=RX-Z+Mv+o(1)(|X|+|v|),\quad
 \Delta r=-ev+o(1)|v|,\quad \Delta u_c=-Wy+o(1)|y|.
\]
All remainders are uniform. The derivative of the rebate with respect
to capital is $O(\tau)$ near $S$, so disappears from the leading term.
When $Z\ne0$, at least one reform household saves positively, giving
$\beta R\E_t\lambda'=\lambda+o(1)$ on these histories.

At $\gamma=1$ these are exactly the estimates needed in Paper~2,
Section 10, Theorem 2. In detail, with $\beta^t$ weights, Jensen on
$Z\ne0$ gives $\|Z\|_W\le (\sqrt{RG}+o(1))\|X\|_W$ by shifting
one date. Set $D=R-\sqrt{RG}$, $J=RX-Z$ and $\lambda_0=5/6$.
The difference of Euler slacks times $Z$ is nonpositive.
Summation and substitution give
\[
 \|J\|_W^2+e\lambda_0 S\|v\|^2
 \le (m+e\sigma/D)\|J\|_W\|v\|
       +o(1)(\|J\|_W^2+\|v\|^2).
\]
Indeed $\|Mv\|_W=m\|v\|$, and the term
$e\E[(\lambda-\lambda_0)X]v$ uses Cauchy--Schwarz, with
$m^2=\E WM^2$, $\sigma^2=\E[(\lambda-\lambda_0)^2/W]$.
The strict test $(m+e\sigma/D)^2<.894<4e\lambda_0 S$ is
Paper~2, Theorem~4 (there with the programs
\prog{code/annual/moments.py} and \prog{code/annual/moments_crosscheck.py}). It forces $v=0$.

For $\gamma\ge2$ let $H=(1+mb)^n$, $U=H'/H$ and take
$\theta_L=1$, $\theta_H=\theta$ using the constants from Paper~2
($\tau_0$ here is a multiplier, unrelated to the tax).
\[
\begin{array}{crrrrrr}
\gamma& n & m & k & h & \tau_0 &\theta\\ \hline
2&2&.041&.007&1&.96&1\\
3&4&.03404&.01641&.99266&1.042&1.03630\\
4&7&.02028&.01525&.98885&.94310&.98280\\
5&10&.01418&.01435&.98660&.83590&.94830
\end{array}
\]
Here primes on random variables mean one date ahead. Sum with weights
$(\beta/h)^t$ and take expectations, denoting this by brackets.
Multiply the difference of Euler slacks by $H'Z$. Its sum is
nonpositive. A shift on the continuation terms gives the leading sum
$\langle H[-UWZy+hX(RWy+e\lambda v)]\rangle$.
Add the identically zero sum
\[
 k\langle\beta RG H'Z^2\E_t(\theta_{i'} W')-hRG H X^2\theta_i W\rangle .
\]
Set $P=\beta RG\E_t(\theta_{i'}W')/W$. Substitution of the
budget leaves
\[
 \langle HW[Uy^2-UMvy+(h-U)RXy
  +he\lambda vX/W + k(UP Z^2-hRG\theta_i X^2)]\rangle
 \le o(1)\langle X^2+y^2+v^2\rangle .
\]
All quantities in the weights are from the baseline law.
Summability and the remainder estimate follow from bounded support,
a positive consumption floor, $\beta<h$ and $Z=RX+Mv-y$
up to the indicated error.

\emph{Why the finite tests of Paper~2 apply.} Subtract $he\tau_0 vX$ from the integrand before averaging.
Its mean at each date is $he\tau_0 S v^2$. Use $Z=RX+Mv-y$
in the remaining quadratic. On $Z\ne0$ the near-equality for
$\E_t\lambda'$ makes $P$, up to a uniform $o(1)$, equal to
\[
 \frac{p l^{\gamma+1}+(1-p)\theta}
 {(1-p+p l^\gamma)^{1+1/\gamma}},\qquad
 l=c'_H/c'_L,\quad p=P_{iL}.
\]
When $Z=0$ its coefficient can be changed freely before substitution.
For $\gamma=3,4,5$ the low-state bins $b\le.01$ have strict baseline
slack, so both plans save zero there. On those bins impose
$y=RX+Mv$ up to the same order of error. This gives exactly the
quadratics of Paper~2, Section 20.5, on the same baseline bins.
For $\gamma=2$ Jensen gives $P\ge1-o(1)$ on $Z\ne0$.
Lowering the coefficient to either $P_j\le1$ of Paper~2,
Section 20.3, is conservative up to this error. The resulting
forms are that section's $Q_j$ homogenized in $(y,X,v)$ with
coefficients evaluated at zero relative departure. A cell
containing zero uses no nonnegativity penalty, and the tangent
factor has zero slope there.

In each case minimize the remainder at $v=1$ in the free variables.
The needed tests are positive leading pivots and expected negative
part of the lower bound divided by $he\tau_0 S$ strictly below one.
The unchanged baseline law gives the following upper bounds in order
of increasing curvature, $.752,.296,.505,.810$. These are the
outward checks of Paper~2 in \prog{code/benchmark/energy.py} and
\prog{code/benchmark/local.py}, with separate integrations in
\prog{crosscheck.py} and \prog{local_area.py} of the same folder.
Because the inequalities are strict on finitely many closed bins,
one can subtract $\zeta(X^2+y^2)$ for sufficiently small $\zeta>0$
before minimizing and preserve both tests. Homogeneity and clearing
now bound the summed left side below by a fixed positive multiple
of $\langle X^2+y^2+v^2\rangle$ up to the same uniform error.
This forces $v=0$ on every date for sufficiently small radii.
Strict concavity at the common prices then contradicts distinctness.
\end{proof}

\paragraph{A second check of the local quadratic.}
The program \prog{code/small_changes/local_check.py} uses the endpoint policy and strict
tail witnesses of Paper~2 as data. It uses no program of that paper.
For $\gamma=2$ use $P=1$ directly. For $\gamma>2$ minimize
the displayed ratio defining the limiting $P$ by clipping $\theta$
to the interval for $l$ (the derivative has the sign of $l-\theta$).
Use $J=1+kP$, $T=hec(1-\tau_0 c^\gamma/H)/\gamma$.
After dividing by $HW$, the free consumption pivot is $UJ$.
Completing its square leaves $C X^2+E Xv+Fv^2$ with
\[
 C=hkR(PR/J-G\theta_i)-\frac{R^2(h-U)^2}{4UJ},\quad
 E=T+\frac{RM[h(2J-1)-U]}{2J},\quad F=-\frac{UM^2}{4J}.
\]
On the strict low bins of curvatures three through five check
$\beta R c^\gamma\sum_j P_{ij}c_j(0)^{-\gamma}<1$.
Here use $C=hR(R-kG\theta_i)$, $E=hRM+T$ and $F=0$
by substitution. Check $C>0$ throughout and charge each bin
an upper bound on $HW\max(0,E^2/(4C)-F)/(h\tau_0\alpha)$
since $eS=\alpha$.

Use bins of width $.01$ up to 30 and $.04$ thereafter, ending
at the support bound of Paper~2, Section 20.1.
Write $s_-,s_+$ for the saving maps obtained from the upper
consumption table at the lower return and the lower consumption
table at the upper return, respectively. Put $a=1$ for curvature
two and $a=1+3(R_+-R_-)$ otherwise. At wealth $x$, bound $b'-b$
below by $s_-(t)-t$ divided by $[1,a]$, where $t=\min(ax,B)$,
and above by $[1,a] (s_+(x/a)-x/a)$.
These follow from the unscaled and scaled comparisons of
Paper~2, Theorems~17 and 19, and decreasing saving minus wealth.
Apply these bounds at bin endpoints, using increasing consumption
and $c=(R-1)b+\ell_i-(b'-b)$, then repeat at the successor
wealth interval to obtain $l$. Use $U=(1+m(b'-b)/(1+mb))^n$.
Round outward to multiples of $10^{-14}$, bracketing roots
by integer powers.

For each endpoint law verify the strict tail witnesses in units
of $10^{-22}$ on their supplied grids. At threshold $x$ let
$j$ be the earliest grid index whose outgoing saving exceeds $x$
in a given origin state. Use the tail at $j$ for the lower
comparison and at $j-1$ for the upper. Use full state mass if
$j=0$ and zero terminal tail at the top grid point. If no index
exists the contribution is zero. Check the weighted sum by
destination state is strictly above the lower witness or strictly
below the upper witness at every nonterminal threshold.
These inequalities bound the true strict tails by the maximum
difference argument of Paper~2, Section 20.1. At each jump of
the bin cost at wealth $x$, weight a positive jump by the upper
tail at the last grid point strictly below $x/a$, and a negative
jump by the lower tail at the earliest point weakly above $ax$
(or zero beyond the grid). These directions follow by the same
wealth comparisons. Adding the initial costs times state masses
gives bounds below $.346,.293,.500,.801$ in increasing curvature
order. This verifies the required strict pivots and aggregate
inequalities separately from the earlier programs.

\paragraph{A bound using market-clearing errors.}
This bound is computer-assisted, because it uses the same finite tests.
Possibly shrinking both neighborhoods, take any two trial paths
in them with the same pre-reform law, initial mean and new primitives.
At the prices and rebates implied by each trial, solve the exact household problem.
Write $F^a_t=K_t-\E a_t$ for that trial's market-clearing error.
For a deterministic sequence set $\|z\|_\pi^2=\sum_{t\ge0}(\beta/h)^t z_t^2$,
using $h=1$ also for log utility. In common goods units,
\[
                 \|\Delta K\|_\pi \le 6\|\Delta F^a\|_\pi .
\]
To see this, every estimate before use of clearing remains valid.
Now $\E X=Sv-\Delta F^a$. Write $a_*=e\lambda_0$ for log
utility and $a_*=he\tau_0$ otherwise. The contribution from
clearing changes to $a_*(Sv^2-v\Delta F^a)$. Reserve one sixth
of $a_*Sv^2$ before the quadratic comparison. At log utility the
strict test still holds since $.894<(5/6)1.2$. At higher
curvatures the largest cost bound is $.810<5/6$. Thus strict
positivity still absorbs the small remainders. After summation
and division by $a_*$ this leaves
$(S/6)\|v\|_\pi^2\le\sum_t(\beta/h)^t v_t\Delta F_t^a$.
Apply Cauchy--Schwarz and $\Delta K=Sv$. In particular, if one
trial is an equilibrium inside the neighborhood, the other trial's
error bounds its discounted distance from that equilibrium.
The bound gives no way to certify membership in the neighborhood
without additional work.
\subsection{From a comparison with growing weights to a convergent equilibrium}
\label{app:lift}
Use baseline wage units and the two-state coupling of
Section~\ref{app:local}. Write $S_+$ for a post-reform stationary stock.

\begin{lemma}[A convergent equilibrium after a small change]\label{lem:lift}
Suppose there is a fixed neighborhood of baseline capital and
a number $a>0$ such that any two trial stocks in this neighborhood,
using the same new primitives and old law, starting at the same old mean and both eventually equal to $S_+$,
satisfy
\[
 \sum_{t\ge1} \pi^t\Delta K_t\Delta F^a_t
 \ \ge\ a\sum_{t\ge1} \pi^t(\Delta K_t)^2 .
 \tag{L}
\]
Here $F^a$ is proposed capital less mean household wealth at
exact optimal choices, and $\pi>1$ is sufficiently close to one.
Then all sufficiently small reforms admit an equilibrium in
this neighborhood with $\sum_{t\ge1}\pi^t(K_t-S_+)^2<\infty$.
Capital and the joint law converge geometrically.
As both economies tend to the benchmark this equilibrium approaches
the baseline uniformly over time and labor histories, including
household wealth and consumption.
\end{lemma}

\begin{proof}
A comparison trial $K^0$ sets capital equal to $S_+$ from date one,
with the actual initial mean at date zero. Both stationary laws
approach the baseline uniformly under the coupling of
Section~\ref{app:local}. At date one the trial household's assets
therefore differ by at most $o(1)$ from those of the post-reform
stationary household. Thereafter the common stationary saving map
contracts this difference by a factor $q<1$ uniform near the
benchmark. Hence the weighted square norm of $F^a(K^0)$ tends
to zero for $\pi q^2<1$.

Vary just coordinates $1,\ldots,n$ by a vector $z$ in a small
closed ball in the norm $\|z\|^2=\sum\pi^t z_t^2$, keeping all
stocks in the neighborhood. Let $f(z)$ be these coordinates of
$F^a(K^0+z)$. This is continuous by Section~\ref{app:exist}.
By (L),
\[
 \langle z,f(z)\rangle
 \ge a\|z\|^2-\|z\|\,\|F^a(K^0)\| .
\]
The right side is positive on the boundary for sufficiently
small reforms, uniformly in $n$. Brouwer's theorem gives a zero.
Indeed, if there were none, the continuous map taking $z$ to
minus the radius times $f(z)/\|f(z)\|$ would have a fixed point
contradicting this boundary inequality. Every such zero satisfies
$\|z\|\le \|F^a(K^0)\|/a$.

Pass to a coordinatewise convergent subsequence as $n\to\infty$.
The same bound holds by taking finite partial sums. At each fixed
date optimal choices converge on bounded sets by finite planning,
and the budget bounds holdings at that date. Thus each market
clears in the limit. This argument imposes the stationary tail
only on trials. It imposes no terminal condition on equilibria.

The norm bound gives $|K_t-S_+|=O(\pi^{-t/2})$.
At common assets in a sufficiently large bounded interval
mapped into itself, compare marginal utilities for the actual and
stationary trials. If the household with higher marginal utility
saves more, its Euler equality, the other Euler inequality and
increasing successor consumption bound the difference by the
maximum successor difference times $\beta\max r<1$, plus a
constant times the next return difference. Otherwise the
consumption shortfall is at most the current cash difference.
The positive consumption floor makes this a Lipschitz bound on
marginal utilities. Iteration gives an $O(\pi^{-t/2})$ difference
at common assets, hence the same bound on saving rules there.
A common invariant interval exists by the uniform contraction in
Section~\ref{app:local}. Iterating that contraction with this
geometrically small error proves geometric convergence in the
same coupling, possibly at a slower rate. Uniform closeness as
the reforms vanish follows from the norm estimate and the
uniform policy and coupling argument of Section~\ref{app:local}.
\end{proof}

A strict quadratic proof at $h=\beta$ suffices for this lemma.
Use weights $\pi^t$ with $h=\beta/\pi$ slightly smaller than
$\beta$. All strict finite tests persist by continuity. For the
eventually constant trials, after the last varying date the two
households face identical constant prices. Their differences in
assets and consumption then decay at least as fast as $q^t$
up to a trial-dependent constant. Thus all shifted quadratic
sums converge absolutely when $\pi q^2<1$. The proof uses no
Euler or saving derivatives at a borrowing threshold.
\subsection{An undiscounted comparison at log utility}\label{app:one}
We give the finite test at the benchmark
stationary law, using the notation of Section~\ref{app:local}.
Set $h=\beta=.96$, $\tau_0=.95$, $W=c^{-2}$,
$H=1+.042b$, $U=H'/H$, with prime denoting the successor.
Define $k=k_i(b)$ by the positive integers in
\prog{code/small_changes/onek.txt} divided by $10^{12}$, one row per wealth bin
of width $.01$ from zero through $140$, low state then high.
Use the right bin at a tie except at the upper endpoint.
The multiplier in the time shift is now
$B=H R^2 W k$. It depends on wealth and the labor state.

\paragraph{Finite-to-infinite comparison.}
Compare two nearby trials using common labor shocks, both at the
same post-change technology and tax schedule. The benchmark
provides coefficients only, using the coupled stationary histories. Let $X,Z,y,v$ be the differences as in
Section~\ref{app:local}, with $Z=X'$ and only $v$ measured relative
to $S$. In the following display $\mathcal Q$ is the leading term of the
Euler comparison plus the difference of successive squares. Up to
uniformly vanishing relative errors, it equals
\[
 \mathcal Q=H W\{(h R X-U Z)y
       + h e c v X + U P Z^2-R^2 k X^2\},
 \quad P=R^2\E_t(W'k')/W.
\]
Here $y=RX+Mv-Z$ to leading order. The first two terms result from the Euler-slack difference
times $H'Z$ and a shift in the continuation term. The last two
give $\E_t[B'Z^2]-BX^2$, so the undiscounted summation only
requires accounting for boundary terms. In particular, for
the eventually constant trials of Lemma~\ref{lem:lift}, writing $\Delta$ for the second trial minus the first, the sum of the actual Euler products is nonpositive
because $(\Delta D) Z\le0$ for the current Euler slacks $D$.
Shifting introduces at date zero the spurious term
$-hH\Delta(r\lambda)X$ with $\lambda$ denoting actual marginal
utility. Thus $\sum_t\E\mathcal Q_t$ is bounded above by
$\E[-hH\Delta(r\lambda)X-BX^2]_{t=0}$ plus
$o(1)\sum_t\E(X^2+y^2+v^2)$.
This boundary is zero for paths from a common law coupled identically.
For different initial holdings it is bounded above by a constant
times $\E(|X_0|(|y_0|+|v_0|))$. The same argument applies
to two nearby trial paths. These estimates follow from Taylor
expansion on compact sets with positive consumption, as in
Section~\ref{app:local}. No differentiability of saving is required.

When $Z\ne0$, at least one household saves positively.
Thus $\beta R\E_t(1/c')=1/c+o(1)$ at the benchmark reference.
Write $p=P_{iL}$, $l=c_H(b')/c_L(b')$.
Then $P$ can be replaced from below up to $o(1)$ by
\[
 P_* = \frac{p\,l^2 k_L^-+(1-p)k_H^-}
                  {\beta^2(1-p+p l)^2},
\]
where each $k_j^-$ is the minimum across all bins meeting the
range of $b'$ from the current bin. Minimize the expression by
clipping $k_H^-/k_L^-$ to the enclosed range of $l$, as direct
differentiation shows. Write $P_0$ for this minimum. At $Z=0$
we may still use $P_0$. On the low bin $0\le b<.01$,
verify $\beta R c\sum_j P_{Lj}/c_j(0)<1$.
The strict slack forces $Z=0$ for both trials there.

Subtract $h e\tau_0 vX$ from $\mathcal Q$. Divide by $HW$
and minimize over $Z$ using $P_0$. The lower bound is
$C X^2+D X v-Fv^2$, where $T=h e c(1-\tau_0 c/H)$ and
\[
 \begin{split}
 C&=R^2\left(\frac{hP_0}{1+P_0}
  -\frac{(U-h)^2}{4U(1+P_0)}-k\right),\\
 D&=T+\frac{R M[h(1+2P_0)-U]}{2(1+P_0)},\qquad
 F=\frac{U M^2}{4(1+P_0)}.
 \end{split}
\]
On the strict low bin set $C=R^2(h-k)$, $D=T+hRM$, $F=0$
instead. The remaining finite tests on each closed bin with
left endpoint $a$ are
\[
 C>0,\qquad HW\left(\frac{D^2}{4C}+F\right)
      <.18+.025a+10000\,\mathbf1_{\{a\ge39.8\}} .
\]
All free-square pivots are strictly positive. By compactness
over finitely many cells one can subtract a common positive
multiple of $X^2+y^2$ and retain the charge bounds. Their mean
is below $.18+.025(4.68)+10000(105\cdot10^{-9})=.29805$ by
the stationary mean and tail bounds of Paper~2, Section~14.
Since $h e\tau_0 S=.32832$, for some $\zeta>0$ the result is
\[
 \E\mathcal Q_t\ge
 h e\tau_0 v_t(\E X_t-Sv_t)
 +\zeta\left(v_t^2+\E(X_t^2+y_t^2)\right),
\]
once the neighborhoods are small enough. This last inequality
is date by date, prior to summing the shifts.
For weights $\pi^t$ near $\pi=1$, use $h=\beta/\pi$ in
the Euler shift and replace $-R^2 k X^2$ by $-R^2 k X^2/\pi$
in the square shift. The outgoing multiplier and $P_0$ are
unchanged. The strict inequalities survive by continuity. Thus for the trials
of Lemma~\ref{lem:lift}, $X_0=0$ and
$\E X_t-Sv_t=-\Delta F^a_t$. Summing with these weights gives
(L), with any sufficiently small positive constant $a$.

\paragraph{Verification.}
The program \prog{code/small_changes/log.py} uses exact rational endpoints.
Interpolate the upper consumption table at $1.04044$ and
the lower at $1.04049$, subtract each from cash at that return
to bracket saving, then subtract the saving interval from cash
at the unknown return to bracket consumption. This uses
the stationary log comparison of Paper~2, Section~11.
For current consumption and successor wealth take increasing
endpoint values. For $U$ use
$1+.042(b'-b)/H$ and decreasing saving minus wealth, and
bound the two successor consumptions at the enclosed savings.
Check every closed interval as above. The separately written program
\prog{code/small_changes/log_check.py} provides a second check of this certificate.
The witness is input data. No accuracy of its construction is
assumed. It was found by repeatedly solving the charge inequality
for the largest admissible current $k$ with successor multipliers
frozen, allowing a small safety margin before rounding.
\subsection{The growing-weight test at curvatures two and three}
\label{app:highlift}
Use exactly the same two trials and the same stationary coupling
as at log utility. Take $H=(1+mb)^\gamma$,
$W=\gamma c^{-\gamma-1}$, $\tau_0=1$ and $h=\beta=.96$.
Use $m=.042,.040$ and support bounds $110,100$ respectively.
Define $k$ as before with the files \prog{code/small_changes/g2k.txt} and
\prog{code/small_changes/g3k.txt},
bins of width $.01$ and the same denominator $10^{12}$.

The time shift uses $B=HR^2Wk$. With the new $W$, replace $hecvX$
inside the braces of $\mathcal Q$ by $hecvX/\gamma$,
since $\lambda/W=c/\gamma$. To bound $P$ on $Z\ne0$, use
$\beta R\E_t(c')^{-\gamma}=c^{-\gamma}+o(1)$.
Dividing by the benchmark $W$ gives the lower coefficient up
to uniform $o(1)$,
\[
 \frac{R^2}{(\beta R)^{1+1/\gamma}}\,
 \frac{p\,l^{\gamma+1}k_L^-+(1-p)k_H^-}
 {(1-p+p l^\gamma)^{1+1/\gamma}} .
\]
The leading factor increases with $R$. The derivative in $l$
has the sign of $lk_L^- - k_H^-$. Clip $k_H^-/k_L^-$ to
the enclosed interval for $l$ as before. For the two successor
minima use the range of bin indices from the saving lower bound
at the left endpoint to the upper bound at the right endpoint,
inclusive, with the tie convention above. Use the stationary
comparisons in Section~\ref{app:local}, including the scale
factor $1+3(R_+-R_-)$ at three. The strict low bin now requires
$\beta R c^\gamma\sum_j P_{Lj}c_j(0)^{-\gamma}<1$.

In $C,D,F$ of Section~\ref{app:one} change only
$T=hec(1-\tau_0 c^\gamma/H)/\gamma$, using the new bounds
for $P,U$. Test $C>0$ and $HW(D^2/(4C)+F)<\mu_i(x)$ at the
bin with left endpoint $x$, where
\[
\begin{aligned}
 \mu_i(x)&=.18+.027x+.10(x-16)_+^2&&(\gamma=2),\\
 \mu_i(x)&=.19+.029x+.05(x-16)_+^2+
 .03\,\mathbf1_{\{i=L,\,x=0\}}&&(\gamma=3).
\end{aligned}
\]
The mean must be strictly below $h\tau_0\alpha=.3456$.
The program \prog{code/small_changes/curvature.py} uses the interval operations and
stationary tail bounds of Paper~2, Section~20. It rounds outward
on the $10^{-14}$ lattice, using integer powers to enclose roots.
Bound the linear part by replacing $x$ by $b$ and using
$\E b=.5625/(R-.92)$. Integrate the increasing positive-part
square against the upper comparison distribution, rescaling
the wealth knots by $1.00009$ at curvature three and rounding
up. For the extra charge at three integrate its indicator against
the lower comparison distribution with the threshold multiplied
by $1.00009$. These directions follow from the common-history
order and the strict-tail tests in Section~\ref{app:local}.
The resulting upper bounds are $.32135$ and $.33456$.
\paragraph{A second check by principal minors.}
The second test uses the original quadratic before either
minimization. Write $\mu$ for the cost allowance on a bin, $P_0$
for a lower bound on the outgoing coefficient, and
$T=hec(1-\tau_0 c^\gamma/H)/\gamma$. Apply the change of coordinate
$Z=z+dRX$ for a fixed rational $d$ in each bin. We choose the
midpoint of the interval for $(h+U)/(2U(1+P_0))$ rounded down.
After adding $\mu v^2$ and dividing by $HW$, the quadratic is
$Az^2+CX^2+Vv^2+BzX+Lzv+EXv$, where
\[
\begin{aligned}
 A&=U(1+P_0),& V&=\mu/(HW),\\
 C&=R^2[h(1-d)+Ud((1+P_0)d-1)-k],&
 L&=-UM,\\
 B&=R[U(2d(1+P_0)-1)-h],&
 E&=T+R(h-Ud)M .
\end{aligned}
\]
On the strict zero-saving bin substitute $Z=0$, use
$C=R^2(h-k)$ and $E=T+hRM$, and append an independent $z^2$.
Check $A>0$, $J=4AC-B^2>0$ and
$JV-CL^2-AE^2+BLE>0$. These are the leading principal minors
apart from positive factors, so strict positivity holds on the
required subspaces. The checks use outward integer rounding on
a $10^{-14}$ lattice, including interpolation of the stationary
saving bounds, and evaluate the determinant directly.

For log utility, \prog{code/small_changes/log_check.py} also checks the two endpoint
policies of Paper~2, Theorem~4, by testing the endpoints of each
quadratic Euler polynomial and its vertex if the vertex is an interior
minimum. This gives 191,772 and 196,629 pieces. The two mean witnesses
are checked at all knots and their saving preimages by exact linear
interpolation. The upper tail witness on the rounded chain gives
$\Pr(b\ge39.8)<105\cdot10^{-9}$. Together these imply the
charge bound $.18+.025S+10000(105\cdot10^{-9})<.298$.

For higher curvatures \prog{code/small_changes/curvature_check.py} brackets successive
savings by monotonicity at the bin endpoints, using the stationary
comparisons of Paper~2, Theorems 17 and 19. For a charge
$a+db+f(b-b_0)_+^2$ with $f\ge0$, integrate the linear part
using the stationary capital bracket. Replace the last term in each
$.01$ bin by its right endpoint value. Weight each increase at a
bin boundary by the upper joint tails summed over both labor labels,
using the same strict-tail checks and scaling as above. This bounds
the expectation including any atoms on boundaries.
At curvature three add $.03$ on the low state bin $[0,.01)$.
Its mass is below $.05$ since the lower joint strict-tail witness
at $.01025$ is above $.45$ and $.01025>.01(1.00009)$.
The base charge expectations before this addition are bounded above by
$.32138673$ and $.33365532$ at curvatures two and three respectively.
Thus even with the extra allowance both totals are below $.3456$.

\paragraph{Conclusion of the existence test.}
For all three curvatures the shifted comparison uses the same
benchmark distribution at every date. Both trials must use the
same new policy and technology and identical initial holdings.
With $\pi>1$ close to one and $h=\beta/\pi$, the weighted sum
of $\mathcal Q$ is at most the uniform remainder of
Section~\ref{app:one}. Since
$\E X_t-Sv_t=-\Delta F^a_t$, the strict lower bounds there give,
after absorbing this remainder,
\[
 he\tau_0\sum_t\pi^t v_t\Delta F^a_t
 \ \ge\ (\zeta/2)\sum_t\pi^t v_t^2 .
\]
This is (L), with $a=\zeta/(2She\tau_0)>0$.
Lemma~\ref{lem:lift} constructs a geometrically converging
equilibrium for every candidate stationary destination. For a
fixed old law all these equilibria stay close enough for the
discounted comparison of Section~\ref{app:local} to identify
their paths. Their limiting stocks are therefore identical,
and stationary contraction identifies the invariant law.
Interchanging old and new gives uniqueness also at the initial
stationary prices. We next exclude paths that might leave the
neighborhood.

\paragraph{A bound on the error of a trial path.}
For all three curvatures one may take $a=1/40$ in (L).
Reserve $1/40$ of the positive clearing coefficient before
absorbing the small remainders. At $\pi=1$ the remainder of that
coefficient exceeds the charge bounds since
\[
 .975(.32832)=.320112>.29805,\qquad
 .975(.3456)=.33696>.33365532+.0015>.32138673 .
\]
Strictness leaves room to choose $\pi>1$ and shrink the neighborhoods.
The resulting inequality also holds for any two nearby trials with
$K-S_+$ in the weighted square space and the same initial holdings
and new primitives. Indeed, cut each trial off at $n$, replacing
later values by $S_+$. The trials converge in norm and so do
their residuals. To see the latter, the marginal utility recursion
in Lemma~\ref{lem:lift} applied to any two trials bounds the
supremum difference at common assets by
$C\sum_{j\ge0}b^j|\Delta K_{t+j}|$ for $b=\beta\max r<1$.
Future shifts have norm at most $\pi^{-j/2}$. By the budget and
bounded consumption this gives a norm bound on the saving difference
at common assets. Propagating it forward using contraction $q$ in
wealth costs a convergent geometric sum since $q\sqrt\pi<1$.
This proves continuity in the indicated norm. Thus against the
constructed equilibrium $K^{\rm eq}$, Cauchy--Schwarz gives
\[
 \|K-K^{\rm eq}\|_\pi\le40\|F^a(K)\|_\pi .
\]
Both the increasing weight and the neighborhood are existential.
An approximate household solution would require separate error control.
\subsection{Ruling out distant paths at log utility}\label{app:oneg}
This part rests on the finite tests of Paper~2, Section~14. Consider the annual two-state log benchmark and a sequence of old
and new economies approaching it, with changes in productivity
and the rebated net tax as in Section~\ref{app:local}. Suppose
that for each pair there is a reference equilibrium from the old
stationary law approaching the baseline uniformly in capital
and coupled household choices, as supplied by Lemma~\ref{lem:lift}.
We show that eventually no other equilibrium exists, regardless
of the duration or magnitude of a proposed departure. This
uses the strict estimates in the proof of Paper~2, Theorem~7.
Its own initial-law hypothesis is not imposed on the reform.

\paragraph{Uniform bounds for a rival.}
Measure household goods in the baseline stationary wage. Write
$S$ for baseline stationary capital in these units and $K_R$
for each new economy's critical stock in the same units.
Old stationary stocks converge to $S$, strictly above the baseline
critical stock. Every competing equilibrium therefore starts
above $K_R$ eventually, so all dates have $K\ge K_R$ and
$\beta r\le1$. Aggregate resources bound capital uniformly
above, and prices and incomes are uniformly bounded with
positive lower bounds. The log cash saving slope is at most
$\beta$ by the finite induction of Paper~2, Section~11.

All rival wealths are bounded uniformly in dates, histories
and economies sufficiently far along the sequence.
To see this, use the following block argument from Paper~2.
If no fixed block length and factor $\rho<1$ eventually
bound every product of $\beta r$ over such a block by $\rho$,
there are arbitrarily long blocks along a subsequence with
products tending to one. Every fixed offset then has limiting
critical prices. The laws are tight by bounded means, so a
diagonal weak limit evolves under the critical household kernel
by policy continuity. Time averaging contradicts the absence of
a finite-mean invariant law there, exactly as in
Section~\ref{app:exist}. Thus a common block bound holds.
Iterate the cash saving slope bound with bounded earnings
and bounded initial supports. This proves the claimed uniform
bound and preserves mean clearing under arbitrary time shifts.

The rival stock $x=K/K_R$ eventually stays below $1.13$.
Here are the details of the transfer. If $1.42$ is reached,
shift to its earliest occurrence along a subsequence. The
limiting benchmark history has the Ramsey floor and the
predecessor is at most $1.42$. Finite planning uses only the
future price path, so the one-step upper estimate in Paper~2,
Section~14.1, applies at that predecessor. It forces the
next stock strictly below $1.42$. Now any subsequential
limit shifted to a visit at or above $1.13$ has the ceiling
$1.42$ everywhere. For a finite shift the initial law limits
to the benchmark law, and an unbounded shift gives a two-sided
history. Both satisfy all the predecessor tests in Section~14.2
there. Specifically, these force the successive strict ceilings
$1.22,1.17,1.15,1.14,1.13$, using lower wealth zero sixty dates
back on the two-sided history or the benchmark stationary
prehistory at the initial boundary. These tests require no
restriction on other past dates. This rules out the visit.

\paragraph{An exact comparison to a moving path.}
Write $b,c,R$ for the reference assets, consumption and
gross return, $a,u,r$ for those of a rival. Let $v$ be
rival minus reference capital divided by $S$, and
$X=a-b$, $Z=X'$, $y=u-c$. Define
$e=(R-r)/v$ and $M=(y_i^{\rm rival}-y_i^{\rm ref})/v-eb$
using actual earnings including transfers, with continuous
extensions for the price and income secants. Thus
$y=rX-Z+Mv$ and $\E X=Sv$. We have $-.02\le v\le.15$
eventually since $1\le x<1.13$ and the baseline stationary
stock in Ramsey units is strictly below $1.016$. The secants
are uniformly close to the baseline secants at the same $v$
by smoothness on a compact positive interval, including
near zero. This controls relative errors for arbitrarily
small differences at arbitrarily late dates.

Put $W=1/(cu)$, $k=.012$, $\tau_0=.82$. With discounted
expectations denoted by brackets, Paper~2, Section~14.3 gives
\[
 \left\langle W\{y^2-Mvy+k(Z^2-\beta R r X^2)\}
                  +evX/c\right\rangle\le0 .
\]
Indeed the Euler-slack difference for reference minus rival,
multiplied by $Z$, is nonnegative, denoted by $D$.
Shift its continuation term using $X_0=0$.
Conditional marginal utilities remain ordered across states
by the ordered rows and incomes (the common rebate preserves
this ordering). For $Z>0$ the rival slack vanishes and
$Z/u\le24$ by the cash slope. For $Z<0$ use $-Z/c\le24$.
Thus nonnegative conditional covariance gives
$WZ^2\le\beta^2 R'r'\E_t(W')Z^2+24D$. Shift and combine
using $24k<1$. All sums converge absolutely.

\paragraph{Transferring the charge bound.}
Use $b^*$ for the coupled baseline stationary wealth.
Subtract $e\tau_0 vX$ before the pointwise comparison.
On the finite bins of Paper~2, Section~14.4, use $b^*$
to choose the wealth cell. Since $b,c$ are uniformly close
to the corresponding stationary values, all coefficients
of the quadratic in $X/v,y/v$ after multiplication by
$cu/v^2$ differ uniformly by $o(1)$ from the benchmark
coefficients. The benchmark requires positive pivots and
positive discriminant margin in its cost formula. These
are strict on finitely many closed bins, so the same bin
costs $H_i(b^*)$ plus a uniform $o(1)$ suffice, including
at shared boundaries. At $v=0$ the homogeneous comparison
still holds directly. For $b^*\ge40$ and $v\ge.04$, use
the separate tail estimate there. Its strict bounds
$r>1.03$, $|M|<11$, $u\ge.7$, $c\ge2.4-o(1)$ and
$e\tau_0/.04<2$ give the same charge $100+2a$ by completing
the square. Here the rival consumption floor follows from
$\beta r\le1$ and the income floor, by threshold induction.

The mean of $H_i(b^*)$ stays below $.239$. For the joint
tail charge, the rival has mean below seven, begins with
assets at most $140+o(1)$ and can gain at most $.68$ per
date since $\beta r\le1$, the log consumption floor is
$.7+.04ra$ and earnings are at most $1.368$ eventually.
Use exactly the baseline resampling argument of Paper~2,
Section~14.4. After 6000 common labor draws, a stationary
copy restarted independently conditional on the same labor
state is within $.2$ of $b^*$ by contraction.
Thus $\E[a\mathbf1_{\{b^*\ge40\}}]$ is bounded by
$(2\cdot7+6000\cdot.68)105\cdot10^{-9}$ or,
at earlier dates, $(141+6000\cdot.68)105\cdot10^{-9}$,
each below $.0005$. The factor two uses equal state masses.
Since $e\tau_0 S>.262-o(1)$, the discounted inequality
now implies $0\ge(.262-.239-.001-o(1))\langle v^2\rangle$.
Every capital difference vanishes. Strict concavity and the
common initial law then fix all individual choices and laws.
This completes global exclusion without a numerical radius.
\subsection{Ruling out distant paths at higher curvature}\label{app:highglobal}
This part rests on the finite tests of Paper~2, Section~20. For $m=2,3,4,5$ consider the same sequence of reforms at
$\gamma=m$. Assume there is an equilibrium uniformly approaching
the benchmark in capital, assets and consumption as in
Lemma~\ref{lem:lift}. Call this the reference. The conclusion is
global uniqueness for $m=2,3$. For $m=4,5$ the conclusion is
uniqueness among paths with $K_t\le1.17S_+$ or $K_t\le1.04S_+$
respectively at every date, where $S_+$ is post-change stationary
capital. These are conditional implications. Their use requires
an independent proof of the stated existence hypothesis.

We adapt the transfer argument in the proof of Paper~2,
Theorem~24. Unlike the comparison there, the reference need
not be stationary. Both paths use the same new prices as functions
of capital, the same tax and transfer rules, the same initial
household draw and the same future labor shocks. Retain the notation
of Section~\ref{app:oneg} for differences, secants and the coupled
baseline law. Use a star for the baseline stationary values,
keeping $S$ for baseline stationary capital.

\paragraph{Compactness.}
The block product argument of Section~\ref{app:oneg} gives
$\prod_{j=1}^n (\beta r_{t+j})^{1/m}\le C\rho^n$ with
$\rho<1$. A common strictly positive income floor $d_0$ gives
the same consumption floor by threshold induction.
Here are the further steps needed for higher curvature
(Paper~2, Section~16). At large assets both savings and consumption
tend uniformly to infinity. Indeed reducing saving proportionally
and scaling subsequent consumption by the same factor is feasible
by positive income. Taking the one-sided derivative gives
$a'u^{-m}\le\beta d_0^{1-m}/(1-\beta)$.
The Euler inequality gives
$(\beta r')^{1/m}u\le r'a'+\max_i y'_i$.
Together with the budget these prove both claims.

The ratio of maximum to minimum consumption across states at common
assets is bounded by comparing deterministic extreme incomes and
using homogeneity. Its uniform limiting supremum at large assets
is one. If instead it is $J>1$, take a subsequence approaching
$J$. The higher-consuming state saves less because the
consumption difference diverges. The ratio is therefore at most
the ratio of the two conditional power means at the same successor
assets, by monotonicity and both Euler equalities. Those assets
diverge. Divide successor consumptions by their minimum and take
a limit. Both rows are strictly positive, and the ratio of their
power means on a common vector in $[1,J]^2$ is strictly below $J$,
a contradiction. Thus above a sufficiently large cutoff every
realized next consumption when next assets exceed this cutoff is
at most $(1+\epsilon)(\beta r')^{1/m}u$ by Euler equality,
with $(1+\epsilon)\rho<1$. Iteration since the last low asset
date, or from the bounded initial support, bounds consumption.
The proportional scaling inequality now bounds wealth.

Consequently shifts preserve optimality and clearing along
subsequences. In the limit the capital bounds of Paper~2,
Section~20, hold at every offset. At two and three the preliminary
cap of five in Ramsey units holds eventually, since shifting to
the predecessor of the earliest violation gives a limiting
benchmark household system with the future Ramsey floor and
the original capped tangent test. Those bounds imply a strictly
smaller next stock. From this cap all predecessor reductions
apply in a shifted limit, with the stationary prehistory for
bounded shifts or zero lower wealth sufficiently far back for
unbounded shifts. This gives upper caps $1.28,1.42$ respectively.
At four and five the imposed caps pass to the limit directly
since $S_+\to S$. Hence every limiting $v$ belongs to
$[-.035,.240],[-.056,.343],[-.078,.17],[-.102,.040]$,
respectively, and the conditional household bounds used by
the respective integer tests hold at the limit.

\paragraph{An exact identity.}
Let $W(c,u)=(c^{-m}-u^{-m})/(u-c)$ extended continuously,
$\lambda=c^{-m}$, and $D,D_u$ be the reference and rival
Euler slacks respectively. Use the integer multipliers of
Paper~2, Section~20, with $H=(1+nb)^j$, $U=H'/H$,
$\theta_L=1$ and the following constants. The last column
is an upper bound on the mean charge relative to the
market-clearing term.
\[
\begin{array}{c|rrrrrrr}
 m&n&j&k&h&\theta_H&\tau_0&\kappa\\\hline
 2&.041&2&.007&1&1&.96&.752\\
 3&.037&3&.0064&1.0024&1&.843&.944\\
 4&.022&5&.0094&.9917&.931&\text{variable}&.947\\
 5&.0097&13&.0135&.988&.917&.845&.998
\end{array}
\]
At curvature four the value of $\tau_0$ is constant within each
of the following groups of price cells, indexed by the lower
endpoint of the group.
\[
\begin{array}{r|rrrrr}
v_{\rm left}&-.078&.120&.135&.150&.160\\
\tau_0&.784&.763&.737&.715&.700
\end{array}
\]
Use $\pi=\beta/h$ and set
$B=W((\beta R)^{-1/m}c,(\beta r)^{-1/m}u)$.
Write
\[
\begin{split}
 I={}&H\{W[U y^2-U M v y+(h-U)rXy]+he v\lambda X\}
 +H'(D-D_u)Z\\
 &+k\{H'\E_t[\theta_{i'} B']Z^2
              -\pi^{-1}H\theta_i B X^2\}.
\end{split}
\]
Then $\sum_t\pi^t\E I_t=0$. Indeed expand the Euler slacks
and shift, using $R\lambda-r u^{-m}=rWy+ev\lambda$ and
$X_0=0$. The auxiliary squares cancel by a second shift.
These are actual date-dependent prices. No stationarity of the
reference enters this identity.

\paragraph{Transferring the integer tests.}
Select the closed benchmark price cell by projecting $v$ to
the indicated interval, breaking ties in common across households.
Use the stationary wealth bin of $b^*$ and let $C_*$ be the
corresponding charge of Paper~2, Theorems~18, 21, 22 and~23,
using the all-cell cost at two. Its expectation is bounded by
$\kappa$ since the benchmark marginal is unchanged. Uniformly,
with $d^2=v^2+X^2+y^2$,
\[
 I-he\tau_0 vX\ge -C_*he\tau_0 S v^2-o(1)d^2 .
\]
Here is the proof. If the estimate fails, there are a number
$\varepsilon_0>0$, economies approaching the benchmark, and dates and
histories in them with $d>0$ and
\[
 I-he\tau_0 vX< -C_*he\tau_0 S v^2-\varepsilon_0 d^2 .
\]
Labels, wealth bins and price cells are finite in number, so pass to a
subsequence on which they are fixed. By compactness pass to a further
subsequence along which all quantities at the date and at both successor
states converge, together with the price paths shifted to that date.
The reference quantities converge to $b^*$ and $c^*$. The limiting
rival choices are optimal in the benchmark economy at a price path
within the bounds just stated, and the limit of $v$ lies in the
selected closed cell.

\emph{First case: $d$ has a positive limit.} The integer tests are
pointwise inequalities for just such data. They use the
conditional square estimate of Paper~2, Section~20: $\E_t[\theta_{i'}B']$ is at
least a positive multiple of $W$ less a loss, and the loss is zero when
both slacks are zero. They charge the loss, multiplied by $kH'Z^2$, to
$H'(D-D_u)Z$. In the first low bin at three through
five they also charge the adjustment there to this slack term. What
remains is their quadratic, which is at least $-C_*he\tau_0 S v^2$, and
at $v=0$ is nonnegative. This contradicts the displayed inequality in the limit.

\emph{Second case: $d\to0$.} Then $v\to0$, $a-b\to0$ and
$u-c\to0$ at this date, and $Z=rX+Mv-y$ gives $|Z|\le Cd$.
Later prices of the rival need not approach the stationary ones. Let
$(\hat v,\hat X,\hat y,\hat Z)$ be a limit of $(v,X,y,Z)/d$, so that
$\hat v^2+\hat X^2+\hat y^2=1$. Apart from
$H'(D-D_u)Z\ge0$ all terms of $I-he\tau_0vX$ are quadratic in
$(v,X,y,Z)$ with convergent coefficients. Hence $(D-D_u)Z/d^2$ stays
bounded along the sequence.
If $\hat Z\ne0$, this forces $D-D_u\to0$. One of the two slacks is
zero, $D_u$ when $Z>0$ and $D$ when $Z<0$, so both tend to
zero. The Euler equalities of both households then hold in the limit,
and the conditional square estimate holds there without loss. It is
stated for every admissible ratio $u'_H/u'_L$ of the rival's successor
consumptions, and therefore needs no convergence of later prices.
If $\hat Z=0$, the outgoing square vanishes in the limit and its
coefficient may be replaced by the one of the integer tests. The strict
slack in the first low bin at three through five excludes
$\hat Z\ne0$. The adjustment there is proportional to $vZ$, so its
quotient by $d^2$ tends to zero.
In either situation, dropping the nonnegative slack term shows that the
quadratic form $q$ of the integer tests, with coefficients at $v=0$,
$X=0$ and $u=c$, satisfies
\[
 q(\hat v,\hat X,\hat y)\le -C_*he\tau_0 S\hat v^2-\varepsilon_0 .
\]
The integer tests exclude this. The selected cell is closed and contains
zero, and zero is an endpoint of every such cell. At two the penalty from nonnegative
assets is not used on such a cell, and the test covers all real values
of $\hat y/\hat v$ and $\hat X/\hat v$. At three through five the box
for the ratio $u/c$ that contains one is tested on both sides of
one. There the boxes for $y$ and $X$ before division by $|v|$ contain
zero, so after division each sign is tested on the whole
half-line. These two sides and the signs of $X$ cover all finite ratios
$\hat y/\hat v$ and $\hat X/\hat v$. The alternative test at
curvature five requires a consumption difference bounded away from zero
and is not used on this box. Thus
$q\ge-C_*he\tau_0S\hat v^2$ when $\hat v\ne0$. When $\hat v=0$, the
homogeneous part in $(X,y)$ is nonnegative by the same tests. Both
contradict the last display. This proves the estimate, including at the
edges of cells. The certified cells are not widened.

\paragraph{Controlling errors uniformly.}
We give the modification of the history estimate from Paper~2,
Section~16. Take a fixed compact wealth interval containing
all realized assets, mapped strictly into itself at its upper
endpoint by the benchmark rule. Let $d_t^\lambda$ be the
supremum difference in current marginal utilities for rival
and reference at common assets and label on this interval.
For constants $C$, $q<\sqrt\pi$ and finite $j$,
\[
 d_t^\lambda\le C\sum_{i=0}^j |v_{t+i}|+q d_{t+1}^\lambda .
\]
Indeed if any of the displayed deviations exceeds a small fixed
tolerance the trivial compact bound suffices. Otherwise both rules
are uniformly close to the stationary one and map into the chosen
interval by finite planning for long enough windows. At common
assets let $z$ be rival saving less reference saving, $w$ the
marginal utility difference in the same order, and $A$ the absolute
consumption secant slope of marginal utility. The budget gives
$z=w/A+O(|v_t|)$. Unless $z,w$ have the same strict sign,
$|w|\le C|v_t|$. Otherwise split successor marginal utilities
at the rival saving and use Euler complementarity to get
\[
 |w|\le C|v_{t+1}|+\beta R' d_{t+1}^\lambda-\beta R' D_1|z|,
\]
where $D_1$ is the conditional mean absolute slope of the
next reference marginal utility in assets between the savings.
Here $R'$ is the reference next return. With
$g_*=(\beta R_*)^{1/m}$, reference consumption slopes in
wealth are at least $R_*-g_*-o(1)$ by the uniform cash slope
argument near constant prices. At least one Euler equality
applies. Uniform closeness and Jensen's inequality therefore give
\[
 \beta R'D_1/A\ge
 \beta R_*(R_*-g_*)c^{m+1}\E_t[(c')^{-m-1}]-o(1)
 \ge (R_*-g_*)/g_*-o(1).
\]
Here the errors become small by choosing a long enough window
and small enough tolerance and reform. The backward coefficient
can thus be made arbitrarily close from above to
$\beta g_*<\sqrt\pi$. In the norm with squared weights
interpreted as $\|v\|^2=\sum_t\pi^t v_t^2$, the forward
look has norm at most $1/\sqrt\pi$. This proves
$\|d^\lambda\|\le C\|v\|$. The reference saving rules are
uniform contractions in wealth, with a common factor $q_1<1$.
Hence the supremum $\bar X$ of absolute asset differences over
histories satisfies
$\bar X_{t+1}\le q_1\bar X_t+C(d_t^\lambda+|v_t|)$.
The budget and $X_0=0$ now give
$\sum_t\pi^t\E d_t^2\le C\|v\|^2$.

Finally $\E X_t=Sv_t$. Summing the transferred comparisons gives
$0\ge[(1-\kappa)\inf_t(h e_t\tau_{0,t} S)-o(1)]\|v\|^2$.
The infimum is bounded below by a positive constant, so the
rival must coincide with the reference by strict concavity.

\subsection{Proof of Theorem~\ref{thm:small}}\label{sec:smallproof}
Sections~\ref{app:one} and~\ref{app:highlift} verify the hypothesis (L) of Lemma~\ref{lem:lift} at $\gamma=1$ and at $\gamma=2,3$. For all sufficiently small changes the lemma therefore gives, for every stationary distribution of the new economy, an equilibrium from the old distribution that stays close to the stock of the benchmark and converges geometrically to that stationary equilibrium. Proposition~\ref{prop:local} says that these paths coincide. A path has only one limit, so the new economy has one stationary equilibrium. Exchanging the two economies gives the same conclusion for the old one. Sections~\ref{app:oneg} and~\ref{app:highglobal} show that for sufficiently small changes no other equilibrium starts from the old distribution, however far it goes and however long it lasts. This proves the theorem.\qed

\section{An explicit range of productivity changes at risk aversion two and three}\label{g2:sec}
Sections~\ref{ra2:sec} and~\ref{ra3:sec} prove much wider ranges by a different argument: every productivity multiplier in
$[.90,1.10]$ at risk aversion exactly two, and every one in $[.989893,1.010376]$ at risk aversion exactly three. In the present
section, for relative risk aversion two and three, we give an explicit interval of productivity changes for which exactly one path
starts from the stationary distribution. The interval is minute. It gives a number where a statement about sufficiently small
changes gives none.

\begin{theorem}[Productivity changes at risk aversion two and three; computer-assisted]\label{g2:thm}
In the annual two-state economy with relative risk aversion $\gamma$ equal to two or three, fix zero tax. Starting at the
stationary joint distribution, change productivity permanently and without warning by the multiplier $A$. There is exactly one
perfect-foresight equilibrium whenever
\[
 (1+\theta)^{-16/25}\le A\le (1-\theta)^{-16/25},
\]
where $\theta=t_*D$ and, with the constants of Table~\ref{g2:tab:radius},
\[
 t_*=\sqrt{(.3456-B_c)/B_0},\qquad
 D=\frac{10^{-4}}{1.04\left(110t_*+76\sqrt{(1+t_*^2)/(1-q^2)}\right)
                   +6.001(1.52)\sqrt{1+t_*^2}} .
\]
\end{theorem}

\begin{table}[ht]
\centering
\caption{Constants of Theorem~\ref{g2:thm}. The last column gives a subinterval of the certified multipliers; its endpoints
are rounded inward.}\label{g2:tab:radius}

\smallskip\small
\begin{tabular}{ccccc}
\toprule
$\gamma$&$q$&$B_c$&$B_0$&Certified subinterval for $A$\\
\midrule
2&$.998739$&$.24688180$&$13.88148673$&$[.999999996625,\ 1.000000003375]$\\
3&$.998640$&$.30142839$&$20.34032090$&$[.999999998054,\ 1.000000001946]$\\
\bottomrule
\end{tabular}
\end{table}

\noindent Neither interval reaches $[.99,1.01]$. The theorem says nothing about larger changes at these two values of risk
aversion. It excludes every other equilibrium, near or far from the steady state, and it does not say that the path converges. The programs are in \prog{code/tax_and_curvature/}, and the command
\texttt{python3 -B} \prog{code/tax_and_curvature/run.py} replays all of them.

\paragraph{Notation in this section.}
The unit is the stationary wage of the destination economy, except in Section~\ref{g2:corridor}, which uses units of the wage at
$K_R$, the stock with gross return $1/\beta$. In Sections~\ref{g2:trial} and~\ref{g2:clearing}, $(b,c)$ are the
\emph{stationary} assets and consumption and $(a,u)$ those of a trial path. In Section~\ref{g2:rival}, $(b,c)$ belong to the
constructed path (``the reference'', which moves) and $(a,u)$ to an arbitrary rival. The letter $A$ is the productivity
multiplier in the theorem and in Section~\ref{g2:model}; later it is a polynomial coefficient, and $A_j$ is a product of powers
of marginal utilities. The letter $q$ is the contraction factor of the table and in Section~\ref{g2:corridor} a lower bound on
assets; $h$ is a slope in Section~\ref{g2:corridor} and a weight in Section~\ref{g2:rival}. Pairs of values are for risk aversion
two and three, in this order. The proof of Theorem~\ref{g2:thm} takes the rest of this section.

\subsection{Model and strategy}\label{g2:model}
Use $\beta=.96$, production $A K^{.36}$ at unit labor, depreciation $.08$, no aggregate uncertainty, labor
$\ell_L=.8,\ell_H=1.2$ and $P_{ii}=.9$. Households choose nonnegative savings and positive consumption to maximize expected
discounted CRRA utility. Capital equals mean incoming assets. Invariant labor masses are halves. Couple households with the same
initial draw and the same labor draws throughout.

We use the stationary inputs of Paper~2, Section~20. For $\gamma=2,3$ the stationary gross return $R_*$ lies in
$(1.03900,1.03902)$ and $(1.03733,1.03736)$ respectively, and stationary assets are bounded by 110 and 100. In destination
stationary wage units, at stock $x$ times the destination steady stock $S$,
\[
 S=.5625/(R_*-.92),\quad r(x)=.92+(R_*-.92)x^{-.64},\quad Y_i(x)=\ell_i x^{.36}.
\]
Scaling goods and assets by $A^{25/16}$ preserves optimality and clearing. Thus the initial assets are $s b_0$ for stationary
assets $b_0$ and $s=A^{-25/16}$. We construct one equilibrium close to stationarity, then compare every equilibrium with it. Only
the constructed path needs a small household deviation.

At cash $M$ the threshold for saving $a$ is
\[
 d_i(a)=\left[\beta r'\sum_jP_{ij}C'_j(r'a+Y'_j)^{-\gamma}\right]^{-1/\gamma}.
\]
Save zero if $M\le d_i(0)$ and otherwise solve $a+d_i(a)=M$. The power mean is increasing, concave and homogeneous. Backward
induction from consuming all gives increasing concave cash consumption $C_i$ and nondecreasing saving. Indeed after the corner the
graph is $(a+d_i(a),d_i(a))$. A lower cash slope $p=\max(0,1-(\beta/r_{\min}^{\gamma-1})^{1/\gamma})$ propagates since
superadditivity gives threshold slope at least $p/(1-p)$. Ordered rows give higher consumption in the high state at common assets.
Comparison with deterministic all-low and all-high incomes bounds the ratio by 1.5 by homogeneity and monotonicity in wealth.

On compact positive price ranges finite plans converge to the unique optimum continuously in cash and prices in the product
topology. Utility is bounded above by zero and consuming future income gives a uniform discounted lower tail bound. Truncated
values converge uniformly, finite-date cash is bounded on bounded initial sets, and strict concavity identifies the initial choice
by compact maximization. Euler conditions and slopes pass to the limit. Finite-date means are continuous by dominated convergence.

\subsection{Trial paths}\label{g2:trial}
Take $x_t=1+v_t$, $v_0=s-1$, with future deviations of finite support satisfying $\|(v_t)_{t\ge1}\|_2\le D$. Write
$d_*=\sqrt{D^2+\theta^2}<10^{-7}$. Let $b,c$ denote stationary assets and consumption and $a,u$ trial quantities. Put $X=a-b$,
$Z=X'$, $y=u-c$. Widen the return brackets by $10^{-8}$ to $[r_-,r_+]$, covering all trial returns by differentiation. The cash
slope exceeds .036 and $r_+(\beta/r_-^{\gamma-1})^{1/\gamma}<q$, so saving contracts incoming assets by $q$.

Let $E_t$ bound the absolute log consumption gap at \emph{common assets} uniformly over assets and labels. The log cash gap is at
most $.361|v_t|$ by log derivatives. Concave nonnegative consumption has log cash elasticity at most one. At common saving the log
threshold gap is bounded by $\delta=E_{t+1}+.04|v_{t+1}|$ by the power mean and the log return derivative divided by $\gamma$. At
equal cash let $u_1\ge u_2$ be the consumptions. The second rule saves $u_1-u_2$ more. Unless both save zero, its threshold at the
smaller saving is at most $u_2-p(u_1-u_2)/(1-p)$. Thus
\[
 u_1/u_2\le [p+(1-p)e^{-\delta}]^{-1}\le e^{(1-p)\delta}.
\]
We can take $E_t=.361|v_t|+.964(E_{t+1}+.04|v_{t+1}|)$, zero after the last disturbance. The geometric kernel is bounded by
$.401(.964)^j$ at lag $j\ge0$, giving $\|E\|_2\le11.14d_*$ and $\sup E_t\le1.52d_*$ by Cauchy--Schwarz.

At common $b\le110$ the two cash terms move in opposite directions, so the gap is at most $8.8|v_t|$. The tables check $.79<c<6$.
Consumption differs at common $b$ by at most $6.001E_t$. Hence the saving perturbation has sequence norm at most $76d_*$. Iteration
and Cauchy--Schwarz give
\begin{equation}\label{g2:eq:near}
\begin{aligned}
 |X|&\le110\theta+76d_*/\sqrt{1-q^2},\\
 |y|&\le1.04\sup|X|+6.001(1.52)d_*\le10^{-4}.
\end{aligned}
\end{equation}
In particular $|X|<10^{-4}$. With $W=\gamma c^{-\gamma-1}$ put $w=(c^{-\gamma}-u^{-\gamma})/(Wy)$. Use continuous values at
equality. The decreasing secant $[1-(1+j)^{-\gamma}]/(\gamma j)$ at $j=\pm10^{-4}/.79$ gives $|w-1|\le.001,.0005$ respectively.

\subsection{Constructing a clearing path}\label{g2:clearing}
Put $R=R_*$, $r=r(1+v)$, $e=.64(R-.92)$, $e_v=(R-r)/v$, $f=((1+v)^{.36}-1)/v$, and $M=f\ell_i-e_v b$. Then $y=rX-Z+Mv$. The
deviations of $e_v,f$ from $e,.36$ are at most $10^{-7}$ by differentiation. Write $H=(1+mb)^\gamma$ with $m=.042,.040$
respectively, $U=H'/H$, and
\[
 \xi=\beta R c^\gamma\, \E_t(c'^{-\gamma}),\qquad P=R^2\,\E_t(W'k')/W .
\]
Here $k=k_i(b)$ is the corresponding column of \prog{g2k.txt} or \prog{g3k.txt} divided by $10^{12}$, constant on bins of width
.01, left closed with the top endpoint included in the last bin. Both checks require $0<k\le1/4$.

\begin{lemma}[Summation]\label{g2:lem:sum}
For $t\ge1$ set
\[
 J=w(\beta r X-UZ)y+\beta e_v c v X/\gamma+UP Z^2-R^2 k X^2
       +U c(1-\xi) Z/\gamma .
\]
At zero take $J_0=U[-wZy+PZ^2+c(1-\xi)Z/\gamma]$. Then $\sum_{t\ge0}\E HWJ_t\le0$.
\end{lemma}

\begin{proof}
Multiply trial Euler slack by $H'Z$. The product is nonpositive since positive slack forces $a'=0$. Subtract and add stationary
slack, shift successor terms and use $R c^{-\gamma}-r u^{-\gamma}=rWwy+e_v v c^{-\gamma}$. The added squares telescope by
conditional expectation. After prices become stationary, the two saving processes contract and consumption differences decay
geometrically. This justifies the shifts.
\end{proof}

At zero, $y=A_0v_0-Z$ with $A_0=.92b+f((R-.92)b+\ell_i)$. Stationary slack times $Z$ is nonnegative. Completing the square gives
$\E HWJ_0\ge-B_0v_0^2$ if $\E[1.001H'WA_0^2/4]\le B_0$.

For later dates, let $p=P_{iL}$, $l=c'_H/c'_L$, and let $k_L^-,k_H^-$ be the smallest successor entries on the range of $b'$. Use a
lower bound $P_*$ on
\[
 \frac{R}{\beta(\beta R)^{1/\gamma}}\,
 \frac{p l^{\gamma+1}k_L^-+(1-p)k_H^-}{(1-p+p l^\gamma)^{1+1/\gamma}} .
\]
The minimizing ratio is $k_H^-/k_L^-$ clipped to the enclosed range. Substitution gives $P\ge \xi^{1+1/\gamma}P_*$. For $\xi<1$,
$b'=0$ and $0\le Z\le10^{-4}$. Since $P_*\le2$ by $l\le1.5$ and $k\le1/4$,
$P_* (1-\xi^{1+1/\gamma}) Z\le c(1-\xi)/\gamma$. Thus slack pays for replacing $P$ by $P_*$. In the lowest low-state bin the test
with successors at zero gives a ratio below $.998$, forcing $b'=0$. The trial ratio stays below one since
\[
 .998(1+10^{-8})[(1+10^{-4}/.79)/(1-10^{-4}/.79)]^\gamma<1 .
\]
There $Z=0$. In this test one can evaluate the successor at zero before proving the corner, since doing so only increases the Euler
ratio.

\paragraph{Finite inequalities.}
On each bin and label find a charge $b_c$ making
\begin{equation}\label{g2:eq:local}
\begin{aligned}
 &w(\beta rX-UZ)(rX-Z+Mv)+\beta c(e_v-e c^\gamma/H)vX/\gamma\\
 &\qquad+UP_* Z^2-R^2 k X^2+b_c v^2/(HW)\ \ge0
\end{aligned}
\end{equation}
for all $X,Z,v$, restricting $Z=0$ as above. Check both endpoints of $w$ by affinity. Method A (\prog{radial_a.py}) eliminates $Z$,
then for the remaining $C X^2+E vX+Fv^2$ before charging requires $C>0$ and $b_c\ge HW(E^2/(4C)-F)$. Method B
(\prog{radial_b.py}) substitutes $Z=z+d r X$ with $d$ near $w(\beta+U)/(2U(w+P_*))$. For coefficients $A,B,C,L,E$ on
$z^2,zX,X^2,zv,Xv$ require $A>0$, $J_*=4AC-B^2>0$ and $J_* b_c/(HW)\ge CL^2+AE^2-BLE$. Append $z^2$ if $Z=0$. Both take the worse
endpoint within each bin. As redundant checks, writing $b_l$ for the bin's left edge and $j=(b_l-16)_+$, the programs also verify
strict feasibility with charges $.18+.027 b_l+.10j^2$ at two and $.19+.029b_l+.05j^2$ at three, adding $.03$ to the latter on the
lowest low-state bin. The actual mean bounds in Table~\ref{g2:tab:mean} use the smaller charges obtained directly from the
quadratic tests.

\begin{table}[ht]
\centering
\caption{Mean charges near the stationary path. The constant $B_c$ of Theorem~\ref{g2:thm} is the larger of the two mean charges,
and $B_0$ is the bound at date zero.}\label{g2:tab:mean}

\smallskip\small
\begin{tabular}{cccc}
\toprule
$\gamma$&A, mean charge at most&B, mean charge at most&Both, date-zero bound\\
\midrule
2&$.24408805$&$.24688180$&$13.88148673$\\
3&$.29163231$&$.30142839$&$20.34032090$\\
\bottomrule
\end{tabular}
\end{table}

For the normalized residual $F_t=1+v_t-\E a_t/S$, $\E X=S(v_t-F_t)$ and $\beta e S=.3456$. Lemma~\ref{g2:lem:sum} now implies
\begin{equation}\label{g2:eq:sphere}
 .3456\sum_{t\ge1}v_t F_t\ \ge\
 (.3456-B_c)\sum_{t\ge1}v_t^2-B_0(s-1)^2 .
\end{equation}
On the sphere of radius $D$ this is nonnegative. In any finite dimension, a continuous residual with no zero would make $-DF/\|F\|$
a self-map of the ball. Its Brouwer fixed point contradicts the sign. For each finite-dimensional problem, all later deviations were
set to zero. Let dimension grow. A diagonal subsequence converges coordinatewise with the same norm bound, and continuity gives
clearing on every date. Date zero clears by construction. Call this path the reference.

\subsection{Capital bounds for any rival}\label{g2:corridor}
Temporarily change units. For either curvature $\gamma$, take $s\in[.861,1.18]$ multiplying stationary incoming assets. Define $K_R$
by a pretax marginal product of $73/600$, making $\beta r(1)=1$. Use its wage and $z=K/K_R$, $B=675/146$, $m=73/600$,
$r(z)=.92+m z^{-.64}$, $w(z)=z^{.36}$, $F(z)=.92z+(m/.36)w(z)$, $g=(\beta r)^{1/\gamma}$. The stationary prices in Paper~2 imply
$\sigma=K_*/K_R\in[L,U]$, with $[L,U]=[1.034,1.036]$ or $[1.057,1.059]$ respectively. Thus $.89<z_0=s\sigma<1.25$. At every date
\begin{equation}\label{g2:eq:corridor}
\begin{gathered}
 .89\le z<Z_f,\qquad z'\ge 1+h(z-1),\\
 (Z_f,h_{z<1},h_{z\ge1})=(1.27,.94,.920)\text{ or }(1.42,.95,.935).
\end{gathered}
\end{equation}
Here $K_*$ denotes the physical stationary stock. For the certified interval $z_0>1$, so $z_t\ge1$ forever. The wider range of $s$
covers the full productivity range $[.90,1.10]$ for these capital checks only. These checks are in \prog{corridor.cpp} and in the
separately written verifier \prog{corridor_b.py}.

\paragraph{Tangents.}
Capital is bounded above by resources. At date zero a household can save a small fixed positive amount and maintain it forever. At
low stocks returns exceed two, and away from zero wages cover depreciation of a sufficiently small holding. Thus utility is finite
and two-date variations give the Euler inequality. Jensen gives $C'\ge g(z')C$ for aggregate consumption $C=F(z)-z'$. If
$z'<\min(1,z)$, then $C'>C>F(z')-z'$, forcing $z''<z'$ and hence geometric consumption growth, impossible. Therefore
$z'\ge\min(1,z)$. For the upper side use the cap and slope pairs $(Z,h)$
\[
(5,.900),(2,.913),(1.4,.917),(1.28,.920)
\]
or
\[
(5,.921),(3,.925),(2,.930),(1.6,.933),(1.46,.935).
\]
Set $T(z)=1+h(\min(z,Z)-1)$, $D=F-T$ and $Q=g(T)D-D(T)$. On each cell of length $.001$ from one to $Z$ check $Q(l)\ge0$ and
$Q(l)+.001\inf Q'>0$, bounding
\[
Q'=g(T)(r-h)-h(r(T)-h)-.074752h T^{-1.64}D/(\gamma g(T)^{\gamma-1})
\]
factorwise from below. Here $l$ is the left endpoint, $Q(1)=0$, $D$ increases and $Q$ increases beyond the cap. Also
$g(T(Z))+r(T(Z))-h>1$. Below one use the indicated lower-side slope instead, checking $Q'<0$ by upper endpoint bounds on the same
mesh from $.89$ to one. Thus $Q\ge0$ there too. If $e=T(z)-z'>0$, aggregate consumption is $D(z)+e$, and the next excess is at least
$[g(T(z))+r(T(z))-h]e$ by Euler--Jensen. There is no crossing to handle since on the lower side $z'<T(z)<1$, and on the upper side
$z'\ge1$. The growth factor exceeds one uniformly, contradicting bounded resources. This proves each tangent. The cap of five
follows by the 25-step test of Paper~2, Section~20.2, from $4.7$ with the corresponding slope. The program checks $F(4.7)-.8/B<5$,
$F(5)-1/B<5$ and $L_0>1$ for $z_0^*=4.7$, $z_{j+1}^*=T(z_j^*)$, $L_{25}=.8$, $L_j=\min(.8w(z_j^*),L_{j+1}/g(z^*_{j+1}))$. These
consumption floors apply on the upper side since subsequent stocks stay above one. From below one $F(1)<5$ suffices.

\paragraph{Predecessor test.}
For a known ceiling $Z$ use any lower cash slope $p\le\max(0,1-g(Z)/r(Z))$ as in Paper~2. Let $q$ be a coupled lower asset, $b$ true
assets, and $c_i$ a lower rule for current consumption under the given future stock lower bounds. For current $z\le v$, the test at
target $y$ is
\begin{equation}\label{g2:eq:pred}
BF(v)-\E c_i(r(v)q+w(v)\ell_i)-p\,r(v)(Bv-\E q)<By.
\end{equation}
This forces $z'<y$. Indeed, raise current wages to $w(v)$, and bound the saving increment from $r(v)q$ to $r(z)b$ by $1-p$ times
their nonnegative difference. Then use $r(z)z\le r(v)v$. This step works even below one.

All forecast stocks are at least one. Append 175 iterates of the applicable tangent to $y$, starting with terminal consumption $.8$.
Use the conditional power mean of order $-\gamma$ divided by $g$ for the Euler threshold. At savings $a=0,.02,\ldots,3.68$, a lower
threshold $d$ gives a lower consumption point $(a+d,d)$ in cash. Join with chords including the origin, extending at slope $p$.
Evaluate at lower cash and iterate backwards, prepending each forced predecessor to the forecast. Cash
$M_i(a,z)=r(z)a+w(z)\ell_i$ increases for $z\ge1$ on this grid since $a<B\ell_i$.

\paragraph{Wealth.}
On the $.002$ grid through $3.68$, upper cash is $M_i(a,Z)$ throughout the corridor. Indeed the only possible interior critical point
is a minimum and the code checks $M_L(3.68,.89)<M_L(3.68,1.27)$, the binding endpoint comparison. Iterate 300 dates from consume-all
upper consumption. From successor bounds compute upper thresholds plus savings $D_j$ with running maxima. At upper cash $M$ the saving
lower bound is the largest passed grid saving, or zero, also maximized with $a_j-(1-p)(D_j-M)$ for the first unpassed point if any.
Subtract from $M$ for upper consumption. This is valid at actual cash by monotonicity. At a forced lower stock and lower grid asset
use the largest passed grid saving at lower cash, or zero.

For dates before zero use a stationary prehistory scaled by $.86$. In the preceding calculation use ceiling $U$, lower stock $L$,
incoming assets $\min(q/.86,3.68)$, then multiply the lower saving by $.86$ and round down. This synthetic process enters below the
initial draw. At each step minimize the two lower saving maps so the bound holds without knowing the calendar date. Initialize at zero
with invariant labor probabilities. Propagate by the Markov matrix, rounding positive-asset masses down and assigning remainders to
zero within state.

\paragraph{Certificate.}
A block in \prog{corridor.witness} records curvature, known ceiling, target, tangent slope and row count. Each row records a length and
bounds $v_1,\ldots,v_n$ on successively earlier stocks conditional on the target being reached. Each bound applies if its date is
nonnegative. Put $v_0=y$. At index $i$ retain an earlier bound or check the strict test with target $v_{i-1}$ and current cap $v_i$.
Form the lower wealth law from the preceding row's earliest bound through index $i+1$, or use zero assets for an empty history.
Conditional on index $i$ existing, nonnegative dates in that history satisfy the earlier bounds, while negative dates use the
stationary prehistory. Each final row has all entries above $1.25$ and ends with $Z$. Thus either the initial stock would exceed $1.25$
or some stock would exceed $Z$. Successive blocks prove the ceilings. Stock entries use units $10^{-9}$, slopes $10^{-3}$. The primary
program rounds outward on a $10^{-9}$ lattice with mass quantum $10^{-15}$. Integer power comparisons with directed bounds verify root
proposals. Secants only select test points.

The second program factors $Q$ by $z-1$. Above one it verifies
\[
 (1-h)(\bar r-h)\sum_{j=0}^{\gamma-1} g(T)^j
 \ge \beta m h\,\frac{1-T^{-.64}}{T-1}D(z)
\]
with $\bar r$ the average return between $z$ and $T$, using the midpoint lower bound by convexity. Below one it reverses the test and
uses the maximum return. It minimizes the upper consumption estimate across the upper threshold knots, propagates probabilities exactly
and uses directed integers with denominator $2500\cdot2^{40}$.

\subsection{Comparing any equilibrium with the reference}\label{g2:rival}
Return to stationary wage units. \emph{From here on} $b,c$ are the moving reference choices and $a,u$ those of the rival. Keep $X,Z,y$ as
differences. Let $x,\tilde x$ be their stocks divided by $S$, $R,r$ their returns, and
\[
 v=\tilde x-x,\quad e=(R-r)/v,\quad f=(\tilde x^{.36}-x^{.36})/v,\quad M=f\ell_i-eb.
\]
Then $X_0=0$, $\E X=Sv$, $y=rX-Z+Mv$. Both stocks start at $s$. The conversion $\sigma^{16}=[(73/600)/(R_*-.92)]^{25}$ yields
$.965\le\tilde x\le1.24$ at two, and $.944+10^{-6}\le\tilde x\le1.343-10^{-6}$ at three. For $|x-1|\le10^{-6}$ the grid at two
partitions $\tilde x-1$ with $v$ widened by $10^{-6}$, the grid at three partitions $v$ itself. Enclose secants first at reference one,
then widen both by $10^{-6}$, also widening the shifted rival return at three. First and second price derivatives have absolute value
below one above .94. This covers each pair of reference and rival on every date, as checked separately in \prog{coverage.py}. Any two
rivals must each coincide with this same reference.

Use stationary bins along the coupled histories. Widen incoming assets, consumption and each conditional next consumption by $10^{-4}$
and net saving by $2\cdot10^{-4}$, by Sections~\ref{g2:trial} and~\ref{g2:clearing}. This is why the stationary weights remain valid. No
assertion that the reference law is stationary is needed.

Write $\lambda=c^{-\gamma}$, $\mu=u^{-\gamma}$, $D_c=\lambda-\beta R'\E_t\lambda'$, $D_u=\mu-\beta r'\E_t\mu'$,
$\mathcal L=(D_c-D_u)Z\ge0$. Define
\[
\begin{gathered}
 A_j=\lambda^{j/\gamma}\mu^{(\gamma+1-j)/\gamma},\quad
 W=\sum_{j=1}^{\gamma}A_j,\quad \omega_j=A_j/W,\\
 T_j=R(\beta R)^{1/\gamma}(r/R)^{(\gamma+1-j)/\gamma}.
\end{gathered}
\]
Then $\lambda-\mu=Wy$. Use $H=(1+mb)^\gamma$, $U=H'/H$, $V=1-\tau c^\gamma/H$, and weights $\pi_0=1,\ \pi_t h_t=\beta\pi_{t-1}$. At two
take $(m,k,\tau,h)=(.041,.007,.96,1)$, at three $(.037,.0064,.843,1.0024)$, with the alternative check using $h=.999$ on bins with upper
deviation strictly below .065. Choose one bin per date.

For $p=P_{iL}$, $l=c'_H/c'_L$, $J=u'_H/u'_L$, the conditional expectation of $A_j(\beta R'\lambda',\beta r'\mu')$ equals
$A_j(\lambda-D_c,\mu-D_u)$ times
\[
 P_j(l,J)=\frac{1-p+p l^j J^{\gamma+1-j}}
 {(1-p+p l^\gamma)^{j/\gamma}(1-p+p J^\gamma)^{(\gamma+1-j)/\gamma}} .
\]
At two take lower coefficients $P_1=(1-p+p l)/\sqrt{1-p+p l^2}$ by positive covariance and $P_2=\min(1,P_2(l,1.5))$ since the derivative
in $J$ has sign $l^2-J$. At three Paper~2, Section~20.7, gives $1\le l,J\le1.38$ on $1\le z\le1.42$ under the stock bounds there. These
apply to both paths by Section~\ref{g2:corridor} and the one-step upper increment $.06$ from the lower consumption intercepts in that
section of Paper~2, which uses only the corridor and clearing. Use $P=\min_{J=1,1.38}\sum\omega_j P_j(l,J)$, minimizing each coefficient
in $l$ at the bin endpoints. This is valid by separate concavity in the normalized low/high probability factors, equivalently in
$(1-p+p J^\gamma)^{-1}$ and its counterpart for $l$. At two use $P=\sum\omega_j P_j$ with the lower coefficients just given.

\paragraph{Slack bound.}
Replacing conditional means by current marginals costs at most $a_*(W-W_0)$ with $W_0=W(\lambda-D_c,\mu-D_u)$ and $a_*=1,1.04$. At two
the lower coefficients are at most one. At three H\"older bounds the exact coefficients by the larger of
$(1-p+p l^4)/(1-p+p l^3)^{4/3}$ and its counterpart for $J$, increasing up to 1.38 and below 1.04 there for each row.

On $z\ge1$, the floor propagates from terminal cash since $\beta r\le1$. Combining it with the minimum slope at zero incoming assets,
then using the budget, gives consumption at least $c_0+p_0 r a$ and $c_0+p_0 a'/(1-p_0)$ on either path, with
$(c_0,p_0)=(.7,.02),(.783,.024)$, using the appropriate return. Indeed returns are at most $1/\beta$, at least 1 and 1.017 respectively,
so the floors propagate by the threshold rule. At $Z>0$ only $D_c$ can be positive, forcing $b'=0$ if so. Write
$d=(\lambda-D_c)^{-1/\gamma}$. Concavity in the first marginal gives
\[
 Z(W-W_0)/D_c\le (Z/u)\sum_{j=1}^{\gamma}(j/\gamma)(d/u)^{\gamma-j}.
\]
At $Z<0$ interchange the paths and use $-Z$. At two $d\le1.5/\sqrt{.96}$ in either direction from next cash at zero, so the bound is below
$49(1+1.5/(1.4\sqrt{.96}))<110$. At three $d\le1.201/.96^{1/3}$ for reference slack and $d\le1.2(1.343)^{.36}/.96^{1/3}$ for rival slack.
The denominators are at least .783 and .7999 respectively by the reference proximity and stationary floor .8. Both ratios are below 1.7.
Thus $a_*k Z^2(W-W_0)\le(1-\rho)\mathcal L$ with $\rho=0,.14$, since $1.04(.0064)(1+2(1.7)/3+1.7^2/3)/.024<.86$.

\begin{lemma}[Comparison]\label{g2:lem:comp}
With $T=\sum\omega_jT_j$ put
\[
 I=H\{W[(hrX-UZ)y+k(UPZ^2-hTX^2)]+he v\lambda X\}+\rho H'\mathcal L .
\]
Then $\sum_t\pi_t\E I_t\le0$.
\end{lemma}

\begin{proof}
Multiply the conditional lower bound by $kH'Z^2$ and subtract $H'\mathcal L$. Expand the slacks and shift, using
$R\lambda-r\mu=rWy+ev\lambda$ and $X_0=0$. This yields the assertion by the slack bound. Shifts converge absolutely since
$a'\le (1-p_0)a/\beta+1.5$, the mean is bounded, $1-p_0<h$, the reference is bounded and consumption has a positive floor.
\end{proof}

\subsection{Finite comparison tests}\label{g2:finite}
Extract $he\tau vX$ from $I$. For $v\ne0$ put $z=y/v$, $Q=X/v$. Before the reserved slack, divide the remainder by $HWv^2$. At two it is a
weighted sum of quadratics
\[
 Az^2+BzQ+CQ^2+Dz+EQ+F
\]
with $L=kUP_j$ and
\[
\begin{gathered}
 A=U+L,\quad B=r(h-U-2L)+heVvj/2,\quad C=Lr^2-khT_j,\\
 D=-(U+2L)M,\quad E=2LrM+hecV/2,\quad F=LM^2 .
\end{gathered}
\]
This uses $\lambda/W=c/2+y\sum\omega_j j/2$. For $v>0$ optionally subtract a nonnegative multiple of $Q+b/v$ by feasibility. Require $C>0$,
eliminate $Q$ to get $az^2+dz+f_0$ with $a>0$. Since $1/W\ge c^3(1+\sigma_0 z)/2$ by convexity in $u/c$, $\sigma_0=3v/(2c)$, a sufficient
charge is $2Ht/(c^3he\tau S)$ with
\[
 d_0=d^2-4af_0,\quad b_0=4a-2d\sigma_0,\qquad
 t=\frac{2d_0}{b_0+\sqrt{b_0^2-4\sigma_0^2d_0}} .
\]
Use zero for $d_0\le0$, otherwise require $b_0>0$ and positive radicand. This makes the discriminant after adding $t(1+\sigma_0 z)$
nonpositive. The second program, \prog{g2b.py}, clears $4C$ before this step.

At three write $d=u/c$, $N=1+d+d^2$, $\eta=\min(1,1/d)$, $\omega_j=d^{j-1}/N$. Use coordinates $(\eta z,\eta Q)$ and multiply the quadratic
by $\eta^2$. With $L=kUP$ the coefficients are
\[
\begin{gathered}
 A=U+L,\quad B=r(h-U-2L),\quad C=Lr^2-khT,\quad D=-(U+2L)M\eta,\\
 E=2LrM\eta+G,\quad G=hecV\eta d^3/N,\quad F=LM^2\eta^2 .
\end{gathered}
\]
On the first low-state stationary bin $b_{\rm stat}\le.001$, the widened zero-saving test gives $D_c>.09$ and $Z\ge0$. Method A
(\prog{g3a.py} with \prog{g3a.cpp}) adds $-he(Hc^{-3}-\tau)vZ/r$ before rescaling. This costs at most $.006Z<.14(.09)Z$ for $Z>0$, since
$0<Hc^{-3}-\tau<1.2$ there and for negative $v$, $|v|\le.056$, $e<.08$ by the extreme secant. Method B (\prog{g3b.py} with
\prog{g3b.cpp}) instead uses $\lambda/W=c/3+y(1+2d+3d^2)/(3N)$, replacing $G$ by $hecV\eta/3$ and adding $heVv(1+2d+3d^2)/(3N)$ to $B$.

Subdivide $d$ below one and its reciprocal above one, covering $[1/8,1]$ and $[0,1]$ since $u\ge.783$, $c<6$. Paper~2, Section~20.7, gives
the lower lines $u\ge\min(A_i+B_i a,C_i+.025a)$ with Ramsey intercepts $(.8,.99),(.974,1.035)$ and slopes $B_i=.044,.0311$. Multiply
intercepts by at least $.944^{.36}$ for stationary units. Method A rounds down to $(.783,.969),(.954,1.008)$, B to
$(.783,.969),(.953,1.012)$. Hence
\[
 -b\le X\le \max((u-A_i)/B_i,(u-C_i)/.025)-b .
\]
A also uses $a\ge(u-\ell_i(1+10^{-6}+fv))/r$. These inequalities and $y=c(d-1)$ bound the two coordinates on sign rectangles. In each
orthant bound coefficients below for absolute coordinates. Test edges by endpoints and any interior vertex, and evaluate the interior
stationary point if the Hessian is positive definite and the point is inside. A singular minimum extends to an edge. Require positive
definiteness for unbounded rectangles. Charge the negative part of the minimum times $HW/(\eta^2 he\tau S)$, requiring zero loss at the
reciprocal endpoint zero. At either curvature the positive pivots in bins meeting $v=0$ suffice there for the homogeneous form.

Thus if $b_*$ bounds the resulting charge then $I\ge he\tau(vX-S b_* v^2)$. Average over stationary history bins. At two maximize over all
price intervals before averaging. At three take the maximum after averaging, since each date has one common price pair.
Table~\ref{g2:tab:share} gives the result.

\begin{table}[ht]
\centering
\caption{Mean charge in the comparison with an arbitrary rival, as a share of the clearing term. A share below one leaves no room for a
second path.}\label{g2:tab:share}

\smallskip\small
\begin{tabular}{cccc}
\toprule
$\gamma$&A, upper share&B, upper share&Price intervals of A and B\\
\midrule
2&$.782070$&$.862025$&55 and 55\\
3&$.946956$&$.964444$&41 and 50\\
\bottomrule
\end{tabular}
\end{table}

Each mean is strictly below one. Since $\E X=Sv$, Lemma~\ref{g2:lem:comp} forces $v=0$ on every date. Strict concavity gives identical
household choices. This completes the proof of Theorem~\ref{g2:thm}, given the arithmetic of the next subsection.\qed

\subsection{Arithmetic and stationary integration}\label{g2:arithmetic}
The wealth grids for the final comparison have steps .05 up to 30 and .20 thereafter at two. Method A at three inserts .001, then uses
steps .05 up to 20, .20 up to 40 and 1 thereafter. Method B uses .04 up to 15, .08 up to 30 and .20 thereafter. Use a shorter final step
as needed. The stock grids are recorded in \prog{g2a.txt}, \prog{g2b.txt}, \prog{g3a.txt} and \prog{g3b.txt} in
\prog{outputs/tax_and_curvature/}, in thousandths.

The inputs are the endpoint consumption brackets and tail witnesses of Paper~2, Section~20. Use the lower-return lower saving map and
upper-return upper saving map, with the common-unit scaling of Paper~2, Sections~20.4 and~20.5, at three (scale between 1 and 1.00009).
Net saving decreases by the cash slope, so endpoint interpolation bounds consumption and net saving throughout a bin. For joint tails above
grid knots take preimages under these increasing maps, rounding the threshold down for upper tails and up for lower tails. The programs
check the two strict inequalities per knot comparing proposed tails with their propagated values, using the two Markov rows. These are the
stationary comparisons of Paper~2. Equivalently, at a positive maximum violation propagation would bound the violation strictly below that
maximum. Use $1/2$ below zero and zero at the top. Integrate step costs either by matching conditional quantiles of the two bounding laws
and taking the largest intervening bin cost, or by adding each signed cost jump times the upper weak tail for positive jumps and the lower
for negative ones.

The programs \prog{radial_a.py}, \prog{radial_b.py}, \prog{g2a.py} and \prog{g2b.py} use directed integers at $10^{-14}$ with exact rational
totals. The pair \prog{g3a.py}, \prog{g3a.cpp} transfers to $10^{-10}$ integers with signed overflow traps. The pair \prog{g3b.py},
\prog{g3b.cpp} uses separate endpoint interpolation, binomial secants, Bernstein bounds on weighted means and binary64 intervals widened
at every operation by $10^{-13}|x|+10^{-17}$ with contraction disabled. The two programs \prog{margin_a.py} and \prog{margin_b.py} bracket all
endpoint radicals by integer powers. The largest interval for this test solves the two binding constraints from
Sections~\ref{g2:trial} and~\ref{g2:clearing}. Outside it the margin $(.3456-B_c)D^2-B_0(s-1)^2$, which these programs also print, is only a
diagnostic. The proximity bounds used to derive the inequality need not hold there.

\section{Productivity changes of up to ten percent at risk aversion two}\label{ra2:sec}
At risk aversion two we treat productivity changes of ordinary size. Section~\ref{g2:sec} covers a few parts in a billion
at this value of risk aversion. Here we follow the direction of the change date by date, and we obtain every change between a
fall and a rise of ten percent.

\begin{theorem}[A permanent productivity change at risk aversion two; computer-assisted]\label{ra2:thm}
In the annual two-state benchmark with relative risk aversion two and no tax, start from the stationary joint distribution before
the change. For every permanent, unanticipated productivity multiplier $A\in[.90,1.10]$ there is exactly one perfect-foresight
equilibrium path, up to null histories. Capital converges to the new stationary stock, and the joint distribution of assets and
earnings converges to its new stationary distribution in first Wasserstein distance.
\end{theorem}

\noindent The interval contains both endpoints. In excluding a second path we do not assume that it converges or stays close to the constructed one; the bounds that any equilibrium path must satisfy are derived below.

\paragraph{Limits.}
The theorem is for one calibration, the two-state annual benchmark with its exact parameters, and for relative risk aversion
exactly two. It implies nothing for values between one and two or above two. The change of productivity is permanent and nobody
expected it. The economy starts from the stationary distribution before the change; other initial distributions and temporary or
announced changes are not treated. We prove convergence without a rate. The interval $[.90,1.10]$ is what we certified and not a
boundary found in the economy: the theorem says nothing about larger changes.

\paragraph{Notation in this section.}
The unit is the stationary wage of the destination economy, except in Section~\ref{ra2:corridor}, which uses units of the wage at
$K_R$, the stock with gross return $1/\beta$. In Section~\ref{ra2:center}, $b$ and $C$ are assets and consumption at trial prices
or at stationary prices. In Section~\ref{ra2:clearing}, $(b,c)$ belong to the trial path on the line and $X,Z,y,v$ are derivatives
along the line. In Section~\ref{ra2:rival}, $(b,c)$ belong to the constructed path (``the reference'') and $(a,u)$ to an arbitrary
rival, and $X,Z,y,v$ are differences between the two. The letter $A$ is the productivity multiplier up to
Section~\ref{ra2:clearing}; $A_0$ is a derivative at date zero, and in Section~\ref{ra2:rival} $A$ is a polynomial coefficient and
$A_j$ a product of powers of marginal utilities. The letter $B$ is the cost at date zero in Section~\ref{ra2:clearing} and
$K_R/w(K_R)$ in Section~\ref{ra2:corridor}. The letter $K$ is a table of coefficients in Section~\ref{ra2:clearing}. The band
endpoints $l_t,u_t$ are not the earnings $\ell_i$. A ``band'' is a range of initial scales together with the bounds on prices that
we use for it.

\medskip\noindent The proof checks $A=1.05$ separately, then covers both signs through five and ten percent. A trial is a proposed
sequence of prices. We find a clearing path near a trial, then exclude every rival, even outside the price bands. The analytic
steps below establish the implications of explicitly stated finite inequalities. All numerical certificates are computer-assisted:
each is checked by two separately written programs, ``the first program'' and ``the second program'', which
Table~\ref{ra2:tab:programs} lists at the end of the section. The proof of Theorem~\ref{ra2:thm} takes the rest of this section.

\subsection{Households and units}\label{ra2:model}
Use $\beta=.96$, production $A K^{.36}$ at unit labor, depreciation $.08$, no aggregate uncertainty, labor
$\ell_L=.8,\ell_H=1.2$ and $P_{ii}=.9$. Households choose nonnegative savings and positive consumption to maximize expected
discounted CRRA utility. Capital equals mean incoming assets. Invariant labor masses are halves. Couple households with the same
initial draw and the same labor draws throughout.

We use the stationary inputs of Paper~2, Section~20. For $\gamma=2$ the stationary gross return $R_*$ lies in $(1.03900,1.03902)$,
and stationary assets are bounded by 110 (Paper~2, Proposition~4 in Section~20.1). In destination stationary wage units, at stock
$x$ times the destination steady stock $S$,
\[
 S=.5625/(R_*-.92),\quad r(x)=.92+(R_*-.92)x^{-.64},\quad Y_i(x)=\ell_i x^{.36}.
\]
Scaling goods and assets by $A^{25/16}$ preserves optimality and clearing (Proposition~\ref{prop:scale}). Thus the initial assets
are $s b_0$ for stationary assets $b_0$ and $s=A^{-25/16}$. Stationary saving at fixed wealth is nondecreasing in the return
throughout this bracket. Paper~2 proves this inside the \emph{proof} of its Theorem~17 (Section~19.1, stationary uniqueness for
risk aversion from 1 to $2.5$), in the step headed ``Return comparison''; the statement of that theorem does not contain it.

At cash $M$ the threshold for saving $a$ is
\[
 d_i(a)=\left[\beta r'\sum_jP_{ij}C'_j(r'a+Y'_j)^{-\gamma}\right]^{-1/\gamma}.
\]
Save zero if $M\le d_i(0)$ and otherwise solve $a+d_i(a)=M$. The power mean is increasing, concave and homogeneous. Backward
induction from consuming all gives increasing concave cash consumption $C_i$ and nondecreasing saving. Indeed after the corner the
graph is $(a+d_i(a),d_i(a))$. A lower cash slope $p=\max(0,1-(\beta/r_{\min}^{\gamma-1})^{1/\gamma})$ propagates since
superadditivity gives threshold slope at least $p/(1-p)$. Ordered rows give higher consumption in the high state at common assets.
Comparison with deterministic all-low and all-high incomes bounds the ratio by 1.5 by homogeneity and monotonicity in wealth.

On compact positive price ranges finite plans converge to the unique optimum continuously in cash and prices in the product
topology. Utility is bounded above by zero and consuming future income gives a uniform discounted lower tail bound. Truncated
values converge uniformly, finite-date cash is bounded on bounded initial sets, and strict concavity identifies the initial choice
by compact maximization. Euler conditions and slopes pass to the limit. Finite-date means are continuous by dominated convergence.

\subsection{Dated bounds for arbitrary trials}\label{ra2:dated}
Use $R\in[1.039011022,1.039011024]$ by the separate stationary checks in Section~\ref{ra2:center}. The rows of
Table~\ref{ra2:tab:bands} give the admissible initial scales, minimum cash slopes and price envelopes. With $h=\min(t,96)$, set
\[
 l_t=1-.0018-a(.93)^h,\qquad u_t=1+.0018+d(.93)^h.
\]
Round these endpoints outward to billionths. Require $x_t\in[l_t,u_t]$ and $x_0=s$. For the scaled initial law these imply
$0\le b_t\le160$ and the joint tail bounds described below. No clearing is assumed.

\begin{table}[ht]
\centering
\caption{The four bands. A productivity gain makes $s$ smaller than one.}\label{ra2:tab:bands}

\smallskip\small
\begin{tabular}{@{}clrrr@{}}
\toprule
Band&$s$&$a$&$d$&$p$ before date 64\\
\midrule
1&$[.924,1]$&$.076$&$0$&$.038$\\
2&$[1,1.085]$&$0$&$.085$&$.035$\\
3&$[.861,.924]$&$.139$&$0$&$.038$\\
4&$[1.084,1.180]$&$0$&$.180$&$.032$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Thresholds.}
Let $a$ denote saving, $M_i(a,x)=ra+Y_i$, $C_i(m)$ consumption at cash $m$, $g=\sqrt{.96r}$, and $H_i$ the conditional mean of
order $-2$. The threshold for saving $a$ at date $t$ is
\[
 D_{it}(a)=H_i((C_{j,t+1}(M_j(a,x_{t+1})))_j)/g(x_{t+1}).
\]
Saving $a>0$ solves $m=a+D_{it}(a)$, with zero saving at or below $D_{it}(0)$. Cash consumption is increasing and concave with
lower slope $p$ in the table, increasing to $.038$ from date 64. Indeed $(1-p)^2 r\ge.96$ throughout, so the common-shift
inequality for the power mean propagates that slope from consume-all by backward induction. Hence saving has slopes in $[0,1-p]$.

Use the grid $a_n=.005n$ through 160. At lower threshold bounds $d^-_n$, the points $(a_n+d_n^-,d_n^-)$ lie weakly below the cash
consumption graph. Join them and the origin by chords and extend beyond the last knot at slope $p$ to form $C^-$. At upper bounds
$d^+_n$, cash $K_n=a_n+d_n^+$ permits saving at least $a_n$. At $m$ a lower saving bound is the maximum of zero, the last passed
grid saving and $a_n-(1-p)(K_n-m)$ at the lowest unpassed knot. Omit absent terms. Subtraction from $m$ gives $C^+$. Both
constructions use increasing knot cash levels. Running maxima of threshold bounds are valid by monotonicity.

For a backward step use the next endpoints $x_k$ with width $D_x=u-l$ and the slope at the successor date. Superscripts on
$M_{jk}$ and $g_k$ use the respective endpoints of $R$. Put $m_{jk}^-=M_{jk}^--.60D_x^2$, $m_{jk}^+=M_{jk}^+$ and
$m_j=\max_k m_{jk}^+$. At each savings knot take
\[
 d_i^- =\min_k H_i\left(\left(\frac{C_j^-(m^-_{jk})}{g_k^++ .002D_x^2}\right)_j\right),
\qquad
 d_i^+=H_i\left(\left(\max_k
 \frac{C_j^+(m_j)-p(m_j-m^+_{jk})}{g_k^-}\right)_j\right).
\]
Indeed $u=x^{-.64}\ge.8$ has range length at most $.64 D_x/.85^2$. Cash is affine in $u$ plus $\ell_j u^{-9/16}$. Its second
derivative is between zero and $1.2(9/16)(25/16)/.8^3$. The concave $g$ has absolute second derivative at most
$(.96\cdot.11902)^2/(4\cdot.99^3)$. Multiplication by squared length divided by eight gives the two chord allowances. Thus cash
dominates interpolation of $m^-_{jk}$ and $g$ is bounded above by interpolation of the padded upper values. Concavity of
consumption and of $H_i$ and homogeneity give the lower formula by comparing interpolated numerator and denominator. For the upper
formula use the opposite chords and $C_j(M_j)\le C_j^+(m_j)-p(m_j-M_j)$, then maximize each component ratio at an endpoint.

Initialize thresholds by zero and 200, valid by next cash and $g>.99$. Take 500 backward steps on the frozen band at 96, then 96
individual steps. Separately take 500 steps at stationary prices with slope $.038$. These are finite bounds on infinite-horizon
policies. Pool thresholds by pointwise minima and maxima from each epoch start $0,4,8,16,32,64$ through the next start inclusive,
ending at 96. The last two tables cover all later dates from 64 and 96, respectively.

\paragraph{Laws.}
Use the grid $b_j=.001j$ through 160. At each grid asset take lower cash $\min_k m_{ik}^-$ and upper cash $m_i$, now using the
current band. At lower cash subtract $C^+$, and at upper cash subtract $C^-$. Round the resulting savings down and up to grid
points after widening by $10^{-8}$ and truncating below at zero. For stationary comparisons both maps may be capped at 110 by the
supplied stationary support. For each map and state let $J_i(j)$ denote the least index at which the new grid saving reaches
$b_j$, with an extra index of tail mass zero if none does. From joint weak tails $q_i(j)=\Pr(b\ge b_j,i)$ of the comparison law
update
\[
 q'_k(j)=\sum_i P_{ik}q_i(J_i(j)).
\]
Round down for lower tails and up for upper tails. This propagates the ordering by coupling ordered assets conditional on labor,
using monotonicity of actual saving and shared labor transitions. The upper calculation checks that assets capable of exceeding 160
have zero incoming mass.

Start stationary lower and upper laws at zero and 110 with labor probabilities one half. Use 2,300 iterations, valid by
invariance. For a band $[s_-,s_+]$ read initial tails at indices $\lceil j/s_-\rceil$ and $1+\lfloor(j-1)/s_+\rfloor$ respectively
for $j>0$. At zero keep mass one half. This rounds upper scaled assets up. Push forward for 96 dates with individual bounds. Pool
joint tails by minima and maxima over each epoch excluding its right endpoint.

For dates from 96 onward start comparisons at zero and 160. Improve them 2,300 times by applying the frozen map and taking minima
of lower and maxima of upper tails with the original bounds at date 96. Each pass covers all dates from 96 by separating the first
date and its successors. The upper endpoint check justifies the initial invariant support bound. Merge this tail with the epoch
starting at 64. Retain every tenth index. For increasing payoffs use upper masses given by differences of successive upper tails on
the retained grid, evaluating at the right endpoint of each interval. For decreasing payoffs use lower masses at left endpoints.
This follows by rounding actual holdings down to the retained grid and comparing weak tails. Both programs check that the last upper
tails vanish.

\subsection{Measuring the error of a center}\label{ra2:center}
\begin{lemma}[Error of a center; computer-assisted]\label{ra2:lem:center}
Use the four rows of \prog{example.txt} in order $A=1.05,.95,1.10,.90$. Set $x_0=s=A^{-25/16}$ exactly. Check $s$ is within
$10^{-12}$ of the recorded value by raising to integer powers. For $1\le t<900$ take $x_t$ equal to one plus entry $t$ counting
from zero in units of $10^{-12}$, then one forever. Also use all 993 rows of \prog{mesh.txt} and 992 of \prog{mid.txt}, with the
same convention except the initial entry also specifies an exact deviation. At trial prices let $b_t$ denote optimal assets
starting with the scaled stationary law. Then
\[
 L=1.0390110223<R_*<1.0390110235=H,\qquad
 \left(\sum_{t\ge1}(x_t-\E b_t/S)^2\right)^{1/2}<\rho,
\]
where $\rho=.00010$ for the four direct trials and $.00021$ for the mesh including midpoints. No claim about accuracy between trial
centers enters this lemma.
\end{lemma}

\noindent The proof consists of the comparisons and finite tests that follow. The program \prog{make_mesh.py} writes \prog{mesh.txt} and \prog{mid.txt} from \prog{example.txt} by exact interpolation; how the trials were found plays no role in the proof.

\paragraph{Consumption tables.}
The comparisons below use only prices, household choices and stationary results from Paper~2. With
$r_t=.92+(R_*-.92)x_t^{-.64}$ and $w_t=x_t^{.36}$, incoming assets $b$ give cash $M=r_tb+w_t\ell_i$. The consumption threshold for
saving $u$ is
\[
 D_i(u)=\left[\beta r_{t+1}\sum_jP_{ij}/C_{t+1,j}(u)^2\right]^{-1/2}
\]
where $C$ is consumption at given incoming assets. At cash $M\le D_i(0)$ consume all, otherwise solve $M=u+D_i(u)$. At stationary
prices the saving Lipschitz constant in assets is at most $\sqrt{\beta R_*}<.99874$. Trial returns may allow temporary expansion.
For the transport error of the first program use $p_T=1-\sqrt{\beta/L}-10^{-12}$ at $T=900$. Step backward with
$B_t=p_{t+1}\sqrt{r^-_{t+1}/\beta}$ and $p_t=B_t/(1+B_t)-10^{-12}$. Threshold slope is at least $B_t$ by superadditivity, so the
cash slope is at least $p_t$. Check $p_t>.02$, $1.025<r_t<1.053$, $w_t<1.07$ and
\[
 \max(1,s)\prod_{t<T}\max(1,r_t^+(1-p_t))<1.4 .
\]

Four stationary tables in the first program give lower and upper comparisons at $L$, then at $H$. Every proposed table is checked.
The knots start at zero with two consumption entries. For trials compute enclosures backward from date 899. Lower comparisons use
lower current cash and the upper next return. Upper comparisons use upper cash and the lower next return.

For the stationary comparison the first program checks these graph inequalities. For each label, take the successive knots $u$ of
the successor comparison table and compute $D_i(u)$ at the proposed successor consumptions. For the lower graph use chords. For the
upper graph add to each knot the larger correction from its incident segments. For a segment with positive increasing consumption
pairs $(a,b)$ and $(a',b')$, the correction is
\[
 .09376\ D_{\rm right}(a'/a-b'/b)^2 .
\]
Indeed in unit coordinates the absolute second derivative of the power mean divided by $\sqrt{\beta r_{t+1}}$ is three times its
level times the product of the two normalized inverse-square weights times the squared difference of log derivatives. The product is
at most $1/4$, and the difference in absolute value is largest at the left. Linear interpolation costs at most one eighth of the
maximum second derivative. Lower chords work by concavity. Denote the resulting levels by $d$. Form the piecewise affine current
graph through
\[
 ((u+d-w_t\ell_i)/r_t,\ d),
\]
extending to the left of the leftmost knot by consumption equal to cash. Check that the horizontal coordinates strictly increase
and the final point covers the current table. Require the proposed lower table below this graph or the proposed upper table above it
at every breakpoint of either function on the current interval. Higher thresholds imply higher consumption by the saving equation.
Thus the comparison passes backward. A lower graph only requires chord dominance at its knots since true consumption is concave. For
an upper graph the power-mean correction gives dominance even between knots.

At a stationary price the successor comparison is the same table. To justify this circular test, suppose the minimum ratio of true
consumption to a lower table were less than one. At a minimizer true saving would strictly exceed saving on the graph. Strict
increase of true successor consumption and the ratio bound at the graph saving would imply that true consumption strictly exceeds
that minimum ratio times the graph level, a contradiction. This also works when graph saving is zero, since its threshold there
exceeds or equals cash. For an upper table use a maximum ratio above one. True saving is then less than graph saving, and the Euler
inequality gives the reverse strict contradiction.

The proof of Theorem~17 of Paper~2 gives monotonicity of stationary saving at fixed wealth in this return range, as said in
Section~\ref{ra2:model}. Thus, once $R_*$ is bracketed, terminal lower consumption can use the lower table at $H$ less $(H-L)b$, and
terminal upper consumption the upper table at $L$ plus $(H-L)b$. Later dates use stationary prices.

\paragraph{Propagation of the law.}
Compare laws by integrals of increasing convex functions of wealth, separately for each label. Expectations over the next label and
composition with the true saving rule preserve this class. To propagate an upper law, replace saving by its upper bound at each
atom, apply the labor transition and split each resulting atom at the two adjacent mesh points preserving its mean. For a lower law
use lower saving truncated at zero, then replace each group with its conditional mean within the new label. Jensen's inequality
gives the two directions. The approximate saving rules themselves need not be convex. Compare to the true convex saving rule before
replacing it by the appropriate bound at the current atoms.

The stationary calculation of the first program uses 52,001 points, proposed by
\[
 \exp(j\log(121)/52000)-1 ,
\]
and groups lower atoms by nearest point. Only ordering, spacing, endpoint bounds and coverage of the transported atoms matter. At each stationary return
endpoint start the lower and upper chains from zero and 110, with equal label masses. The true invariant law lies between these
initial laws by the support and monotonicity arguments in Paper~2, Section~20.1. After $n=5300$ steps check
\[
 \bar b_L^{\, +} + n\epsilon < .5625/(L-.92),\qquad
 \bar b_H^{\, -} - n\epsilon > .5625/(H-.92),\qquad
 \epsilon=4\cdot10^{-11}.
\]
Here $\bar b$ denotes a computed mean and the superscript denotes the bound. Thus stationary clearing lies strictly between these
returns by continuity and uniqueness. Take as stationary lower and upper proxies the lower law at $L$ and the upper law at $H$,
respectively. Stationary saving monotonicity justifies this choice. Multiply their wealth by the initial scale and continue both for
$T=900$ steps using the trial tables. For these trial and inherited errors use $\epsilon=8\cdot10^{-11}$.

Let $b_t^\pm$ be the resulting means. Compute
\begin{align*}
 d_t=\max\bigl(0,\ &x_t-[b_t^--(n+t)\epsilon](L-.92)/.5625,\\
 &[b_t^++(n+t)\epsilon](H-.92)/.5625-x_t\bigr)+10^{-11}.
\end{align*}
For two discrete laws define
\[
 G(P,Q)=\sum_i\max_{k\ge0}\int(b-k)_+\,d(P_i-Q_i)(b),
\]
where subscripts denote joint masses by label. Only zero and the two lists of atom locations need be tested. Denote stationary and
terminal proxies by $\nu^\pm$ and $\mu^\pm$, and set
\[
 g=\max\{G(\mu^+,\nu^-),G(\nu^+,\mu^-)\}+(2n+T)\epsilon+10^{-10}.
\]
The final check is
\[
 \sum_{t=1}^T d_t^2+(4.4g)^2 < \rho^2.
\]

To see why the tail test suffices, conditional expected wealth $j$ dates later at the true stationary prices is increasing, convex
and $.99874^j$-Lipschitz in current wealth. Subtract its value at zero separately within each label. Those constants cancel between
the true terminal and stationary laws. Every resulting function is a nonnegative mixture of $(b-k)_+$ with total weight at most
$.99874^j$, by integrating its increasing right derivative. Hence mean discrepancies are at most $g(.99874)^j$. Dividing by $S$ and
summing squares for $j\ge1$ costs less than $(4.4g)^2$. To account for numerical projection errors, propagate each increasing convex
test backward. The product check bounds test slopes by 1.4, including initial scaling. Since saving at zero is at most $1.2(1.07)$,
the test levels on $[0,121]$ are at most $1.4(121+900\cdot1.2\cdot1.07)<2000$. Prior stationary steps preserve this interval by the
stationary support and contraction. This suffices for the stated projection allowances in the first program. In the second program
projection is outward for all increasing convex tests. See Section~\ref{ra2:arithmetic}.

\subsection{A clearing path from the actual initial law}\label{ra2:clearing}
Fix a center $\hat x$ with initial scale $\hat s$ in the same band as $s$, $|s-\hat s|\le\delta$. Use $\delta=0$ directly and
$.00008$ on the mesh. Put the future coordinates $1,\ldots,n$, $n\ge900$, in the closed Euclidean ball of radius $D=.00168$ around
the center, keeping later coordinates one. Join the center to a boundary trial by a straight line, varying the initial scale on the
same line. Initial assets are always $x_0 b_0$ with $b_0$ here the original draw. Both endpoints lie in the convex band of
Section~\ref{ra2:dated} since we check
\[
 l_t+D\le\hat x_t\le u_t-D\qquad (t\ge1).
\]

Write $v=\dot x$, use $b$ for current assets, $c$ for consumption, $X=\dot b$, $Z=X'$, $y=\dot c$, and
\begin{gather*}
 e=.64(r-.92)/x,\qquad e_* = .64(R_*-.92),\\
 M=.36x^{-.64}\ell_i-eb,\qquad y=rX-Z+Mv .
\end{gather*}

\begin{lemma}[Differentiation]\label{ra2:lem:diff}
Put $H=(1+.042b)^2,\ U=H'/H,\ W=2H/c^3$. Take bounded coefficients $K=K_{ti}(b)$ and $P=\E_t K'$. For almost every point of the
line,
\begin{equation}\label{ra2:eq:sum}
\begin{aligned}
 0={}&\E[-WU Zy+PZ^2]_0\\
 &+\sum_{t\ge1}\E\left\{W[(\beta r X-UZ)y+\beta e c v X/2]+PZ^2-KX^2\right\}_t .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For fixed $n$ the stationary continuation has Lipschitz consumption and saving. Finite backward induction gives local Lipschitz
dependence on the line parameter, uniformly on bounded cash sets. The threshold uses positive consumptions and inversion of
$a+d(a)$ is 1-Lipschitz in cash and in uniform shifts of $d$, including at the corner. Forward induction gives the same property
along histories. Fubini and countably many dates give simultaneous differentiability almost everywhere, also for both successors.
For Euler slack $D_c=c^{-2}-\beta r'\E_t(c'^{-2})$ we have $Z\dot D_c=0$. At positive saving slack vanishes locally, and at zero
saving the derivative of nonnegative saving is zero. In the product $H' Z\dot D_c$ the current marginal contributes $-WU Zy$. At the
next date the two shifted terms are $W\beta rX y$ and $W\beta e c v X/2$, using $X'=Z$. Add the telescoping squares starting at
$P_0 Z_0^2$. No derivative of $H$ or $K$ is taken. After date $n$ the stationary saving contraction gives geometric decay of
derivatives, justifying summation. The finite-date bounds justify differentiating expectations.
\end{proof}

\paragraph{Initial charge.}
Date-zero cash is $.92s b_0+s^{.36}[(R_*-.92)b_0+\ell_i]$ on the line, using $s$ here for its current scale. Denote its derivative
in $s$ by $A_0$. Since $y_0=A_0v_0-Z_0$, set $N=WU=2(1+.042b')^2/c^3$. Obtain $P_0\ge-\eta$ from the date-one coefficients, with
$\eta=0$ in bands 1--2 and $.05$ in bands 3--4. For the latter require $N\ge.10$. Completing the square gives a lower bound
$-Bv_0^2$ if
\begin{equation}\label{ra2:eq:initial}
 \E\frac{N^2 A_0^2}{4(N-\eta)}\le B .
\end{equation}
The fraction increases with $N$ on this range. Use the stationary upper law from Section~\ref{ra2:dated}. Split the scale range from
the left in steps of $.01$ with a shortened last step. In each $.01$ wealth bin bound $c$ below using lower cash and the date-zero
chords, $b'$ above by upper cash less that bound, and $A_0$ above at lower scale and upper asset and return. Reverse bounds to check
the floor on $N$. Integrate the running maximum by label and maximize over scale pieces. The signed coefficients telescope. Date zero
must absorb any negative contribution from date one.

\paragraph{Why the coefficient at date one may be negative.}
We write this step out. With $y_0=A_0v_0-Z_0$ the integrand of the date-zero term in~\eqref{ra2:eq:sum} is
\[
 (N+P_0)Z_0^2-N A_0 v_0 Z_0 ,
\]
where $P_0$ is the conditional mean of $K$ at date one. If $K\ge-\eta$ at date one, then $P_0\ge-\eta$. Provided that $N>\eta$, the
minimum of this expression over $Z_0$ is at least
\[
 -\frac{N^2A_0^2v_0^2}{4(N-\eta)} .
\]
The derivative of $N^2/(N-\eta)$ in $N$ is $N(N-2\eta)/(N-\eta)^2$, so the fraction increases in $N$ when $N\ge2\eta=.10$. An upper
bound of $N$ therefore gives an upper bound of the cost. Both programs check $N\ge.10$ and use the upper bound of $N$. At later dates
$K$ may be negative as well, because the inequality~\eqref{ra2:eq:local} below needs only $1+P/(WU)>0$, which is checked in each cell where saving may be positive; where it is zero, $Z=0$ and $P$ does not enter.
The telescoping sum leaves only the date-zero term $P_0Z_0^2$, so a negative coefficient costs nothing at any other date. The
smallest entries of $K$ at date one occur in band~3. They are above $-.0371$ in the first program and above $-.0427$ in the second, and
$-.05$ is allowed.

\paragraph{Future dates.}
Use $j=0$ in band 4 and 1 otherwise, and $h=1$ only in band 3 and 0 otherwise. Write $z_+=\max(z,0)$. Set
\[
\begin{aligned}
\mu_t(b)={}&.12+.010 b+.090(b-18)_+^2+
 [.005+.012j(1-t/20)_+](b-10)_+^2\\
 &+[.11+.07(1-.03t)_+](1-b/1.5)_+
 +.20h(1-t/15)_+(1-b/.4)_+ .
\end{aligned}
\]
Integrate increasing and decreasing parts separately by Section~\ref{ra2:dated} using the earliest relevant date in each epoch. Set
$T=.48c(e-e_*c^2/H)$. Require on each bin
\begin{equation}\label{ra2:eq:local}
 W[(\beta rX-UZ)(rX-Z+Mv)+TvX]+PZ^2-KX^2+\mu_t v^2\ge0 .
\end{equation}
Write $\mu=\mu_t(b)$. The coefficient of $vX$ changes because $WT=W\beta ec/2-\beta e_*$. This subtracts $\beta e_*v X$ from the
summand before charging. Use bins of width $.005$ through 160, both labels and the full dated stock bands. Subdivide each price
interval, retaining the entire future band. Enclose $c$ by Section~\ref{ra2:dated} and use the minimum of $.9K'_{i}+.1K'_{1-i}$ over
all possible successor bins as a lower bound for $P$. Extra bins above the support are immaterial. For $q=P/(WU)$, $a=1/(1+q)$ put
\[
 J=T+rMa[\beta q-(U-\beta)/2],\qquad G=\mu-WUM^2a/4 .
\]
After minimizing in $Z$ the mixed term is $WJvX$ and the $v^2$ coefficient is $G$. Minimizing in $v$ proves~\eqref{ra2:eq:local} if
\begin{equation}\label{ra2:eq:K}
 1+q>0,\quad G>0,\quad K\le a r^2[\beta P/U-W(U-\beta)^2/(4U)]-W^2J^2/(4G).
\end{equation}
If upper cash is strictly below the lower threshold at zero, $Z=0$ and instead require
$K\le W\beta r^2-W^2(\beta r M+T)^2/(4\mu)$. From date 96 use one table forever. Start at $.07$, cap the lower bound on the allowed
value at $.3$, and iterate to propose a table. Check the old entries themselves against the inequalities, then recurse back to
date 1, subtracting $2\cdot10^{-7}$ in the first program and $10^{-8}$ in the second from the capped bounds. Require positive entries
after date 10 and $K_1\ge-\eta$. No convergence of the proposal calculation is assumed.

\paragraph{Existence.}
Put $F_t=x_t-\E b_t/S$. Then $\E X=S(v-\dot F)$ and $\beta e_*S=.3456$. Write $M_\mu$ for an upper bound on $\E\mu_t$ at all dates
from 1. Integrate Lemma~\ref{ra2:lem:diff} and~\eqref{ra2:eq:local} on the line. The center error costs at most $.3456D\rho$ by
Cauchy--Schwarz. On the boundary, using future coordinates on the left,
\begin{equation}\label{ra2:eq:sphere}
 .3456\langle v,F\rangle/D^2
 \ge .3456(1-\rho/D)-M_\mu-B(\delta/D)^2 .
\end{equation}
Table~\ref{ra2:tab:margins} gives the constants and the resulting lower bounds, which are positive.

\begin{table}[ht]
\centering
\caption{Constants of~\eqref{ra2:eq:sphere} and lower bounds on its right side. ``Direct'' refers to the four trials at $A=1.05$,
$.95$, $1.10$ and $.90$ with $\rho=.00010$ and $\delta=0$, ``mesh'' to $\rho=.00021$ and $\delta=.00008$.}\label{ra2:tab:margins}

\smallskip\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Band&$B$ at most&$M_\mu$ at most&Direct lower bound&Mesh lower bound\\
\midrule
1&$15.088$&$.230$&$.0950$&$.0381$\\
2&$13.839$&$.249$&$.0760$&$.0220$\\
3&$16.907$&$.236$&$.0890$&$.0280$\\
4&$14.026$&$.249$&$.0760$&$.0215$\\
\bottomrule
\end{tabular}
\end{table}

The mesh consists of scales $.86160+.00016i$ for $0\le i\le1984$. Clip each closed cell at its own band's endpoints. Their union
covers $[.86160,1.17904]$, which suffices by comparing sixteenth powers with $A^{-25}$. The table uses the separate direct check for
each named endpoint.

If the projected continuous $F$ had no zero, the map $\hat x-DF/\|F\|$ would have a Brouwer fixed point contradicting this sign. Date
zero clears by construction. Let $n$ increase. A diagonal subsequence converges coordinatewise in the same ball by the finite partial
sums. Continuity yields clearing on every date. Call this path the reference.

\paragraph{Convergence.}
The center is eventually constant, so $x-1$ is square summable and $x_t$ tends to one. By Section~\ref{ra2:model} the shifted saving
rules converge uniformly on $[0,160]$ to the stationary rule, since shifted prices converge in the product topology and the asset
interval is compact. Couple a stationary draw with the reference using the same labor history. The mean absolute asset gap satisfies
$d_{t+1}\le .99874d_t+o(1)$ by stationary saving contraction. Thus it vanishes, proving the asserted convergence of the joint law.

\subsection{Capital bounds for every rival}\label{ra2:corridor}
Temporarily measure goods in Ramsey wages, that is, in units of the wage at $K_R$, and put $z=K/K_R$, $B=675/146$, $m=73/600$,
$r=.92+m z^{-.64}$, $w=z^{.36}$, $F(z)=.92z+(m/.36)w$, $g=\sqrt{\beta r}$. The stationary ratio $\sigma=K_*/K_R$, where $K_*$ is
the physical stationary stock, satisfies $\sigma^{16}=(m/(R_*-.92))^{25}$ and $1.034<\sigma<1.036$. Thus $.89<z_0=s\sigma<1.25$.
We prove
\begin{equation}\label{ra2:eq:corridor}
 .89\le z<1.27\quad\text{and}\quad(1-z')_+\le.94(1-z)_+ .
\end{equation}

\paragraph{Tangents.}
Stocks are bounded above by resources. Finite utility follows by saving a small fixed positive asset from date zero. When stocks are
low the return exceeds two, elsewhere wages cover depreciation on that holding. A two-date variation gives the household Euler
inequality. Jensen gives $C'\ge g(z')C$ for aggregate consumption $C=F(z)-z'$. If $z'<\min(1,z)$, then $C'>C>F(z')-z'$, forcing
$z''<z'$ and hence impossible geometric consumption growth. Thus $z'\ge\min(z,1)$ along the path.

Apply the following bounds for cap and slope pairs $(Z,h)=(5,.900)$, $(2,.913)$, $(1.4,.917)$, $(1.28,.920)$. Set
$T(z)=1+h(\min(z,Z)-1)$, $D=F-T$ and $Q=g(T)D-D(T)$. On each $.001$ cell from one to $Z$ check $Q(l)\ge0$ and
$Q(l)+.001\inf Q'>0$ at its left endpoint $l$, bounding
\[
 Q'=g(T)(r-h)-h(r(T)-h)-.074752h T^{-1.64}D/(2g(T))
\]
factorwise from below. Here $Q(1)=0$, $D$ increases and $Q$ increases beyond the cap. For $.89\le z<1$ instead use $h=.94$,
verifying $Q'<0$ by factorwise upper bounds on each $.001$ cell. Thus $Q\ge0$ on both sides. Also $g(T(Z))+r(T(Z))-h>1$. If
$e=T(z)-z'>0$, consumption is $D(z)+e$, and the next excess is at least $[g(T(z))+r(T(z))-h]e$ by Jensen, concavity of $F$ and
linearity of $T$ below the cap. Indeed when $e>0$ both $z'$ and $T(z)$ are on the same side of one, below the cap. The growth factor
is uniformly above one on either side, contradicting boundedness. To obtain the cap five check $F(4.7)-.8/B<5$, $F(5)-1/B<5$ and
$L_0>1$ for $z_0^*=4.7$, $z_{j+1}^*=T(z_j^*)$, $L_{25}=.8$, $L_j=\min(.8w(z_j^*),L_{j+1}/g(z^*_{j+1}))$. From below one $F(1)<5$
suffices. The resource test at $4.7$ applies from one through $4.7$, the second between $4.7$ and 5 by the bound $L_0$. They prove
the cap by induction. The floors follow by the threshold rule since $\beta r\le1$.

\paragraph{Predecessor test.}
For a known ceiling $Z$ use any lower cash slope $p\le\max(0,1-g(Z)/r(Z))$ as in Paper~2. Let $q$ be a coupled lower asset, $b$ true
assets, and $c_i$ a lower rule for current consumption under the given future stock lower bounds. For current $z\le v$, the test at
target $y$ is
\begin{equation}\label{ra2:eq:pred}
BF(v)-\E c_i(r(v)q+w(v)\ell_i)-p\,r(v)(Bv-\E q)<By.
\end{equation}
This forces $z'<y$. Indeed, raise current wages to $w(v)$, and bound the saving increment from $r(v)q$ to $r(z)b$ by $1-p$ times
their nonnegative difference. Then use $r(z)z\le r(v)v$.

The conditional forecast from the target onward has stocks at least one. Append 175 iterates of the applicable tangent to $y$,
starting with terminal consumption $.8$. Use the conditional power mean of order $-2$ divided by $g$ for the Euler threshold. At
savings $a=0,.02,\ldots,3.68$, a lower threshold $d$ gives a lower consumption point $(a+d,d)$ in cash. Join with chords including
the origin, extending at slope $p$. Evaluate at lower cash and iterate backwards, prepending each forced predecessor to the forecast.
Cash $M_i(a,z)=r(z)a+w(z)\ell_i$ increases for $z\ge1$ on this grid since $a<B\ell_i$.

\paragraph{Wealth.}
On the $.002$ grid through $3.68$, upper cash is $M_i(a,Z)$ throughout the corridor~\eqref{ra2:eq:corridor}. Indeed the only possible
interior critical point is a minimum and the code checks $M_L(3.68,.89)<M_L(3.68,1.27)$, the binding endpoint comparison. Iterate 300
dates from consume-all upper consumption. From successor bounds compute upper thresholds plus savings $D_j$ with running maxima. At
upper cash $M$ the saving lower bound is the largest passed grid saving, or zero, also maximized with $a_j-(1-p)(D_j-M)$ for the
lowest unpassed point if any. Subtract from $M$ for upper consumption. This is valid at actual cash by monotonicity. At a forced lower
stock and lower grid asset use the largest passed grid saving at lower cash, or zero.

For dates before zero use a stationary prehistory scaled by $.86$. In the preceding calculation use ceiling $1.036$, lower stock
$1.034$, incoming assets $\min(q/.86,3.68)$, then multiply the lower saving by $.86$ and round down. This synthetic process enters
below the initial draw since $.86<s$. At each step minimize the two lower saving maps so the bound holds without knowing the calendar
date. Initialize at zero with invariant labor probabilities. Propagate by the Markov matrix, rounding positive-asset masses down and
assigning remainders to zero within state.

\paragraph{Certificate.}
A block in \prog{corridor.witness} records curvature, known ceiling, target, tangent slope, row count. Each row records a length and
bounds $v_1,\ldots,v_n$ on successively earlier stocks conditional on the target being reached. Each bound applies if its date is
nonnegative. Put $v_0=y$. At index $i$ retain an earlier bound or check the strict test with target $v_{i-1}$ and current cap $v_i$.
Form the lower wealth law from the preceding row's earliest bound through index $i+1$, or use zero assets for an empty history.
Conditional on index $i$ existing, nonnegative dates in that history satisfy the earlier bounds, while negative dates use the
stationary prehistory. Each final row has all entries above $1.25$ and ends with $Z$. Thus either the initial stock would exceed
$1.25$ or some stock would exceed $Z$. Successive blocks prove the ceilings. Stock entries use units $10^{-9}$, slopes $10^{-3}$. The
first program rounds outward on a $10^{-9}$ lattice with mass quantum $10^{-15}$. Integer power comparisons with directed bounds verify
root proposals. Secants only select test points.

The second program factors $Q$ by $z-1$. Above one it verifies
\[
 (1-h)(\bar r-h)\sum_{j=0}^{1} g(T)^j
 \ge \beta m h\,\frac{1-T^{-.64}}{T-1}D(z)
\]
with $\bar r$ the average return between $z$ and $T$, using the midpoint lower bound by convexity. Below one it reverses the factored
inequality and uses the largest return on the segment. It minimizes the upper consumption estimate across the upper threshold knots,
propagates probabilities exactly and uses directed integers with denominator $2500\cdot2^{40}$.

\subsection{All equilibrium paths agree}\label{ra2:rival}
Return to stationary wage units. Reference variables are $(b,c,x,R)$ for assets, consumption, stock ratio and gross return. Rival
variables are $(a,u,\tilde x,r)$. Couple histories as before. Define
\begin{gather*}
 X=a-b,\quad Z=X',\quad y=u-c,\quad v=\tilde x-x,\\
 e=(R-r)/v,\quad f=(\tilde x^{.36}-x^{.36})/v,\quad M=f\ell_i-eb .
\end{gather*}
Use the limiting derivatives at equality. Thus $X_0=0$, $\E X=Sv$ and $y=rX-Z+Mv$. For both paths $.861\le x,\tilde x\le1.229$ by
Section~\ref{ra2:corridor} and $1.024\le r,R\le1.052$. The lower bound $.861$ uses $z_t\ge\min(z_0,1)$ from the first step there, with $x_0=s>.8616$ and $1/1.036>.965$. For the reference we also have Section~\ref{ra2:dated}. Both have consumption at
least $.69+.03ra$ in rival notation. To see this put $d_t=(1-z_t)_+$ in Ramsey units. By differentiation, $\log g(z)\le.046(1-z)_+$ on
the corridor. The zero-asset floor
\[
 .8(.861)^{.36}\exp\Bigl(-.046\sum_{j>t}d_j\Bigr)
 \ge .8(.861)^{.36}(1-.046\cdot.11\cdot.94/.06)>.69
\]
is below current low earnings and propagates backward from every consume-all horizon by the threshold rule. The slope follows from
$.97^2(1.024)>.96$.

In an epoch starting at $E$ the rival ratio is at least $\min(s_-,.965)$. In band 3 also use $(1-.11(.94)^E)/1.036$ as a lower bound.
Through date 3 in that band it is at most $1.164$. Indeed mean saving gives
\[
 \tilde x'\le .97r\tilde x+(\tilde x^{.36}-.69)/S<\tilde x+.08,
\]
using $\tilde x^{.36}\le.64+.36\tilde x$ and checking the resulting affine inequality at both endpoints.

\paragraph{Weights.}
Write $\lambda=c^{-2},\ \nu=u^{-2}$, $D_c=\lambda-\beta R'\E_t\lambda'$, $D_u=\nu-\beta r'\E_t\nu'$ and
$\mathcal L=(D_c-D_u)Z\ge0$. Put
\begin{gather*}
 A_j=\lambda^{j/2}\nu^{(3-j)/2},\quad W=A_1+A_2,\quad \omega_j=A_j/W,\\
 T_j=R\sqrt{\beta R}(r/R)^{(3-j)/2}.
\end{gather*}
Then $\lambda-\nu=Wy$. Take $H=(1+.041b)^2,\ U=H'/H$. The rows of Table~\ref{ra2:tab:k} give $10^6 k_0$ and the successive increments
$10^6(k_{t+1}-k_t)$ by epoch. Use $\tau=.94$ except in band 3, where it is $.92$ before date 4 and $.96$ from 4 through 31.

\begin{table}[ht]
\centering
\caption{The weights $k_t$ in millionths: the value at date zero and the increment per date in each epoch, by the first date of the
epoch.}\label{ra2:tab:k}

\smallskip\small
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
Band&Start&0&4&8&16&32&64 onward\\
\midrule
1, 2&4800&130&90&65&35&12&0\\
3&4300&210&150&110&65&17&0\\
4&3600&265&210&150&72&14&0\\
\bottomrule
\end{tabular}
\end{table}

For $p=P_{iL}$, $l=c'_H/c'_L$, $J=u'_H/u'_L$ in $[1,1.5]$, the conditional expectation of $A_j(\beta R'\lambda',\beta r'\nu')$ equals
$A_j(\lambda-D_c,\nu-D_u)$ times
\[
 \frac{1-p+p l^j J^{3-j}}
 {(1-p+p l^2)^{j/2}(1-p+p J^2)^{(3-j)/2}} .
\]
Use lower bounds
\[
 P_1=\frac{1-p+p l}{\sqrt{1-p+p l^2}},\qquad
 P_2=\min\left(1,\frac{1-p+1.5p l^2}{(1-p+p l^2)\sqrt{1+1.25p}}\right),
\]
the first by positive covariance and the second since the derivative in $J$ has sign $l^2-J$. The former decreases in $l$, the latter
increases.

\begin{lemma}[Comparison]\label{ra2:lem:comp}
Put $P=\sum\omega_j P_j$ and $T=\sum\omega_j T_j$. Then
\begin{equation}\label{ra2:eq:comp}
 \sum_t\beta^t\E I_t\le0,\qquad
 I=H\{W[(rX-UZ)y+k_{t+1}UPZ^2-k_tTX^2]+e v\lambda X\}.
\end{equation}
\end{lemma}

\begin{proof}
Put $W_0=W(\lambda-D_c,\nu-D_u)$. Then
\begin{equation}\label{ra2:eq:conditional}
 WP\le\beta\,\E_t[W'T']+(W-W_0).
\end{equation}
Indeed $\beta W'T'$ sums the transformed successor monomials and $P_j\le1$ limits the loss from replacing the marginals. The
consumption floor and budget give $u\ge.66+.03a'/.97$ since earnings never exceed $1.5$, and likewise for the reference. At $Z>0$ only
$D_c$ may be positive, forcing $b'=0$ if so. Then $d=(\lambda-D_c)^{-1/2}\le1.5/\sqrt{.96}$ by next cash at zero. Concavity in
$\lambda$ gives
\[
 Z(W-W_0)/D_c\le (Z/u)(1+d/(2u))<71 .
\]
This uses $Z/u\le.97/.03$ when $D_c>0$. If both slacks vanish the loss is zero. At $Z<0$ exchange the paths. Thus, since
$71(.014)<1$, $k_{t+1}Z^2(W-W_0)\le\mathcal L$.

Multiply the conditional bound~\eqref{ra2:eq:conditional} by $k_{t+1}H'Z^2$, subtract $H'\mathcal L$, expand the slacks and shift one
date, using $R\lambda-r\nu=rWy+ev\lambda$. This proves~\eqref{ra2:eq:comp}. These shifts converge absolutely. We have
$a'\le .97(1.052)a+1.5$, mean assets bounded by clearing and the individual maximum growing at most as $(.97\cdot1.052)^t$. Thus
discounted second moments are summable. Reference assets are bounded and consumption is bounded away from zero.
\end{proof}

\paragraph{Finite comparison.}
Set $h=1$, $V=1-\tau c^2/H$. Extract $he\tau vX$ from $I$. For $v\ne0$ put $z=y/v$, $Q=X/v$. Divide the remainder by $HWv^2$. It is a
weighted sum of quadratics
\[
 Az^2+BzQ+CQ^2+Dz+EQ+F
\]
with $L=k_{t+1}UP_j$ and
\begin{gather*}
 A=U+L,\quad B=r(h-U-2L)+heVvj/2,\quad C=Lr^2-k_t hT_j,\\
 D=-(U+2L)M,\quad E=2LrM+hecV/2,\quad F=LM^2 .
\end{gather*}
This uses $\lambda/W=c/2+y\sum\omega_j j/2$. For $v>0$ optionally subtract a nonnegative multiple of $Q+b/v$ by feasibility. Require
$C>0$, eliminate $Q$ to get $az^2+dz+f_0$ with $a>0$. For $\theta\in\{1,1/2,1/4,1/8,1/16\}$ set $\sigma_0=(1+\theta/2)v/c$,
$J=4\theta/(1+\theta)^2$. Convexity of $d^2/(1+d)$ at $d=u/c$ gives by tangency at $\theta$
\[
 1/W=c^3d^2/(1+d)\ge c^3J(1+\sigma_0 z)/2 .
\]
Hence a sufficient charge is $2Ht/(c^3he\tau SJ)$ with
\[
 d_0=d^2-4af_0,\quad b_0=4a-2d\sigma_0,\qquad
 t=\frac{2d_0}{b_0+\sqrt{b_0^2-4\sigma_0^2d_0}} .
\]
Here $d$ again denotes the linear coefficient. Use zero for $d_0\le0$, otherwise require $b_0>0$ and positive radicand for a chosen
tangent. This makes the discriminant after adding $t(1+\sigma_0 z)$ nonpositive. The second program clears $4C$ first. To avoid
interval losses put $q=eVvj/2$ and use
\[
 4AC-B^2=4U\{k_{t+1}P_j(r^2+rq-k_tT_j)-k_tT_j\}-[q-r(U-1)]^2 .
\]

At $v=0$ the same pivots suffice for the homogeneous form. Let $b_*$ dominate the two charges. Then $I\ge e\tau(vX-S b_*v^2)$. Use 8,
8, 20 and 12 subdivisions of the reference band at epoch start across bands 1 to 4. The rival step is $.003$ in the first program and
$.004$ in the second ($.003$ in band 3), clipping at the endpoints. Monotonicity bounds secants in both arguments. Bound next
consumption ratios on the whole reference epoch, allowing also the opening of the next epoch, and bound $k_t$ over each epoch with the
given increment. Use wealth steps $.02$ to 20, $.04$ to 40 and $.10$ thereafter. The net saving upper slope is $(1-p)R-1$. Integrate
the maximum bin charge between the lower and upper asset quantiles separately by labor state and price rectangle. This follows by
coupling the true quantile with both bounding quantiles, using weak tails at the bin edges. All common price rectangles are covered
separately in the checks. Table~\ref{ra2:tab:charge} gives the result.

\begin{table}[ht]
\centering
\caption{Largest mean charge in the comparison with an arbitrary rival, as a share of the clearing term, rounded up over all epochs. A
share below one leaves no room for a second path.}\label{ra2:tab:charge}

\smallskip\small
\begin{tabular}{@{}lcccc@{}}
\toprule
&Band 1&Band 2&Band 3&Band 4\\
\midrule
First program&$.689$&$.658$&$.983$&$.958$\\
Second program&$.653$&$.608$&$.903$&$.849$\\
\bottomrule
\end{tabular}
\end{table}

All are strictly below one. The price pair is common across histories, so $e\tau S(1-\E b_*)v^2$ is a lower bound on $\E I$. Since
$\E X=Sv$ and $e>0$, Lemma~\ref{ra2:lem:comp} forces $v=0$ on every date. Strict concavity identifies the household choices. This
proves uniqueness against arbitrary rivals and completes the proof of Theorem~\ref{ra2:thm}, given the arithmetic of the next
subsection.\qed

\subsection{Arithmetic and the two sets of programs}\label{ra2:arithmetic}
The finite tests have the implications given above. Floating-point searches and trial generation carry no weight. The programs require
assertions, nearest binary64, extended precision with at least 64 significand bits for the law in the first program, and no contraction
or fast math. The file \prog{ARITHMETIC.md} in the folder of the programs details the operation counts, grids and guards.

\paragraph{Dated bounds and date zero.}
The first program uses directed integers with billionth thresholds and $5\cdot10^{-9}$ outward threshold padding. The second uses exact
price brackets at $10^{-12}$ and guarded positive-weight interpolation, evaluates the power mean by a product divided by a root mean
square, and checks containment of all emitted tables. Both use integer tails. The initial test integrates positive cost jumps against
upper tails in the first program and masses against increasing costs in the second.

\paragraph{Centers.}
For stationary inputs the first program checks the graph breakpoints. The second splits at zero saving and successor knots, checking
all degree-four Bernstein coefficients of $\beta r'c^2(pH^2+(1-p)L^2)-L^2H^2$ for successor consumptions $L,H$, with sign nonpositive
below and nonnegative above. A lower consumption bound must also be affordable. An upper bound above cash is automatic. This tests the
threshold at proposed saving. The stationary ratio argument applies equally to these tests.

\paragraph{All trials.}
The first program directly builds lower chords and lifts upper chord endpoints by the largest adjacent graph deficit at any breakpoint,
using $.094$ in the curvature correction. The second uses lower chords and upper affine bounds. At grid asset $u$ evaluate two successor
affine majorants there and take the tangent of the concave power mean at that positive pair. This gives a threshold majorant
$h+z(a-u)$, hence consumption at most $\min(m,[h+z(m-u)]/(1+z))$, also at the corner. At the terminal date take affine intercepts
maximizing the gap over the upper table knots. It suffices that upper lines hold on the interval from zero to the supremum of actual
holdings conditional on each labor state. Saving is continuous and monotone and both transitions have positive probability, so actual
saving there stays in the successor intervals. Tangency needs only positive inputs at the anchor even when it lies outside. Lower proxy
atoms stay in these intervals by convex order applied to excess over the supremum. Upper proxy atoms use the lower chords, valid through
the whole grid by concavity and constant extension of lower thresholds.

\paragraph{Transport.}
The first program uses guarded aggregation. The second uses integer conditional masses with denominator $10^{17}$. After transition round
cumulative masses up in the lower law and down in the upper, preserving total mass. Both use the tail argument in
Section~\ref{ra2:center}.

\paragraph{Quadratics.}
The first program uses intervals inflated by $10^{-14}(1+|x|)$ per operation, with power and square root proposals checked by integer
powers of intervals. The second separately encloses saving levels and uses separate interval operations, with relative padding
$3\cdot10^{-15}$ and absolute padding at least $10^{-23}$. Price powers in the second use interval power tests or binomial series with
explicit remainder. Both check the positive pivots and final inequalities, using separately generated storage tables. Separate programs
check the actual emitted price intervals for gaps on both axes, the infinite tail, every center coordinate and the adjacent scale cells.
Verification includes the full scale cells and all dates after the final stored coordinate.

\paragraph{What the two sets share.}
The trial paths, the bands, the schedules $k_t$ and the weights $H$, $\mu_t$ and $\tau$ are choices that both programs test. The
first program for the capital bounds produces the certificate \prog{corridor.witness}, and the second checks it. One generator proposes the stationary consumption tables for both, and each program tests them
in its own way. The second program computes its own dated thresholds and laws, checks that the tables printed by the first contain them,
and then uses the printed tables.

\paragraph{Programs.}
Table~\ref{ra2:tab:programs} lists the programs, which are in \prog{code/risk_aversion_two/}, and the result files, which are in
\prog{outputs/risk_aversion_two/}. In the names of the result files, $n=1,\ldots,4$ is the number of the band. The command
\texttt{python3 -B} \prog{code/risk_aversion_two/run.py} repeats every check; it takes about an hour.

\begin{table}[ht]
\centering
\caption{The finite inequalities of this section, the two programs that check each of them, and their saved
results.}\label{ra2:tab:programs}

\smallskip\footnotesize
\begin{tabular}{@{}p{.32\linewidth}p{.18\linewidth}p{.21\linewidth}p{.2\linewidth}@{}}
\toprule
Inequality&First program&Second program&Result files\\
\midrule
\raggedright Stationary return, Lemma~\ref{ra2:lem:center}&
\raggedright \prog{w1/stage.cpp}&
\raggedright \prog{aim3/center_b.cpp}&
\raggedright \prog{stationA.txt}, \prog{directB.txt}\tabularnewline
\addlinespace[2pt]
\raggedright Dated thresholds and joint tails, Section~\ref{ra2:dated}&
\raggedright \prog{A/dynamic.cpp}&
\raggedright \prog{B/dynamic_b.py}, \prog{B/dynamic_b.cpp}&
\raggedright \texttt{dynamicA}$n$, \texttt{dynamicB}$n$\tabularnewline
\addlinespace[2pt]
\raggedright Error of the four direct trials, Lemma~\ref{ra2:lem:center}&
\raggedright \prog{w1/fast.cpp}&
\raggedright \prog{w3/fast.cpp}&
\raggedright \prog{directA.txt}, \prog{directB.txt}\tabularnewline
\addlinespace[2pt]
\raggedright Error of the $1{,}985$ mesh trials, Lemma~\ref{ra2:lem:center}&
\raggedright \prog{w1/fast.cpp}&
\raggedright \prog{w3/mesh_b.py}, \prog{w3/mesh_b.cpp}&
\raggedright \prog{centerA.txt}, \prog{midA.txt}, \prog{centerB.txt}, \prog{midB.txt}\tabularnewline
\addlinespace[2pt]
\raggedright Cost at date zero~\eqref{ra2:eq:initial}, the floor on $N$ and the means of $\mu_t$&
\raggedright \prog{A/start.cpp}&
\raggedright \prog{B/negcost.py}&
\raggedright \texttt{initialA}$n$, \texttt{initialB}$n$\tabularnewline
\addlinespace[2pt]
\raggedright Condition~\eqref{ra2:eq:K} on $K$ at every date&
\raggedright \prog{A/derivative.cpp}&
\raggedright \prog{B/negative.cpp}&
\raggedright \texttt{derivativeA}$n$, \texttt{derivativeB}$n$\tabularnewline
\addlinespace[2pt]
\raggedright Capital bounds~\eqref{ra2:eq:corridor} for every rival&
\raggedright \prog{old/corridor.cpp}&
\raggedright \prog{old/corridor_b.py}&
\raggedright \prog{corridor.txt}, \prog{corridorB.txt}\tabularnewline
\addlinespace[2pt]
\raggedright Charge against any rival, Table~\ref{ra2:tab:charge}&
\raggedright \prog{A/global.cpp}&
\raggedright \prog{B/global_b.cpp}&
\raggedright \texttt{globalA}$n$, \texttt{globalB}$n$\tabularnewline
\addlinespace[2pt]
\raggedright Covering of prices, dates and scales; margins of Table~\ref{ra2:tab:margins}&
\raggedright \prog{check.py}&
\raggedright \prog{check_results.py}, \prog{B/coverage_b.py}&
\raggedright \prog{coverage.txt}, \prog{summary.txt}, \texttt{coverB}$n$\tabularnewline
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{Productivity changes of one percent at risk aversion three}\label{ra3:sec}
At relative risk aversion three we prove uniqueness and convergence for productivity changes of ordinary size, up to about one
percent in either direction.

\begin{theorem}[Productivity changes of one percent at risk aversion three; computer-assisted]\label{ra3:thm}
In the annual two-state economy let relative risk aversion be three, with no taxes. Start in the stationary joint law and multiply
productivity permanently and without warning by $A$. For every
\[
 A\in[1.016^{-16/25},.984^{-16/25}]\supset[.989893,1.010376]
\]
there is exactly one perfect-foresight equilibrium up to null histories. Capital converges to the new steady stock and the joint
law converges in Wasserstein distance of order one. In particular the result covers the $1\%$ increase and the full interval
$[.99,1.01]$.
\end{theorem}

\noindent ``Up to null histories'' means that prices are unique at every date, and that the plan of every household is unique for
its initial assets and labor history. The theorem excludes every other equilibrium, whether or not it converges or stays near the
steady state.

\paragraph{Limits of the theorem.}
The theorem holds for one calibration, the two-state annual benchmark of Section~\ref{sec:model}, and for risk aversion exactly
three, not for values near three. The economy starts from the stationary law before the change, and the change is permanent and not
anticipated. Convergence is proved without a rate. Changes outside the interval are not decided. The proof does not extend to them as it stands. Wider price bands raise the bound on the charge at future dates, and what is then left of the margin in the existence step does not cover the cost of the initial scale at the spacing used here. At a productivity multiplier of $1.10$, moreover, the starting stock lies below the lower bound used here for every rival. For the range $[.90,1.10]$ we computed these costs and checked the trial residuals at six multipliers only. This does not decide how many paths there are.

\paragraph{Programs.}
The programs are in \prog{code/risk_aversion_three/}, and \texttt{python3 -B} \prog{code/risk_aversion_three/run.py} runs all of them.
Each finite inequality is checked by two separately written programs, which we call the first and the second program;
Table~\ref{ra3:tab:programs} at the end of the section names them. The two share the proposed tables, the trial paths, the price
band, the parameters of the weights and the inputs from Paper~2. Each checks the proposed tables with its own arithmetic.

\paragraph{Notation in this section.}
A prime denotes the next date unless a derivative is explicitly indicated. The unit is the stationary wage of the destination
economy, except in Section~\ref{ra3:corridor}, which uses the wage at $K_R$, the stock with gross return $1/\beta$. In
Sections~\ref{ra3:bands} to~\ref{ra3:existence}, $b$ and $c$ are assets and consumption on a trial path, and $b_0$ is the initial
draw from the stationary law. In Section~\ref{ra3:rival}, $(b,c)$ belong to the constructed path (``the reference'', which moves)
and $(a,u)$ to an arbitrary rival. Several letters are used again with a new meaning, which is stated where it begins. The function
$\rho(r)$ is a change of units and the number $\rho$ a bound on a residual. The pair $L,J$ brackets the return in
Section~\ref{ra3:trial}, $[L,U]$ brackets a ratio of stocks in Section~\ref{ra3:corridor}, and in Section~\ref{ra3:rival} $J$ is a
ratio of consumptions and $L$ a coefficient. The letter $B$ is the bound on the initial cost in Section~\ref{ra3:existence} and the
ratio of $K_R$ to its wage in Section~\ref{ra3:corridor}. The letter $U$ is $H'/H$ in Sections~\ref{ra3:existence}
and~\ref{ra3:rival}, $\mu$ is a charge in Section~\ref{ra3:existence} and a marginal utility in Section~\ref{ra3:rival}, and $A$ is
the productivity multiplier except for the products $A_j$ in Section~\ref{ra3:rival}.

The proof constructs a clearing path in a dated price band and excludes all rivals, including those outside that band. The
implications of the finite inequalities are analytic. The bounds themselves require computer assistance. The proof of
Theorem~\ref{ra3:thm} takes the rest of this section.

\subsection{Households and units}\label{ra3:model}

Use $\beta=.96$, production $A K^{.36}$ at unit labor, depreciation $.08$, no aggregate uncertainty, labor
$\ell_L=.8,\ell_H=1.2$ and $P_{ii}=.9$. Households choose nonnegative savings and positive consumption to maximize expected
discounted CRRA utility. Capital equals mean incoming assets. Invariant labor masses are halves. Couple households with the
same initial draw and the same labor draws throughout.

We use the stationary inputs of Paper~2, Section~20. For $\gamma=3$ the stationary gross return $R_*$ lies in
$(1.03733,1.03736)$, and stationary assets are bounded by 101. (Paper~2, Section~20.1, gives the bound 100 at the ends of
this interval in their own wage units; the change of units is by a factor of at most 1.00009.) In destination stationary wage
units, at stock $x$ times the destination steady stock $S$,
\[
 S=.5625/(R_*-.92),\quad r(x)=.92+(R_*-.92)x^{-.64},\quad Y_i(x)=\ell_i x^{.36}.
\]
Scaling goods and assets by $A^{25/16}$ preserves optimality and clearing. Thus the initial assets are $s b_0$ for stationary
assets $b_0$ and $s=A^{-25/16}$. Set $\gamma=3$. Paper~2, Section~20.4, compares saving in common units after multiplying
wealth and consumption at return $r$ by $\rho(r)=1+3(r-1.03733)$. We use both its individual bracket and the wider comparison
with $k=2,h=3,B=190$, so the scaled comparisons include the endpoint knots.

This wider comparison is part of the proof of Theorem~19 of Paper~2 (Section~20.4, ``Two types of comparison''), not of its
statement. It covers every risk aversion in $[2,3]$, hence the endpoint three, and says that scaled saving rises with the
return, for returns in $[1.03733,1.03902]$ and on assets up to 190. The programs \prog{wide.py} and \prog{region.py} of
Paper~2 check it.

At cash $M$ the threshold for saving $a$ is
\[
 d_i(a)=\left[\beta r'\sum_jP_{ij}C'_j(r'a+Y'_j)^{-\gamma}\right]^{-1/\gamma}.
\]
Save zero if $M\le d_i(0)$ and otherwise solve $a+d_i(a)=M$. The power mean is increasing, concave and homogeneous. Backward
induction from consuming all gives increasing concave cash consumption $C_i$ and nondecreasing saving. Indeed after the
corner the graph is $(a+d_i(a),d_i(a))$. A lower cash slope $p=\max(0,1-(\beta/r_{\min}^{\gamma-1})^{1/\gamma})$ propagates
since superadditivity gives threshold slope at least $p/(1-p)$. Ordered rows give higher consumption in the high state at
common assets. Comparison with deterministic all-low and all-high incomes bounds the ratio by 1.5 by homogeneity and
monotonicity in wealth.

On compact positive price ranges finite plans converge to the unique optimum continuously in cash and prices in the product
topology. Utility is bounded above by zero and consuming future income gives a uniform discounted lower tail bound. Truncated
values converge uniformly, finite-date cash is bounded on bounded initial sets, and strict concavity identifies the initial
choice by compact maximization. Euler conditions and slopes pass to the limit. Finite-date means are continuous by dominated
convergence.

\subsection{Enclosing arbitrary paths near the trials}\label{ra3:bands}

Write $R=R_*$ and use $R\in[1.03734765,1.03734771]$ by Section~\ref{ra3:trial}. Let $x_0=s\in[.984,1.016]$. For $t\ge0$,
enclose $x_t$ in $[l_t,u_t]$ given by
\[
 1\ \pm\ \left(.00156+.016(.95)^{\min(t,96)}\right),
\]
rounded out to billionths. The file \prog{band} records these bounds. Put $M_i(a,x)=r(x)a+Y_i(x)$, $g(x)=(.96r(x))^{1/3}$ and
let $H_i$ be the row power mean of order $-3$. The lower cash slope $p$ is .036 through date 62, .037 thereafter and at
stationarity. Check $(1-p)^3r^2\ge.96$ at the low return on each date. The weaker floor can always be retained when stepping
across the change.

Write $C_i(m)$ for cash consumption. Use the grid $a_n=.005n$ through 160. At lower threshold bounds $d^-_n$, the points
$(a_n+d_n^-,d_n^-)$ lie weakly below the cash consumption graph. Join them and the origin by chords and extend beyond the
last knot at slope $p$ to form $C^-$. At upper bounds $d^+_n$, cash $K_n=a_n+d_n^+$ permits saving at least $a_n$. At $m$ a
lower saving bound is the maximum of zero, the last passed grid saving and $a_n-(1-p)(K_n-m)$ at the lowest unpassed knot.
Omit absent terms. Subtraction from $m$ gives $C^+$. Both constructions use increasing knot cash levels. Running maxima of
threshold bounds are valid by monotonicity.

For a backward step use the next endpoints $x_k$ with width $D_x=u-l$ and a valid lower slope at the successor date.
Superscripts on $M_{jk}$ and $g_k$ use the respective endpoints of $R$. Put $m_{jk}^-=M_{jk}^--.60D_x^2$, $m_{jk}^+=M_{jk}^+$
and $m_j=\max_k m_{jk}^+$. At each savings knot take
\[
 d_i^- =\min_k H_i\left(\left(\frac{C_j^-(m^-_{jk})}{g_k^++ .002D_x^2}\right)_j\right),
\qquad
 d_i^+=H_i\left(\left(\max_k
 \frac{C_j^+(m_j)-p(m_j-m^+_{jk})}{g_k^-}\right)_j\right).
\]
Indeed $u=x^{-.64}\ge.8$ has range length at most $.64 D_x/.85^2$. Cash is affine in $u$ plus $\ell_j u^{-9/16}$. Its second
derivative is between zero and $1.2(9/16)(25/16)/.8^3$. The concave $g$ has absolute second derivative at most
$2(.96\cdot.11902)^2/(9\cdot.99^5)$. Multiplication by squared length divided by eight gives the two chord allowances. Thus
cash dominates interpolation of $m^-_{jk}$ and $g$ is bounded above by interpolation of the padded upper values. Concavity of
consumption and of $H_i$ and homogeneity give the lower formula by comparing interpolated numerator and denominator. For the
upper formula use the opposite chords and $C_j(M_j)\le C_j^+(m_j)-p(m_j-M_j)$, then maximize each component ratio at an
endpoint.

Initialize thresholds by zero and 200, valid by next cash and $g>.99$. Take 500 backward steps on the frozen band at 96, then
96 individual steps. Separately take 500 steps at stationary prices with slope $.037$. These are finite bounds on
infinite-horizon policies. Pool thresholds by pointwise minima and maxima from each epoch start $0,4,8,16,32,64$ through the
next start inclusive, ending at 96. Use the frozen table for every date from 96.

\paragraph{Laws.} Use the grid $b_j=.001j$ through 160. At each grid asset take lower cash $\min_k m_{ik}^-$ and upper cash
$m_i$, now using the current band. At lower cash subtract $C^+$, and at upper cash subtract $C^-$. Round the resulting
savings down and up to grid points with outward arithmetic and a floor of zero. For stationary comparisons both maps may be
capped at 101 by the supplied stationary support. For each map and state let $J_i(j)$ denote the least index at which the new
grid saving reaches $b_j$, with an extra index of tail mass zero if none does. From joint weak tails $q_i(j)=\Pr(b\ge b_j,i)$
of the comparison law update
\[
 q'_k(j)=\sum_i P_{ik}q_i(J_i(j)).
\]
Round down for lower tails and up for upper tails. This propagates the ordering by coupling ordered assets conditional on
labor, using monotonicity of actual saving and shared labor transitions. The upper calculation checks that assets capable of
exceeding 160 have zero incoming mass.

Start stationary lower and upper laws at zero and 101 with labor probabilities one half. Use 2,300 iterations, valid by
invariance. For a band $[s_-,s_+]$ read initial tails at indices $\lceil j/s_-\rceil$ and $1+\lfloor(j-1)/s_+\rfloor$
respectively for $j>0$. At zero keep mass one half. This rounds upper scaled assets up. Push forward for 96 dates with
individual bounds. Pool joint tails by minima and maxima over each epoch excluding its right endpoint.

For dates from 96 onward start comparisons at zero and 160. Improve them 2,300 times by applying the frozen map and taking
minima of lower and maxima of upper tails with the original bounds at date 96. Each pass covers all dates from 96 by
separating the first date and its successors. The upper endpoint check justifies the initial invariant support bound. Keep
this tail separate from dates 64--95. Retain every tenth index. For increasing payoffs use upper masses given by differences
of successive upper tails on the retained grid, evaluating at the right endpoint of each interval. For decreasing payoffs use
lower masses at left endpoints. This follows by rounding actual holdings down to the retained grid and comparing weak tails.
Both programs check that the last upper tails vanish.

\subsection{Trial residuals}\label{ra3:trial}

\begin{lemma}[Trial residuals; computer-assisted]\label{ra3:lem:trial}
Put $F_t=x_t-\E b_t/S$ for optimal holdings on a trial path. For the two direct rows $A=1.01,.99$ in \prog{g1/example.txt} use $x_0=A^{-25/16}$ exactly. Check this differs from one plus the recorded deviation by less than
$10^{-12}$ using sixteenth powers. For the 129 and 128 rows of \prog{g1/mesh.txt} and \prog{g1/mid.txt}, use the recorded initial
deviations exactly. Deviations from one are in trillionths for dates 0 through 699 and zero thereafter. Then
\[
\begin{gathered}
 L=1.0373476752<R_*<1.0373476780=J,\\
 \|(F_t)_{t\ge1}\|_2<\rho,\qquad
 \rho=.000067\text{ direct},\quad .000090\text{ mesh}.
\end{gathered}
\]
\end{lemma}

\begin{proof}
At both endpoint returns enclose stationary consumption with the four proposed piecewise linear tables. In the first program
check the cash graph of Section~\ref{ra3:model} using threshold chords on each savings segment. For an upper bound increase
both endpoint thresholds by $.12501\,d_{\rm right}(a'/a-b'/b)^2$, taking the larger incident correction, where
$(a,b),(a',b')$ are the two successive pairs of successor consumptions. The second derivative in segment units has absolute
value four times the threshold times the product of normalized inverse-cube weights times the squared difference of log
derivatives. The product is at most $1/4$ and the difference in magnitude is largest on the left. Interpolation costs at most
one eighth of the maximum curvature. Check the proposed current graph below or above the resulting graph at all breakpoints
of both. A minimum ratio of true to lower consumption below one would imply greater true saving at that point. Strictly
higher successor consumption at that saving and homogeneity then contradict the minimum ratio by the Euler equation. The
maximum ratio above one for the upper bound gives the reverse contradiction. The second program instead splits at successor
knot preimages and checks coefficients in the degree-six Bernstein expansion of
\[
 .96r c^3[p_i C_H^3+(1-p_i)C_L^3]-C_H^3 C_L^3,\qquad p_i=P_{iL},
\]
nonpositive for the lower bound and nonnegative for the upper where saving is positive, as in Paper~2, Section~20.

Propagate bounds on expectations of increasing convex wealth functions separately by label. True saving is increasing and
convex, preserving this class under composition and expectation. At comparison atoms use the relevant bound on saving, then
split onto neighboring grid points preserving the mean for an upper bound, or pool into conditional means by destination
label for a lower bound. Jensen gives the stated directions. The approximated policies need no shape assumption for this
step. Start stationary bounds at zero and 100 by the endpoint support from the checked invariant graphs. After $n=5300$ steps
in the first program and 5700 in the second require the upper mean at $L$ below $.5625/(L-.92)$ and the lower at $J$ above
$.5625/(J-.92)$ including rounding errors. This brackets the unique stationary return by continuity. Take lower and upper
stationary proxies $\nu^-,\nu^+$ at $L,J$, dividing and multiplying their assets respectively by $m=\rho(J)/\rho(L)$ by
Section~\ref{ra3:model}.

Start the trial with both proxies multiplied by the trial scale. Use backward comparison through $T=700$, then transport
forward to terminal proxies $\mu^\pm$. At $T$ the scaled saving order gives
\[
 C_J^-(b/m)-(J-L)(b+3.6)\le C_*(b)
 \le C_L^+(mb)+(J-L)(b+3.6)
\]
in incoming asset coordinates, by evaluating at common scaled wealth $\rho(R_*)b$ and using monotonicity. The second program
uses $s_L(b)/[1+3(J-L)]\le s_*(b)\le[1+3(J-L)]s_J(b)$ for the saving functions. Apply only inside the verified domain. The
second program extends upper consumption beyond 99 by the upper value at 99 and an upper secant slope from 98 to 99, and
lower consumption by monotonicity. The first program repeats the graph comparisons on the trial, with factor .1251. The
second program uses lower chords and upper supporting lines. A line dominating successor consumption in each state gives an
upper threshold line by the power mean's supporting plane. A threshold line of slope $d$ becomes a cash line of slope
$d/(1+d)$, also valid at the corner by the cash bound.

In the first program let $\epsilon=8\cdot10^{-11}$. Let $b_t^\pm$ be the resulting means. Compute
\[
 d_t=\max\left(0,\ x_t-
 [b_t^--(n+t)\epsilon](L-.92)/.5625,\ 
 [b_t^++(n+t)\epsilon](J-.92)/.5625-x_t\right)+10^{-11}.
\]
For two discrete laws define
\[
 G(P,Q)=\sum_i\max_{k\ge0}\int(b-k)_+\,d(P_i-Q_i)(b),
\]
where subscripts denote joint masses by label. Only zero and the two lists of atom locations need be tested. Denote
stationary and terminal proxies by $\nu^\pm$ and $\mu^\pm$, and set
\[
 g=\max\{G(\mu^+,\nu^-),G(\nu^+,\mu^-)\}+(2n+T)\epsilon+10^{-10}.
\]
The final check is
\[
 \sum_{t=1}^T d_t^2+(4.2g)^2 < \rho^2.
\]

The second program uses outward projection, $10^{-10}$ on each normalized mean and outward conversion for the terminal
comparisons. To see why the tail test suffices, conditional expected wealth $j$ dates later at the true stationary prices is
increasing, convex and $.99862^j$-Lipschitz in current wealth. Subtract its value at zero separately within each label. Those
constants cancel between the true terminal and stationary laws. Every resulting function is a nonnegative mixture of
$(b-k)_+$ with total weight at most $.99862^j$, by integrating its increasing right derivative. Hence mean discrepancies are
at most $g(.99862)^j$. Dividing by $S$ and summing squares for $j\ge1$ costs less than $(4.2g)^2$. Indeed
$(.96J)^{1/3}<.99862$. Section~\ref{ra3:arithmetic} gives the operation bounds.
\end{proof}

\subsection{From the trial to an equilibrium}\label{ra3:existence}

The interlaced rows give every scale from .984 to 1.016 in steps of .000125. Fix a center $\hat x$ with initial scale $\hat
s$ in the same band as $s$, $|s-\hat s|\le\delta$. Use $\delta=0$ directly and $.0000625$ on the mesh. Put the future
coordinates $1,\ldots,n$, $n\ge700$, in the closed Euclidean ball of radius $D=.00156$ around the center, keeping later
coordinates one. Join the center to a boundary trial by a straight line, varying the initial scale on the same line. Initial
assets are always $x_0 b_0$ with $b_0$ here the original draw. Both endpoints lie in the convex band of
Section~\ref{ra3:bands} since we check
\[
 l_t+D\le\hat x_t\le u_t-D\qquad (t\ge1).
\]

\begin{lemma}[Differentiation]\label{ra3:lem:diff}
Write $v=\dot x$, use $b$ for current assets, $c$ for consumption, $X=\dot b$, $Z=X'$, $y=\dot c$, and
\[
 e=.64(r-.92)/x,\quad e_* = .64(R_*-.92),\quad M=.36x^{-.64}\ell_i-eb,
 \quad y=rX-Z+Mv .
\]
Put $H=(1+.041b)^3,\ U=H'/H,\ W=3H/c^4$. Take bounded coefficients $K=Wk_{ti}(b)$ and $P=\E_t K'$. For almost every
point of the line,
\[
 0=\E[-WU Zy+PZ^2]_0+
 \sum_{t\ge1}\E\left\{W[(\beta r X-UZ)y+\beta e c v X/3]+PZ^2-KX^2\right\}_t .
\]
\end{lemma}

\begin{proof}
For fixed $n$ the stationary continuation has Lipschitz consumption and saving. Finite backward induction gives local
Lipschitz dependence on the line parameter, uniformly on bounded cash sets. The threshold uses positive consumptions and
inversion of $a+d(a)$ is 1-Lipschitz in cash and in uniform shifts of $d$, including at the corner. Forward induction gives
the same property along histories. Fubini and countably many dates give simultaneous differentiability almost everywhere,
also for both successors. A null set of line parameters is enough, because the market-clearing errors are Lipschitz along the
line and are therefore the integrals of their derivatives. For Euler slack $D_c=c^{-3}-\beta r'\E_t(c'^{-3})$ we have
$Z\dot D_c=0$. At positive saving slack vanishes locally, and at zero saving the derivative of nonnegative saving is zero. In
the product $H' Z\dot D_c$ the current marginal contributes $-WU Zy$. At the next date the two shifted terms are $W\beta rX
y$ and $W\beta e c v X/3$, using $X'=Z$. Add the telescoping squares starting at $P_0 Z_0^2$. No derivative of $H$ or $K$ is
taken. After date $n$ the stationary saving contraction gives geometric decay of derivatives, justifying summation. The
finite-date bounds justify differentiating expectations.
\end{proof}

\paragraph{Initial cost.} Write $A_0$ for the derivative in $s$ of $.92s b_0+s^{.36}[(R_*-.92)b_0+\ell_i]$. Since
$y_0=A_0v_0-Z_0$ and $P_0\ge0$, completing the square costs at most $Bv_0^2$ in expectation if $\E[WU A_0^2/4]\le B$.
Split the scale in steps of .01 from the left, shortening the last. In each stationary asset bin of width .01 use lower cash
and lower chords for $c$, upper cash less this bound for $b'$, and the upper asset, upper return and lower scale for $A_0$.
Integrate the running maximum by label against upper stationary tails, and maximize over scale cells.

\paragraph{Future costs.} Set
\[
 \mu=.14+.016b+.075(b-16)_+^2+.006(b-10)_+^2+.14(1-b/1.5)_+,
 \qquad T=.32c(e-e_*c^3/H).
\]
Integrate increasing and decreasing parts separately by Section~\ref{ra3:bands}. Since $WT=W\beta ec/3-\beta e_*$, require in
each .005 asset bin through 160, each label and each date from one,
\begin{equation}
 W[(\beta rX-UZ)(rX-Z+Mv)+TvX]+PZ^2-KX^2+\mu v^2\ge0 .\label{ra3:eq:point}
\end{equation}
At positive saving the Euler equality yields the lower bound on $P/(WU)$
\[
 q=(\beta r')^{-4/3}
 \frac{p_i l^4 k_L^-+(1-p_i)k_H^-}{(1-p_i+p_i l^3)^{4/3}},
 \qquad l=c'_H/c'_L,
\]
where $k_i^-$ denotes a successor lower bound. Take the lowest value on the allowed bins, returns and consumption ratios from
Section~\ref{ra3:bands}. Differentiation places the minimum at $k_H^-/k_L^-$ clipped to the ratio interval. Indeed $W'/
(WU)=(c/c')^4$ and Euler eliminates the level of successor consumption. At zero saving $Z=0$, so replacing $P$ is harmless.
Cash and consumption bound possible saving. To tighten the range of net saving on a bin, its incremental slope is at most
$(1-p)r-1$. For the upper bound use the left endpoint plus the positive part of this slope bound times width, reversing for
the lower bound at the right.

Writing $a=1/(1+q)$, eliminate $Z$ and then $v$. With $J_0=T+rMa[\beta q-(U-\beta)/2]$, the two finite checks are
\[
 G=\mu-WUM^2a/4>0,\qquad
 0<k\le ar^2[\beta q-(U-\beta)^2/(4U)]-WJ_0^2/(4G).
\]
Where upper cash lies below the lower zero-saving threshold, just check $0<k\le\beta r^2-W(\beta rM+T)^2/(4\mu)$. From 96 use
one table. Iterate the upper bounds capped at .25 to obtain proposals. Accept only when the table itself passes all interval
tests against its own successors. Work backward to date one, taking the minimum across current price pieces. The first
program uses two terminal price pieces, separate minima by successor label and $2\cdot10^{-7}$ deductions. The second program
uses one terminal piece, minimizes conditional bounds over common successor bins and deducts $10^{-8}$. The full successor
price range remains in both.

\paragraph{Existence.} Put $F_t=x_t-\E b_t/S$. Then $\E X=S(v-\dot F)$ and $\beta e_*S=.3456$. Write $M_\mu$
for an upper bound on $\E\mu_t$ at all dates from 1. Integrate Lemma~\ref{ra3:lem:diff} and \eqref{ra3:eq:point} on
the line. The center error costs at most $.3456D\rho$ by Cauchy--Schwarz. On the boundary, using future coordinates on the
left,
\[
 .3456\langle v,F\rangle/D^2
 \ge .3456(1-\rho/D)-M_\mu-B(\delta/D)^2 .
\]

\begin{table}[ht]
\centering
\caption{Bounds used in the existence step.}\label{ra3:tab:bounds}

\smallskip\small
\begin{tabular}{lcc}
\toprule
Bound&First program&Second program\\
\midrule
Initial $B$&$21.534076$&$21.519672$\\
Maximum mean $M_\mu$&$.262564$&$.262517$\\
Direct residual norm&$.00006429$&$.00006661$\\
Maximum mesh residual norm&$.00008579$&$.00008830$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{ra3:tab:bounds} gives the bounds of the two programs. With $B=21.535,M_\mu=.26257$ the right side exceeds .0681
directly and .0285 on the mesh. If the projected continuous $F$ had no zero, the map $\hat x-DF/\|F\|$ would have a Brouwer
fixed point contradicting this sign. Date zero clears by construction. Let $n$ increase. A diagonal subsequence converges
coordinatewise in the same ball by the finite partial sums. Continuity yields clearing on every date. Call this path the
reference.

\paragraph{Convergence.} The center is eventually constant, so $x-1$ is square summable and $x_t$ tends to one. By
Section~\ref{ra3:model} the shifted saving rules converge uniformly on $[0,160]$ to the stationary rule, since shifted prices
converge in the product topology and the asset interval is compact. Couple a stationary draw with the reference using the
same labor history. The mean absolute asset gap satisfies $d_{t+1}\le .99862d_t+o(1)$ by stationary saving contraction. Thus
it vanishes, proving the asserted convergence of the joint law.

\subsection{Bounds for every possible rival}\label{ra3:corridor}

Temporarily change units. Take $s\in[.861,1.18]$ multiplying stationary incoming assets. Define $K_R$ by a pretax marginal
product of $73/600$, making $\beta r(1)=1$. Use its wage and $z=K/K_R$, $B=675/146$, $m=73/600$, $r(z)=.92+m z^{-.64}$,
$w(z)=z^{.36}$, $F(z)=.92z+(m/.36)w(z)$, $g=(\beta r)^{1/\gamma}$. Write $K_*$ for physical stationary capital. The
stationary prices in Paper~2 imply $\sigma=K_*/K_R\in[L,U]$, with the fresh notation $[L,U]=[1.057,1.059]$. Thus
$.89<z_0=s\sigma<1.25$. For our interval $z_0>1$. We need $1\le z<1.42$ and $z'\ge1+.935(z-1)$.

\paragraph{Tangents.} Capital is bounded above by resources. At date zero a household can save a small fixed positive amount
and maintain it forever. At low stocks returns exceed two, and away from zero wages cover depreciation of a sufficiently
small holding. Thus utility is finite and two-date variations give the Euler inequality. Jensen gives $C'\ge g(z')C$ for
aggregate consumption $C=F(z)-z'$. If $z'<\min(1,z)$, then $C'>C>F(z')-z'$, forcing $z''<z'$ and hence geometric consumption
growth, impossible. Therefore $z'\ge\min(1,z)$. For the upper side use the cap and slope pairs $(Z,h)$
\[
(5,.921),(3,.925),(2,.930),(1.6,.933),(1.46,.935).
\]
Set $T(z)=1+h(\min(z,Z)-1)$, $D=F-T$ and $Q=g(T)D-D(T)$. On each $.001$ cell from one to $Z$ check $Q(l)\ge0$ and
$Q(l)+.001\inf Q'>0$, bounding
\[
Q'=g(T)(r-h)-h(r(T)-h)-.074752h T^{-1.64}D/(\gamma g(T)^{\gamma-1})
\]
factorwise from below. Here $l$ is the left endpoint, $Q(1)=0$, $D$ increases and $Q$ increases beyond the cap. Also
$g(T(Z))+r(T(Z))-h>1$. If $e=T(z)-z'>0$, aggregate consumption is $D(z)+e$, and the next excess is at least
$[g(T(z))+r(T(z))-h]e$ by Euler--Jensen. Here $z'\ge1$. The growth factor exceeds one uniformly, contradicting bounded
resources. This proves each tangent. The cap of five follows by the 25-step test of Paper~2, Section~20.2, from $4.7$ with
the corresponding slope. The program checks $F(4.7)-.8/B<5$, $F(5)-1/B<5$ and $L_0>1$ for $z_0^*=4.7$, $z_{j+1}^*=T(z_j^*)$,
$L_{25}=.8$, $L_j=\min(.8w(z_j^*),L_{j+1}/g(z^*_{j+1}))$. These consumption floors apply on the upper side since subsequent
stocks stay above one. From below one $F(1)<5$ suffices.

\paragraph{Predecessor test.} For a known ceiling $Z$ use any lower cash slope $p\le\max(0,1-g(Z)/r(Z))$ as in Paper~2. Let
$q$ be a coupled lower asset, $b$ true assets, and $c_i$ a lower rule for current consumption under the given future stock
lower bounds. For current $z\le v$, the test at target $y$ is
\[
BF(v)-\E c_i(r(v)q+w(v)\ell_i)-p\,r(v)(Bv-\E q)<By.
\]
This forces $z'<y$. Indeed, raise current wages to $w(v)$, and bound the saving increment from $r(v)q$ to $r(z)b$ by $1-p$
times their nonnegative difference. Then use $r(z)z\le r(v)v$. This step works even below one.

All forecast stocks are at least one. Append 175 iterates of the applicable tangent to $y$, starting with terminal
consumption $.8$. Use the conditional power mean of order $-\gamma$ divided by $g$ for the Euler threshold. At savings
$a=0,.02,\ldots,3.68$, a lower threshold $d$ gives a lower consumption point $(a+d,d)$ in cash. Join with chords including
the origin, extending at slope $p$. Evaluate at lower cash and iterate backwards, prepending each forced predecessor to the
forecast. Cash $M_i(a,z)=r(z)a+w(z)\ell_i$ increases for $z\ge1$ on this grid since $a<B\ell_i$.

\paragraph{Wealth.} On the $.002$ grid through $3.68$, upper cash is $M_i(a,Z)$ throughout the corridor. Indeed the only
possible interior critical point is a minimum and the code checks $M_L(3.68,.89)<M_L(3.68,1.27)$, the binding endpoint
comparison. Iterate 300 dates from consume-all upper consumption. From successor bounds compute upper thresholds plus savings
$D_j$ with running maxima. At upper cash $M$ the saving lower bound is the largest passed grid saving, or zero, also
maximized with $a_j-(1-p)(D_j-M)$ for the first unpassed point if any. Subtract from $M$ for upper consumption. This is valid
at actual cash by monotonicity. At a forced lower stock and lower grid asset use the largest passed grid saving at lower
cash, or zero.

For dates before zero use a stationary prehistory scaled by $.86$. In the preceding calculation use ceiling $U$, lower stock
$L$, incoming assets $\min(q/.86,3.68)$, then multiply the lower saving by $.86$ and round down. This synthetic process
enters below the initial draw. At each step minimize the two lower saving maps so the bound holds without knowing the
calendar date. Initialize at zero with invariant labor probabilities. Propagate by the Markov matrix, rounding positive-asset
masses down and assigning remainders to zero within state.

\paragraph{Certificate.} A block in \prog{corridor.witness} records curvature, known ceiling, target, tangent slope and row
count. Each row records a length and bounds $v_1,\ldots,v_n$ on successively earlier stocks conditional on the target being
reached. Each bound applies if its date is nonnegative. Put $v_0=y$. At index $i$ retain an earlier bound or check the strict
test with target $v_{i-1}$ and current cap $v_i$. Form the lower wealth law from the preceding row's earliest bound through
index $i+1$, or use zero assets for an empty history. Conditional on index $i$ existing, nonnegative dates in that history
satisfy the earlier bounds, while negative dates use the stationary prehistory. Each final row has all entries above $1.25$
and ends with $Z$. Thus either the initial stock would exceed $1.25$ or some stock would exceed $Z$. Successive blocks prove
the ceilings. Stock entries use units $10^{-9}$, slopes $10^{-3}$. The first program rounds outward on a $10^{-9}$ lattice
with mass quantum $10^{-15}$. Integer power comparisons with directed bounds verify root proposals. Secants only select test
points.

The second program factors $Q$ by $z-1$. Above one it verifies
\[
 (1-h)(\bar r-h)\sum_{j=0}^{\gamma-1} g(T)^j
 \ge \beta m h\,\frac{1-T^{-.64}}{T-1}D(z)
\]
with $\bar r$ the average return between $z$ and $T$, using the midpoint lower bound by convexity. Below one it reverses the
test and uses the maximum return. It minimizes the upper consumption estimate across the upper threshold knots, propagates
probabilities exactly and uses directed integers with denominator $2500\cdot2^{40}$.

\subsection{Comparing the moving reference with every rival}\label{ra3:rival}

Return to stationary wage units and reset the notation. Here $b,c$ are the moving reference choices and $a,u$ those of the
rival. Put $X=a-b,Z=X',y=u-c$. Let $x,\tilde x$ be their stocks divided by $S$, $R,r$ their returns, and
\[
 v=\tilde x-x,\quad e=(R-r)/v,\quad f=(\tilde x^{.36}-x^{.36})/v,\quad M=f\ell_i-eb.
\]
Use continuous limits at zero. We have $X_0=0$, $\E X=Sv$ and $y=rX-Z+Mv$. By Section~\ref{ra3:corridor} and
$\sigma^{16}=[(73/600)/(R_*-.92)]^{25}$ we have $.944\le\tilde x\le1.343$. No convergence assumption is imposed on the rival.

Write $\lambda=c^{-\gamma}$, $\mu=u^{-\gamma}$, $D_c=\lambda-\beta R'\E_t\lambda'$, $D_u=\mu-\beta r'\E_t\mu'$,
$\mathcal L=(D_c-D_u)Z\ge0$. Define
\[
 A_j=\lambda^{j/\gamma}\mu^{(\gamma+1-j)/\gamma},\quad
 W=\sum_{j=1}^{\gamma}A_j,\quad \omega_j=A_j/W,\quad
 T_j=R(\beta R)^{1/\gamma}(r/R)^{(\gamma+1-j)/\gamma}.
\]
Then $\lambda-\mu=Wy$. Use $H=(1+mb)^\gamma$, $U=H'/H$, $V=1-\tau c^\gamma/H$, and weights $\pi_0=1,\ \pi_t
h_t=\beta\pi_{t-1}$. Take $m=.037,\tau=.870$. At each date use a common price cell. Set $h=.999,1.0015,1.006$ as the upper
endpoint of its difference interval is below .035, from .035 to below .16, or at least .16. In millionths start $k_0=5500$
and add $70,55,40,26,12,6,0$ per date in epochs starting at $0,4,8,16,32,64,96$. Thus $k'=k_{t+1}$ reaches .007312 and stays
there.

For $p=P_{iL}$, $l=c'_H/c'_L$, $J=u'_H/u'_L$, the conditional expectation of $A_j(\beta R'\lambda',\beta r'\mu')$ equals
$A_j(\lambda-D_c,\mu-D_u)$ times
\[
 P_j(l,J)=\frac{1-p+p l^j J^{\gamma+1-j}}
 {(1-p+p l^\gamma)^{j/\gamma}(1-p+p J^\gamma)^{(\gamma+1-j)/\gamma}} .
\]
Paper~2, Section~20.7, gives $1\le l,J\le1.38$ on $1\le z\le1.42$ under the stock bounds there. These apply to both paths by
Section~\ref{ra3:corridor} and the one-step upper increment $.06$ from the lower consumption intercepts in that section of
Paper~2, which uses only the corridor and clearing. Use $P=\min_{J=1,1.38}\sum\omega_j P_j(l,J)$, minimizing each coefficient
in $l$ at the bin endpoints. This is valid by separate concavity in the normalized low/high probability factors, equivalently
in $(1-p+p J^\gamma)^{-1}$ and its counterpart for $l$. By H\"older, each exact coefficient is at most the larger of $(1-p+p
l^4)/(1-p+p l^3)^{4/3}$ and its counterpart for $J$. Both increase up to 1.38 and stay below 1.04. Consequently
\[
 \beta\E_t[T'W']\ge PW-1.04(W-W_0),\qquad
 T=\sum_j\omega_j T_j,\quad W_0=W(\lambda-D_c,\mu-D_u).
\]
Here $W(\cdot,\cdot)$ is the sum of the three marginal products $A_j$.

\paragraph{Slack.} Either path has consumption at least $.783+.024ra$ in its own notation. The floor follows from the lowest
wage, $\beta r\le1$, and the cash slope from $r\ge1.017$. Since labor income is below 1.34, also $u\ge.76+.024a'/.976$. At
$Z>0$ only $D_c$ can be positive. In that case $b'=0$, $Z=a'$ and $d_0=(\lambda-D_c)^{-1/3}\le1.36$ by next cash at zero.
Concavity in the first marginal, using its derivative at the smaller value, gives
\[
 Z(W-W_0)/D_c\le (Z/u)[1+2d_0/(3u)+(d_0/u)^2/3]
 \le (.976/.024)1.2 .
\]
Indeed with $t=.76/u$ use $(1-t)(1+1.2t+1.08t^2)\le1.2$. Interchange paths when $Z<0$. Thus $1.04k'Z^2(W-W_0)\le.63\mathcal
L$.

\paragraph{Summation.} Define
\[
 I=H\{W[(hrX-UZ)y+k'UPZ^2-khTX^2]+he v\lambda X\}+.37 H'\mathcal L .
\]
Then $\sum_t\pi_t\E I_t\le0$. To see this, multiply the conditional inequality by $k'H'Z^2$ and use the slack bound.
Expand $H'\mathcal L=H'ZWy-\beta H'Z\,\E_t(R'\lambda'-r'\mu')$. Shift the successor terms, using
$R\lambda-r\mu=rWy+ev\lambda$, the weight recursion and $X_0=0$. Absolute convergence follows from bounded reference assets,
consumption floors, bounded mean assets and $a'\le.976a/\beta+1.5$ since $.976<\min h$.

\paragraph{Finite comparison.} Require $I\ge he\tau(vX-Sb_*v^2)$ with cell costs $b_*$ of mean strictly below one. After
extracting $he\tau vX$, optionally subtract $\theta heH\lambda VvZ/r$ from the remaining expression without the reserved
slack. Use zero unless $V>0$ and cash forces a reference corner with certified slack $D_c>0$. There $Z\ge0$. Use $\theta=1$
if $v\ge0$. Otherwise choose $0\le\theta\le1$ with $\theta heV|v|\le.37D_cUr c^3$. This makes the adjusted expression a lower
bound including the reserve.

Put $d=u/c$, $N=1+d+d^2$, $\eta=\min(1,1/d)$ and $\omega_j=d^{j-1}/N$. At $v\ne0$ multiply the adjusted expression by
$\eta^2/(HWv^2)$. With $L=k'UP$, $G=hecV\eta d^3/N$, in coordinates $z=\eta y/v$, $q=\eta X/v$ the coefficients on
$z^2,zq,q^2,z,q,1$ are
\[
\begin{gathered}
 U+L,\quad r(h-U-2L),\quad Lr^2-khT,\\
 -(U+2L)M\eta+\theta G/r,\quad
 2LrM\eta+(1-\theta)G,\quad LM^2\eta^2-\theta GM\eta/r.
\end{gathered}
\]
The second program uses $cd^3/N=c/3+(u-c)(1+2d+3d^2)/(3N)$ to transfer part of the fifth coefficient into the second.

Enclose reference choices by Section~\ref{ra3:bands}, including both successor labels. Paper~2, Section~20.7, gives
$u\ge\min(A_i+B_i a,C_i+.025a)$ with Ramsey intercept pairs $(.8,.99),(.974,1.035)$, multiplied by at least $.944^{.36}$
here, and slopes $.044,.0311$. Thus
\[
 \max(0,(u-\ell_i\tilde x^{.36})/r)-b\le X\le
 \max((u-A_i)/B_i,(u-C_i)/.025)-b.
\]
Use these bounds and $y=c(d-1)$, subdividing $d$ below one and $1/d$ above one. In each sign quadrant bound coefficients
below on absolute coordinates. Check edge endpoints, feasible edge vertices and any interior positive-definite stationary
minimum. A singular flat minimum extends to an edge. Require positive definiteness for unbounded rectangles. The homogeneous
$v=0$ case follows from the same pivots in cells touching zero. Charge the negative part of the minimum times $HW/(\eta^2
he\tau S)$, requiring zero loss at reciprocal endpoint zero.

For each common price pair bound the mean by splitting each label's mass interval at both bounding laws' weak tails and using
the largest charge between the two quantile bins. The notes \prog{A/NOTES.md} and \prog{B/COMPARISON.md} in the program
folder give the partitions. The two coverage programs read the actual price rectangles. In every epoch they cover the hull of
the reference band through the next start and all differences to every admissible rival. The last epoch is infinite. All 586
rectangles pass each check. The worst mean bounds are .933641105 in the first program and .904886438 in the second. Taking
expectations now gives strict positivity whenever $v\ne0$ since $\E X=Sv$. Summation forces $v=0$ at every date, and
strict concavity fixes the household choices. This completes the proof of Theorem~\ref{ra3:thm}, given the arithmetic of the
next subsection.\qed

\subsection{Arithmetic}\label{ra3:arithmetic}
Both programs use 64-bit signed integers with 128-bit products where required, or IEEE binary64 under nearest rounding with
outward guards. All programs use assertions. They are not compiled with fast math or contraction. An unguarded approximation
may propose an interval or a table. Only the enclosing checks count. The numerical bounds in the theorem allow for the
printed precision of the final totals.

\paragraph{Stationary policies and the trial residual.}

The common proposal generator supplies knots and candidate values only. Each check builds the stationary laws anew. The error
allowances of the first program are derived at the end of this subsection, and the note \prog{g1/METHODS.md} in the program
folder describes its graph inequalities. On the primary stationary policy tables the root checks use extended precision with
at least 64 significand bits. The final signs use 5,300 iterations on 52,001 grid points. The direct trials use 14,500 policy
intervals and 17,000 law intervals. The interlaced grids use 11,000 and 13,000. The starting allowance on the law corrects
for both the stationary price transformation and the nonrational initial scale. Trial signs are taken from opposing prices
and policies, with the slope product \eqref{ra3:eq:slope} verified for every row.

The second program uses 15 decimal places and exact integer comparisons for the stationary Euler signs. To check the lower
consumption graph take lower current cash and interpolate the successor table at the resulting saving. This increases the
future marginal at fixed graph height. For the upper graph use the opposite choice. Split where the resulting affine saving
crosses zero or any grid point. Check all seven coefficients of the signed degree-six polynomial, directing each of its two
products separately. If saving is constant, using the two endpoint consumption heights still checks the full segment. The
four policy checks in \prog{g3/verify.cpp} use integer outward interpolation. Values are below 8, so the unreduced products of
scaled cubic coefficients, including the largest combined binomial weight 20, stay below the signed 128-bit limit.

The second program iterates the stationary law 5,700 times. At each asset grid point the next interval length is the floor of
$(10^{15}+x)/13500$ in integer units, clipped at 100. Conditional label mass is $10^{17}$. Upper projection splits upward
with denominator $2^{60}$ and rounds the mass going right up. Lower projection pools and floors mean wealth. Round the
successive cumulative label masses after the transition down for upper laws and up for lower laws. Totals are exactly
conserved. The common-unit factor in the second program is bounded above by $1+3(J-L)$. It uses that factor for the initial
law and the terminal saving estimates.

The trial part of the second program, \prog{g3/trial.h}, uses 18,000 points for the direct cases and 14,000 for the mesh. The
grid from 0 to 115 need only be increasing and spaced by more than $10^{-6}$. For prices use the binomial series through
degree 13 with $|x-1|\le.03$. The Taylor remainder is at most $.03^{14}/.97$. The absolute sum of the nonconstant terms is
below .23. With binary64 unit roundoff below $1.12\cdot10^{-16}$, the accumulated sum error is below $10^{-14}$ including the
recurrence for each term (bound term $k$ by its absolute magnitude times $5k$ units of roundoff). Return bounds widen by
$2\cdot10^{-14}$ plus $2\cdot10^{-13}$ at zero. The initial wage error from rounding the exact multiplier is below $10^{-12}$
and covered by the cash guard. Upper support lines cover the graph at all knots and the extrapolated endpoint at 116, by the
secant bound in Section~\ref{ra3:trial}.

For upper lines evaluate the homogeneous mean of the successor line heights at the saving knot. Its gradient dotted into the
two lines is an upper bound everywhere by concavity and Euler homogeneity, including where a line gives a loose bound. Carry
each resulting line's slope through cash inversion. The upper envelope used is the minimum of any selected valid lines and
the cash bound. Lower evaluation uses the chord or the final height. The positive guard in each direction is
$2\cdot10^{-11}$. Inputs lie between .5 and 10 and slopes between 0 and 1.2. A cube-root proposal passes a relative cubing
check of $2\cdot10^{-14}$. Its relative error including input arithmetic is below $1.2\cdot10^{-14}$. In the slope
calculation all factors and sums before the final line evaluation are nonnegative. The gradient has relative arithmetic error
below $4\cdot10^{-14}$ including the root. Passing to $d/(1+d)$ does not increase this relative error. Even multiplied by 170
this error is below $7\cdot10^{-12}$. Products and differences on cash and linear interpolation cost below $10^{-12}$ since
the cash knot gap is at least the grid gap less two guards, and the interpolated height increment is no larger than that gap
plus two guards. At a nearly tied knot either adjacent formula has the same limiting value within these guards. The line
evaluated at an off-grid asset is carried as its height and slope, and rounded out again in computing saving.

The trial masses of the second program remain integers. The right split uses a guard of $2\cdot10^{-15}$ times the incoming
mass plus one integer unit before truncation. The lower bucket mean is decreased by $(n+1)5\cdot10^{-13}$ for $n$ incoming
terms, then floored at the bucket's left edge. This dominates positive summation and conversion errors even at 156 units of
wealth. Count includes the incoming terms of both labels. The cumulative rounding rule above applies again. Normalized means
use $10^{-10}$ of padding, exceeding the error of at most 36,000 nonnegative additions with mean below six. The terminal
sweep converts locations out by $10^{-12}$ and evaluates calls by integer tail differences. The final norm uses a $10^{-12}$
guard and rounds up in trillionths.

\paragraph{Prices, moving laws and comparisons.}

The first program uses the billionth grid for cash, thresholds and real root arguments, with intermediate powers rounded at
$10^{-14}$. Write $P=10^9,V=9P^4$. To bound the conditional inverse-cube mean at integer inputs $a,b$, take floors of
$V/a^3,V/b^3$. Their 9-to-1 sum, with ten added for the lower bound and zero for the upper, bounds the denominator of the
cubed mean with numerator $10V$. Divide down, take the integer cube root by bracketing with cubes, add one for the upper
direction. Zero input gives zero. Even $10V$ is below $2^{127}$. All law masses use denominator $10^{17}$. The note
\prog{B/ROUNDING.md} in the program folder describes the dated computation of the second program, which uses the chord
allowances .062 and .0002 in place of .60 and .002.

The endpoints of the derivative and initial-cost intervals of the first program are widened at every operation by
$10^{-14}(1+|z|)$. Threshold interpolation adds $10^{-9}$ in the outward direction. Cash knot conversion error is below
$5\cdot10^{-14}$. Adjacent cash abscissas are at least .005 apart, and the chord's saving increment is .005. Perturbations of
the abscissas thus cost at most three times their absolute errors plus arithmetic on terms below 400. Either neighboring
candidate at an upper threshold is valid with this guard. Successor bins receive $10^{-8}$ in index units. The terminal
iteration can use ordinary floating point for proposals. The accepting pass checks every entry with interval arithmetic,
bracketing the cube root by cubing. Only this pass and the verified dated steps enter the proof. The notes \prog{B/NOTES.md},
\prog{A/NOTES.md} and \prog{B/COMPARISON.md} describe the other calculations. The corridor programs and their witness use the
units of Section~\ref{ra3:corridor}.

\paragraph{Rounding in the first program for the trial residual.} Use binary64 round-to-nearest, extended precision with at
least 64 significand bits and contraction of floating operations disabled. Bracket the wage power by checking 25th powers
against ninth powers. Verify cube-root candidates by cubing, with the relative error of the cubed threshold below $10^{-14}$
for the trial and $10^{-16}$ for the stationary check. The stationary graph check adds the factor $.12501$ instead of $.125$,
widens the threshold by $10^{-13}$ in the required direction, and requires another $10^{-13}$ of slack. The directed trial
construction uses $.1251$ and widens by $10^{-12}$ at thresholds and $2\cdot10^{-12}$ after interpolation. All consumption
inputs are between $.75$ and 8. Knot prices and coordinates are below 101, and horizontal rounding error is below $10^{-13}$.
The cash slope is at most one. Interpolation uses an endpoint plus the fraction of the local difference and the resulting
consumption slopes are at most two in wealth. These bounds cover the arithmetic errors including near coincident knots. The
terminal transformation adds $10^{-12}$ to its correction. The direct initial scaling has an allowance of $1.1\cdot10^{-12}$.

The trial slope calculation starts at $p_T=.037$ with $(1-p_T)^3 L^2>.96$. Backward use
$B_t=p_{t+1}[(r_{t+1}^-)^2/.96]^{1/3}$ and $p_t=B_t/(1+B_t)$, rounding down by $10^{-13}$ at the root and the slope.
Superadditivity of the power mean yields the threshold slope $B_t$, so $p_t$ bounds the cash consumption slope from below. With $m=\rho(J)/\rho(L)$ as in Section~\ref{ra3:trial}, check
\begin{equation}
 m\max(1,s)\prod_{t<T}\max(1,r_t^+(1-p_t))<1.5 \label{ra3:eq:slope}
\end{equation}
with an extra $2\cdot10^{-12}$ on the initial factor and $10^{-14}$ on each remaining factor. Thus the composed increasing
convex test functions have slopes at most 1.5. Saving at zero assets is at most $1.2(1.07)$. On the computational grid the
composed tests stay below $1.5(100+700\cdot1.2\cdot1.07)<2000$, with earlier stationary transitions preserving the wealth
interval.

Mass and moment sums use fewer than 10,000 nonnegative summands per source label and destination. Their extended-precision
relative accumulation error is below $6\cdot10^{-16}$. Binary64 splitting changes the split fraction by less than $10^{-15}$,
and grouping uses positive first moments. Including the labor probabilities and conversion back to binary64 gives a mass and
moment allowance below $10^{-14}$ times total incoming mass on tests bounded by one with slopes at most $.01$. The saving
evaluation costs less than $10^{-12}$ in wealth by the interpolation and slope bounds. Each incoming label mass is checked
below $.51$, and dropping masses below $10^{-29}$ costs less than $2\cdot10^{-24}$ per step. These bounds give the stated
$\epsilon$ for the composed tests, including the inherited stationary calculations. The stationary price signs alone need
only half this allowance. Final extended-precision sums over the ordered atoms have the additional $10^{-11}$ and $10^{-10}$
margins displayed in Section~\ref{ra3:trial}.

\subsection{Which program checks which inequality}\label{ra3:programs}
Table~\ref{ra3:tab:programs} lists the programs. The letters A, B, g1, g3 and old are folders in
\prog{code/risk_aversion_three/}, and the result files are in \prog{outputs/risk_aversion_three/}. The programs
\prog{check_results.py} and \prog{scale_check.py} read the result files and check, in exact arithmetic, that the 257 initial scales
cover the interval without a gap, that every trial path keeps the distance $D$ from the edges of the band, and that the two
margins of Section~\ref{ra3:existence} hold.

\begin{table}[ht]
\centering
\caption{Programs and result files for Theorem~\ref{ra3:thm}.}\label{ra3:tab:programs}

\smallskip\small
\begin{tabular}{@{}llll@{}}
\toprule
Inequality&First program&Second program&Result files\\
\midrule
Return bracket&\prog{g1/station.cpp}&\prog{g3/verify.cpp}&\prog{stationA}, \prog{directB}\\
Trial residuals&\prog{g1/fast.cpp}&\prog{g3/trial.h}&\prog{direct}, \prog{mesh}, \prog{mid}\\
Household and law bounds&\prog{A/dynamic.cpp}&\prog{B/dynamic_b.cpp}&\prog{dynamic}\\
Initial and future costs&\prog{A/start.cpp}&\prog{B/price.py}&\prog{initial}\\
Inequality~\eqref{ra3:eq:point}&\prog{A/derivative.cpp}&\prog{B/g3.cpp}&\prog{derivative}\\
Stocks of every rival&\prog{old/corridor.cpp}&\prog{old/corridor_b.py}&\prog{corridor}, \prog{corridorB}\\
Comparison with a rival&\prog{A/global_a.cpp}&\prog{B/global_b.cpp}&\prog{global}\\
Cover of all price pairs&\prog{A/coverage_a.py}&\prog{B/coverage_b.py}&\prog{coverage}\\
Initial scales and margins&\prog{check_results.py}&\prog{scale_check.py}&\prog{summary}, \prog{scale}\\
\bottomrule
\end{tabular}

\smallskip
\parbox{.95\textwidth}{\footnotesize Result files have the ending \prog{.txt}. Where one name is given for both programs, the
letter A or B follows it, for the first and the second program.}
\end{table}

\section{Convergence and the changes in capital}\label{sec:memory}
For the annual experiments in which convergence is open, the following test relates it to the changes in capital from one date to the next.

\begin{proposition}[A test based on changes in capital]\label{prop:memory}
Fix any of the changes of Theorem~\ref{thm:specified} and its initial distribution. Let $S(k)$ be mean wealth in the invariant distribution of households when all prices and transfers are fixed at those for capital $k$, without market clearing. Write $d_s=|K_{s+1}-K_s|$.
\begin{enumerate}
\item For some $C<\infty$, $0<q<1$ and integer $N$, the same for all equilibria, every path satisfies
\begin{equation}\label{eq:frozen}
 |K_t-S(K_t)|\le Cq^{t-N}+C\sum_{s\ge N}q^{|t-s|}d_s\qquad(t\ge N).
\end{equation}
The bound also holds with the left side replaced by the mean absolute difference in wealth under a coupling to that invariant distribution with the same current labor state.
\item If the stationary stock after the change is unique, a path converges if and only if $d_t\to0$.
\item In the cases of Proposition~\ref{prices} after the change, the left side of \eqref{eq:frozen} can be replaced by $|K_t-K_*|$ with a larger $C$, where $K_*$ is the unique stationary stock. In these cases every path that is eventually monotone converges at least geometrically, including the joint distribution under a coupling.
\end{enumerate}
\end{proposition}
\noindent No numerical constants are given. The proposition does not say that equilibria are monotone or that the changes vanish. It concerns the whole infinite sequence, and a path that looks flat at the end of a finite computation does not verify its condition.

\paragraph{Uniform control of household decisions.}
By the strict asymptotic floor and resource ceiling all stocks from
date $N$ onward belong to a compact interval $I$ with
$\beta r\le b<1$ and positive bounded incomes. Work with arbitrary
price sequences from this interval. Letters $C,q$ below may change
from line to line but always satisfy the stated restrictions.
The details are given because a uniform one-step contraction in
assets need not follow from $\beta r<1$ at high curvature.

As in Paper~3, Theorem~8, for any such sequence and labor history,
incoming assets $a$ at any date lead after $n$ periods to assets
bounded above by
\[
 B+Cq^n(1+a)^\gamma
\]
for a uniform finite $B$. To see this with rebates, let income be in
$[m,M']$ with $m>0$. Consumption $c$ is at least $m$ by threshold
induction. If outgoing assets are $s$, cutting them by a small fraction
and scaling subsequent choices down by this fraction is feasible,
consuming surplus income. Differentiating the lower bound on
the resulting gain gives
$s c^{-\gamma}\le\beta m^{1-\gamma}/(1-\beta)$.
Thus $c$ diverges uniformly with incoming assets. So does $s$
since $g'c\le r's+M'$ by the Euler inequality, with
$g'=(\beta r')^{1/\gamma}$ and primes denoting the next date.

For clarity, the ratio of largest to smallest consumption across
labels at common wealth tends uniformly to one at high wealth.
It is bounded by $M'/m$ by comparison with constant incomes
$m,M'$ at the same returns, homogeneity and monotonicity.
The comparison follows by finite threshold induction.
If the limiting supremum of the ratios at diverging wealth were
$H>1$, take a sequence approaching it. The label with highest
consumption must eventually save less than the label with lowest
consumption since the income gap is bounded. At the smaller saving
the ratio of their successor negative power means bounds the original
ratio above by the Euler equalities and monotonicity in wealth.
Normalize the vector of successor consumptions by its minimum and
pass to a subsequence with fixed labels and limiting vector in
$[1,H]$. Since both transition rows have full support the ratio
of the two power means is strictly below $H$, a contradiction.

Above a sufficiently large cutoff for outgoing assets, every next
consumption is thus at most $(1+\epsilon)b^{1/\gamma}c$, with
this factor strictly below one. On runs of high assets consumption
falls geometrically. Starting at the last visit below the cutoff,
or at the initial date if there is no visit, the bound on
$s c^{-\gamma}$ proves the displayed estimate. Initial holdings
at $N$ are uniformly bounded by the finite number of budgets from
the bounded old stationary support.

In fact, at common prices and shocks the effect of changing incoming
assets in any fixed bounded interval decays geometrically, even for
the largest curvatures. The $n$-step saving map is increasing and
convex as a composition of such maps by threshold inversion.
On a fixed bounded interval its slopes are bounded above by secants
from the right endpoint to $q^{-n/\gamma}$ for all large $n$.
The displayed estimate bounds the numerators uniformly, so the slopes
are $O(q^{n/\gamma})$. This uses a bounded interval of starting
assets and allows arbitrary future subcritical price sequences in $I$.

\paragraph{Sensitivity to future prices.}
For two stock sequences in $I$ let $D_j$ be the supremum over
labels and incoming assets of the absolute difference of date-$j$
marginal utilities at common assets. Then
\[
 D_j\le C(|K_j-\widetilde K_j|+|K_{j+1}-\widetilde K_{j+1}|)
                      +bD_{j+1}.
\]
Indeed, orient the comparison at any label and asset so the
higher marginal utility is in plan one. If it saves strictly more,
its Euler equality and the other plan's inequality, together with
monotonicity of successor consumption, give the bound from the next
date alone. Otherwise its consumption shortfall is no larger than
the cash difference, at most $C(1+a)|K_j-\widetilde K_j|$.
Since $1+a\le C c^\gamma$ in that plan by the budget and the saving
bound, the marginal utility difference is at most
$C|K_j-\widetilde K_j|$. Interchanging the plans as needed proves
the recursion. Iteration is legitimate since $D_j\le 2m^{-\gamma}$.
On bounded asset sets consumption is also bounded above, so inverting
marginal utilities and using the budget bounds the saving difference
there by $C\sum_{k\ge j} b^{k-j}|K_k-\widetilde K_k|$.

\paragraph{Freezing prices.}
At any $t\ge N$, start a household at $N$ from the invariant law
for constant $K_t$ and use the actual labor history from $N$ onward.
This is possible by the invariant labor marginal. The frozen saving
rule contracts assets uniformly over $I$ by the stationary slope
bound $\min(r,(\beta r)^{1/\gamma})$. Compare the two incoming
assets after each step, using the saving difference at actual assets
and then the contraction at frozen prices. At date $t$ their mean
absolute difference is bounded by
\[
 Cq^{t-N}+C\sum_{N\le j<t}q^{t-1-j}
           \sum_{k\ge j}q^{k-j}|K_k-K_t|
\]
for a common $q<1$. For each $k$ summing over $j$ gives a coefficient
at most $Cq^{|k-t|}$. Bound $|K_k-K_t|$ by intervening increments
and sum the geometric tails to obtain \eqref{eq:frozen}.

\paragraph{Implications.}
If increments tend to zero, the right side tends to zero.
Continuity of $S$ on $I$ then makes every limit point stationary.
Uniqueness gives convergence, with the law converging by
Section~\ref{app:limit}. More generally the same conclusion follows
when stationary stocks contain no interval, since a bounded scalar
sequence with vanishing increments accumulates at every point
between its lower and upper limits. The converse is immediate.

For the monotone stationary comparisons, in a neighborhood of
the clearing stock, scaled demand as a function of the return has
strictly negative derivative bounded away from zero, and scaled
supply is nondecreasing. Their absolute gap therefore dominates
a positive constant times $|K_t-K_*|$ there, since the return has
nonzero derivative and the scaling is smooth and positive.
Continuity and uniqueness extend this domination to $I$.

For an eventually monotone path restart the bound at a sufficiently
late $N$. Write $D_t=|K_t-K_*|=\sum_{s\ge t}d_s$.
Summing \eqref{eq:frozen} with this stronger left side over $t\ge j$
gives
\[
 \sum_{t\ge j}D_t\le C(D_j+E_j),\qquad
 E_j=q^{j-N}+\sum_{N\le s<j}q^{j-1-s}d_s .
\]
Since $E_{j+1}=q E_j+d_j$, we also have
$\sum_{t\ge j}E_t=(E_j+D_j)/(1-q)$.
The tail sum of $D_t+E_t$ is therefore at most a fixed multiple of
its initial term, so shrinks geometrically by subtraction.
Comparing directly to fixed prices at $K_*$ in the preceding
coupling proves geometric convergence of the joint law, increasing
the geometric factor slightly if needed.

\section{A five-state economy in which more than one path follows}\label{sec:five}
The economy of this section has five earnings states, risk aversion two, $\beta=.42$, $\delta=.971863$ and no taxes. Households pass through the states $0,1,2,3$ in order, then return to $0$ directly or through a state $Z$ with equal probabilities. Each of the four numbered states has mass $2/9$, and $Z$ has mass $1/9$. The structure is that of the five-state economy of Paper~2, with other parameters. The stationary allocation is as follows.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
State & 0 & 1 & 2 & 3 & $Z$\\
\midrule
Income & 1.01 & .1504855 & .0828345 & .000015882615 & .75\\
Assets & 0 & .01 & .004 & .0614313 & 0\\
Consumption & 1 & .147 & $.147^2$ & $.147^3$ & .75\\
\bottomrule
\end{tabular}
\end{center}
Section~\ref{sec:branches} gives the formulas. The capital share is about $.00108545$.

\begin{theorem}[At least two paths after a productivity increase; computer-assisted]\label{thm:two}
In this economy the stationary equilibrium is unique at every positive level of productivity. Start from the original stationary distribution and increase productivity permanently and without warning by $.1$, $1$, $5$ or $10$ percent. There are at least two perfect-foresight equilibrium paths. At date one, relative to the new steady capital, path A lies in $(.966,.967)$ and path B in $(1.033,1.035)$. Both approach the same cycle of period two, in opposite phases.
\end{theorem}
\noindent The theorem does not count all paths. The parameters are extreme and the economy is not a calibration. The very low income in state 3 makes households save for it, and they leave state 3 with nothing because a high income follows. They also leave $Z$ with nothing. Between these dates Euler equalities determine the growth of consumption, and the budget over each spell fixes its level at given prices. Each capital market therefore depends on a short window of past and future prices. This makes a finite calculation decisive for an infinite path: we enclose the limiting cycle and bound the distance of every date's capital from a proposed sequence by a tolerance that shrinks geometrically. Two programs with different methods show that the market equations have a solution near each proposed sequence. They start from the same proposed sequences, which are input data and are verified by both. Theorem~\ref{thm:two} is Lemma~\ref{lem:onelaw} together with Lemma~\ref{lem:twopaths}.

\subsection{The economy and its stationary equilibrium}\label{sec:branches}
We use the spell structure of Paper~2, Sections 2--6, with new primitives. States $0,1,2,3$ follow in order. From $3$ move to $0$ or $Z$ with equal probabilities, and from $Z$ move to $0$. The numbered states have mass $m=2/9$ each, and $Z$ has mass $1/9$. Set
\[
 \beta=.42,\quad \gamma=2,\quad d=1-\delta=.028137,\quad g=.147,\quad r=g^2/\beta=.05145 .
\]
Let $(a_0,\ldots,a_4)=(0,.01,.004,.995\beta g,0)$, $S=\sum_i a_i=.0754313$,
$K_*=mS$ and $T=(r-d)S$. Define $Y_i=g^i+a_{i+1}-ra_i$ for $0\le i\le3$,
$Y_Z=.75$, $\bar Y=m(\sum_{i=0}^3Y_i+.375)$ and
\[
 \ell_i=Y_i/\bar Y,\quad
 \alpha=\frac{mT}{\bar Y+mT},\qquad A=\frac{(r-d)K_*^{1-\alpha}}{\alpha}.
\]
The initial law has wealth $a_i$ at each numbered state and zero at $Z$.
At $K_*$ the wage is $\bar Y$. Consumption $g^i$ on the numbered states and $.75$ at $Z$ gives interior Euler equalities until $3$. Both resets satisfy the Euler inequalities since $g^4<.75$ and $.75g<1$. This verifies stationarity.

\paragraph{Stationary exclusion.}
Divide goods by the wage relative to $\bar Y$. Write $R$ for a candidate gross return and $x=\sqrt{\beta R}$. Clearing requires $(R-d)\mathbb E a/m=T$. For $R\ge .08$ the contribution from saving in state zero alone exceeds $T$. Indeed next cash must cover $x$ times current consumption by Euler, so this contribution is at least
$(R-d)(xY_0-Y_1)/(R+x)$, increasing in each argument here and above $T$ at $(.08,.183)$, with $.183^2<.08\beta$.

For $d<R\le .08$, $.108<x<.184$ and $R/x=x/\beta<1/2$.
At these prices the wealth policy contracts by at most $.08$ by cash monotonicity of both saving and consumption. Feasibility bounds invariant support by $\max Y_i/.92$, so the invariant law is unique by common labor histories. To construct it, partition the numbered spell into blocks starting and ending with zero wealth. Choose the prefix minimizing entry consumption under this terminal condition, then repeat on the suffix. Within a block the consumption ratio is $x$. Prefix minimality gives nonnegative saving, and the next block starts at consumption at least $x$ times previous consumption by comparing to the combined prefix. These are the weighted-average comparisons in Paper~2, Section 4.
Entry consumption exceeds $.5$ since $\min_{0\le i<3} Y_i/.184^i>.5$ and the four-date ratio is at least $Y_2/(2\beta\cdot.184)>.5$. Final consumption is at most $\sum_{i=0}^3Y_i(.08)^{3-i}<.011$. Both reset inequalities follow. Bounded assets and marginal utilities make the discounted terminal term in the concavity comparison vanish, establishing unrestricted optimality.

For an artificial unbroken spell from $i=0,1$ through 3 set
\[
 D_i=\sum_{j=i}^3 x^{j-i}R^{3-j},\quad N_i=\sum_{j=i}^3 Y_j R^{3-j},\quad
 b_i=0,\quad b_{j+1}=Rb_j+Y_jD_i-x^{j-i}N_i .
\]
With $R=x^2/\beta$, put $P_i=(R-d)\sum_{j=i}^2 b_{j+1}-TD_i$.
The program \prog{code/five_state/stationary.py} recovers these polynomials of degree at most $12-4i$ from values at integers $0,\ldots,12-4i$ by exact forward differences. Indeed $D_i,N_i$ have degree at most $2(3-i)$, and the largest added exponent for $b_{j+1}$ is $\max_{i\le k\le j}(k-i+2(j-k))=2(j-i)$. Check
\begin{itemize}
\item $P_0(g)=0$. After dividing by $x-g$ and substituting $x=.108+z$, all coefficients are nonnegative and the constant is positive.
\item Every coefficient of $(1+z)^8P_1((.108+gz)/(1+z))$ is negative.
\end{itemize}
\begin{lemma}[One stationary law]\label{lem:onelaw}
The two tests on $P_0$ and $P_1$ above hold, and they imply that the stationary equilibrium is unique at every positive level of productivity.
\end{lemma}
\begin{proof}
For $x>g$ the actual ratios $c_j/x^j$ are nondecreasing by Euler. Their weighted mean with weights $x^j R^{3-j}$ equals $N_0/D_0$. Every prefix mean is weakly lower, so assets are at least those of the artificial spell. Thus excess is at least $P_0/D_0>0$. For $x<g$, incoming wealth at 3 is positive since $.108Y_2>Y_3$. If incoming wealth at 2 is zero, wealth at 1 must also be zero by $gY_0<Y_1$ and the interior Euler equality. Remaining saving is at most $Y_2/(1+.108/\beta)<S$. Otherwise the excess is $P_0/D_0$ or $P_1/D_1$ according as wealth at 1 is positive or zero. Both are negative. This leaves only $x=g$, where the stationary allocation clears. Productivity cancels in the wage normalization.
\end{proof}

As a separate check, \prog{code/five_state/stationary_check.py} bisects $[d,.051449]$, $[.051449,.051451]$, $[.051451,.08]$ using outward rounding at $10^{-24}$ and integer square roots. For each of the eight partitions compute block entry consumption as $N_i/D_i$ with the block end in place of 3. Reject a mask only if some internal saving is strictly negative or a cut violates $c_{i+1}\ge x c_i$ strictly. For each remaining mask check $x c_3<\min(c_0,.75)$, $.75x<c_0$, and strict negative or positive excess on the outer intervals respectively. In the middle require a single block and positive derivative of excess in $R$. Retain at least one mask in every leaf. These inequalities suffice by the same contraction and prefix argument.
\subsection{Two infinite paths after each permanent change}\label{sec:fivepaths}
Let productivity become $aA$ with $a=1,1.001,1.01,1.05,1.10$. Multiply goods by $h=a^{-1/(1-\alpha)}$. The new stationary stock in these units is $K_*$, initial wealth is $h a_i$, and at scaled capital $x_tK_*$ we have
\[
 x_0=h,\qquad W_t=x_t^\alpha,\quad R_t=d+(r-d)W_t/x_t,\quad G_t=\sqrt{\beta R_t}.
\]
Earnings are $Y_i W_t$. A separate case holds $a=1$ and adds $(-1000,1026,-26,0,0)10^{-6}$ to date-zero incomes. This experiment balances by equal masses on the numbered states. Its amounts were chosen to display opposite rankings.

A spell with nominal start $s$ begins at $j=\max(0,-s)$, date $s+j$. Set $U=h a_j$, $V=0$ and $H=1$. At steps $i=j,\ldots,3$, date $t=s+i$, multiply $H$ by $G_t$ if $i>j$, then put
\[
 U\gets R_tU+Y_iW_t+\text{transfer}_{it},\qquad V\gets R_tV+H.
\]
Entry consumption $c=U_{\rm end}/V_{\rm end}$ makes terminal savings zero. At each step consumption is $Hc$ and saving is $U-Vc$. In $Z$ consume all earnings. For $t\ge1$ write $E_t$ for the sum of incoming assets from starts $t-3,t-2,t-1$ less $Sx_t$.

\paragraph{Finite inequalities.}
The following tests use the precise decimal proposals in \prog{code/five_state/centers.json}. Any proposals meeting them suffice. Let $z$ be the cycle pair and $M$ the proposed inverse.
\begin{enumerate}
\item Repeat $z$ by parity, use $E=(E_4,E_5)$, and take the sup norm. Check $\det M\ne0$,
$\|ME(z)\|<.01\cdot10^{-18}$, and on the closed $10^{-18}$ box around $z$, $\|I-MDE\|_\infty<.01$. Require the even and odd boxes inside $(1.033,1.034)$ and $(.967,.968)$ respectively.
\item For each case and each order of phases, use the listed entries at dates 1 through 13, the true scaled initial condition at zero and the exact cycle from date 14 as center $p$. With $\varepsilon=10^{-8}$, require
\[
 \max_{1\le t\le16} 2^t|2E_t(p)|<.02\varepsilon,\qquad
 \max_{1\le t\le18}\sum_{k=\max(1,t-3)}^{t+2}
 2^{t-k}|\mathbf 1_{k=t}+2\partial_k E_t|<.98.
\]
Use the full cycle enclosure for any unknown center and, for the derivative test, add radii $\varepsilon/2^{\min(t,14)}$ at every positive date. Check $.966<x_1<.967$ on A and $1.033<x_1<1.035$ on B.
\item On all these full boxes require positive consumption, internal savings between $.001$ and $.1$, complete-spell entry consumption between $.8$ and $1.2$, final consumption below $.02$, $0<G_t<.16$ and $.7<.75W_t<.8$. Evaluate the loss ratios against the welfare bounds below.
\end{enumerate}
\begin{lemma}[Two paths for each experiment]\label{lem:twopaths}
The finite inequalities above hold, and for each listed experiment they give at least two perfect-foresight equilibria from the original stationary distribution, approaching opposite phases of one nonconstant cycle.
\end{lemma}
\begin{proof}
The cycle map $x\mapsto x-ME(x)$ contracts and maps the box into itself. Invertibility gives clearing. On the closed path ball $\sup_{t\ge1}2^t|x_t-p_t|\le\varepsilon$, use $x\mapsto x+2E(x)$. Each row involves only dates $t-3$ through $t+2$, truncated at zero. From 17 onward the center residual vanishes and the two derivative bounds repeat by parity. The shift and row tests thus give a contraction into the same ball in a complete metric. Its fixed point clears at every date, and discrepancies from the chosen phase vanish. The intervals at date one separate the paths. Both resets hold strictly by the bounds on $G$ and consumption. The allocations solve the Euler system with complementarity. Bounded marginal utilities and assets imply optimality by concavity and discounting as before. Each numbered state carries the cohort coming from its predecessor and both possible entries into state zero carry zero assets. This proves distributional consistency and gives convergence to the phase laws by continuity.
\end{proof}

\paragraph{Arithmetic.}
The program \prog{code/five_state/paths.py} uses outward integer bounds on $10^{-38}\mathbb Z$ and brackets square roots by consecutive lattice points. For a power $x^b$ it uses $z=(x-1)/(x+1)$ with $|z|<.1$. Truncate $2\sum_{i\ge0}z^{2i+1}/(2i+1)$ at $i=19$, bounding the error by $3(.1)^{41}$. For $|b\log x|<1/4$ truncate the exponential at degree 26 with error at most $2(1/4)^{27}/27!$. Each remainder fits in one lattice unit. To differentiate the terminal budget, hold entry consumption fixed, differentiate the forward wealth recursion using $W'=\alpha W/x$, $R'=(\alpha-1)(R-d)/x$ and $d\log G=dR/(2R)$. If the resulting terminal asset derivative is $b_4$, subtract $V b_4/V_{\rm end}$ at each outgoing asset to restore the endpoint. The present-value method of the second program is described in Section~\ref{app:welfare}.
\subsection{How far the example lies from annual parameters}\label{app:distance}
The following measure was fixed before the search. With $I_j$ the four annual intervals in order $(\beta,\gamma,\alpha,\delta)$, set
\[
 D=\max_j\frac{\operatorname{dist}(\theta_j,I_j)}{|I_j|},
 \qquad (|I_j|)_j=(.05,4,.15,.08).
\]
Earnings, the initial law and productivity do not enter the score. One unit means one full interval width in the most distant coordinate. The convention gives no credit for moving a second parameter closer while the worst coordinate stays fixed.

\paragraph{Search.}
The search is computed only and is part of no proof.
For the five states of Paper~2 we varied the undepreciated share, then the discount factor, growth $g$, and the three interior assets. We used $r=g^2/\beta$ and constructed positive earnings from budgets. The polynomial sign at $-1$ in Paper~2, Section~9, guided the search. We tried points just below a sign change in $d$ and solved for alternating prices. This is a search criterion only. The program \prog{code/five_state/search.py} replays selected steps. The proof uses only the resulting numbers, each of which is verified. We claim no optimality across parameter values or labor chains.

\paragraph{Can the model period be longer than a year?}
A model period of $T$ years must satisfy both $\beta=.96^T$ and $d=.92^T$. The table entries follow by powers at the two neighboring integers.
\begin{center}\small
\begin{tabular}{lrrl}
\toprule
Example & $D$ & $T$ fitting $\beta$ & Discrepancy in $d$\\
\midrule
This paper, five states & $10.6482875$ & $(21,22)$ & $.92^{22}>.028137$\\
Paper 2, five states & $10.9875$ & $1$ & $.92>.001$\\
\bottomrule
\end{tabular}
\end{center}
No finite $T$ fits both parameters, even allowing fractional years. The capital shares are also below $.25$ and do not change under this convention. Relabeling these periods does not supply an annual interpretation. The example here is slightly closer to the annual ranges than that of Paper~2, and it remains more than ten interval widths away. The measure ignores the extreme earnings profile.

\section{Welfare and the choice of a path}\label{sec:welfare}
For an equilibrium path let $V$ be the constant consumption that gives the same expected utility, so that $u(V)=(1-\beta)\E\sum_{t\ge0}\beta^tu(c_t)$, before the earnings state is known. We report $100(V_2/V_1-1)$ for a move from path~1 to path~2. This is a common proportional change of consumption at every history, and it need not describe the gain of any particular earnings group.

In the five-state economy the choice of path matters. After a productivity increase of one percent, a household would need about $.447$ percent more consumption at every date and history on path B to be as well off as on path A. After an increase of $.1$ percent the sign of the ex ante welfare change against the old stationary allocation depends on the path. The opposite signs come from leaving the stationary path and not from the reform: without any reform, two paths of the same kind already give about $+.2249$ and $-.2221$ percent against staying. These two numbers are computed in floating point and are part of no proof. Table~\ref{tab:welfare} gives the figures, and Section~\ref{app:welfare} shows how they are obtained.

\begin{table}[ht]
\centering
\caption{Welfare in the five-state example, in percent of consumption (computer-assisted enclosures). ``Stationary'' means that the economy stays at the old steady state. The comparisons of B with A hold the new productivity fixed. The transfer is paid at date zero with productivity unchanged; it collects $.001$ from each household in state 0 and $.000026$ from each in state 2, and pays $.001026$ to each in state 1. Its amounts were chosen to display a reversal.}\label{tab:welfare}
\small
\begin{tabular}{@{}llr@{}}
\toprule
Experiment & Comparison & Percent of consumption\\
\midrule
Productivity $+.1\%$ & Stationary to A & $[.298093,.298095]$\\
 & Stationary to B & $[-.149086,-.149084]$\\
\midrule
Productivity $+1\%$ & B to A & $[.446775,.446777]$\\
Productivity $+5\%$ & B to A & $[.442180,.442182]$\\
Productivity $+10\%$ & B to A & $[.436785,.436787]$\\
\midrule
One-time transfer & A to A with transfer & $[.0002840,.0002852]$\\
 & B to B with transfer & $[-.0002673,-.0002661]$\\
\bottomrule
\end{tabular}
\end{table}

At annual parameters the welfare error from the choice of a path is zero in the cases of Theorems~\ref{thm:main}, \ref{thm:small}, \ref{ra2:thm} and~\ref{ra3:thm}, because there is only one path. In the other annual experiments Section~\ref{app:bounds} gives an upper bound on the difference in welfare between any two paths. It is below $48$ percent of consumption for the two-state productivity experiments at integer risk aversion from one to five. A bound of this size says little about a small reform.

\subsection{Welfare on the two paths of the five-state example}\label{app:welfare}
The figures of this subsection are computer-assisted. In the five-state economy of Section~\ref{sec:five}, write
$L=\sum_{t\ge0}\beta^t\mathbb E(1/c_t)$ in the goods units used in
the path check. With productivity multiplier $a$, scaled goods equal
$h=a^{-1/(1-\alpha)}$ times original goods. Hence the loss in original
goods is $hL$. The gain from B to A within a policy is
$100(L_B/L_A-1)$ percent. With the original stationary path as reference,
the gain after the productivity reform is $100(L_*/(hL)-1)$, where
\[
 L_*=\frac{(2/9)\sum_{i=0}^3g^{-i}+4/27}{1-\beta}.
\]
For the separate date-zero transfer the comparison instead holds
the choice of limiting phase fixed. Use $100(L_{\rm base}/L_{\rm transfer}-1)$
on each of the two paths. This compares endpoints and makes no monotonicity
claim about intermediate policies.

\begin{center}\small
\begin{tabular}{lr}
\toprule
Policy & Gain from B to A in percent\\
\midrule
Unchanged & $[.447965,.447967]$\\
Date-zero transfer & $[.448519,.448521]$\\
Productivity $+.1\%$ & $[.447845,.447847]$\\
Productivity $+1\%$ & $[.446775,.446777]$\\
Productivity $+5\%$ & $[.442180,.442182]$\\
Productivity $+10\%$ & $[.436785,.436787]$\\
\bottomrule
\end{tabular}
\end{center}
Relative to staying stationary, the $.1\%$ productivity increase
gives $[.298093,.298095]\%$ on A and $[-.149086,-.149084]\%$ on B.
The separate transfer changes consumption equivalents by
$[.0002840,.0002852]\%$ on A and $[-.0002673,-.0002661]\%$ on B.

\paragraph{A second program.}
The second program, \prog{code/five_state/paths_check.py}, uses the same proposals
as \prog{code/five_state/paths.py}. On every remaining stretch of a spell, let $P_i,H_i$
be products of returns and Euler growth factors from the date after entry
through $i$, with both products one at entry $j$. For income $y_i$
inclusive of any transfer and entering wealth $b$, it uses
\[
 c_i=H_i\frac{R_j b+\sum_{k=j}^3 y_k/P_k}
                    {\sum_{k=j}^3 H_k/P_k}.
\]
It propagates interval derivatives of this quotient through the budgets.
It rounds out on $10^{-40}\mathbb Z$, brackets square roots by
integer square roots and the next integer, and expands $x^p$ through
degree 47 in $x-1$ for $|p|\le1$, $|x-1|\le1/8$. The absolute
remainder is at most $(1/8)^{48}(8/7)<10^{-40}$ since the binomial
coefficients have magnitude at most one. It factors out $1/a$ when
computing $h$. It checks the cycle and path inequalities including
both tail parities. A period loss is bounded by summing the four
reciprocal consumptions with weight $2/9$ and that at $Z$ with
weight $1/9$. Starting at date 17 every price in each relevant spell
lies in the uniform two-phase boxes. If $I_t$ encloses these period losses,
the remaining discounted sum lies in
$\beta^{17}(I_{17}+\beta I_{18})/(1-\beta^2)$ by a geometric series.
This proves that the finite interval ratios enclose infinite welfare.
Neither program sets future deviations to zero.
\subsection{How large could the welfare error be at annual parameters?}\label{app:bounds}
Fix the starting law and the policy. Define $V$ as
the constant consumption giving utility
$(1-\beta)\sum_{t\ge0}\beta^t\mathbb E u(c_t)$ under the one-period
utility function $u$. Let $G$ solve $F'(G)=1/\beta$ before taxes
at the new productivity. Write $W=w(G)$ and set
\[
 \begin{gathered}J=\min(K_0,K_R),\qquad U=\max(K_0,M),\qquad
 b_i=\min\{y_i(J),y_i(U)\},\\
 L=u^{-1}\bigg(\sum_i\pi_i u(b_i)\bigg),\qquad
 H=W+(1/\beta-1)K_0 .\end{gathered}
\]
Here $K_R,M,y_i$ are the post-reform quantities of
Section~\ref{app:exist}. For every equilibrium,
\[
 0<L\le V\le H.
\]
Income is concave in capital. Its minimum over the feasible interval
is at an endpoint. Consuming all cash from the outset is feasible
and achieves at least the stated lower utility since labor is stationary.
For the ceiling, concavity gives $F(K)\le W+K/\beta$.
Multiply aggregate feasibility by $(1-\beta)\beta^t$, telescope
and use Jensen's inequality over dates and households.
Thus the absolute selection error in consumption equivalents
relative to either path is at most $100(H/L-1)$ percent.
It concerns exact equilibria. An unverified numerical path can
also have residual or truncation errors.

\paragraph{Bound using agreement over a finite horizon.}
For $\gamma>1$ suppose two equilibria have identical capital at
dates $0,\ldots,N-1$. Either household can copy the other's
plan on this prefix and consume all cash thereafter. Since power
utility in the normalization $u(c)=c^{1-\gamma}/(1-\gamma)$ is negative,
dropping the original continuation gives
\[
 (V_1/V_2)^{\gamma-1}
 \le 1+\beta^N(H/L)^{\gamma-1}.
\]
Indeed the copied utility on the prefix exceeds the original
lifetime utility and the new continuation adds at least
$\beta^N u(L)$. The bound holds in either direction. More generally,
replace the one on the right by $\lambda^{1-\gamma}$ if at each
date of the prefix a fraction $\lambda$ of the copied consumption is
affordable. One sufficient choice, in the direction from plan 1
to prices 2, starts at $z_{-1}=1$ and takes
$z_t=\min\{1,z_{t-1}r_{2t}/r_{1t},\min_i y_{2it}/y_{1it}\}$ and
$\lambda=\min_{0\le t<N}z_t$. Saving $z_t$ times plan 1's saving
leaves at least $z_t$ times its consumption by the budget.
A necessary departure at some unknown date supplies no such
prefix agreement.

\paragraph{Numerical implications.}
These numbers are computer-assisted, because they use return brackets of Paper~2. For the unchanged two-state economy use Paper~2, Theorem~4,
Proposition~4 and Theorem~19, in particular $R>1.03552$ at
$\gamma=4$ and $R>1.03360$ at $\gamma=5$. Write $S$ for stationary
capital. Since $G/W=675/146$ and
$S/G=[(73/600)/(R-.92)]^{25/16}$, these bounds give
$S/G<1.085,1.114$ respectively by raising to power 16.
The income floor in units of $W$ is just $\ell_i$.
The power means of $.8,1.2$ of orders $-3,-4$ exceed $.924,.909$
respectively, by cubing and taking fourth powers.
Thus $H/L<1.31,1.34$, giving error below $31\%,34\%$ respectively.
If capital agrees for 100 dates these bounds fall below $1.3\%,1.4\%$
since $.96^{100}<.017$ and $(1+x)^{1/p}\le 1+x/p$ for $p\ge1$.

For all five integer curvatures the untaxed two-state initial law
has $S/G_{\rm old}<1.114$ by the same price brackets.
For productivity changes between $-10\%$ and $+10\%$ at zero tax,
$K_0/G<1.114(.9)^{-25/16}<1.32$ and
$w(J)/W\ge(1.1)^{-9/16}>.94$. The lowest power mean is
the one at curvature five by monotonicity of means, so
$H/L<(1+1.32(675/146)/24)/(.94\cdot.909)<1.48$.
These ceilings are conservative. For the other chains and for
tax changes the endpoint formula applies directly, with the
chosen pre-reform stationary stock. If only bounds on that
stock are known one may use $K_{R,\rm old}$ in $J$ and $M_{\rm old}$
in $U$ and $H$ by Section~\ref{app:exist}.

\section{Related literature}\label{sec:literature}
\paragraph{Stationary equilibria and transitions.} The model is that of Aiyagari (1994). Most uniqueness results for economies of this kind concern stationary equilibria. Light (2020) proves uniqueness in this model for relative risk aversion at most one and a production function with a gross-substitutes property. Achdou et al. (2022) prove it in a continuous-time Huggett economy without borrowing when the elasticity of intertemporal substitution is at least one. Such results do not settle the number of transitions. Calvet (2001) finds a continuum of equilibria in an infinite-horizon exchange economy with income risk whose steady state is unique; with a finite horizon the equilibrium there is unique. Toda and Walsh (2024) trace this to the absence of a terminal condition at infinity. Walsh and Young (2024) compute self-fulfilling paths between steady states of an Aiyagari economy with three steady states. Walsh (2026), who proves that one example has at least three steady states, writes that little is known about stability and determinacy.

\paragraph{Uniqueness and existence of transitions.} Ndiaye (2026) proves uniqueness of transitions in a continuous-time Huggett economy without borrowing, with an elasticity of intertemporal substitution of at least one and interest rates that are fixed after some date, if aggregate consumption satisfies intertemporal gross substitutes. H\"ofer and H\"ofer (2026) prove existence of a dynamic equilibrium from any admissible initial distribution, without uniqueness, in a class of continuous-time economies with log utility that includes production economies.

Pr\"ohl (2025) studies recursive equilibria in an economy with aggregate and idiosyncratic risk. She states existence (Theorem~18), and uniqueness within an admissible set of policies that are smooth functions of the wealth distribution (Lemma~20 and Proposition~21). She states that uniqueness remains without aggregate risk and then concerns the transition from the initial distribution (p.~31). She notes that other recursive or sequential equilibria may exist outside the admissible set (p.~30). Her statement allows for aggregate risk, is not tied to particular parameter values and compares policy functions within that set. Our theorems hold for the stated cases without aggregate risk, with computer-assisted proofs. They compare all sequential equilibrium paths from one initial distribution, whether or not a path comes from a policy function of the current distribution.

Boppart, Krusell and Mitman (2018) compute the perfect-foresight path after a small temporary shock, with the economy assumed to be back in its steady state after a fixed number of periods (p.~83). They write that they do not characterize the uniqueness of this path, and they leave the question for future research (p.~91).

We study the nonlinear Aiyagari economy in discrete time at given parameters and impose no terminal condition. We prove that exactly one transition follows the changes of Theorem~\ref{thm:main}: productivity changes at log utility between $-15.3$ and $+11.9$ percent, the repeal of a capital income tax of $10$ or $20$ percent, and the introduction of a tax of exactly $10$ percent. We prove the same for productivity changes of up to ten percent at risk aversion exactly two (Theorem~\ref{ra2:thm}) and of one percent at risk aversion exactly three (Theorem~\ref{ra3:thm}).

\paragraph{Computer-assisted verification.} Kubler (2011) gives a condition, which can be checked by computation, under which an exact equilibrium lies close to a computed approximate one in stationary economies described by finitely many polynomial conditions. His application is an economy with overlapping generations. The condition gives existence near the approximation and not uniqueness: the set that it verifies may contain several equilibria (p.~1385). The finite tests behind Theorems~\ref{thm:main}, \ref{ra2:thm} and~\ref{ra3:thm} have a further purpose: with the arguments in the text they exclude every second path. For Theorems~\ref{ra2:thm} and~\ref{ra3:thm} a part of the tests also places an equilibrium path near a computed one.

\paragraph{Convergence.} Huggett (1997, Theorem~2) shows, for Markov earnings and bounded utility with convex marginal utility, that on every equilibrium path capital rises over time while it is below the steady state of the economy with complete markets. He gives no theorem on convergence, and he computes a path that is not monotone and returns slowly to the steady state. Without earnings risk and with equal discount factors, Hernandez (1991), as described by Huggett (1997), shows that capital converges monotonically to the steady state from any distribution of capital if capital income increases in capital. Theorem~\ref{cv:thm} proves convergence at log utility for productivity changes between $-1.8$ and $+2.1$ percent, Theorem~\ref{ra2:thm} at risk aversion two for changes of up to ten percent, Theorem~\ref{ra3:thm} at risk aversion three for changes of one percent, and Theorem~\ref{thm:small} for changes that are sufficiently small.

\paragraph{Linearized models.} Auclert et al. (2026) give a test of determinacy for linearized models with heterogeneous agents, and Hagedorn (2026) gives a criterion for local determinacy in incomplete-markets models with government bonds. These tests concern the economy near a steady state. Theorems~\ref{thm:main}, \ref{thm:small}, \ref{ra2:thm} and~\ref{ra3:thm} concern all perfect-foresight paths of the nonlinear economy from one initial distribution.

\paragraph{Reforms of the tax on capital income.} Studies of tax reform compute the transition that follows a policy change. Domeij and Heathcote (2004) compute the transition after permanent, unanticipated changes of the capital income tax, with the labor tax adjusted, and find that most households lose from its reduction. In the version of 2003 the path is computed on the assumption that the economy has reached a new steady state by a fixed date (pp.~35--36). Our tax experiments use equal rebates and lower rates, and they do not cover theirs. Dyrda and Pedroni (2023) compute the transition to the final stationary equilibrium for each tax policy that they consider. The question here is whether such a computed transition is the only equilibrium from its starting point.

\paragraph{Several paths and cycles in related models.} In the deterministic one-sector model with unequal discount factors and a no-borrowing constraint, the stationary equilibrium is unique (Becker, 1980) and can occur together with a cycle of period two (Becker and Foias, 1987). Sorger (1994, Theorem~1), as described by Becker and Mitra (2012, Section~5.3), has the stationary equilibrium and a periodic equilibrium from the same initial distribution of capital. The most patient household holds all the capital on both paths. By the convergence result of Becker and Foias, production is not Cobb--Douglas in such an example. Papers~1 and~2 of this series construct cycles, and several paths from one stationary distribution, in Aiyagari economies with a unique steady state and extreme parameters. Section~\ref{sec:five} gives such an economy for a permanent change of productivity.

\section{How this work was carried out}\label{sec:how}

{\sloppy The results, proofs and programs of this paper were developed with the assistance of AI tools, along with the author's Economic Modeling Studio, under the author's direction. The author is responsible for the content and for any errors.\par}

\textbf{Status of the results:}
\makeatletter\@beginparpenalty=10000 \makeatother
{\sloppy
\begin{itemize}
\item Theorem~\ref{thm:main}: proved, computer-assisted. It collects Theorem~\ref{sc:thm} (productivity), Theorem~\ref{cv:thm} (convergence), Theorem~\ref{thm:dated} (repeal of a tax) and Theorem~\ref{tx:thm} (introduction of a tax).
\item Theorem~\ref{thm:small}: proved, computer-assisted. The inequalities with growing weights are checked at $\gamma=1$ by \prog{code/small_changes/log.py} and separately by \prog{code/small_changes/log_check.py}, and at $\gamma=2,3$ by \prog{code/small_changes/curvature.py} and separately by \prog{code/small_changes/curvature_check.py}. The exclusion of distant paths rests on the finite tests of Paper~2, Sections~14 and~20. The proofs in the text supply the construction of the path, its convergence and the comparison of infinite paths. No size of the change is given.
\item Theorem~\ref{thm:specified}: proved in the text, without a computation.
\item Theorem~\ref{sc:thm}: proved, computer-assisted. The program \prog{code/scaled/corridor.py} checks the bounds on capital; \prog{code/scaled/domain.py} and \prog{code/scaled/residual.cpp} give the bounds on consumption, which \prog{code/scaled/check_claims.cpp} checks again; the pointwise inequality is checked by \prog{code/scaled/verify.cpp} and separately by \prog{code/scaled/verify_b.cpp}. The proof in the text supplies the comparison of two infinite paths and existence.
\item Theorem~\ref{cv:thm}: proved, computer-assisted. The comparison with weights that do not fall is checked by \prog{code/scaled/energy.cpp} with \prog{code/scaled/integrate.cpp} and separately by \prog{code/scaled/compare.cpp} with \prog{code/scaled/mean.cpp}; further programs in the same folder check the estimates for the household and the margins.
\item Theorem~\ref{thm:dated}: proved, computer-assisted. The bounds on capital are checked by \prog{code/dated_stages/capital_bounds/run.py} and separately by \prog{code/dated_stages/capital_bounds_check.py}. The comparison is checked by \prog{envelope.py}, \prog{stages.py} and \prog{energy.cpp} in \prog{code/dated_stages/moving_paths/}, and separately by \prog{household_check.py}, \prog{stages_check.py} and \prog{energy_check.cpp} in \prog{code/dated_stages/}. The distribution before the repeal is bounded by \prog{code/dated_stages/old_tax/verify_tax.py} and \prog{code/dated_stages/old_law.py}, and separately by \prog{code/dated_stages/old_tax_check.py}. The bound for a computed path in Section~\ref{sec:dated} has the same status.
\item Theorem~\ref{tx:thm}: proved, computer-assisted. The bounds on capital are checked by \prog{tax_corridor.cpp} and separately by \prog{taxcorr_b.py} in \prog{code/tax_and_curvature/}; the household bounds by \prog{envelope.py} and separately by \prog{independent.py}, and the comparison by \prog{energy.cpp} and separately by \prog{independent.cpp}, all in \prog{code/tax_and_curvature/tax/}.
\item Theorem~\ref{g2:thm}: proved, computer-assisted. The programs in \prog{code/tax_and_curvature/} come in pairs: \prog{corridor.cpp} and \prog{corridor_b.py}, \prog{radial_a.py} and \prog{radial_b.py}, \prog{g2a.py} and \prog{g2b.py}, \prog{g3a.cpp} and \prog{g3b.cpp}, \prog{margin_a.py} and \prog{margin_b.py}. The range is minute, and convergence is not claimed.
\item Theorem~\ref{ra2:thm}: proved, computer-assisted. The programs in \prog{code/risk_aversion_two/} come in pairs, listed in Table~\ref{ra2:tab:programs}. The proof in the text supplies the construction of the path, its convergence and the comparison of infinite paths. It uses the stationary results of Paper~2, Sections~19.1 and~20.1. Convergence has no stated rate.
\item Theorem~\ref{ra3:thm}: proved, computer-assisted. The programs in \prog{code/risk_aversion_three/} come in pairs, listed in Table~\ref{ra3:tab:programs}. The proof in the text supplies existence, convergence and the comparison of infinite paths. It uses the stationary results of Paper~2, Section~20. Convergence has no stated rate.
\item Theorem~\ref{thm:two}: proved, computer-assisted. The stationary equilibrium is checked by \prog{code/five_state/stationary.py} and separately by \prog{code/five_state/stationary_check.py}, the paths by \prog{code/five_state/paths.py} and separately by \prog{code/five_state/paths_check.py}. The proof in the text supplies optimality and the reduction of infinitely many markets to finitely many checks. The theorem does not count all paths.
\item Propositions~\ref{prop:scale}, \ref{prices} and~\ref{prop:memory}: proved in the text, without a computation.
\item Proposition~\ref{prop:local}: proved, computer-assisted, from the finite tests of Paper~2; \prog{code/small_changes/local_check.py} checks the inequalities at $\gamma=2,\ldots,5$ again. It gives no radius. The two bounds on market-clearing errors in Section~\ref{sec:small} (factors $6$ and $40$) have the same status, and so has the conditional statement at $\gamma=4,5$ in Section~\ref{app:highglobal}.
\item Lemmas~\ref{lem:trunc}, \ref{lem:dated}, \ref{lem:lift}, \ref{g2:lem:sum}, \ref{g2:lem:comp}, \ref{ra2:lem:diff}, \ref{ra2:lem:comp} and~\ref{ra3:lem:diff}: proved in the text. Lemmas~\ref{lem:repeal}, \ref{ra2:lem:center}, \ref{ra3:lem:trial}, \ref{lem:onelaw} and~\ref{lem:twopaths}: proved, computer-assisted, as parts of Theorems~\ref{thm:dated}, \ref{ra2:thm}, \ref{ra3:thm} and~\ref{thm:two}.
\item The welfare figures of Table~\ref{tab:welfare} and Section~\ref{app:welfare}: certified enclosures, from \prog{code/five_state/paths.py} and separately \prog{code/five_state/paths_check.py}. The bound $L\le V\le H$ of Section~\ref{app:bounds} is proved in the text; its numerical values use return brackets of Paper~2 and are computer-assisted.
\item The search of Section~\ref{app:distance}: computed in floating point, not proved. No proof uses it.
\end{itemize}}

\textbf{What remains open:} At log utility convergence is open for productivity changes outside $[.9817,1.0218]$, for the repeal of a tax of $10$ or $20$ percent and for the introduction of a tax of $10$ percent. Uniqueness at log utility is open for productivity changes outside $[.8467,1.1197]$, for the introduction of a tax at any other rate that is not sufficiently small, and for the repeal of a tax at any other such rate, $36$ percent included. At risk aversion exactly two uniqueness is open for productivity changes outside $[.90,1.10]$, and at exactly three for those outside $[1.016^{-16/25},.984^{-16/25}]$. At both values it is open for every change of the tax that is not sufficiently small. No rate of convergence is known for the changes of ordinary size at these two values. At other values of risk aversion above one uniqueness is open for every change considered here. Other earnings processes, other values of the discount factor, the capital share and depreciation, initial distributions other than the old stationary one (up to a common scale), changes that are temporary or announced in advance, and aggregate risk are not treated. In the five-state economy the number of paths is not known.

\textbf{Limits:} The annual benchmark is a stylized process with two earnings states and not an estimated earnings model. The results hold for its exact parameters, for permanent and unanticipated changes and for perfect foresight without aggregate shocks. Uniqueness for changes of ordinary size is proved at log utility, at risk aversion exactly two for productivity changes of up to ten percent, and at risk aversion exactly three for productivity changes of about one percent. Nothing follows for values between these or above three, and no tax change of ordinary size is covered at risk aversion two or three. Theorems~\ref{ra2:thm} and~\ref{ra3:thm} prove convergence without a rate, and their ranges are what the method certifies and not boundaries found in the economy. The neighborhood in Theorem~\ref{thm:small} has no stated size, and the ranges of Theorem~\ref{g2:thm} are a few parts in a billion. The geometric factor in Theorem~\ref{cv:thm} comes from the method of proof and does not describe the economy: in our computed transitions, which are not part of any proof, about $11$ percent of the gap to the new steady state closes in a year at first and about $1$ percent a year much later. The proofs take the stationary results of Paper~2 as given, and that paper has not been peer reviewed. The five-state economy is an example with extreme parameters and not a calibration: the discount factor is $.42$, depreciation is $97.2\%$, the capital share is about $.11\%$ and earnings in one state are close to zero. The welfare differences between its paths do not carry over to the annual economy.

{\sloppy\textbf{Programs and saved outputs:} The programs are in the folder \prog{code/} of \url{https://github.com/tatashbar/aiyagari-unique-transition-paths}, and their saved outputs are in \prog{outputs/}. The command \texttt{python3} \prog{code/verify.py} runs all the checks. Those of Theorem~\ref{ra2:thm} take about an hour on a computer with 16 processors, those of Theorem~\ref{ra3:thm} between one and two hours, and all others about forty minutes together.
The command needs Python~3.11 or later with assertions enabled, the compiler GNU \texttt{g++} with C++20, and no other package; the checks of Theorem~\ref{ra2:thm} need about 8~GB of memory. Outside the folders \prog{code/risk_aversion_two/} and \prog{code/risk_aversion_three/} the programs use integer and rational arithmetic, with three exceptions: \prog{code/dated_stages/moving_paths/energy.cpp}, \prog{code/tax_and_curvature/tax/energy.cpp} and \prog{code/tax_and_curvature/g3b.cpp} use floating-point intervals that are widened at every operation. For each of these three a second program checks the same inequalities in integer arithmetic. In the two folders just named, both programs of a pair use outward-widened floating-point intervals, or floating-point arithmetic with proved error allowances, for the pointwise inequality along the line, for the comparison with an arbitrary other path and in part of the checks of the trial paths. For the cost at date zero and for the bounds at each date some of the programs use such arithmetic as well. The programs read tables of proposed bounds, kept in the same folders, and verify every inequality that the proofs need of them, however the tables were found. Some programs also read tables of Paper~2, which are in the repository of that paper; \prog{code/README.md} says how to fetch them.\par}

\textbf{Earlier work:} The model is that of Aiyagari (1994). Uniqueness of stationary equilibria at low risk aversion is due to Light (2020), uniqueness of transitions in a Huggett economy under a gross-substitutes condition to Ndiaye (2026), and existence of dynamic equilibria in a class of continuous-time economies to H\"ofer and H\"ofer (2026). Pr\"ohl (2025) states uniqueness within a class of recursive policies. The rise of capital below the steady state of the economy with complete markets, on every equilibrium path, and the lower bound for stationary capital are due to Huggett (1997) for bounded utility without a tax, the first of them with convex marginal utility. Several paths from one initial condition are known in related economies from Sorger (1994) and Calvet (2001). The two-state benchmark, its stationary equilibrium and the comparison of a path with the stationary one come from Paper~2 of the series, as does the structure of the five-state economy; the existence argument and the treatment of late dates adapt Paper~3. The proofs use standard tools: concavity and Euler inequalities, Jensen's inequality, the fixed-point theorems of Brouwer and of Schauder and Tychonoff, and contractions on spaces of sequences. Section~\ref{sec:literature} gives the comparisons.

{\sloppy\textbf{The series:} This text is Paper~4 of the series ``Uniqueness and Dynamics in the Aiyagari Model'', which has four papers, all work in progress: Paper~1, ``A Unique Steady State Does Not Guarantee Convergence in the Aiyagari Model'' (Atashbar, 2026a; \url{https://github.com/tatashbar/aiyagari-unique-steady-state-no-convergence}; \href{https://doi.org/10.5281/zenodo.25672721}{doi:10.5281/zenodo.25672721}); Paper~2, ``A Unique Steady State Does Not Determine the Future in the Aiyagari Model'' (Atashbar, 2026b; \url{https://github.com/tatashbar/aiyagari-unique-steady-state-dynamic-multiplicity}; \href{https://doi.org/10.5281/zenodo.25672812}{doi:10.5281/zenodo.25672812}); Paper~3, ``Stationary Uniqueness, Dynamic Determinacy, and Global Convergence in the Aiyagari Model'' (Atashbar, 2026c; \url{https://github.com/tatashbar/aiyagari-uniqueness-determinacy-convergence}; \href{https://doi.org/10.5281/zenodo.25672814}{doi:10.5281/zenodo.25672814}); Paper~4, this text (\url{https://github.com/tatashbar/aiyagari-unique-transition-paths}).\par}

{\sloppy\textbf{Changes from Version 1.0:} Version~1.1 adds two theorems with their proofs and programs: Theorem~\ref{ra2:thm} (Section~\ref{ra2:sec}), on productivity changes of up to ten percent at risk aversion two, and Theorem~\ref{ra3:thm} (Section~\ref{ra3:sec}), on productivity changes of one percent at risk aversion three. The sentences that say what is proved and what is open are brought in line with them, and what follows the new sections is renumbered: Theorem~9 of Version~1.0 is now Theorem~\ref{thm:two}. The sentences on earlier work are corrected and extended. Huggett (1997) allows for Markov earnings, not only for independent ones, and his Theorems~1 and~2 are now credited in Section~\ref{app:exist}. The source of the parameters and of the earnings grid is named. Pr\"ohl (2025), Boppart, Krusell and Mitman (2018), Kubler (2011) and Hernandez (1991) are added, and Domeij and Heathcote (2004) are described more exactly. No other statement, proof or number changed. Version~1.2 shortens the section on how the work was carried out. No result, proof or program changed.\par}

{\sloppy}
\end{document}